\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\makeatletter
\newcommand{\keeptogether}{\interlinepenalty=10000 \predisplaypenalty=10000 \postdisplaypenalty=10000
  \interdisplaylinepenalty=10000 \@itempenalty=10000 \@beginparpenalty=10000 \@endparpenalty=10000 }
\AtBeginEnvironment{theorem}{\keeptogether}
\AtBeginEnvironment{lemma}{\keeptogether}
\AtBeginEnvironment{proposition}{\keeptogether}
\AtBeginEnvironment{corollary}{\keeptogether}
\AtBeginEnvironment{definition}{\keeptogether}
\makeatother

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\appto\th@definition{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother

\newcommand{\papertitle}{An inverse theorem for the biased edge-isoperimetric inequality}
\newcommand{\E}{\mathbb{E}}                                  %

\newcommand{\ee}{\mathrm{e}}                                  %
\newcommand{\dd}{\mathrm{d}}                                  %
\newcommand{\eps}{\varepsilon}                                %
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cube}[1]{\{0,1\}^{#1}}
\newcommand{\by}[1]{\overset{\raisebox{1.6pt}{\text{\tiny #1}}}}

\newcommand{\mup}{\mu_p}                                      %
\newcommand{\mupin}[2][p]{\mu_{#1}^{#2}}                      %
\newcommand{\Mpin}[2][]{M_{#1#2}}                             %
\newcommand{\ecost}{\mathfrak{e}}                             %
\newcommand{\Bc}{B_c}                                         %
\newcommand{\Ec}{E_c}                                         %
\newcommand{\Dbin}[2]{D(#1\,\Vert\,#2)}                       %
\newcommand{\Dstr}{D_{\mathrm{str}}}
\newcommand{\Dwk}{D_{\mathrm{wk}}}
\newcommand{\Epsi}{E_{\psi}}
\newcommand{\EHel}{E_{\mathrm{Hel}}}
\newcommand{\Law}{\mathcal{L}}                                %
\newcommand{\Uavg}{\mathcal{U}}                               %
\newcommand{\strict}[1]{1^{\mathrm{strict}}_{#1}}             %
\newcommand{\Sprec}[1]{S_{\prec #1}}                          %
\newcommand{\tilt}[1]{\pi_{#1}}                               %
\newcommand{\xihat}[1]{\hat\xi_{#1}}                          %
\newcommand{\qclip}[1]{q_{#1}(\rho^2)}                        %
\newcommand{\psirem}[1]{\psi_{#1}}                            %
\newcommand{\Zmix}{Z_\lambda}                                 %
\newcommand{\Pcond}[1]{P_{\mid #1}}                           %
\newcommand{\gav}[1]{\langle g\rangle_{#1}}                   %
\newcommand{\Wtot}{W}                                         %
\newcommand{\Uzero}{U_0}
\newcommand{\Urho}{U_\rho}
\newcommand{\Usharp}{U^\sharp}
\newcommand{\Gain}{G}                                         %
\newcommand{\Cost}{\Theta}                                    %
\newcommand{\dtil}{\tilde d}                                  %
\newcommand{\Poly}{\Gamma}                                    %
\newcommand{\oddsent}{\chi}                                   %
\newcommand{\Obj}{\Omega}                                     %
\newcommand{\gap}{\varphi}
\newcommand{\Xib}[1]{\Xi_{#1}}%
\newcommand{\Ups}{\Upsilon}%
\newcommand{\Upst}[1]{\tilde\Upsilon_{#1}}%
\newcommand{\Umean}[2]{\langle\Uzero^\sharp\rangle^{#1}_{#2}}%
\newcommand{\xizero}{\hat\xi_0}%
\DeclareMathOperator{\Ber}{Ber}

\DeclareMathOperator{\OR}{OR}
\hypersetup{pdftitle={\papertitle},pdfauthor={David Turturean}}

\begin{document}

\title{\papertitle}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
For the $p$-biased product measure $\mu_p$ and an increasing family $F$ of subsets of a finite set, the
edge-isoperimetric inequality states that $p\,\frac{d}{dp}\mu_p(F)\ge\mu_p(F)\log_p\mu_p(F)$. Kahn and
Kalai conjectured in 2006 that if $0<\mu_p(F)<1$ and the left side is at most $C\log(1/p)$ times the
right side, that is, $p\,\frac{d}{dp}\mu_p(F)\le C\,\mu_p(F)\log(1/\mu_p(F))$, then some set of at most
$K\log(1/\mu_p(F))$ elements, once required to be present, raises the probability of $F$ by a factor at
least $1+\delta$, where $K$ and $\delta>0$ depend on $C$ only. We prove their conjecture; with natural
logarithms it holds with $K=\ee^{1024+4.64\,C}$ and $\delta=\ee^{-C}/2$. The proof gives a statement for
any product measure: if a random member of $F$ has on average $B$ elements whose removal takes it out
of $F$, then for every $L\ge1024$ some set of at most $\ee^{L}B$ elements, once required to be present,
raises the probability of $F$ to at least $\exp(-2.32\,B/L)$.
\end{abstract}

\maketitle

\section*{AI disclosure}

{\setlength{\emergencystretch}{2.5em}
The theorems of this paper and their proofs were obtained using \mbox{GPT-6.3-Astra}. The text was
written by Claude Fable~5.2, which also wrote out the proofs in full, made explicit the constants $K$
and $\delta$ of the conjecture (Theorem~\ref{thm:kk}) and the constants of Corollary~\ref{cor:eps} and of
Theorem~\ref{thm:deficit}, added the rate of convergence in Theorem~\ref{thm:sharp}, put the proof of
the scalar inequality (Lemma~\ref{lem:scalar}) into the form it has in Section~\ref{sec:scalar}, drew
Figure~\ref{fig:map}, and worked out the comparisons with earlier work. David Turturean is responsible for the paper.\par}

{\small\tableofcontents}

\linespread{1.08}\selectfont

\section{Introduction}\label{sec:intro}

Let $F$ be an increasing family of subsets of $[n]=\{1,\dots,n\}$: every set that contains a member of
$F$ is a member of $F$. We write $x$ for a subset of $[n]$ and call the elements of $[n]$
\emph{coordinates}.

For $0<p<1$ let $\mup$ be the product measure on the subsets of $[n]$ under which
each coordinate is present with probability $p$, and let $m(p)=\mup(F)$.

By the formula of Margulis~\cite{Margulis} and Russo~\cite{Russo81}, the derivative $m'(p)$ is the total
influence
$I_p(F)=\sum_{i=1}^n\mup\bigl(\{x:\text{ exactly one of $x$ and $x\triangle\{i\}$ belongs to $F$}\}\bigr)$.

The edge-isoperimetric inequality for $\mup$ states that
\begin{equation}\label{eq:isoperimetric}
p\,I_p(F)\ \ge\ m(p)\log_pm(p),
\end{equation}
with equality when $F$ is a subcube $\{x:x\supseteq R\}$. It is inequality~(3) of Kahn and
Kalai~\cite{KK}, who prove it by induction on $n$; Keevash, Lifshitz, Long and
Minzer~\cite[p.~249]{KLLM} credit it to Russo~\cite{Russo82} and, independently, to Kahn and Kalai.

Kahn and Kalai~\cite{KK} call $F$ \emph{$(C,p)$-optimal} when the
inequality~\eqref{eq:isoperimetric} is tight to within the factor $C$, that is, when $p\,m'(p)\le C\,m(p)\log_pm(p)$. A family is therefore
$(C\log(1/p),p)$-optimal exactly when $p\,m'(p)\le C\,m(p)\log(1/m(p))$.

Kahn and Kalai wrote that they ``would
like to say, very roughly, that if (3) is fairly tight for a pair $(F,p)$, then $F$ is close (in
$\mu_p$) to some property generated by small sets''~\cite{KK}, and they made the following conjecture,
of which we state part~(a) in the words of the arXiv version.

The quotation above and the box below print $F$ where Kahn and Kalai write $\mathcal F$. In the conjecture $X$ is the ground
set, $S$ is a random subset of $X$ with the distribution $\mu_p$, and $F$ is increasing with $0<m(p)<1$.

\begin{center}
\setlength{\fboxsep}{7pt}%
\fbox{\begin{minipage}{0.86\textwidth}
\textbf{Conjecture 6} (Kahn and Kalai~\cite{KK}). \emph{Given $C$, there are $K,\delta>0$ such that for
any $(C\log(1/p),p)$-optimal $F$ (and $m(p)=\mu_p(F)$):}

\smallskip
\emph{(a) There is an $R\subset X$ of size at most $K\log(1/m(p))$, such that}
\[\mu_p(S\in F\mid S\supseteq R)\ \ge\ (1+\delta)\,m(p).\]
\end{minipage}}
\end{center}

Keevash, Lifshitz, Long and Minzer call part~(a) the Kahn--Kalai Isoperimetric
Conjecture~\cite[p.~249]{KLLM}, and they
wrote that ``the Isoperimetric Conjecture remains open''~\cite[p.~250]{KLLM}. Kalai wrote in August 2026: ``The central inverse conjecture, Conjecture
6(a) in our paper, is still open, although some stronger versions (6(b) and 6(c)) turned out to be
false''~\cite{KalaiBlog}.

In this paper we prove Conjecture~6(a).

We write $\ln$ for the natural logarithm and $\ee$ for its
base, and for $L\ge1024$ we put
\begin{equation}\label{eq:kappa}
\kappa(L)=\frac{2(1+1/L)}{L-20\ln L}+\frac{2}{L^{2}} ,
\end{equation}
a number with $2<L\,\kappa(L)\le2.32$.

In the statements below $L$ is a free parameter: the number of
coordinates required to be present is allowed to grow like $\ee^{L}$, and the exponent in the bound for the probability of $F$ given these coordinates
decreases like $\kappa(L)$, that is, like $2/L$.

\begin{theorem}\label{thm:kk}%
Let $0<p<1$ and $C>0$, and let $F$ be an increasing family of subsets of $[n]$ with $0<m<1$, where
$m=m(p)=\mup(F)$, and with $p\,m'(p)\le C\,m\ln(1/m)$.
\begin{enumerate}
\item[(i)] We have $m\le1-\ee^{-C}$.
\item[(ii)] Let $0<\alpha<1$, and let $L\ge1024$ be a number with $\kappa(L)\,C\le\alpha$, for
example $L=\max(1024,\,2.32\,C/\alpha)$. Then there is a set $R\subseteq[n]$ with
\[\abs{R}\le\alpha\,\ee^{L}\ln(1/m)\qquad\text{and}\qquad\mup(x\in F\mid x\supseteq R)\ \ge\ m^{\alpha}.\]
\end{enumerate}
In particular Conjecture~6(a), read with natural logarithms, holds with $K=\ee^{1024+4.64\,C}$ and
$\delta=\ee^{-C}/2$; Remark~\ref{rem:base} gives the constants for another base.
\end{theorem}

Part~(i) says that the hypothesis keeps $m$ away from $1$, so that the factor $m^{\alpha-1}$ gained in
part~(ii) is at least $(1-\ee^{-C})^{\alpha-1}>1$.

For each fixed $\alpha$ the bound on $\abs R$ in
part~(ii) grows exponentially with $C$, and Proposition~\ref{prop:example} below shows that
exponential growth in $C$ is necessary.

The constant $\ee^{1024}$ is large: since $\ln(1/m)\ge\ee^{-C}$ by part~(i), the number $K\ln(1/m)$ is at least
$\ee^{1024+3.64\,C}$. When $F$ has a member with at most
$K\ln(1/m)$ elements, that member can serve as the set $R$ of Conjecture~6(a): every set that contains
it belongs to $F$, and $(1+\delta)\,m<1$ by part~(i). The constants of Theorem~\ref{thm:kk} therefore give information only for
families all of whose members have more than $K\ln(1/m)$ elements.

The value $1024$ is the lower end of the range $L\ge1024$ for which the numerical inequalities of
Lemmas~\ref{lem:kappa} and~\ref{lem:parameters} are proved, and Section~\ref{sec:open} asks for smaller values of $L$.

The closest earlier result is a theorem of Keevash, Lifshitz, Long and
Minzer~\cite[Theorem~1.5]{KLLM}. Write $I[f]$ for the total influence of a Boolean function $f$ on the
cube and $\mup(f)$ for its mean. Their theorem says that for $p\le1/2$ and every real number $k\ge1$,
every Boolean function $f$ with $p\,I[f]<k\,\mup(f)$ has a set $J$ of at most $C_0k$ coordinates such
that $f$ with the coordinates of $J$ set to $1$ has mean at least $\ee^{-C_0k}$, where $C_0$ is an
absolute constant; $f$ need not be increasing.

Keevash, Lifshitz, Long and Minzer note that, by their theorem, an increasing family with
$p\,m'(p)<m\ln(1/m)/(100C_0)$ has a set of at most $\ln(1/m)/100$ coordinates that raises the
measure of the family to at least $m^{1/100}$; here $k=\ln(1/m)/(100C_0)$, which is at least $1$ when
$\ln(1/m)\ge100C_0$.

For $p\le1/2$ and $\ln(1/m)\ge100C_0$ their theorem gives the conclusion of
Conjecture~6(a), in a stronger form, when the constant $C$ of the hypothesis is smaller than $1/(100C_0)$.

With $k=\alpha\ln(1/m)/C_0$, where $C_0C<\alpha<1$, the same reasoning covers every $C<1/C_0$: for
$p\le1/2$ and $\ln(1/m)\ge C_0/\alpha$, an increasing family with $p\,m'(p)\le C\,m\ln(1/m)$ has a set of
at most $\alpha\ln(1/m)$ coordinates that raises its measure to at least $m^{\alpha}$.

By~\eqref{eq:isoperimetric}, the hypothesis $p\,m'(p)\le C\,m\ln(1/m)$ with $0<m<1$ forces
$C\ge1/\ln(1/p)$, so that a constant $C$ smaller than $1/C_0$ is possible only when
$p<\ee^{-C_0}$.

Keevash, Lifshitz, Long and Minzer describe their theorem as a variant form of the conjecture of Kahn
and Kalai, and write that this variant ``is only effective in the $p$-biased setting for small $p$''~\cite[p.~275]{KLLM}.

For $p\le1/2$ and $m$ bounded below, the conclusion of Conjecture~6(a) follows from an earlier theorem,
with constants that depend on $C$ and on the lower bound. Let $m\ge m_0>0$. By part~(i) of
Theorem~\ref{thm:kk}, $m$ is then bounded away from $0$ and $1$, and $\ln(1/m)\ge\ee^{-C}$.

Theorem~1.4 of~\cite{KLLM}, quoted under \emph{Related results} below, applies: its hypothesis is a
bound on $p\,I[f]$, and here $p\,m'(p)\le C\,m\ln(1/m)\le C/\ee$.

This theorem gives a set $J$ for which $\mup(x\in F\mid x\supseteq J)-m$ is at least a positive number; this
number and the size of $J$ depend on $C$ and $m_0$ only. The size is then at most a multiple of
$\ln(1/m)$.

In Theorem~\ref{thm:kk} the constants $K$ and $\delta$ depend on $C$ only, for every $m$ in $(0,1)$.

Part~(ii) of Theorem~\ref{thm:kk} is a special case of a statement about arbitrary product measures.
Let $p=(p_1,\dots,p_n)\in(0,1)^n$, write $r_i=1-p_i$, and let $\mup$ now be the product measure under
which the coordinate $i$ is present with probability $p_i$; we call $p_i$ the \emph{bias} of $i$. When all biases are equal we write $p$ also for their common value.

For a set $J$ of
coordinates, $\mupin J$ is the distribution of $x\cup J$ when $x$ has the distribution $\mup$, so that
$\mupin J(F)=\mup(x\in F\mid x\supseteq J)$.

A coordinate $i$ of a member $x$ of $F$ is \emph{pivotal} when $i\in x$ and $x\setminus\{i\}\notin F$.

For a nonempty increasing family $F$ with $m=\mup(F)$ we put
\begin{equation}\label{eq:BF}
\begin{gathered}
B_i(F)=\frac{\mup\bigl(\{x\in F:\ i\in x,\ x\setminus\{i\}\notin F\}\bigr)}{m},\\
B(F)=\sum_{i=1}^nB_i(F),\qquad \Bc(F)=\sum_{i=1}^nc_i\,B_i(F),
\end{gathered}
\end{equation}
where $c_i=r_i\ln(1/r_i)/p_i$ is a number between $0$ and $1$, close to $1$ when $p_i$ is small. So
$B(F)$ is the mean number of pivotal coordinates of a random member of $F$, and $\Bc(F)\le B(F)$.

The
weights $c_i$ are those of the dual isoperimetric inequality of Kahn and Kalai, which enters the proof
of Theorem~\ref{thm:kk} in Section~\ref{sec:definitions}. The weights are also the limits of the factors that appear in
Section~\ref{sec:reduction} when a coordinate is replaced by $N$ coordinates of small bias and $N$ tends
to infinity.

When all the biases are equal to $p$, the
formula of Margulis and Russo gives $B(F)=p\,m'(p)/m(p)$, and the hypothesis of Conjecture~6(a) reads
$B(F)\le C\ln(1/m)$.

\begin{theorem}\label{thm:tradeoff}%
Let $n\ge1$, let $p\in(0,1)^n$ be any biases, and let $F$ be a nonempty increasing family of subsets
of $[n]$. For every $L\ge1024$ there is a set $J\subseteq[n]$ with
\begin{equation}\label{eq:tradeoff}
\ee^{-L}\abs{J}+\ln\frac{1}{\mupin{J}(F)}\ \le\ \kappa(L)\,\Bc(F),
\end{equation}
where $\kappa(L)$ is the number in~\eqref{eq:kappa}. In particular
\[\abs{J}\le\kappa(L)\,\ee^{L}\,\Bc(F)\qquad\text{and}\qquad\mupin{J}(F)\ge\exp\bigl(-\kappa(L)\,\Bc(F)\bigr).\]
\end{theorem}

Since $L\,\kappa(L)$ decreases to $2$ as $L\to\infty$ (Lemma~\ref{lem:kappa}), some set of at most
$\ee^{L}\Bc(F)$ coordinates, once fixed, raises the probability of $F$ to at least
$\exp\bigl(-(2+o(1))\Bc(F)/L\bigr)$ (Remark~\ref{rem:manycoordinates}).

Corollary~\ref{cor:eps} is a consequence of Theorem~\ref{thm:tradeoff} with the exponent prescribed: for every $0<\eps\le1$ a
set of at most $\ee^{1018/\eps}\,\Bc(F)$ coordinates gives probability at least $\ee^{-\eps\Bc(F)}$, and
the number $1018$ can be replaced by $2+o(1)$ as $\eps\to0$.

Theorems~\ref{thm:kk}
and~\ref{thm:tradeoff} are proved in Section~\ref{sec:definitions}, the second from
Theorem~\ref{thm:functional} below.

With $L=1024$, Theorem~\ref{thm:tradeoff} gives at most $\ee^{1018}B(F)$ coordinates and probability at
least $\exp(-0.0023\,B(F))$, hence at least $\ee^{-B(F)}$. In this weaker form it is, for increasing
families, the conclusion of~\cite[Theorem~1.5]{KLLM} with the constant $\ee^{1018}$ in the number of
coordinates, for every $p$ and for unequal biases.

For a common
bias the isoperimetric inequality~\eqref{eq:isoperimetric} gives $m\ge p^{B(F)}$ with no coordinate
fixed, and the bound $\exp(-\kappa(L)\Bc(F))$ of Theorem~\ref{thm:tradeoff} says more than this exactly
when $\kappa(L)\,c<\ln(1/p)$, where $r=1-p$ and $c=r\ln(1/r)/p$.

The next statement, proved in Section~\ref{sec:example}, gives lower bounds for Theorems~\ref{thm:kk} and~\ref{thm:tradeoff}.
Its family is the ``dual tribes'' example of Kahn and Kalai, who give $m(p)$ and $m'(p)$ for
it~\cite{KK}. They describe it as the dual of the tribes example of Ben-Or and
Linial~\cite{BenOrLinial}.

The dual of a family consists of the sets whose complements do not belong to
the family. The tribes example, for coordinates split into blocks, is the family of the sets that
contain a whole block.

For $p\le1/2$, Example~5.8 of~\cite{KLLM} is built on the
family of Proposition~\ref{prop:example}, with blocks chosen so that its measure is bounded away from $0$ and $1$. Let $f$ be the indicator of this family.

In the example, fixing coordinates to $1$ raises the mean of $f$ by an amount that is exponentially small in $p\,I[f]$, unless the number of fixed
coordinates is exponential in $p\,I[f]$.

\begin{proposition}\label{prop:example}%
Let $0<p<1$, $r=1-p$ and $c=r\ln(1/r)/p$. Let $\ell\ge1$ divide $n$, split $[n]$ into $n/\ell$ blocks of
$\ell$ coordinates, and let $F$ be the family of the sets that meet every block, under $\mup$ with all
biases equal to $p$. Then, for every number $\gamma>0$,
\begin{equation}\label{eq:exampleB}
B(F)=\frac{n\,p\,r^{\ell-1}}{1-r^{\ell}},\qquad
\min_{J\subseteq[n]}\Bigl(\gamma\abs{J}+\ln\frac1{\mupin{J}(F)}\Bigr)
=\frac n\ell\,\min\Bigl(\gamma,\ \ln\frac1{1-r^{\ell}}\Bigr) .
\end{equation}
Consequently, for fixed $p$, with $o(1)$ referring to $L\to\infty$ in parts~(a) and~(b) and to
$\ell\to\infty$ in part~(c):
\begin{enumerate}
\item[(a)] with $\ell=\lceil(L+1)/\ln(1/r)\rceil$, the left side of~\eqref{eq:tradeoff}, minimized over
$J$, which is the minimum in~\eqref{eq:exampleB} for $\gamma=\ee^{-L}$, equals $(1+o(1))\,\Bc(F)/L$;
\item[(b)] with $\ell=\lceil(L+3\ln L)/\ln(1/r)\rceil$, every set $J$ of at most $\ee^{L}B(F)$ coordinates
has $\mupin{J}(F)\le\exp\bigl(-(1-o(1))\,\Bc(F)/L\bigr)$;
\item[(c)] for every $\ell$ the family $F$ satisfies $B(F)=C_\ell\ln(1/m)$ with a number $C_\ell$ that
depends on $p$ and $\ell$ only, and $C_\ell=(1+o(1))\,\ell p/r$. Every set $J$ with
$\mupin{J}(F)\ge m^{\alpha}$, where $0<\alpha<1$, has at least
$(1-\alpha)\,\ee^{(c+o(1))C_\ell}\ln(1/m)$ coordinates. When $n=\ell$, every set $J$ with
$\mupin{J}(F)>m$ has at least $\ee^{(c+o(1))C_\ell}\ln(1/m)$ coordinates.
\end{enumerate}
\end{proposition}

By parts~(a) and~(b), $\kappa(L)$ in Theorem~\ref{thm:tradeoff} cannot be replaced by a number below
$(1-o(1))/L$, so the best constant in front of $\Bc(F)/L$ lies between $1$ and $2$.

In part~(c) the
family satisfies the hypothesis of Conjecture~6(a) with $C=C_\ell$, and the numbers $C_\ell$ tend to
infinity with $\ell$. Each block contributes $\ln\bigl(1/(1-r^{\ell})\bigr)=\ee^{-(c+o(1))C_\ell}$ to
$\ln(1/m)$, and a fixed coordinate helps its own block only; both bounds of part~(c) come from this.

For one block ($n=\ell$) the family consists of the nonempty subsets of $[\ell]$, its measure
$m=1-r^{\ell}$ is close to $1$, and the set $R$ of
Conjecture~6(a) is nonempty, since it raises the probability above $m$; so $K\ln(1/m)\ge1$. Here $\ln(1/m)$ is the contribution of the one block computed above, so the constant $K$ of Conjecture~6(a) must
satisfy $\ln K\ge(c+o(1))\,C_\ell$, where $c$ is close to $1$ when $p$ is small.

When the
number of blocks is large compared with $r^{-\ell}$, the measure
$m=(1-r^{\ell})^{n/\ell}\le\exp\bigl(-(n/\ell)\,r^{\ell}\bigr)$ is small. The middle sentence of
part~(c), which holds for every number of blocks, shows the same growth for a set that raises the
probability to $m^{\alpha}$, as in part~(ii) of Theorem~\ref{thm:kk}.

In the other direction,
part~(ii) of Theorem~\ref{thm:kk} with $\alpha$ close to $1$ shows that Conjecture~6(a) holds, for some
$\delta>0$ that depends on $C$, with $\ln K\le(2+o(1))\,C$ as $C\to\infty$.

In part~(ii) the set $R$ has at most $K\ln(1/m)$ elements with $K=\alpha\,\ee^{L}$, and $\ln K\le L$
because $\alpha<1$. The condition $\kappa(L)\,C\le\alpha$ reads $L\ge L\,\kappa(L)\,C/\alpha$. Since
$L\,\kappa(L)\to2$ as $L\to\infty$ (Lemma~\ref{lem:kappa}), this condition holds with
$L=(2+o(1))\,C/\alpha$ as $C\to\infty$. Hence $\ln K\le(2+o(1))\,C/\alpha$ for every $0<\alpha<1$.

Section~\ref{sec:open}
states the two gaps as open problems: the gap between $1$ and $2$ for the constant in front of
$\Bc(F)/L$, and the gap between the lower bound and the upper bound for the constant $K$ of
Conjecture~6(a).

Theorem~\ref{thm:tradeoff} follows from a functional inequality, an inequality for arbitrary
probability distributions on the cube $\cube n$, whose points we identify with the subsets of $[n]$.

Fix $L\ge1024$ and $\gamma=\ee^{-L}$. For a function $h$ on the cube, $\Mpin[p,]{S}(h)$ is its mean
under $\mupin S$.

\begin{definition}\label{def:tests}%
A function $h$ on $\cube n$ is increasing if $h(x)\le h(x')$ whenever $x\subseteq x'$. A \emph{test} at
the biases $p$ is an increasing function $h\ge0$ on $\cube n$ with
\begin{equation}\label{eq:tests}
\Mpin[p,]{S}(h)\ \le\ \ee^{\gamma\abs S}\qquad\text{for every }S\subseteq[n],
\end{equation}
the empty set included. For a probability distribution $Q$ on $\cube n$,
\[V_Q(p)=\sup\bigl\{\E_Q\ln h:\ h\text{ a test at the biases }p\bigr\}.\]
\end{definition}

The constraints bound the mean of $h$ under $\mup$ by $1$, and by $\ee^{\gamma\abs S}$ when the
coordinates of a set $S$ are fixed to $1$. The number $V_Q(p)$ depends on $\gamma$, that is, on $L$.

For $Q=\mup(\cdot\mid F)$ let $J$ be a set that minimizes the left side of~\eqref{eq:tradeoff}. The
function $\ee^{\gamma\abs J}1_F/\mupin J(F)$ is then a test, and it shows that $V_Q(p)$ is at least this
minimum (Lemma~\ref{lem:events}).

The functional inequality bounds $V_Q(p)$ by a cost of the edges of the cube. For a function $g$ on
$\cube n$ and a coordinate $i$, let $g_1$ and $g_0$ be the functions of the other coordinates obtained
by setting the coordinate $i$ to $1$ and to $0$, and let $\E_{-i}$ be the expectation over the other
coordinates under the product measure.

For $y,z>0$ put
\begin{equation}\label{eq:edgecost}
\psi(y,z)=\abs{y-z}-\min(y,z)\,\abs{\ln(y/z)},\qquad
\ecost(y,z)=\psi(y,z)+\frac1L\,\bigl(\sqrt y-\sqrt z\bigr)^2 ,
\end{equation}
extended continuously to $y,z\ge0$.

For a distribution $Q$ with density $g$ with respect to $\mup$ put
\begin{equation}\label{eq:EcBc}
\Ec(Q)=\sum_{i=1}^nc_i\,p_i\,\E_{-i}\,\ecost(g_1,g_0),\qquad
\Bc(Q)=\sum_{i=1}^nc_i\,p_i\,\E_{-i}\,(g_1-g_0)_+ .
\end{equation}
Here $y_+=\max(y,0)$. For $Q=\mup(\cdot\mid F)$ the second sum is $\Bc(F)$ and the first is
$(1+1/L)\,\Bc(F)$.

\begin{theorem}\label{thm:functional}%
Let $L\ge1024$ and put
\begin{equation}\label{eq:parameters}
\gamma=\ee^{-L},\qquad a=\frac1L,\qquad\rho=\frac1{L^{2}},\qquad s=\frac{L-20\ln L}{2}.
\end{equation}
For every $n\ge1$, every $p\in(0,1)^n$ and every probability distribution $Q$ on $\cube n$,
\begin{equation}\label{eq:functional}
V_Q(p)\ \le\ \frac{\Ec(Q)}{s}+2\rho\,\Bc(Q).
\end{equation}
\end{theorem}

Written out, \eqref{eq:functional} reads $V_Q(p)\le2\,\Ec(Q)/(L-20\ln L)+2\,\Bc(Q)/L^{2}$, and the
coefficient $\kappa(L)$ of Theorem~\ref{thm:tradeoff} is $(1+a)/s+2\rho$.

By Theorem~\ref{thm:sharp}
below, which is proved in Section~\ref{sec:sharp}, the constant $2$ in the factor $1/s=2/(L-20\ln L)$
is the best possible as $L\to\infty$; for the families of Theorem~\ref{thm:tradeoff} this leaves the
interval between $1$ and $2$ described after Proposition~\ref{prop:example}.

In Theorem~\ref{thm:sharp} the tests
and the edge cost are those of the value $L$ under consideration: $\gamma=\ee^{-L}$
in~\eqref{eq:tests} and the factor $1/L$ in~\eqref{eq:edgecost}.

\begin{theorem}\label{thm:sharp}%
For every sufficiently large integer $L$ let $n=L^{3}$ and let all biases equal $1/L$. There are
distributions $Q_L$ on $\cube n$, with densities that are increasing functions of the number of ones,
such that as $L\to\infty$
\begin{equation}\label{eq:sharp}
\frac{L\,V_{Q_L}(p)}{\Ec(Q_L)}\longrightarrow2\qquad\text{and}\qquad
\frac{\rho\,\Bc(Q_L)}{\Ec(Q_L)/L}\longrightarrow0 .
\end{equation}
More precisely $L\,V_{Q_L}(p)/\Ec(Q_L)=2-(16+o(1))/\ln L$. Consequently, if a constant $\kappa'$ has the
property that $V_Q(p)\le\kappa'\,\Ec(Q)/L+2\rho\,\Bc(Q)$ for all large $L$, all $p$ and all $Q$, then
$\kappa'\ge2$.
\end{theorem}

The constraints~\eqref{eq:tests}, the number $V_Q(p)$ and the function $\psi$ of
Theorem~\ref{thm:functional} have relatives in the literature.
Keevash, Lifshitz, Long and Minzer call a Boolean function $f$ global when fixing a small set $J$ of
coordinates to $1$ raises its mean by little. With $f_{J\to1}$ denoting $f$ with the coordinates of $J$
set to $1$, they require that $\mup(f_{J\to1})$ exceed $\mup(f)$ by at most a prescribed amount for
every $J$ up to a prescribed size~\cite[Definition~4.1]{KLLM}.

Keller, Lifshitz and Marcus work with the condition that the mean of a restriction is at most the mean of the function times
a constant factor for each restricted coordinate, as in~\eqref{eq:tests}.

These authors fix a
base larger than $1$ and obtain a restriction $f_{S\to x}$, the function $f$ with the coordinates of $S$
set to the values $x$. The mean of this restriction grows by a factor of at most the base for each further restricted coordinate. To obtain the restriction they choose $S$ and $x$ so that the mean of $f_{S\to x}$ divided by
the $\abs S$-th power of the base is largest~\cite[Section~6.3]{KLM}.

A set $J$ that minimizes the left side
of~\eqref{eq:tradeoff} is such a choice for the indicator of $F$, with the base $\ee^{\gamma}$ and all
coordinates fixed to $1$.

The number $V_Q(p)$ of Definition~\ref{def:tests} is a largest mean logarithm among the increasing
functions whose means under a set of measures are bounded. Theorems on the largest mean logarithm among
all nonnegative functions with such bounds are quoted in
Section~\ref{sec:splitting}, before Lemma~\ref{lem:split}.

For $y\ge z>0$ we have $\psi(y,z)=z\ln(z/y)-z+y$, and $\psi$ is symmetric. A cost of this kind, with the
roles of the two values exchanged, appears in Wu's modified logarithmic Sobolev inequality for the
Poisson space~\cite{Wu}. In the form of~\cite[(61)]{Chafai}, that inequality bounds the entropy of a
positive function by the mean, over the configurations, of an integral over an added point with respect
to the intensity measure. The integrand is $y\ln(y/z)-y+z$, where $z$ is the value of the function at
the configuration and $y$ its value with the point added.

Our last result, proved in Section~\ref{sec:deficit}, concerns a common bias. For $L$ above a bound
that depends on the bias, it gives a set $J$ for which the left side of~\eqref{eq:tradeoff} is at most
$\ee^{-L}B(F)$ plus a multiple of the deficit of $F$ in the isoperimetric
inequality~\eqref{eq:isoperimetric}.

\begin{theorem}\label{thm:deficit}%
Let $0<p<1$, $r=1-p$, $\theta=\ln(1/p)$ and $c=r\ln(1/r)/p$, and let all biases equal $p$. Let
$L\ge\max\bigl(1200,\ 8\ln(1/r)\bigr)$ and $\gamma=\ee^{-L}$. Every nonempty increasing family $F$ of
subsets of $[n]$, with $m=\mup(F)$, has a set $J\subseteq[n]$ with
\begin{equation}\label{eq:deficit}
\gamma\abs{J}+\ln\frac1{\mupin{J}(F)}\ \le\ \gamma\,B(F)+\frac{4.1\,c}{\theta L}\,\Bigl(\theta\,B(F)-\ln\frac1m\Bigr).
\end{equation}
The number $\theta B(F)-\ln(1/m)$ is nonnegative; it is the deficit of $F$ in the isoperimetric
inequality~\eqref{eq:isoperimetric}. When $F=\{x:x\supseteq S\}$ is a subcube, the right side
of~\eqref{eq:deficit} equals $\gamma\abs{S}$, and the left side is at least $\gamma\abs S$ for every $J$,
with equality for $J=S$.
\end{theorem}

The lower bound on $L$ ensures that Theorem~\ref{thm:tradeoff} can be applied with the number
$L-\ln(2L/r)\ge1024$ in the place of $L$.

The proof gives a coefficient, displayed
in~\eqref{eq:kexact} of Section~\ref{sec:deficit}, that is at most $4.1\,c/(\theta L)$ and equals
$(2+o(1))\,c/(\theta L)$ as $L\to\infty$ for fixed $p$.

The right side of~\eqref{eq:deficit} is smaller
than the bound $\kappa(L)\,c\,B(F)$ of Theorem~\ref{thm:tradeoff} exactly when $\ln(1/m)$ exceeds a
certain fraction of $\theta B(F)$. For the coefficient $4.1\,c/(\theta L)$ this fraction lies between
$0.43$ and $0.52$; for the coefficient~\eqref{eq:kexact} it is about one hundredth when $p=1/2$ and
$L=1200$ (Remark~\ref{rem:deficit}).

\emph{Related results.}
For the uniform measure let $\partial A$ be the set of the edges of the cube with exactly one end in a
family $A$. The families for which $\abs{\partial A}/\abs{A}$ exceeds its minimum
$\log_2(2^n/\abs{A})$ by a bounded amount are well understood.

In the notation of
Theorem~\ref{thm:deficit} with $p=1/2$, a family of measure $m$ whose deficit is bounded differs, on a
set of measure at most $\eps m$, from a union of subcubes whose number depends on the bound and on
$\eps$ only (Keevash and Long~\cite[Theorem~4]{KeLo}; Keller and Lifshitz~\cite[Theorem~1.6]{KeLi}).
When the deficit is small the family is close in the same sense to one subcube (Ellis~\cite{Ellis}; for
$\mup$ with $p$ bounded away from $1$, Ellis, Keller and Lifshitz~\cite[Theorem~1.8]{EKL}).

These
theorems hold for families that need not be increasing (for $\mup$, when
$p\le1/2$~\cite[Theorem~1.7]{EKL}). For families of bounded or small deficit they say more than
Theorem~\ref{thm:deficit} above, which holds for a deficit of any size and for every $p$.

For the uniform measure and a set $A$ whose measure $\mu(A)$ lies between $n^{-\ln n}$ and a fixed
negative power of $n$, Laschos proves that if for every set $S$ of at most $\sqrt n$ coordinates the
projection of $A$ on the remaining coordinates has measure at most $\ee\,\mu(A)$, then
$\abs{\partial A}/\abs{A}\ge\frac1{60}\ln(1/\mu(A))\ln\ln n$ for large $n$~\cite[Proposition~1]{Laschos}.

For increasing $A$ the quotient $\abs{\partial A}/\abs{A}$ is $B(A)$ and the measure of the projection is the measure of $A$ given
that the coordinates of $S$ are $1$. So for large $n$ an increasing $A$ in this range of measures with
$B(A)<\frac1{60}\ln(1/\mu(A))\ln\ln n$ has a set of at most $\sqrt n$ coordinates that raises the measure of $A$
by a factor larger than $\ee$. The number of fixed coordinates is bounded by $\sqrt n$ there and by a
multiple of $\ln(1/\mu(A))\le(\ln n)^2$ in Conjecture~6(a).

The sets of Laschos need not be increasing; for a
general set the projection lets the coordinates of $S$ take, for each configuration of the others, the
values most favorable to $A$.

Kahn and Kalai remark that, for $\mup(F)$ bounded away from $0$ and $1$, Conjecture~6(a) ``is similar to a
theorem of Bourgain''~\cite{KK}.

Bourgain's theorem~\cite[Proposition~1]{Bourgain} concerns an
increasing family $A$ with $\mup(A)=1/2$ and $p\,\frac{d}{dp}\mup(A)<C$, for $p=o(1)$: there is
$\delta=\delta(C)>0$ such that either the sets that contain a member of $A$ of size at most $10C$ have
measure more than $\delta$, or some set $R\notin A$ of size at most $10C$ has
$\mup(A\mid x\supseteq R)>1/2+\delta$. By Bourgain's remark, the measure of $A$ can be any fixed value in
$(0,1)$, with that value in place of $1/2$ in the conclusion.

For $p\le1/2$ and an increasing $f$ of measure bounded away from $0$ and $1$ with $I[f]\le k/p$,
Keevash, Lifshitz, Long and Minzer sharpened Bourgain's theorem to a set $J$ of $O(k)$ coordinates with
$\mup(f_{J\to1})\ge\mup(f)+\ee^{-O(k)}$~\cite[Theorem~1.4]{KLLM}, and
Hatami~\cite[Corollary~2.10]{Hatami} obtained conditional probability at least $1-\eps$ from a set whose
size depends on $k$, the measure and $\eps$.

In these three results the measure is bounded below:
by hypothesis in Bourgain's theorem and in Theorem~1.4 of~\cite{KLLM}, and in Hatami's corollary through
the size of the set, which depends on the measure. Theorem~\ref{thm:kk} holds for every measure $m$
in $(0,1)$, with a set whose size is linear in $\ln(1/m)$.

For measures bounded away from $0$ and $1$, Bourgain's theorem and Theorem~1.4 of~\cite{KLLM} bound the size of the set linearly in $C$. Under the hypothesis of Theorem~\ref{thm:kk} we have $p\,m'(p)\le C\,m\ln(1/m)<C$, because $m\ln(1/m)\le1/\ee$.

For $p=o(1)$ and a fixed measure, the sets of Bourgain's theorem then have at most $10C$ elements. For $p\le1/2$, Theorem~1.4 of~\cite{KLLM} then gives a set of $O(C)$ coordinates. The constant $K=\ee^{1024+4.64\,C}$ of Theorem~\ref{thm:kk} is exponential in $C$.

\emph{The other conjectures of Kahn and Kalai.}
The name ``Kahn--Kalai conjecture'' is now mostly used for Conjecture~1 of~\cite{KK}, which Park and
Pham proved, calling it the ``expectation-threshold'' conjecture~\cite{PP}. In it $F$ is an increasing family other than the empty family and the family of
all sets, and $p_c(F)$ is the value of $p$ at which $\mup(F)=1/2$.

Conjecture~1 gives, for every such
$F$, a number $p>p_c(F)/(K_1\log n)$ and a family of sets such that every member of $F$ contains one of
them and the numbers $p^{\abs S}$, over the sets $S$ of the family, add up to less than $1/2$; here
$K_1$ is an absolute constant.

Part~(b) of Conjecture~6 asks for a
family of sets of size at most $K\log(1/m(p))$ such that $F$ differs, on a set of measure $o(m(p))$,
from the family of the sets that contain one of them.

Part~(c) is stated with a constant of its own. For some fixed $C>0$ and every
$(C\log(1/p),p)$-optimal $F$, it asks for a family
of sets such that every member of $F$ contains one of them and the numbers $p^{\abs S}$, over the
sets $S$ of the family, add up to at most $1/2$.

Keller and Lifshitz gave a counterexample to their own
formulation of part~(b) for the uniform measure~\cite[Proposition~5.4]{KeLi}, and part~(c) is among the
versions that the sentence of Kalai quoted after Conjecture~6 calls false.

For $\mup(F)$ bounded away from $0$ and $1$, Kahn and Kalai write that part~(b) ``is a conjecture of
Friedgut''~\cite{KK}.

Friedgut conjectured that an increasing family $F$ with
$p\,I_p(F)\le k$ is, for every $\eps>0$, $\eps$-close to an increasing family whose minimal elements have
size bounded in terms of $k$ and $\eps$~\cite[Conjecture~1.5]{Friedgut99}. Liu and Meng~\cite{LM} proved
this; Filmus and Minzer~\cite{FM} proved it for $p\le1/2$ and $k\ge1$ with the bound $2^{O(k/\eps)}$ and
showed that this bound is of the right order in $k$. The error $\eps$ of these two theorems is
additive: a family of measure at most $\eps$ is $\eps$-close to the empty family.

Conjecture~7 of~\cite{KK} asserts that for each $C>0$ every family $F$ as in Conjecture~1 is
$(C\log(1/p),p)$-optimal, and so satisfies the hypothesis of Conjecture~6, for some $p$ between
$p_c(F)/(K_2\log n)$ and $p_c(F)$, with a number $K_2$ that depends on $C$ only.

Kahn and Kalai note
that Conjecture~7 and Conjecture~6(c) together would give Conjecture~1~\cite{KK}. Diskin and Kreitner gave a
counterexample to Conjecture~7~\cite{DK}.

\emph{The method.}
The theorem of Keevash, Lifshitz, Long and Minzer quoted after Theorem~\ref{thm:kk} is proved with a
hypercontractive inequality for global functions~\cite[Theorem~1.3]{KLLM}.

The proof of Theorem~\ref{thm:functional} is variational. It takes, for a test $h$, a set $J$ of fixed
coordinates and a distribution $P$ on the other coordinates that together maximize a functional. The
functional is built from the mean of $\ln h$ under $P$, a substitute for the relative entropy of $P$,
the cost of the edges for $P$ and the size of $J$.

The inequality follows from the first-order conditions at the maximizing pair, applied to one coordinate at a time and averaged over the orders of
the coordinates.

The proof occupies Sections~\ref{sec:reduction} to~\ref{sec:scalar}; its plan is at the beginning of
Sections~\ref{sec:reduction} and~\ref{sec:splitting}.

Figure~\ref{fig:map} shows how the main statements depend on each other and does not show every use.
The arrow from Theorem~\ref{thm:tradeoff} to Theorem~\ref{thm:kk} passes through Corollary~\ref{cor:alpha},
and the arrow from Theorem~\ref{thm:tradeoff} to Theorem~\ref{thm:deficit} through
Lemma~\ref{lem:tradeoffhyp}; Corollary~\ref{cor:alpha} and Lemma~\ref{lem:tradeoffhyp} are not drawn.

Among the uses that are not drawn, the proof of Proposition~\ref{prop:small}(i) also uses
Lemmas~\ref{lem:split} and~\ref{lem:maximizer} directly and takes from Lemma~\ref{lem:scalar} the number that
enters its bound on the biases. The derivation of~\eqref{eq:order}, which stands just before that proof, uses
Lemma~\ref{lem:parameters}, and the proof of Lemma~\ref{lem:gain} uses Lemmas~\ref{lem:parameters}
and~\ref{lem:split}. The proof of
Proposition~\ref{prop:reduction} uses Lemma~\ref{lem:averaging} through Lemmas~\ref{lem:sweep}
and~\ref{lem:eventsplit}, and the proof of Theorem~\ref{thm:deficit} also uses the isoperimetric
inequality~\eqref{eq:isoperimetric}.

The two dotted lines of the figure carry no implication. Theorem~\ref{thm:sharp} shows that the constant $2$ in the factor $1/s$ of
Theorem~\ref{thm:functional} is the best possible as $L\to\infty$. Proposition~\ref{prop:example} gives lower
bounds for the coefficient of Theorem~\ref{thm:tradeoff} and for the number of coordinates in
Theorem~\ref{thm:kk}.

\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1cm, y=1cm,
  box/.style={draw, rounded corners=2pt, align=flush center, font=\footnotesize, text width=#1, inner sep=3pt},
  box/.default=4.0cm,
  main/.style={box=#1, line width=0.9pt},
  main/.default=5.5cm,
  ext/.style={box=#1, dashed},
  ext/.default=4.9cm,
  arr/.style={-{Stealth[length=4.5pt]}, line width=0.45pt},
  rel/.style={densely dotted, line width=0.6pt}]
\def\dx{5.45}
\node[box=5.5cm] (split) at (0,0) {Section~\ref{sec:splitting}: relative entropy to mixtures with fixed coordinates\\
  (Lemmas~\ref{lem:parameters} to~\ref{lem:psi}, Proposition~\ref{prop:splitting})};
\node[box=5.5cm] (max) at (0,-1.9) {Section~\ref{sec:maximizer}: a maximizing pair is positive, increasing and stationary, with bounded means\\
  (Lemmas~\ref{lem:maximizer} to~\ref{lem:moments})};
\node[box=5.5cm] (one) at (0,-3.82) {Section~\ref{sec:onecoordinate}: the first-order condition for one coordinate at a time\\
  (Lemmas~\ref{lem:weights} to~\ref{lem:hellinger}, Proposition~\ref{prop:onecoordinate})};
\node[box=5.5cm] (sum) at (0,-5.36) {Proposition~\ref{prop:summation}: summation over all orders of the coordinates};
\node[main] (small1) at (0,-6.92) {Proposition~\ref{prop:small}(i): for small biases $p$ and the raised biases $q$,\\
  $V_Q(q)\le E(Q)/s$};
\node[main] (small2) at (0,-8.49) {Proposition~\ref{prop:small}(ii): for small biases,\\
  $V_Q(p)\le E(Q)/s+2\rho\,B(Q)$};
\node[main] (func) at (0,-10.07) {Theorem~\ref{thm:functional}: for all biases,\\
  $V_Q(p)\le\Ec(Q)/s+2\rho\,\Bc(Q)$};
\node[main] (trade) at (0,-11.65) {Theorem~\ref{thm:tradeoff}: increasing families under any product measure};
\node[main=4.9cm] (kk) at (-2.75,-13.14) {Theorem~\ref{thm:kk}: Conjecture~6(a) of Kahn and Kalai};
\node[main=4.9cm] (def) at (2.75,-13.14) {Theorem~\ref{thm:deficit}: a bound in terms of the isoperimetric deficit};
\node[box] (scalar) at (\dx,-5.36) {Lemma~\ref{lem:scalar}: the scalar inequality for the two orders of a pair of coordinates
  (proved in Section~\ref{sec:scalar})};
\node[box] (bias) at (\dx,-8.49) {Proposition~\ref{prop:biases}: raising the biases lowers $V_Q$ by at most $2\rho\,B(Q)$};
\node[box] (orr) at (\dx,-10.07) {Lemma~\ref{lem:or}: a coordinate as the maximum of $N$ coordinates of small bias};
\node[box] (test) at (\dx,-11.65) {Lemma~\ref{lem:events}: the test and the energy of an increasing family};
\node[ext] (dual) at (-2.75,-14.62) {the dual isoperimetric inequality of Kahn and Kalai};
\node[box=4.9cm] (red) at (2.75,-14.62) {Proposition~\ref{prop:reduction}: reduction to events that satisfy the condition on the means};
\node[box] (sharp) at (-\dx,-9.87) {Theorem~\ref{thm:sharp}: the constant $2$ in $1/s=2/(L-20\ln L)$ is the best possible as
  $L\to\infty$ (Section~\ref{sec:sharp})};
\node[box] (ex) at (-\dx,-11.65) {Proposition~\ref{prop:example}: the dual tribes family gives lower bounds
  (Section~\ref{sec:example})};
\draw[arr] (split) -- (max); \draw[arr] (max) -- (one); \draw[arr] (one) -- (sum);
\draw[arr] (sum) -- (small1); \draw[arr] (small1) -- (small2); \draw[arr] (small2) -- (func);
\draw[arr] (func) -- (trade); \draw[arr] (trade) -- (kk); \draw[arr] (trade) -- (def);
\draw[arr] (scalar) -- (sum); \draw[arr] (one.east) -| (scalar.north); \draw[arr] (bias) -- (small2);
\draw[arr] (orr) -- (func); \draw[arr] (test) -- (trade); \draw[arr] (dual) -- (kk); \draw[arr] (red) -- (def);
\draw[rel] (sharp.east) -- (sharp.east -| func.west); \draw[rel] (ex.east) -- (ex.east -| trade.west);
\end{tikzpicture}
\caption{The main statements and their dependence. An arrow from one box to another means that the first is
used in the proof of the second, directly or through a short consequence that is not drawn. A box that names a
section stands for the statements listed in the box. A heavy border marks the chain from
Proposition~\ref{prop:small} to Theorems~\ref{thm:kk} and~\ref{thm:deficit}. The dashed box is the inequality~\eqref{eq:dual}, cited from Kahn and Kalai~\cite{KK}. The two dotted lines carry no implication. The notation is that of
Definition~\ref{def:tests}, \eqref{eq:EcBc} and~\eqref{eq:parameters}; the raised biases are
$q_i=p_i+\rho\,p_ir_i$ with $r_i=1-p_i$; $E(Q)$ and $B(Q)$ are the sums~\eqref{eq:EcBc} without the weights $c_i$.}\label{fig:map}
\end{figure}
\section{Derivation of Kahn and Kalai's conjecture from the functional inequality}\label{sec:definitions}

Theorem~\ref{thm:tradeoff} follows from Theorem~\ref{thm:functional} by the choice of the distribution
$\mup(\cdot\mid F)$ and of one test, and Theorem~\ref{thm:kk} follows from Theorem~\ref{thm:tradeoff}
and the dual isoperimetric inequality of Kahn and Kalai, which in natural logarithms is the
inequality~\eqref{eq:dual}.

As in the Introduction, a point $x$ of $\cube n$ is identified with the set of its ones, a subset of
$[n]$.

The
word increasing, for a family of subsets of $[n]$ and for a real function on $\cube n$, refers to
inclusion, as in the first sentence of the Introduction and in Definition~\ref{def:tests}. A nonempty increasing family contains the point $[n]$. We
use the convention $0\ln0=0$.

The biases $p=(p_1,\dots,p_n)\in(0,1)^n$, the numbers $r_i=1-p_i$ and the product measure $\mup$ on
$\cube n$ are those of the Introduction. For a set $S\subseteq[n]$, the measure $\mupin S$
with the coordinates of $S$ fixed to one is, as there, the distribution of $x\cup S$ when $x$ has the distribution
$\mup$.

We write $\Mpin S(f)$ for the integral of a function $f$ with respect to $\mupin S$, and
$\Mpin[p,]S(f)$, as in~\eqref{eq:tests}, when the biases have to be shown.

On the cube $\cube T$ of a set $T$ of coordinates, $\mup$ again denotes the product measure with the
biases $p_i$, $i\in T$.

The \emph{section of a family} $F$ at a set $S\subseteq[n]$ is the family
$F_S=\{x\subseteq[n]\setminus S:\ x\cup S\in F\}$ on the cube of the coordinates outside $S$. Thus
$\mupin S(F)=\mup(F_S)$.

For a function $f$ on $\cube n$ and a coordinate $i$, the \emph{sections of the function} $f$ in the
direction $i$ are the functions $f_1(x)=f(x\cup\{i\})$ and $f_0(x)=f(x)$ of
$x\subseteq[n]\setminus\{i\}$. For a function $g$ these sections were written $g_1$ and $g_0$
before~\eqref{eq:edgecost}. As there, $\E_{-i}$ is the expectation with respect to $\mup$ on
$\cube{[n]\setminus\{i\}}$.

The sections in the direction $i$ of the indicator $1_F$ of a family $F$
are written $1_{F,1}$ and $1_{F,0}$.

Unless $L$ is said to vary, $L\ge1024$
is a fixed real number and $\gamma$, $a$, $\rho$, $s$ are the numbers that~\eqref{eq:parameters} assigns
to it.

\begin{definition}\label{def:variation}%
For a nonnegative function $f$ on $\cube n$ put
\[B_i(f)=p_i\,\E_{-i}(f_1-f_0)_+,\qquad B(f)=\sum_{i=1}^nB_i(f),\qquad \Bc(f)=\sum_{i=1}^nc_i\,B_i(f),\]
where $(y)_+=\max(y,0)$, and the numbers $c_i=r_i\ln(1/r_i)/p_i$ are the weights of~\eqref{eq:BF}.
For a probability distribution $Q$ with density $g$ with respect to $\mup$ put $B_i(Q)=B_i(g)$, $B(Q)=B(g)$ and
$\Bc(Q)=\Bc(g)$. For a nonempty increasing family $F$ put $B_i(F)=B_i(\mup(\cdot\mid F))$, and likewise $B(F)$ and
$\Bc(F)$.
\end{definition}

We call $B(f)$ the \emph{variation} of $f$. For a nonempty increasing family $F$ the number $B(F)$, the variation of the
density $1_F/\mup(F)$ of $\mup(\cdot\mid F)$, is the mean number of pivotal coordinates
of~\eqref{eq:BF}; this is shown in~\eqref{eq:pivotal}.

The weights satisfy $0<c_i<1$. They are positive because $0<r_i<1$. The logarithm of a positive
number other than one is smaller than that number minus one, and for the number $1/r_i$ this says
$\ln(1/r_i)<1/r_i-1=p_i/r_i$, that is, $r_i\ln(1/r_i)<p_i$. Consequently $\Bc(f)\le B(f)$ for every
$f\ge0$.

Let $F$ be a nonempty increasing family and $m=\mup(F)$. The density of $\mup(\cdot\mid F)$ is
$g=1_F/m$. Since $F$ is increasing, the sections of $g$ in a direction $i$ satisfy $g_1\ge g_0$, and at a
point $x\subseteq[n]\setminus\{i\}$ the difference $g_1(x)-g_0(x)$ equals $1/m$ if $x\cup\{i\}\in F$
and $x\notin F$, and $0$ otherwise.

The coordinate $i$ is present with probability $p_i$, independently of
the other coordinates, and therefore
\begin{equation}\label{eq:pivotal}
B_i(F)=\frac{p_i}{m}\,\E_{-i}\bigl(1_{F,1}-1_{F,0}\bigr)
=\frac{\mup\bigl(\{x\in F:\ i\in x,\ x\setminus\{i\}\notin F\}\bigr)}{m}.
\end{equation}
The right side is the number $B_i(F)$ of~\eqref{eq:BF}, the conditional probability, given $F$, that
$i$ is a pivotal coordinate. So for families Definition~\ref{def:variation} agrees with~\eqref{eq:BF}.

Let all biases be equal to $p$, and write $m(p)=\mup(F)$ as a function of $p$. By the formula of
Margulis and Russo quoted in the Introduction, $m'(p)$ is the total influence $I_p(F)$.

For an
increasing family the term of the coordinate $i$ in $I_p(F)$ is $\E_{-i}(1_{F,1}-1_{F,0})$, so that
$m'(p)=\sum_i\E_{-i}(1_{F,1}-1_{F,0})$, and~\eqref{eq:pivotal} gives
\begin{equation}\label{eq:Bcommon}
B(F)=\frac pm\sum_{i=1}^n\E_{-i}\bigl(1_{F,1}-1_{F,0}\bigr)=\frac{p\,m'(p)}{m(p)} .
\end{equation}

\begin{definition}\label{def:energy}%
Let $\psi$ and the \emph{edge cost} $\ecost(y,z)=\psi(y,z)+a(\sqrt y-\sqrt z)^2$ be the functions
of~\eqref{eq:edgecost}, where $a=1/L$; the continuous extension of $\psi$ to $y,z\ge0$ has
$\psi(y,0)=\psi(0,y)=y$. For a nonnegative function $f$ on $\cube n$,
\[E(f)=\sum_{i=1}^np_i\,\E_{-i}\,\ecost(f_1,f_0),\qquad \Ec(f)=\sum_{i=1}^nc_i\,p_i\,\E_{-i}\,\ecost(f_1,f_0),\]
and $E(Q)=E(g)$, $\Ec(Q)=\Ec(g)$ for a distribution $Q$ with density $g$.
\end{definition}

We call $E(f)$ the \emph{energy} of $f$, and $\Ec(f)$ its energy with the weights $c_i$.

The function
$\psi$ is symmetric and nonnegative: for $y\ge z>0$,
\[\psi(y,z)=y-z-z\ln\frac yz=z\,\Bigl(\frac yz-1-\ln\frac yz\Bigr)\ \by{$\ln u\le u-1$}{\ge}\ 0 .\]
The same formula shows the continuity at the boundary. If $z\to0$ while $y$ tends to a positive limit,
then $z\ln(y/z)\to0$ and $\psi(y,z)$ tends to that limit; if $y$ and $z$ both tend to $0$, then
$0\le\psi(y,z)\le\abs{y-z}\to0$, so that $\psi(0,0)=0$.

Consequently $\ecost\ge0$, and for every $y\ge0$
\begin{equation}\label{eq:evalues}
\ecost(y,y)=0,\qquad \ecost(y,0)=\ecost(0,y)=(1+a)\,y .
\end{equation}

Each of $\psi(y,z)$, $(\sqrt y-\sqrt z)^2$ and $(y-z)_+$ is positively homogeneous of degree one. The same therefore holds for
$\ecost$, and for $E$, $\Ec$, $B$ and $\Bc$ as functions of $f\ge0$.

\begin{lemma}\label{lem:events}%
Let $F$ be a nonempty increasing family and $Q=\mup(\cdot\mid F)$. Then $\Ec(Q)=(1+a)\Bc(F)$, $\Bc(Q)=\Bc(F)$, and
\[V_Q(p)\ \ge\ \min_{J\subseteq[n]}\Bigl(\gamma\abs J+\ln\frac1{\mupin J(F)}\Bigr).\]
\end{lemma}

\begin{proof}
The equality $\Bc(Q)=\Bc(F)$ is the definition of $\Bc(F)$ in Definition~\ref{def:variation}.

\emph{Step 1: the energy of $Q$.} Let $m=\mup(F)$, so that $Q$ has the density $g=1_F/m$. Fix a
coordinate $i$ and a point $x\subseteq[n]\setminus\{i\}$. Since $F$ is increasing, the pair
$(g_1(x),g_0(x))$ is one of $(0,0)$, $(1/m,1/m)$ and $(1/m,0)$. By~\eqref{eq:evalues} the edge cost of
these pairs is $0$, $0$ and $(1+a)/m$, and in each of the three cases
\[\ecost(g_1,g_0)=(1+a)\,(g_1-g_0)_+ .\]

We multiply by $c_ip_i$, apply $\E_{-i}$ and sum over $i$:
\[\Ec(Q)=(1+a)\sum_{i=1}^nc_i\,p_i\,\E_{-i}(g_1-g_0)_+\by{Definition~\ref{def:variation}}{=}(1+a)\,\Bc(Q)=(1+a)\,\Bc(F).\]

\emph{Step 2: a test.} Let $J\subseteq[n]$ be a set at which $\gamma\abs S+\ln(1/\mupin S(F))$ is
smallest among all $S\subseteq[n]$; every $\mupin S(F)$ is at least $\mup(F)>0$ because $F$ is
increasing. Put
\[h=\frac{\ee^{\gamma\abs J}}{\mupin J(F)}\,1_F .\]

The function $h$ is nonnegative and increasing. For every $S\subseteq[n]$ the choice of $J$ gives
\[\Mpin S(h)=\ee^{\gamma\abs J}\,\frac{\mupin S(F)}{\mupin J(F)}
=\exp\Bigl(\gamma\abs J+\ln\frac1{\mupin J(F)}-\ln\frac1{\mupin S(F)}\Bigr)\ \le\ \ee^{\gamma\abs S},\]
so $h$ is a test at the biases $p$ in the sense of Definition~\ref{def:tests}.

\emph{Step 3: the value of the test.} The distribution $Q$ is carried by $F$, and $h$ is constant on $F$. Hence
\[V_Q(p)\ \by{Step 2}{\ge}\ \E_Q\ln h=\gamma\abs J+\ln\frac1{\mupin J(F)}
\by{Step 2}{=}\min_{S\subseteq[n]}\Bigl(\gamma\abs S+\ln\frac1{\mupin S(F)}\Bigr).\qedhere\]
\end{proof}

In the next lemma $L$ varies, and $a$, $\rho$, $s$ are the functions of $L$ in~\eqref{eq:parameters}.

\begin{lemma}\label{lem:kappa}%
For $L\ge1024$ we have $\kappa(L)=(1+a)/s+2\rho$, the product $L\,\kappa(L)$ is decreasing in $L$,
$2<L\,\kappa(L)\le2.32$, and $L\,\kappa(L)\to2$ as $L\to\infty$. Also $\kappa(1024)\,\ee^{1024}\le\ee^{1018}$.
\end{lemma}

\begin{proof}
\emph{Step 1: the identity $\kappa(L)=(1+a)/s+2\rho$.} By~\eqref{eq:parameters}, $(1+a)/s=2(1+1/L)/(L-20\ln L)$ and
$2\rho=2/L^2$, and the sum of the two is $\kappa(L)$ as defined in~\eqref{eq:kappa}. Multiplying by $L$,
\begin{equation}\label{eq:Lkappa}
L\,\kappa(L)=\frac{2\,(1+1/L)}{1-20\,(\ln L)/L}+\frac2L .
\end{equation}

\emph{Step 2: monotonicity and the limit.} The derivative of $(\ln L)/L$ is $(1-\ln L)/L^2$, which is
negative for $L>\ee$. Hence $(\ln L)/L$ is decreasing on $[1024,\infty)$, and it tends to $0$.

At
$L=1024$ we have $\ln1024=10\ln2$, and $0.69314<\ln2<0.69315$ gives
\begin{equation}\label{eq:log1024}
0.135378\ <\ \frac{20\ln1024}{1024}=\frac{200\ln2}{1024}\ <\ 0.135381 .
\end{equation}

The denominator $1-20(\ln L)/L$ in~\eqref{eq:Lkappa} is therefore positive and increasing on
$[1024,\infty)$, with limit $1$. The numerator $2(1+1/L)$ and the term $2/L$ are positive and
decreasing, with limits $2$ and $0$. So $L\,\kappa(L)$ is decreasing on $[1024,\infty)$ and tends
to~$2$. Its first term is larger than $2$, because the numerator is larger than $2$ and the
denominator lies between $0$ and $1$; hence $L\,\kappa(L)>2$ for every $L\ge1024$.

\emph{Step 3: the value at $L=1024$.} By~\eqref{eq:log1024} the denominator at $L=1024$ lies between
$0.864619$ and $0.864622$, and the numerator is $2+2/1024=2.001953125$. Since
$0.864622\cdot2.31540<2.001946$ and $0.864619\cdot2.31542>2.001956$, the first term
of~\eqref{eq:Lkappa} lies between $2.31540$ and $2.31542$. The second term is $2/1024=0.001953125$.
Adding,
\begin{equation}\label{eq:kappa1024}
2.31735\ <\ 1024\,\kappa(1024)\ <\ 2.31738 .
\end{equation}
By Step~2, $L\,\kappa(L)\le1024\,\kappa(1024)<2.32$ for every $L\ge1024$.

\emph{Step 4: the last claim.} By~\eqref{eq:kappa1024}, $\kappa(1024)<2.31738/1024<0.00227$. Since
$\ee^{6}<404$ and $0.00227\cdot404<1$, we get $\kappa(1024)<\ee^{-6}$ and
$\kappa(1024)\,\ee^{1024}<\ee^{1018}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tradeoff} from Theorem~\ref{thm:functional}]
Let $L\ge1024$, let $F$ be a nonempty increasing family of subsets of $[n]$, and put
$Q=\mup(\cdot\mid F)$. Then
\begin{align*}
\min_{J\subseteq[n]}\Bigl(\gamma\abs J+\ln\frac1{\mupin J(F)}\Bigr)
&\by{Lemma~\ref{lem:events}}{\le}V_Q(p)
\by{\eqref{eq:functional}}{\le}\frac{\Ec(Q)}{s}+2\rho\,\Bc(Q)\\
&\by{Lemma~\ref{lem:events}}{=}\Bigl(\frac{1+a}{s}+2\rho\Bigr)\Bc(F)
\by{Lemma~\ref{lem:kappa}}{=}\kappa(L)\,\Bc(F).
\end{align*}

Since $\gamma=\ee^{-L}$, a set $J$ at which the minimum is attained satisfies~\eqref{eq:tradeoff}. The two
terms on the left of~\eqref{eq:tradeoff} are nonnegative, so each of them is at most
$\kappa(L)\,\Bc(F)$. These two inequalities are the two bounds stated after~\eqref{eq:tradeoff}.
\end{proof}

\begin{corollary}\label{cor:eps}%
Let $F$ be a nonempty increasing family of subsets of $[n]$ under any biases. For every $0<\eps\le1$
there is a set $J\subseteq[n]$ with
\[\mupin J(F)\ \ge\ \ee^{-\eps\Bc(F)}\qquad\text{and}\qquad\abs J\ \le\ \ee^{C(\eps)/\eps}\,\Bc(F),\]
where $C(\eps)$ is a number that depends only on $\eps$, with $C(\eps)\le1018$ for every $\eps\le1$,
$C(\eps)\le2.32$ for $\eps\le\kappa(1024)$, and $C(\eps)\to2$ as $\eps\to0$.
Here $\kappa(1024)=0.00226\ldots$
\end{corollary}

\begin{proof}
\emph{Step 1: the function $\kappa$.} By Lemma~\ref{lem:kappa}, $\kappa(L)$ is the product of
$L\,\kappa(L)$, which is positive and decreasing on $[1024,\infty)$, and of $1/L$. Hence $\kappa$ is
continuous and strictly decreasing on $[1024,\infty)$, and $\kappa(L)\le2.32/L\to0$. So for every
$0<\eps\le\kappa(1024)$ there is exactly one $L\ge1024$ with $\kappa(L)=\eps$. Since
$L\,\kappa(L)>2$, we have $\eps=\kappa(L)>2/L$, and this $L$ tends to infinity as $\eps\to0$.

\emph{Step 2: the number $C(\eps)$.} For $0<\eps\le\kappa(1024)$ let $L$ be the solution of
$\kappa(L)=\eps$ and put $C(\eps)=\eps L=L\,\kappa(L)$. For $\kappa(1024)<\eps\le1$ put $C(\eps)=1018$.
By Lemma~\ref{lem:kappa}, $C(\eps)\le2.32$ in the first case, and $C(\eps)\to2$ as $\eps\to0$ because
$L\to\infty$. The digits of $\kappa(1024)$ follow from~\eqref{eq:kappa1024}:
$0.00226<2.31735/1024<\kappa(1024)<2.31738/1024<0.00227$.

\emph{Step 3: the case $\eps\le\kappa(1024)$.} Theorem~\ref{thm:tradeoff}, with the solution $L$ of
$\kappa(L)=\eps$, gives a set $J$ with $\mupin J(F)\ge\exp(-\kappa(L)\Bc(F))=\ee^{-\eps\Bc(F)}$ and
\[\abs J\ \le\ \kappa(L)\,\ee^{L}\,\Bc(F)=\eps\,\ee^{L}\,\Bc(F)\ \by{$\eps\le1$}{\le}\ \ee^{L}\,\Bc(F)\by{Step 2}{=}\ee^{C(\eps)/\eps}\,\Bc(F).\]

\emph{Step 4: the case $\kappa(1024)<\eps\le1$.} Theorem~\ref{thm:tradeoff} with $L=1024$ gives a set
$J$ with $\mupin J(F)\ge\exp(-\kappa(1024)\Bc(F))\ge\ee^{-\eps\Bc(F)}$ and
\[\abs J\ \le\ \kappa(1024)\,\ee^{1024}\,\Bc(F)\by{Lemma~\ref{lem:kappa}}{\le}\ee^{1018}\,\Bc(F)\ \by{$\eps\le1$}{\le}\ \ee^{1018/\eps}\,\Bc(F).\qedhere\]
\end{proof}

The dependence on $\eps$ in Corollary~\ref{cor:eps}, of the form $\ee^{O(1/\eps)}$, is that of Friedgut's junta theorem, by which a Boolean function of total influence $I$ under the uniform measure is $\eps$-close to a function of $2^{O(I/\eps)}$ coordinates~\cite{Friedgut98}. There $\eps$ bounds the distance to that function, while here it is the coefficient of $\Bc(F)$ in the exponent of the bound on $\mupin J(F)$. There the number of coordinates is exponential in the total influence as well, and here it is linear in $\Bc(F)$.

\begin{remark}\label{rem:manycoordinates}%
For $L\ge1024$ the
set $J$ of Theorem~\ref{thm:tradeoff} has at most $\kappa(L)\,\ee^{L}\,\Bc(F)\le\ee^{L}\,\Bc(F)$ coordinates, because
$\kappa(L)\le2.32/L<1$, and
\[\mupin J(F)\ \ge\ \exp\bigl(-\kappa(L)\,\Bc(F)\bigr)=\exp\Bigl(-\bigl(2+o(1)\bigr)\,\frac{\Bc(F)}{L}\Bigr)\qquad(L\to\infty).\]
The term $o(1)$ is $L\,\kappa(L)-2$. It depends on $L$ alone, lies between $0$ and $0.32$, and tends
to $0$ by Lemma~\ref{lem:kappa}.
\end{remark}

\begin{corollary}\label{cor:alpha}%
Let $F$ be an increasing family under any biases, with $m=\mup(F)$, $0<m<1$ and $\Bc(F)\le C\ln(1/m)$. For every $0<\alpha<1$ and
every $L\ge1024$ with $\kappa(L)\,C\le\alpha$ there is a set $J$ with $\abs J\le\alpha\,\ee^L\ln(1/m)$ and
$\mupin J(F)\ge m^\alpha$.
\end{corollary}

\begin{proof}
Let $J$ be the set that Theorem~\ref{thm:tradeoff} gives for this $L$. The two bounds of the theorem, the hypothesis
$\Bc(F)\le C\ln(1/m)$ and the choice of $L$ give
\begin{align*}
\abs J&\ \by{Theorem~\ref{thm:tradeoff}}{\le}\ \kappa(L)\,\ee^{L}\,\Bc(F)\ \by{hypothesis}{\le}\ \kappa(L)\,C\,\ee^{L}\ln\frac1m\ \by{$\kappa(L)\,C\le\alpha$}{\le}\ \alpha\,\ee^{L}\ln\frac1m,\\
\ln\frac1{\mupin J(F)}&\ \by{Theorem~\ref{thm:tradeoff}}{\le}\ \kappa(L)\,\Bc(F)\ \by{hypothesis}{\le}\ \kappa(L)\,C\ln\frac1m\ \by{$\kappa(L)\,C\le\alpha$}{\le}\ \alpha\ln\frac1m .
\end{align*}
The second line says $\mupin J(F)\ge m^{\alpha}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kk}]
All biases are equal to $p$, we write $r=1-p$, and $m=m(p)=\mup(F)$ satisfies $0<m<1$ and
$p\,m'(p)\le C\,m\ln(1/m)$.

\emph{Step 1: the dual isoperimetric inequality.}
Kahn and Kalai apply the isoperimetric inequality to the family $\{x:[n]\setminus x\notin F\}$ under $\mu_{1-p}$ and obtain the dual inequality $(1-p)\,I_p(F)\ge(1-m)\log_{1-p}(1-m)$~\cite[the display after Conjecture~6]{KK}.
Here $I_p(F)=m'(p)$ by the formula of Margulis and Russo, and
$\log_{1-p}(1-m)=\ln\bigl(1/(1-m)\bigr)/\ln(1/r)$. Multiplied by $\ln(1/r)>0$, the dual inequality
reads
\begin{equation}\label{eq:dual}
(1-m)\ln\frac1{1-m}\ \le\ r\ln\frac1r\;m'(p).
\end{equation}

For a common bias all the weights $c_i$ have one value $c=r\ln(1/r)/p$. Then $m\,\Bc(F)=c\,p\,m'(p)=r\ln(1/r)\,m'(p)$ by~\eqref{eq:Bcommon}, and the weights $c_i$ are those of the
dual inequality: \eqref{eq:dual} reads $m\,\Bc(F)\ge(1-m)\ln\bigl(1/(1-m)\bigr)$.

\emph{Step 2: part~(i).} We have $r\ln(1/r)<p$, as shown after Definition~\ref{def:variation}, and
$m'(p)=I_p(F)\ge0$. With the hypothesis of Theorem~\ref{thm:kk} and $\ln(1/m)\le1/m-1=(1-m)/m$,
\[r\ln\frac1r\;m'(p)\ \by{$r\ln(1/r)<p$}{\le}\ p\,m'(p)\ \by{hypothesis}{\le}\ C\,m\ln\frac1m\ \by{$\ln y\le y-1$}{\le}\ C\,(1-m).\]
With~\eqref{eq:dual} the three inequalities give $(1-m)\ln\bigl(1/(1-m)\bigr)\le C\,(1-m)$. We divide by $1-m>0$ and
obtain $\ln\bigl(1/(1-m)\bigr)\le C$, that is, $m\le1-\ee^{-C}$.

\emph{Step 3: part~(ii).} For a common bias all the weights $c_i$ are equal to $c=r\ln(1/r)/p<1$, and
\[\Bc(F)=c\,B(F)\ \le\ B(F)\by{\eqref{eq:Bcommon}}{=}\frac{p\,m'(p)}{m}\ \by{hypothesis}{\le}\ C\ln\frac1m .\]
So $F$ satisfies the hypothesis of Corollary~\ref{cor:alpha} with the same constant $C$.

For
$0<\alpha<1$ and $L\ge1024$ with $\kappa(L)\,C\le\alpha$, the corollary gives a set $R\subseteq[n]$ with
$\abs R\le\alpha\,\ee^{L}\ln(1/m)$ and $\mupin R(F)\ge m^{\alpha}$, and $\mupin R(F)$ is the conditional
probability $\mup(x\in F\mid x\supseteq R)$ of Theorem~\ref{thm:kk}.

The choice
$L=\max(1024,\,2.32\,C/\alpha)$ is admissible, because Lemma~\ref{lem:kappa} gives
$\kappa(L)\,C\le2.32\,C/L\le\alpha$.

\emph{Step 4: the constants $K$ and $\delta$.} We apply part~(ii) with $\alpha=1/2$ and
$L=\max(1024,\,4.64\,C)$. This $L$ is at most $1024+4.64\,C$, and part~(ii) gives a set $R$ with
\[\abs R\ \le\ \tfrac12\,\ee^{L}\ln\frac1m\ \le\ \ee^{1024+4.64\,C}\ln\frac1m
\qquad\text{and}\qquad \mup(x\in F\mid x\supseteq R)\ \ge\ m^{1/2}=m^{-1/2}\,m .\]

The factor $m^{-1/2}$ is bounded from below: for $0\le y<1$ we have $(1-y)(1+y/2)^2=1-\tfrac34y^2-\tfrac14y^3\le1$, hence
$(1-y)^{-1/2}\ge1+y/2$. With $y=\ee^{-C}$,
\[m^{-1/2}\ \by{part~(i)}{\ge}\ \bigl(1-\ee^{-C}\bigr)^{-1/2}\ \ge\ 1+\tfrac12\,\ee^{-C}.\]
So $\abs R\le K\ln(1/m)$ and $\mup(x\in F\mid x\supseteq R)\ge(1+\delta)\,m$ with
$K=\ee^{1024+4.64\,C}$ and $\delta=\ee^{-C}/2$, which is the assertion of Conjecture~6(a) when its
logarithms are natural.
\end{proof}

\begin{remark}\label{rem:base}
Kahn and Kalai write $\log$ in Conjecture~6. Suppose that $\log$ is the logarithm to the base $2$, so
that $\log y=\ln y/\ln2$. Their hypothesis with the constant $C$ is then
$p\,m'(p)\le(C/\ln2)\,m\ln(1/m)$, the hypothesis of Theorem~\ref{thm:kk} with $C/\ln2$ in place of $C$,
and $\ln(1/m)=\ln2\cdot\log(1/m)$ in the bound on $\abs R$. Theorem~\ref{thm:kk} therefore gives
Conjecture~6(a) in base $2$ with
\[K=\ln2\cdot\ee^{1024+4.64\,C/\ln2}\qquad\text{and}\qquad\delta=\tfrac12\,\ee^{-C/\ln2}.\]

For any other base, $\ln2$ is replaced by the natural logarithm of the base: the constant of the
hypothesis is divided by this logarithm before Theorem~\ref{thm:kk} is applied, and the resulting $K$ is multiplied
by it.
\end{remark}
\section{The dual tribes family}\label{sec:example}

In Proposition~\ref{prop:example} all biases are equal to $p$, the set $[n]$ is split into $n/\ell$
blocks of $\ell$ coordinates, and $F$ consists of the sets that meet every block. We write $r=1-p$ and
$c=r\ln(1/r)/p$.

Under $\mup$ a set misses a given block with probability $r^{\ell}$, and the blocks are
disjoint, so
\begin{equation}\label{eq:examplem}
m=\mup(F)=\bigl(1-r^{\ell}\bigr)^{n/\ell},\qquad \ln\frac1m=\frac n\ell\,\ln\frac1{1-r^{\ell}} .
\end{equation}

The logarithm of a positive number is at most that number minus one, as was used after
Definition~\ref{def:variation}. For $0<y<1$ the numbers $1-y$
and $1/(1-y)$ give $\ln(1-y)\le-y$ and $\ln\bigl(1/(1-y)\bigr)\le1/(1-y)-1$, that is,
\begin{equation}\label{eq:logbounds}
y\ \le\ \ln\frac1{1-y}\ \le\ \frac y{1-y}\qquad(0<y<1).
\end{equation}

In the proof below each term $o(1)$ of Proposition~\ref{prop:example} is bounded in absolute value by a function
of $p$
and $L$, or of $p$ and $\ell$, that tends to zero, so the convergence is uniform in the number
$n/\ell$ of blocks.

\begin{proof}[Proof of Proposition~\ref{prop:example}]
\emph{Step 1: the value of $B(F)$.} By~\eqref{eq:pivotal}, $m\,B_i(F)$ is the probability of the set
of all $x\in F$ with $i\in x$ and $x\setminus\{i\}\notin F$.

For $x\in F$ with $i\in x$, the set
$x\setminus\{i\}$ meets every block other than the block of $i$, so $x\setminus\{i\}\notin F$ exactly
when $i$ is the only element of $x$ in its block. The event is therefore that $i$ is present, that
the other $\ell-1$ coordinates of its block are absent, and that $x$ meets each of the other
$n/\ell-1$ blocks. These three conditions concern disjoint sets of coordinates, and
with~\eqref{eq:examplem}
\[B_i(F)=\frac{p\,r^{\ell-1}\,\bigl(1-r^{\ell}\bigr)^{n/\ell-1}}{\bigl(1-r^{\ell}\bigr)^{n/\ell}}
=\frac{p\,r^{\ell-1}}{1-r^{\ell}} .\]
The sum over the $n$ coordinates is the first formula of~\eqref{eq:exampleB}.

\emph{Step 2: the minimum over $J$.} Let $J\subseteq[n]$, and let $S\subseteq J$ contain exactly one
coordinate of each block that $J$ meets. If $X$ has the distribution $\mup$, then $X\cup J$ meets the
$\abs S$ blocks that $J$ meets, and it meets each of the other blocks with probability $1-r^{\ell}$,
independently. Hence
\begin{equation}\label{eq:examplepin}
\mupin J(F)=\bigl(1-r^{\ell}\bigr)^{n/\ell-\abs S}.
\end{equation}

Let $\gamma>0$. Since $\abs J\ge\abs S$, \[\gamma\abs J+\ln\frac1{\mupin
J(F)}\ \by{\eqref{eq:examplepin}}{\ge}\ \abs S\,\gamma+\Bigl(\frac n\ell-\abs S\Bigr)\ln\frac1{1-r^{\ell}}
\ \ge\ \frac n\ell\,\min\Bigl(\gamma,\ \ln\frac1{1-r^{\ell}}\Bigr).\] The middle expression is a sum of $n/\ell$
numbers, of which $\abs S$ are equal to $\gamma$ and the others to $\ln\bigl(1/(1-r^{\ell})\bigr)$; this gives
the second inequality. There is equality in
both places for $J=\emptyset$ if $\ln\bigl(1/(1-r^{\ell})\bigr)\le\gamma$, and for a set $J$ with
exactly one coordinate in each block otherwise. This is the second formula of~\eqref{eq:exampleB}.

\emph{Step 3: $\ln(1/m)$ in terms of $\Bc(F)$.} All weights are equal to $c$, and $c\,p=r\ln(1/r)$, so
Step~1 gives
\[\Bc(F)=c\,B(F)=n\,\ln\frac1r\;\frac{r^{\ell}}{1-r^{\ell}} .\]

In the rest of this step and in
Steps~4 and~5 the number $L$ varies, in place of the fixed number $L\ge1024$ of
Section~\ref{sec:definitions}: it is any positive number in this step and in Step~4, and any number
$L\ge3$ in Step~5. We divide the second formula of~\eqref{eq:examplem} by the formula for $\Bc(F)$ just displayed: for every $L>0$,
\begin{equation}\label{eq:exampleratio}
\ln\frac1m=\frac{L}{\ell\ln(1/r)}\cdot\frac{1-r^{\ell}}{r^{\ell}}\,\ln\frac1{1-r^{\ell}}\cdot\frac{\Bc(F)}{L} .
\end{equation}
By~\eqref{eq:logbounds} with $y=r^{\ell}$, the second factor on the right lies between $1-r^{\ell}$
and $1$.

\emph{Step 4: part~(a).} Let $L>0$ and $\ell=\lceil(L+1)/\ln(1/r)\rceil$. Then
$L+1\le\ell\ln(1/r)<L+1+\ln(1/r)$, and in particular $r^{\ell}\le\ee^{-L-1}$.
Hence
\[\ln\frac1{1-r^{\ell}}\ \by{\eqref{eq:logbounds}}{\le}\ \frac{r^{\ell}}{1-r^{\ell}}\ \by{$r^{\ell}\le\ee^{-L-1}$}{\le}\ \frac{\ee^{-L-1}}{1-\ee^{-L-1}}\ \by{$\ee^{-1}(1+\ee^{-L})<1$}{<}\ \ee^{-L}.\]

By the last display and Step~2 with $\gamma=\ee^{-L}$, the minimum
over $J$ of the left side of~\eqref{eq:tradeoff} is attained at $J=\emptyset$ and equals $\ln(1/m)$.

In~\eqref{eq:exampleratio} the first factor now lies between $L/(L+1+\ln(1/r))$ and $L/(L+1)$, and
the second between $1-\ee^{-L-1}$ and $1$. Therefore
\[\bigl(1-\ee^{-L-1}\bigr)\,\frac{L}{L+1+\ln(1/r)}\cdot\frac{\Bc(F)}{L}\ \le\
\min_{J\subseteq[n]}\Bigl(\ee^{-L}\abs J+\ln\frac1{\mupin J(F)}\Bigr)\ \le\ \frac{L}{L+1}\cdot\frac{\Bc(F)}{L} .\]
The two coefficients of $\Bc(F)/L$ depend on $p$ and $L$ only and tend to $1$ as $L\to\infty$. This
is part~(a).

\emph{Step 5: part~(b).} Let $L\ge3$ and $\ell=\lceil(L+3\ln L)/\ln(1/r)\rceil$. Then
$L+3\ln L\le\ell\ln(1/r)<L+3\ln L+\ln(1/r)$, hence $\ee^{L}\,r^{\ell}\le L^{-3}$ and
$r^{\ell}\le\ee^{-L}L^{-3}\le1/2$. Since $p/r=\ln(1/r)/c$, Step~1 gives
\[\ee^{L}\,B(F)=\frac n\ell\cdot\frac{\ell\ln(1/r)}{c}\cdot\frac{\ee^{L}\,r^{\ell}}{1-r^{\ell}}
\ \le\ \frac n\ell\cdot\frac{2\,\bigl(L+3\ln L+\ln(1/r)\bigr)}{c\,L^{3}} .\]

Let $J$ be a set of at most $\ee^{L}B(F)$ coordinates, and let $S\subseteq J$ be as in Step~2, so
that $\abs S\le\abs J\le\ee^{L}B(F)$. By the last display,
\[\ln\frac1{\mupin J(F)}\by{\eqref{eq:examplepin}}{=}\Bigl(\frac n\ell-\abs S\Bigr)\ln\frac1{1-r^{\ell}}
\ \ge\ \Bigl(1-\frac{2\,\bigl(L+3\ln L+\ln(1/r)\bigr)}{c\,L^{3}}\Bigr)\,\frac n\ell\,\ln\frac1{1-r^{\ell}} .\]
By~\eqref{eq:examplem} the last two factors are $\ln(1/m)$, and in~\eqref{eq:exampleratio} the first
factor is at least $L/(L+3\ln L+\ln(1/r))$ and the second at least
$1-r^{\ell}\ge1-\ee^{-L}L^{-3}$. Hence
\[\ln\frac1{\mupin J(F)}\ \ge\ \Bigl(1-\frac{2\,\bigl(L+3\ln L+\ln(1/r)\bigr)}{c\,L^{3}}\Bigr)\,
\frac{L}{L+3\ln L+\ln(1/r)}\,\bigl(1-\ee^{-L}L^{-3}\bigr)\cdot\frac{\Bc(F)}{L}\]
for every $L$ for which the first factor on the right is positive, which is the case for all large $L$
because $c\,L^3$ grows faster than $L+3\ln L+\ln(1/r)$.

The three factors in front of
$\Bc(F)/L$ depend on $p$ and $L$ only, and each tends to $1$ as $L\to\infty$. This is part~(b).

\emph{Step 6: part~(c), the number $C_\ell$.} By Step~1 and~\eqref{eq:examplem},
\[C_\ell=\frac{B(F)}{\ln(1/m)}=\frac{\ell\,p}{r}\cdot\frac{r^{\ell}}{\bigl(1-r^{\ell}\bigr)\ln\bigl(1/(1-r^{\ell})\bigr)},\]
which depends on $p$ and $\ell$ only. By~\eqref{eq:logbounds} with $y=r^{\ell}$, the last fraction
lies between $1$ and $1/(1-r^{\ell})$:
\begin{equation}\label{eq:Cell}
\frac{\ell\,p}{r}\ \le\ C_\ell\ \le\ \frac{\ell\,p}{r\,\bigl(1-r^{\ell}\bigr)} .
\end{equation}
So $C_\ell=(1+o(1))\,\ell p/r$ as $\ell\to\infty$.

\emph{Step 7: part~(c), the number $1/\ln\bigl(1/(1-r^{\ell})\bigr)$ in terms of $C_\ell$.} Let $\ell$ be so large that
$r^{\ell}\le1/2$. By~\eqref{eq:logbounds},
$r^{\ell}\le\ln\bigl(1/(1-r^{\ell})\bigr)\le r^{\ell}/(1-r^{\ell})\le2\,r^{\ell}$, and the logarithm
of the reciprocals is
\[\ell\ln\frac1r-\ln2\ \le\ \ln\frac{1}{\ln\bigl(1/(1-r^{\ell})\bigr)}\ \le\ \ell\ln\frac1r ,\]
where the left side is nonnegative.

We divide by $C_\ell$ and use~\eqref{eq:Cell}, together with
$\ell\ln(1/r)=c\,\ell p/r$:
\[c\,\bigl(1-r^{\ell}\bigr)\Bigl(1-\frac{\ln2}{\ell\ln(1/r)}\Bigr)\ \le\
\frac1{C_\ell}\,\ln\frac{1}{\ln\bigl(1/(1-r^{\ell})\bigr)}\ \le\ c .\]
The left side depends on $p$ and $\ell$ only and tends to $c$ as $\ell\to\infty$. Hence
\begin{equation}\label{eq:expC}
\frac1{\ln\bigl(1/(1-r^{\ell})\bigr)}=\ee^{(c+o(1))\,C_\ell}\qquad(\ell\to\infty).
\end{equation}

\emph{Step 8: part~(c), a set that raises the probability to $m^{\alpha}$.} Let $0<\alpha<1$, let
$J\subseteq[n]$ satisfy $\mupin J(F)\ge m^{\alpha}$, and let $S\subseteq J$ be as in Step~2.
By~\eqref{eq:examplem} and~\eqref{eq:examplepin}, $\mupin J(F)=m^{1-\abs S\ell/n}$. Since $0<m<1$,
the inequality $m^{1-\abs S\ell/n}\ge m^{\alpha}$ says $1-\abs S\ell/n\le\alpha$. Therefore
\[\abs J\ \ge\ \abs S\ \ge\ (1-\alpha)\,\frac n\ell
\by{\eqref{eq:examplem}}{=}(1-\alpha)\,\frac{\ln(1/m)}{\ln\bigl(1/(1-r^{\ell})\bigr)}
\by{\eqref{eq:expC}}{=}(1-\alpha)\,\ee^{(c+o(1))\,C_\ell}\,\ln\frac1m .\]

\emph{Step 9: part~(c), one block.} Let $n=\ell$. Then $F$ is the family of the nonempty subsets of
$[\ell]$, and $\ln(1/m)=\ln\bigl(1/(1-r^{\ell})\bigr)$ by~\eqref{eq:examplem}. A set $J$ with
$\mupin J(F)>m$ is nonempty, because $\mupin{\emptyset}(F)=m$. So
\[\abs J\ \ge\ 1=\frac{\ln(1/m)}{\ln\bigl(1/(1-r^{\ell})\bigr)}
\by{\eqref{eq:expC}}{=}\ee^{(c+o(1))\,C_\ell}\,\ln\frac1m .\qedhere\]
\end{proof}
\section{Reduction to small biases}\label{sec:reduction}

Theorem~\ref{thm:functional} follows from an inequality with the weights $1$ in place of the weights
$c_i$, for biases below a bound that depends on $L$ only. To see this, each coordinate $i$ is
written as the maximum of $N$ independent coordinates of a smaller bias. The left side
of~\eqref{eq:functional} does not decrease under this substitution, and the terms of the coordinate
$i$ in the energy and in the variation are multiplied by a factor that tends to $c_i$ as
$N\to\infty$.

\begin{proposition}\label{prop:small}%
For every $L\ge1024$ there is a number $p_0(L)\in(0,1/2]$ such that for every $n\ge1$, every
$p\in(0,p_0(L))^n$ and every probability distribution $Q$ on $\cube n$ the following hold, with
$q_i=p_i+\rho\,p_ir_i$:
\begin{enumerate}
\item[(i)] $V_Q(q)\le E(Q)/s$;
\item[(ii)] $V_Q(p)\le E(Q)/s+2\rho\,B(Q)$.
\end{enumerate}
Here $E(Q)$ and $B(Q)$ are computed with the density of $Q$ with respect to $\mup$.
\end{proposition}

The number $p_0(L)$ is $\min\bigl(1/2,\,p_*(\rho)\bigr)$, where $p_*(\cdot)$ comes from
Lemma~\ref{lem:scalar}, which we call the \emph{scalar inequality}. It is an inequality between explicit functions of three real variables. Its parameters are the biases of two
coordinates and two arbitrary nonnegative numbers, called thresholds, one for each of these coordinates. For each $\eps>0$ the inequality holds whenever both biases are below a number $p_*(\eps)>0$. The
number $\eps$ enters one of the functions, and the inequality is used once, with $\eps=\rho$.

The proof of the scalar inequality, in Section~\ref{sec:scalar}, obtains $p_*(\eps)$ from a
compactness argument, without a numerical value. The theorems use only its existence: the bound $p_0(L)$ on the biases depends on $L$
only, and Theorems~\ref{thm:functional} and~\ref{thm:tradeoff} hold for all biases, with constants in
which $p_0(L)$ has no part.

We call the numbers $q_i$ the \emph{raised biases}. Part~(i) is stated at the raised biases because of the
last step of its proof, at the end of Section~\ref{sec:pairing}.

That step replaces a random set $X$ by a random
set $Y\supseteq X$ in which every coordinate $i$ has conditional probability at least $q_i$ given the
coordinates before $i$ in an order of the coordinates. The relative entropy of the distribution of $Y$ is then
taken with respect to the product measure with the biases $q$, and the constraint~\eqref{eq:tests} is used at
these biases.

Part~(ii) follows from part~(i) and
Proposition~\ref{prop:biases}, which bounds the change of $V_Q$ between the biases $p$ and $q$; the
deduction is at the end of Section~\ref{sec:coupling}.

Part~(i) is proved in Sections~\ref{sec:splitting} to~\ref{sec:pairing}, with the help of the scalar inequality, Lemma~\ref{lem:scalar}. The plan of the proof of part~(i) is at the beginning of Section~\ref{sec:splitting}.

\begin{lemma}\label{lem:or}%
Let $N\ge1$, let $p_{i,N}=1-r_i^{1/N}$, and let $\OR_N\colon\cube{[n]\times[N]}\to\cube n$ send a point to the set of
those $i$ for which at least one of the coordinates $(i,1),\dots,(i,N)$ is present. Give the coordinate $(i,k)$ the
bias $p_{i,N}$ and write $\mu_{p_N}$ for the resulting product measure. For a distribution $Q$ on $\cube n$ with
density $g$ let $Q_N$ be the distribution with density $g\circ\OR_N$ with respect to $\mu_{p_N}$. Then:
\begin{enumerate}
\item[(a)] the image of $\mu_{p_N}$ under $\OR_N$ is $\mup$, and the image of $Q_N$ is $Q$;
\item[(b)] if $h$ is a test at the biases $p$, then $h\circ\OR_N$ is a test at the biases $p_N$, and
$\E_{Q_N}\ln(h\circ\OR_N)=\E_Q\ln h$; hence $V_Q(p)\le V_{Q_N}(p_N)$;
\item[(c)] with $c_{i,N}=N\,p_{i,N}(1-p_{i,N})^{N-1}/p_i$,
\[E(Q_N)=\sum_{i=1}^nc_{i,N}\,p_i\,\E_{-i}\,\ecost(g_1,g_0)\qquad\text{and}\qquad B(Q_N)=\sum_{i=1}^nc_{i,N}\,B_i(Q),\]
and $c_{i,N}\to c_i$ as $N\to\infty$.
\end{enumerate}
In~(c) the left sides are computed on $\cube{[n]\times[N]}$ at the biases $p_N$, and on the right
$g_1$, $g_0$ are the sections of $g$ in the direction $i$ and $\E_{-i}$ refers to $\mup$.
\end{lemma}

\begin{proof}
\emph{Step 1: part~(a).} Let $X$ have the distribution $\mu_{p_N}$. The coordinate $i$ belongs to
$\OR_N(X)$ when at least one of $(i,1),\dots,(i,N)$ belongs to $X$. For different $i$ these events
depend on disjoint sets of independent coordinates, so they are independent, and the event of $i$
fails with probability $(1-p_{i,N})^{N}=r_i$. Hence $\OR_N(X)$ has the distribution $\mup$, and for
every real function $f$ on $\cube n$
\begin{equation}\label{eq:ORimage}
\int f\circ\OR_N\,\dd\mu_{p_N}=\int f\,\dd\mup .
\end{equation}

For $f=g$, the identity~\eqref{eq:ORimage} says that $Q_N$ has total mass $1$. With $fg$ in place
of $f$ it says
$\E_{Q_N}(f\circ\OR_N)=\int(fg)\circ\OR_N\,\dd\mu_{p_N}=\int fg\,\dd\mup=\E_Qf$, so the image of $Q_N$
under $\OR_N$ is $Q$.

\emph{Step 2: part~(b), the constraints.} Let $h$ be a test at the biases $p$. The function
$h\circ\OR_N$ is nonnegative, and it is increasing because $\OR_N$ preserves inclusion.

Let $S'$ be a
set of coordinates of $\cube{[n]\times[N]}$, and let $S\subseteq[n]$ be the set of those $i$ for which
some $(i,k)$ belongs to $S'$. Then $\abs S\le\abs{S'}$, and $\OR_N(x\cup S')=\OR_N(x)\cup S$ for every
point $x$ of $\cube{[n]\times[N]}$. So if $X$ has the distribution $\mu_{p_N}$, then
$\OR_N(X\cup S')=\OR_N(X)\cup S$, and $\OR_N(X)$ has the distribution $\mup$ by part~(a). Hence the
image of $\mupin[p_N]{S'}$ under $\OR_N$ is $\mupin S$, and
\[\Mpin[p_N,]{S'}(h\circ\OR_N)=\Mpin[p,]{S}(h)\by{\eqref{eq:tests}}{\le}\ee^{\gamma\abs S}\ \by{$\abs S\le\abs{S'}$}{\le}\ \ee^{\gamma\abs{S'}} .\]
This holds for every $S'$, so $h\circ\OR_N$ is a test at the biases $p_N$.

\emph{Step 3: part~(b), the values.} By part~(a), $\E_{Q_N}\ln(h\circ\OR_N)=\E_Q\ln h$, where both sides
may be $-\infty$. Hence $\E_Q\ln h\le V_{Q_N}(p_N)$ for every test $h$ at the biases $p$, and the
supremum over $h$ gives $V_Q(p)\le V_{Q_N}(p_N)$.

\emph{Step 4: part~(c), one edge.} Fix a coordinate $(i,k)$ and a set $x$ of coordinates of
$\cube{[n]\times[N]}$ other than $(i,k)$. We call the coordinates $(i,k')$ with $k'\ne k$ the
\emph{siblings} of $(i,k)$. The set $\OR_N(x)\setminus\{i\}$ consists of those $j\ne i$ for which some
$(j,k')$ belongs to $x$.

The two sections of $g\circ\OR_N$ in the direction $(i,k)$ have at $x$ the values
$g\bigl(\OR_N(x\cup\{(i,k)\})\bigr)=g_1\bigl(\OR_N(x)\setminus\{i\}\bigr)$ and
\[g\bigl(\OR_N(x)\bigr)=\begin{cases}g_1\bigl(\OR_N(x)\setminus\{i\}\bigr)&\text{if $x$ contains a sibling of $(i,k)$,}\\
g_0\bigl(\OR_N(x)\setminus\{i\}\bigr)&\text{otherwise,}\end{cases}\]
where $g_1$ and $g_0$ are the sections of $g$ in the direction $i$.
Since $\ecost(y,y)=0$ by~\eqref{eq:evalues}, the edge cost of these two values is
$\ecost(g_1,g_0)$, evaluated at $\OR_N(x)\setminus\{i\}$, if $x$ contains no sibling of $(i,k)$, and it
is $0$ otherwise.

\emph{Step 5: part~(c), the mean over the other coordinates.} Let $x$ be distributed according to the
product measure on the coordinates other than $(i,k)$. The event that $x$ contains no sibling of
$(i,k)$ has probability $(1-p_{i,N})^{N-1}$ and depends on the siblings only.

The set
$\OR_N(x)\setminus\{i\}$ depends only on the coordinates $(j,k')$ with $j\ne i$, and by part~(a),
applied to the coordinates other than $i$, it has the distribution $\mup$ on
$\cube{[n]\setminus\{i\}}$. The event and the set are independent. By Step~4 the mean of the edge cost in the
direction $(i,k)$ is therefore $(1-p_{i,N})^{N-1}\,\E_{-i}\,\ecost(g_1,g_0)$. We multiply by the bias
$p_{i,N}$ and sum over the $N$ coordinates $(i,1),\dots,(i,N)$ and over $i$:
\[E(Q_N)=\sum_{i=1}^nN\,p_{i,N}(1-p_{i,N})^{N-1}\,\E_{-i}\,\ecost(g_1,g_0)=\sum_{i=1}^nc_{i,N}\,p_i\,\E_{-i}\,\ecost(g_1,g_0).\]

The function $(y-z)_+$ vanishes for $y=z$ as well. Steps~4 and~5 with $(y-z)_+$ in place of
$\ecost(y,z)$ give $B(Q_N)=\sum_ic_{i,N}\,p_i\,\E_{-i}(g_1-g_0)_+=\sum_ic_{i,N}\,B_i(Q)$.

\emph{Step 6: part~(c), the limit.} We have $p_{i,N}=1-\ee^{-\ln(1/r_i)/N}$, and $(1-\ee^{-y})/y\to1$
as $y\to0$, so $N\,p_{i,N}\to\ln(1/r_i)$. Also $(1-p_{i,N})^{N-1}=r_i^{\,1-1/N}\to r_i$. Therefore
\[c_{i,N}=\frac{N\,p_{i,N}\,(1-p_{i,N})^{N-1}}{p_i}\ \longrightarrow\ \frac{r_i\ln(1/r_i)}{p_i}=c_i\qquad(N\to\infty).\qedhere\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:functional} from Proposition~\ref{prop:small}]
Let $L\ge1024$, $n\ge1$ and $p\in(0,1)^n$, and let $Q$ be a probability distribution on $\cube n$
with density $g$. We use the notation of Lemma~\ref{lem:or}.

\emph{Step 1: the choice of $N$.} Since $1-\ee^{-y}\le y$, we have
$p_{i,N}=1-\ee^{-\ln(1/r_i)/N}\le\ln(1/r_i)/N$. Hence $p_{i,N}<p_0(L)$ for every $i$ as soon as
$N>\max_i\ln(1/r_i)/p_0(L)$. The bound $p_0(L)$ on the biases was fixed before $n$ and $p$, and $N$ is chosen
after them.

\emph{Step 2: Proposition~\ref{prop:small}(ii) on the larger cube.} For such $N$ the cube $\cube{[n]\times[N]}$ has $nN$
coordinates, all with biases below $p_0(L)$.
Proposition~\ref{prop:small}(ii) applies to the distribution $Q_N$ on it. With Lemma~\ref{lem:or},
\begin{equation}\label{eq:beforelimit}
\begin{aligned}
V_Q(p)&\by{Lemma~\ref{lem:or}(b)}{\le}V_{Q_N}(p_N)\by{Proposition~\ref{prop:small}(ii)}{\le}\frac{E(Q_N)}{s}+2\rho\,B(Q_N)\\
&\by{Lemma~\ref{lem:or}(c)}{=}\sum_{i=1}^nc_{i,N}\Bigl(\frac{p_i\,\E_{-i}\,\ecost(g_1,g_0)}{s}+2\rho\,B_i(Q)\Bigr).
\end{aligned}
\end{equation}

\emph{Step 3: the limit $N\to\infty$.} The left side of~\eqref{eq:beforelimit} does not depend on
$N$. On the right, the $n$ numbers in the large brackets are nonnegative and do not depend on $N$,
and their coefficients $c_{i,N}$ tend to $c_i$ by Lemma~\ref{lem:or}(c). Letting $N\to\infty$ we obtain
\[V_Q(p)\ \le\ \sum_{i=1}^nc_i\Bigl(\frac{p_i\,\E_{-i}\,\ecost(g_1,g_0)}{s}+2\rho\,B_i(Q)\Bigr)\by{\eqref{eq:EcBc}}{=}\frac{\Ec(Q)}{s}+2\rho\,\Bc(Q),\]
which is~\eqref{eq:functional}.
\end{proof}

The number $nN$ of coordinates in Step~2 grows without bound, which is why the bound $p_0(L)$ of
Proposition~\ref{prop:small} has to be the same in every dimension.

The reduction is used also when
all the biases $p_i$ are below $p_0(L)$ from the start: Proposition~\ref{prop:small} has the weights
$1$, and the limit $N\to\infty$ replaces them by the weights $c_i<1$.
\section{A dual formula and the effect of raising the biases}\label{sec:coupling}

The number $V_Q(p)$ of Definition~\ref{def:tests} is the supremum of the concave function
$h\mapsto\E_Q\ln h$ over the tests, which are the solutions of finitely many linear
inequalities. By duality $V_Q(p)$ is also a minimum, taken over the triples $(X,Y,J)$ of random
subsets of $[n]$ in which $X$ has the distribution $Q$ and $Y$ contains both $X$ and $J$
(Proposition~\ref{prop:coupling}); such a triple is called a coupling below.

The conditions on a coupling
involve $Q$ and no biases. A coupling that attains the minimum at one vector of biases can therefore
be inserted at another vector, and this bounds the difference of $V_Q$ at the two vectors
(Proposition~\ref{prop:biases}).

Everything in this section holds for arbitrary biases $p\in(0,1)^n$. The later sections use only the
last statement of Proposition~\ref{prop:biases}, the inequality $V_Q(p)\le V_Q(q)+2\rho\,B(Q)$ for the
raised biases $q$ of Proposition~\ref{prop:small}.

For a probability distribution $P$ and a finite measure $P'$ on the same finite set, with $P(x)=0$
wherever $P'(x)=0$, the \emph{relative entropy} of $P$ with respect to $P'$ is
\[D(P\,\Vert\,P')=\sum_{x}P(x)\,\ln\frac{P(x)}{P'(x)},\]
where the terms with $P(x)=0$ are zero.

We write $\Law(Y)$ for the distribution of a random object
$Y$ and $\Law(Y\mid J=S)$ for its conditional distribution given an event $\{J=S\}$.

For a random set
$X\subseteq[n]$, the number $X_i\in\{0,1\}$ is the indicator of $i\in X$, and $X_{-i}=X\setminus\{i\}$.

For a distribution $Q$ on $\cube n$, a \emph{coupling} is a triple $(X,Y,J)$ of random subsets of
$[n]$ such that $X$ has the distribution $Q$, $X\subseteq Y$ and $J\subseteq Y$.

\begin{proposition}\label{prop:coupling}%
For every $p\in(0,1)^n$ and every distribution $Q$ on $\cube n$,
\begin{equation}\label{eq:coupling}%
V_Q(p)=\min\Bigl[\gamma\,\E\abs J+\E\,D\bigl(\Law(Y\mid J)\,\Vert\,\mupin J\bigr)\Bigr],
\end{equation}
where the minimum is over the joint distributions of random sets $X,Y,J\subseteq[n]$ with $X$ distributed as $Q$,
$X\subseteq Y$ and $J\subseteq Y$, and the second term is the mean over $J$ of the relative entropy of the
conditional distribution of $Y$ given $J$ with respect to $\mupin J$. In addition there are a test $h$ that attains
$V_Q(p)$ and a triple $(X,Y,J)$ that attains the minimum such that
\begin{equation}\label{eq:optimal}%
\begin{gathered}
h(X)=h(Y)\ \text{almost surely},\\
\Law(Y\mid J=S)=\ee^{-\gamma\abs S}\,h\,\mupin S\quad\text{whenever }\Pr(J=S)>0 .
\end{gathered}
\end{equation}
\end{proposition}

By Strassen's theorem~\cite{Strassen} (see~\cite[Theorem~4.2]{GrimmettPGS}), a distribution lies below another in the stochastic order exactly when the two are the distributions of random sets $X\subseteq Y$.
The condition $X\subseteq Y$ in~\eqref{eq:coupling} therefore says that the distribution of $Y$ lies
above $Q$ in this order.

The formula~\eqref{eq:coupling} equates the largest mean logarithm of a test with a least cost built
from relative entropies. The theorem of Gr\"unwald, de Heide and Koolen on reverse information
projections~\cite[Theorem~1]{GHK}, quoted before Lemma~\ref{lem:split}, is an equality of this kind.

We call the expression in the brackets of~\eqref{eq:coupling} the \emph{cost of the coupling} $(X,Y,J)$:
\begin{equation}\label{eq:cost}
\gamma\,\E\abs J+\sum_{S\subseteq[n]}\Pr(J=S)\,D\bigl(\Law(Y\mid J=S)\,\Vert\,\mupin S\bigr),
\end{equation}
where the sum is over the sets $S$ with $\Pr(J=S)>0$. Since $J\subseteq Y$, the distribution
$\Law(Y\mid J=S)$ is carried by the points $x\supseteq S$, at which $\mupin S(x)>0$, so every term is
finite.

An \emph{upward edge} is a pair of points $x$, $x'$ with $x'=x\cup\{i\}$ for some $i\notin x$;
we write $x\to x'$.

\begin{proof}[Proof of Proposition~\ref{prop:coupling}]
\emph{Step 1: the value of a test is at most the cost of a coupling.} Let $h$ be a test at
the biases $p$ and $(X,Y,J)$ a coupling. If $h(x)=0$ at a point $x$ with $Q(x)>0$, then
$\E_Q\ln h=-\infty$. Otherwise $h(X)>0$ almost surely, and since $h$ is increasing and $X\subseteq Y$,
\begin{equation}\label{eq:monotone}
\E_Q\ln h=\E\ln h(X)\ \le\ \E\ln h(Y)=\sum_{S}\Pr(J=S)\,\E\bigl[\ln h(Y)\mid J=S\bigr].
\end{equation}

Fix $S$ with $\Pr(J=S)>0$. In the following sums $x$ runs over the points with
$\Pr(Y=x\mid J=S)>0$; at these points $h(x)>0$ and $\mupin S(x)>0$. By the definition of the relative
entropy,
\begin{align*}
\E\bigl[\ln h(Y)\mid J=S\bigr]-D\bigl(\Law(Y\mid J=S)\,\Vert\,\mupin S\bigr)
&=\sum_x\Pr(Y=x\mid J=S)\,\ln\frac{h(x)\,\mupin S(x)}{\Pr(Y=x\mid J=S)}\\
&\by{Jensen}{\le}\ \ln\sum_xh(x)\,\mupin S(x)\ \by{$h\ge0$}{\le}\ \ln\Mpin S(h)\by{\eqref{eq:tests}}{\le}\gamma\abs S .
\end{align*}

We multiply by $\Pr(J=S)$, sum over $S$, and insert the result in~\eqref{eq:monotone}:
\[\E_Q\ln h\ \le\ \gamma\,\E\abs J+\sum_{S}\Pr(J=S)\,D\bigl(\Law(Y\mid J=S)\,\Vert\,\mupin S\bigr).\]
So $V_Q(p)$ is at most the cost of every coupling.

\emph{Step 2: a maximizing test.} The tests at the biases $p$ are the solutions of finitely many
inequalities $\le$ between linear functions of the values $h(x)$, so they form a closed set.
The constraint~\eqref{eq:tests} for $S=\emptyset$ reads $\sum_x\mup(x)\,h(x)\le1$ and gives
$h(x)\le1/\mup(x)$ at every point $x$. The set of tests is therefore compact. On it the function
$h\mapsto\E_Q\ln h=\sum_{x:\,Q(x)>0}Q(x)\ln h(x)$ is continuous with values in $[-\infty,\infty)$, so
it attains its supremum $V_Q(p)$ at some test $h$.

The constant $1$ is a test, hence
$\E_Q\ln h=V_Q(p)\ge0$, and $h(x)>0$ at every point with $Q(x)>0$.

\emph{Step 3: multipliers.} We fix the test $h$ of Step~2. A function $h'$ on $\cube n$ is a test at
the biases $p$ exactly when it satisfies the linear inequalities
\begin{gather*}
\ee^{-\gamma\abs S}\sum_x\mupin S(x)\,h'(x)\le1\quad\text{for every }S\subseteq[n],\\
h'(x)-h'(x')\le0\quad\text{for every upward edge }x\to x',\qquad -h'(x)\le0\quad\text{for every }x\subseteq[n].
\end{gather*}
A constraint is \emph{active} if $h$ satisfies it with equality.

The function $h'\mapsto\E_Q\ln h'$ is
differentiable at $h$; its partial derivative with respect to the value at $x$ is $Q(x)/h(x)$ if
$Q(x)>0$ and $0$ if $Q(x)=0$.

A short step from $h$ in a direction along which the left side of no active constraint
increases stays in the polyhedron of tests. Since $h$ is a maximizer over this polyhedron, the derivative
at $h$ is at most $0$ in every such direction. By Farkas'
lemma the gradient at $h$ is then a combination, with nonnegative coefficients, of the gradients of
the left sides of the active constraints.

Let $\lambda_S\ge0$ and $\lambda_{xx'}\ge0$ be the coefficients of the constraints of the first and of
the second kind in such a combination, with $\lambda_S=0$ and $\lambda_{xx'}=0$ for the constraints
that are not active. The left side of a constraint of the third kind has the gradient $-1$ at $x$ and
$0$ elsewhere, and this constraint is active only if $h(x)=0$.

Comparing the entries of the gradients
at a point $x$ we get
\begin{equation}\label{eq:normal}
\frac{Q(x)}{h(x)}\ \le\ \sum_{S}\lambda_S\,\ee^{-\gamma\abs S}\,\mupin S(x)+\sum_{x':\,x\to x'}\lambda_{xx'}-\sum_{x'':\,x''\to x}\lambda_{x''x},
\end{equation}
with equality if $h(x)>0$, where the left side is read as $0$ if $Q(x)=0$.

\emph{Step 4: the balance at a point.} We multiply~\eqref{eq:normal} by $h(x)$. If $h(x)>0$ there is
equality; if $h(x)=0$, then $Q(x)=0$ by Step~2 and both sides become $0$. In the last sum,
$\lambda_{x''x}>0$ only if the constraint $h(x'')\le h(x)$ is active, so that
$h(x)\,\lambda_{x''x}=h(x'')\,\lambda_{x''x}$. For every point $x$ therefore
\begin{equation}\label{eq:balance}
Q(x)+\sum_{x'':\,x''\to x}h(x'')\,\lambda_{x''x}
=\sum_{S}\lambda_S\,\ee^{-\gamma\abs S}\,h(x)\,\mupin S(x)+\sum_{x':\,x\to x'}h(x)\,\lambda_{xx'} .
\end{equation}

We sum~\eqref{eq:balance} over all $x$. An upward edge $x\to x'$ contributes $h(x)\,\lambda_{xx'}$
once on the left, at the point $x'$, and once on the right, at the point $x$. These terms cancel.
By Step~3, $\ee^{-\gamma\abs S}\,\Mpin S(h)=1$ whenever $\lambda_S>0$, and
\begin{equation}\label{eq:sumlambda}
1=\sum_xQ(x)\by{\eqref{eq:balance}}{=}\sum_{S}\lambda_S\,\ee^{-\gamma\abs S}\,\Mpin S(h)\by{Step 3}{=}\sum_{S}\lambda_S ,
\end{equation}
so $(\lambda_S)$ is a probability
vector on the subsets of $[n]$.

\emph{Step 5: a random walk.} Let $f(x)$ denote the common value of the two sides
of~\eqref{eq:balance}. On the left, $f(x)$ is the mass $Q(x)$ that starts at $x$ plus the mass that
arrives along the upward edges that end at $x$. On the right, the mass $f(x)$ is divided among the
sets $S$ and the upward edges that leave $x$.

We define a random walk on $\cube n$ accordingly. It
starts at a point $X$ with the distribution $Q$. At a point $x$ with $f(x)>0$ it either stops and
chooses a set $S$, or it moves along an upward edge to a point $x'$, with the probabilities
\[\frac{\lambda_S\,\ee^{-\gamma\abs S}\,h(x)\,\mupin S(x)}{f(x)}\quad\text{(stop and put $J=S$)},\qquad
\frac{h(x)\,\lambda_{xx'}}{f(x)}\quad\text{(move to $x'$)},\]
which add up to $1$ by~\eqref{eq:balance}.

The walk moves to larger sets only, so it stops after at
most $n$ moves. Let $Y$ be the point at which it stops and $J$ the set chosen there.

\emph{Step 6: the walk visits $x$ with probability $f(x)$.} We prove this by induction on $\abs x$;
it shows in particular that the walk never reaches a point with $f(x)=0$, so that Step~5 defines
the walk completely. The walk visits $x$ if it starts there or if it moves to $x$ from the lower end $x''$
of an upward edge $x''\to x$.

By the induction hypothesis the walk visits $x''$ with probability
$f(x'')$, and then it moves to $x$ with probability $h(x'')\,\lambda_{x''x}/f(x'')$. Hence
\[\Pr(\text{the walk visits }x)=Q(x)+\sum_{x'':\,x''\to x}f(x'')\,\frac{h(x'')\,\lambda_{x''x}}{f(x'')}
=Q(x)+\sum_{x'':\,x''\to x}h(x'')\,\lambda_{x''x}=f(x),\]
where a point $x''$ with $f(x'')=0$ contributes $0$ in each of the sums: it is never visited, and
$h(x'')\,\lambda_{x''x}$ is one of the nonnegative terms of the right side of~\eqref{eq:balance} at
$x''$, whose sum is $f(x'')=0$. For $x=\emptyset$ the sums are empty.

\emph{Step 7: the joint distribution of $Y$ and $J$.} By Steps~5 and~6, for every point $x$ and every
set $S$,
\begin{equation}\label{eq:joint}
\Pr(Y=x,\ J=S)=f(x)\cdot\frac{\lambda_S\,\ee^{-\gamma\abs S}\,h(x)\,\mupin S(x)}{f(x)}=\lambda_S\,\ee^{-\gamma\abs S}\,h(x)\,\mupin S(x).
\end{equation}
At a point $x$ with $f(x)=0$ the middle member is read as $0$: the walk does not visit $x$, and the right
member is one of the nonnegative terms of the right side of~\eqref{eq:balance} at $x$, whose sum is
$f(x)=0$.

The sum over $x$ is $\Pr(J=S)=\lambda_S\,\ee^{-\gamma\abs S}\,\Mpin S(h)=\lambda_S$, as
in~\eqref{eq:sumlambda}. Dividing~\eqref{eq:joint} by $\lambda_S>0$ we obtain
$\Pr(Y=x\mid J=S)=\ee^{-\gamma\abs S}\,h(x)\,\mupin S(x)$, the second statement
of~\eqref{eq:optimal}.

\emph{Step 8: the triple is a coupling and $h(X)=h(Y)$.} The walk moves to larger sets only, so
$X\subseteq Y$. By~\eqref{eq:joint}, $\Pr(Y=x,\,J=S)=0$ unless $\mupin S(x)>0$, that is, unless
$S\subseteq x$; so $J\subseteq Y$.

The walk moves along an upward edge $x\to x'$ only if
$h(x)\,\lambda_{xx'}>0$. Then $\lambda_{xx'}>0$, the constraint $h(x)\le h(x')$ is active, and
$h(x)=h(x')$. So $h$ is constant along the walk, and $h(X)=h(Y)$.

\emph{Step 9: the cost of this coupling.} By Step~2, $h(Y)=h(X)>0$ almost surely. For a set $S$ with
$\lambda_S>0$, Step~7 says that $\Law(Y\mid J=S)$ has the density $\ee^{-\gamma\abs S}h$ with respect
to $\mupin S$, and therefore
\[D\bigl(\Law(Y\mid J=S)\,\Vert\,\mupin S\bigr)=\E\bigl[\ln\bigl(\ee^{-\gamma\abs S}h(Y)\bigr)\mid J=S\bigr]
=\E\bigl[\ln h(Y)\mid J=S\bigr]-\gamma\abs S .\]
We insert this in~\eqref{eq:cost}. The terms $\gamma\abs S$ add up to $\gamma\,\E\abs J$, and the
cost of $(X,Y,J)$ is
\[\gamma\,\E\abs J+\E\ln h(Y)-\gamma\,\E\abs J=\E\ln h(Y)\by{Step 8}{=}\E\ln h(X)=\E_Q\ln h\by{Step 2}{=}V_Q(p).\]

By Step~1 no coupling has a smaller cost. So the minimum in~\eqref{eq:coupling} is
attained at $(X,Y,J)$ and equals $V_Q(p)$.
\end{proof}

For a test $h$ and a point $x$ we say that the $i$-edge through $x$, the pair of
$x\setminus\{i\}$ and $x\cup\{i\}$, is \emph{strict} if $h(x\cup\{i\})>h(x\setminus\{i\})$. Let
$\strict i(x)$ be $1$ if this edge is strict and $0$ otherwise; it depends on $x$ through
$x\setminus\{i\}$ only.

The next lemma is applied once, in the proof of Proposition~\ref{prop:biases}, and is the one place where
the equality $h(X)=h(Y)$ of~\eqref{eq:optimal} is used.

In the lemma and in Proposition~\ref{prop:biases}, $\hat v_i$ is the conditional
probability under $Q$ that the coordinate $i$ is present, given all the other coordinates.

\begin{lemma}\label{lem:strict}%
Let $h$ and $(X,Y,J)$ be as in~\eqref{eq:optimal}, and let $\hat v_i=\Pr_Q(X_i=1\mid X_{-i})$. Then for every $i$
\begin{equation}\label{eq:strict}%
\E\bigl[(Y_i-p_i)\,1_{\{i\notin J\}}\bigr]\ \le\ \E_Q(\hat v_i-p_i)_+ .
\end{equation}
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:coupling}, $h$ is a test, hence increasing, the triple $(X,Y,J)$ is
a coupling, so that $X\subseteq Y$ and $J\subseteq Y$, and the two statements of~\eqref{eq:optimal}
hold.

\emph{Step 1: the edges that are not strict cancel.} Fix a set $S$ with $i\notin S$ and
$\Pr(J=S)>0$, and a point $x\subseteq[n]\setminus\{i\}$ with $x\supseteq S$. The measure $\mupin S$
gives the points $x\cup\{i\}$ and $x$ masses in the ratio $p_i:r_i$, that is,
$r_i\,\mupin S(x\cup\{i\})=p_i\,\mupin S(x)$. With the second statement of~\eqref{eq:optimal},
\begin{align*}
\E\bigl[(Y_i-p_i)\,1_{\{Y\setminus\{i\}=x\}}\mid J=S\bigr]
&=r_i\,\Pr(Y=x\cup\{i\}\mid J=S)-p_i\,\Pr(Y=x\mid J=S)\\
&\by{\eqref{eq:optimal}}{=}\ee^{-\gamma\abs S}\,\bigl(r_i\,h(x\cup\{i\})\,\mupin S(x\cup\{i\})-p_i\,h(x)\,\mupin S(x)\bigr)\\
&=\ee^{-\gamma\abs S}\,p_i\,\mupin S(x)\,\bigl(h(x\cup\{i\})-h(x)\bigr).
\end{align*}
This is $0$ if the $i$-edge through $x$ is not strict. If $x\not\supseteq S$, the left side is $0$
because $J\subseteq Y$.

We multiply by $\Pr(J=S)$ and sum over the sets $S$ that do not contain $i$
and over $x$. Only the points $x$ with a strict $i$-edge remain, and on the event
$\{Y\setminus\{i\}=x\}$ we have $\strict i(Y)=\strict i(x)$. Hence
\begin{equation}\label{eq:insert}
\E\bigl[(Y_i-p_i)\,1_{\{i\notin J\}}\bigr]=\E\bigl[(Y_i-p_i)\,1_{\{i\notin J\}}\,\strict i(Y)\bigr].
\end{equation}

\emph{Step 2: a pointwise inequality.} We show that almost surely
\begin{equation}\label{eq:pointwise}
(Y_i-p_i)\,1_{\{i\notin J\}}\,\strict i(Y)\ \le\ (X_i-p_i)\,\strict i(X).
\end{equation}

\emph{Case 1: $\strict i(Y)=1$ and $i\in Y$.} Then $h(Y)>h(Y\setminus\{i\})$. If $i\notin X$, then
$X\subseteq Y\setminus\{i\}$ and $h(X)\le h(Y\setminus\{i\})<h(Y)$, against $h(X)=h(Y)$. So $i\in X$,
and
\[h(X\setminus\{i\})\ \by{$X\subseteq Y$}{\le}\ h(Y\setminus\{i\})\ <\ h(Y)\by{\eqref{eq:optimal}}{=}h(X),\]
which says $\strict i(X)=1$. The right side of~\eqref{eq:pointwise} is $1-p_i$, and the left side is
$1-p_i$ or $0$.

\emph{Case 2: $\strict i(Y)=1$ and $i\notin Y$.} Then $i\notin X$ and $i\notin J$, because both sets
are contained in $Y$. The left side of~\eqref{eq:pointwise} is $-p_i$, and the right side is
$-p_i\,\strict i(X)\ge-p_i$.

\emph{Case 3: $\strict i(Y)=0$.} The left side of~\eqref{eq:pointwise} is $0$, and we have to show
that the right side is not negative. It is negative only if $\strict i(X)=1$ and $i\notin X$, that
is, if $h(X\cup\{i\})>h(X)$. Suppose this. If $i\in Y$, then $X\cup\{i\}\subseteq Y$ and
$h(Y)\ge h(X\cup\{i\})>h(X)$, against $h(X)=h(Y)$. If $i\notin Y$, then
\[h(Y\cup\{i\})\ \by{$X\subseteq Y$}{\ge}\ h(X\cup\{i\})\ >\ h(X)\by{\eqref{eq:optimal}}{=}h(Y)=h(Y\setminus\{i\}),\]
so the $i$-edge through $Y$ is strict, against $\strict i(Y)=0$. So the right side
of~\eqref{eq:pointwise} is not negative.

\emph{Step 3: the expectation of the pointwise inequality.} We take the expectation of~\eqref{eq:pointwise} and
use~\eqref{eq:insert} on the left. On the right, $\strict i(X)$ is a function of $X_{-i}$ with the values $0$ and $1$, and the
conditional expectation of $X_i$ given $X_{-i}$ is $\hat v_i$. Therefore
\[\E\bigl[(Y_i-p_i)\,1_{\{i\notin J\}}\bigr]\ \le\ \E\bigl[(X_i-p_i)\,\strict i(X)\bigr]
=\E_Q\bigl[(\hat v_i-p_i)\,\strict i(X)\bigr]\ \le\ \E_Q(\hat v_i-p_i)_+ .\qedhere\]
\end{proof}

For $0<p<1$ and a real number $y$, the bias $p$ \emph{tilted} by $y$ is
\begin{equation}\label{eq:tilt}
\begin{gathered}
\tilt p(y)=\frac{p\,\ee^{y}}{1-p+p\,\ee^{y}},\\
\text{so that}\quad
\frac{\tilt p(y)}{1-\tilt p(y)}=\frac{p}{1-p}\,\ee^{y}\quad\text{and}\quad
\frac{\dd}{\dd y}\ln\bigl(1-p+p\,\ee^{y}\bigr)=\tilt p(y).
\end{gathered}
\end{equation}
The function $\tilt p$ is increasing, $\tilt p(0)=p$, and its derivative is
$\tilt p(y)\,(1-\tilt p(y))\le1/4$.

For $v\in[0,1]$ and $0<p<1$ we write $\Ber(v)$ for the
distribution on $\{0,1\}$ that gives $1$ the probability $v$, and
\[\Dbin vp=D\bigl(\Ber(v)\,\Vert\,\Ber(p)\bigr)=v\ln\frac vp+(1-v)\ln\frac{1-v}{1-p} .\]

\begin{proposition}\label{prop:biases}%
Let $p,q\in(0,1)^n$ with $p_i\le q_i$ for every $i$, and $\omega_i=\ln\bigl(q_ir_i/(p_i(1-q_i))\bigr)$. For every
distribution $Q$ on $\cube n$, with $B_i(Q)$ computed at the biases $p$,
\begin{equation}\label{eq:biases}%
\begin{aligned}
V_Q(p)-V_Q(q)\ &\le\ \sum_{i=1}^n\E_Q\bigl[D^+(\hat v_i\Vert p_i)-D^+(\hat v_i\Vert q_i)\bigr]\\
&\le\ \sum_{i=1}^n\omega_i\,\E_Q(\hat v_i-p_i)_+\ =\ \sum_{i=1}^n\omega_i\,r_i\,B_i(Q),
\end{aligned}
\end{equation}
where $\Dbin vp$ is the relative entropy of the distribution $\Ber(v)$ with respect to $\Ber(p)$ and
$D^+(v\Vert p)=1_{\{v>p\}}\Dbin vp$.
For $q_i=p_i+\rho\,p_ir_i$ we have $\omega_i\le2\rho$, and therefore $V_Q(p)\le V_Q(q)+2\rho\,B(Q)$.
\end{proposition}

\begin{proof}
\emph{Step 1: a path from $p$ to $q$.} Since $p_i\le q_i$, the odds $q_i/(1-q_i)$ are at least
$p_i/r_i$, so $\omega_i\ge0$. By~\eqref{eq:tilt} the bias $\tilt{p_i}(\vartheta\omega_i)$ has the odds
$(p_i/r_i)\,\ee^{\vartheta\omega_i}$, which is $q_i/(1-q_i)$ for $\vartheta=1$.

For $0\le\vartheta\le1$ let
$\tilt p(\vartheta\omega)$ denote the vector of biases with the coordinates $\tilt{p_i}(\vartheta\omega_i)$.
It is $p$ for $\vartheta=0$ and $q$ for $\vartheta=1$, and each of its coordinates is nondecreasing in $\vartheta$.

\emph{Step 2: two inequalities for the tilt.} Let $0<p<1$ and let $y$, $y'$ be real numbers. Then
\begin{equation}\label{eq:taylor}
\begin{aligned}
\ln\frac{\tilt p(y)}{\tilt p(y')}&\ \le\ (y-y')\,\bigl(1-\tilt p(y)\bigr)+\frac{(y-y')^2}{8},\\
\ln\frac{1-\tilt p(y)}{1-\tilt p(y')}&\ \le\ -(y-y')\,\tilt p(y)+\frac{(y-y')^2}{8} .
\end{aligned}
\end{equation}

For the proof, the definition of the tilt gives $\ln\tilt p(y)=\ln p+y-\ln(1-p+p\,\ee^{y})$ and
$\ln(1-\tilt p(y))=\ln(1-p)-\ln(1-p+p\,\ee^{y})$. The function $y\mapsto\ln(1-p+p\,\ee^{y})$ has the
derivative $\tilt p(y)$ and a second derivative between $0$ and $1/4$, by~\eqref{eq:tilt}.

Taylor's
formula at the point $y$, with the remainder of second order, gives
\[\ln\bigl(1-p+p\,\ee^{y'}\bigr)-\ln\bigl(1-p+p\,\ee^{y}\bigr)\ \le\ -(y-y')\,\tilt p(y)+\frac{(y-y')^2}{8} .\]
The left side is $\ln\bigl((1-\tilt p(y))/(1-\tilt p(y'))\bigr)$, which is the second line
of~\eqref{eq:taylor}, and adding $y-y'$ to both sides gives the first.

\emph{Step 3: one step along the path.} Let $0\le\vartheta'<\vartheta\le1$. We claim that
\begin{equation}\label{eq:onestep}
V_Q\bigl(\tilt p(\vartheta'\omega)\bigr)-V_Q\bigl(\tilt p(\vartheta\omega)\bigr)\ \le\
(\vartheta-\vartheta')\sum_{i=1}^n\omega_i\,\E_Q\bigl(\hat v_i-\tilt{p_i}(\vartheta\omega_i)\bigr)_+
+\frac{(\vartheta-\vartheta')^2}{8}\sum_{i=1}^n\omega_i^2 .
\end{equation}

Let $h$ and $(X,Y,J)$ be the test and the coupling of Proposition~\ref{prop:coupling} for the biases
$\tilt p(\vartheta\omega)$. The conditions for a coupling do not involve the biases. So
$(X,Y,J)$ is a coupling for the biases $\tilt p(\vartheta'\omega)$ as well, and by
Proposition~\ref{prop:coupling} its cost there is at least $V_Q(\tilt p(\vartheta'\omega))$, while its cost
at the biases $\tilt p(\vartheta\omega)$ equals $V_Q(\tilt p(\vartheta\omega))$.

The term $\gamma\,\E\abs J$ is
the same in both costs. The difference of two relative entropies of one distribution is the mean of
the logarithm of the ratio of the two reference measures, and therefore
\begin{equation}\label{eq:twocosts}
\begin{aligned}
&V_Q\bigl(\tilt p(\vartheta'\omega)\bigr)-V_Q\bigl(\tilt p(\vartheta\omega)\bigr)\\
&\qquad\le\ \E\,D\bigl(\Law(Y\mid J)\,\Vert\,\mupin[\tilt p(\vartheta'\omega)]{J}\bigr)
-\E\,D\bigl(\Law(Y\mid J)\,\Vert\,\mupin[\tilt p(\vartheta\omega)]{J}\bigr)
=\E\,\ln\frac{\mupin[\tilt p(\vartheta\omega)]{J}(Y)}{\mupin[\tilt p(\vartheta'\omega)]{J}(Y)} .
\end{aligned}
\end{equation}

For a set $S$ and a point $x\supseteq S$, the measure with the coordinates of $S$ fixed to one gives
$x$ a mass that is the product, over the coordinates $i\notin S$, of the bias of $i$ if $i\in x$ and
of one minus this bias if $i\notin x$. The logarithm in~\eqref{eq:twocosts} is therefore a sum over
the coordinates $i\notin J$.

By~\eqref{eq:taylor} with $p=p_i$, $y=\vartheta\omega_i$ and
$y'=\vartheta'\omega_i$, the term of $i$ is at most
$(\vartheta-\vartheta')\,\omega_i\,(1-\tilt{p_i}(\vartheta\omega_i))+(\vartheta-\vartheta')^2\omega_i^2/8$ if $i\in Y$, and at
most $-(\vartheta-\vartheta')\,\omega_i\,\tilt{p_i}(\vartheta\omega_i)+(\vartheta-\vartheta')^2\omega_i^2/8$ if $i\notin Y$.
In both cases this is the bound in
\[\ln\frac{\mupin[\tilt p(\vartheta\omega)]{J}(Y)}{\mupin[\tilt p(\vartheta'\omega)]{J}(Y)}\ \le\
\sum_{i\notin J}\Bigl[(\vartheta-\vartheta')\,\omega_i\,\bigl(Y_i-\tilt{p_i}(\vartheta\omega_i)\bigr)+\frac{(\vartheta-\vartheta')^2\,\omega_i^2}{8}\Bigr].\]
We take the expectation. By Lemma~\ref{lem:strict} at the biases $\tilt p(\vartheta\omega)$,
\[\E\bigl[\bigl(Y_i-\tilt{p_i}(\vartheta\omega_i)\bigr)\,1_{\{i\notin J\}}\bigr]\ \le\
\E_Q\bigl(\hat v_i-\tilt{p_i}(\vartheta\omega_i)\bigr)_+ ,\]
and $\omega_i\ge0$. With~\eqref{eq:twocosts} the last two displays prove~\eqref{eq:onestep}:
\begin{align*}
&V_Q\bigl(\tilt p(\vartheta'\omega)\bigr)-V_Q\bigl(\tilt p(\vartheta\omega)\bigr)\\
&\quad\by{\eqref{eq:twocosts}}{\le}\sum_{i=1}^n\Bigl[(\vartheta-\vartheta')\,\omega_i\,\E\bigl[\bigl(Y_i-\tilt{p_i}(\vartheta\omega_i)\bigr)\,1_{\{i\notin J\}}\bigr]+\frac{(\vartheta-\vartheta')^2\,\omega_i^2}{8}\,\Pr(i\notin J)\Bigr]\\
&\quad\by{Lemma~\ref{lem:strict}}{\le}(\vartheta-\vartheta')\sum_{i=1}^n\omega_i\,\E_Q\bigl(\hat v_i-\tilt{p_i}(\vartheta\omega_i)\bigr)_+
+\frac{(\vartheta-\vartheta')^2}{8}\sum_{i=1}^n\omega_i^2 .
\end{align*}

\emph{Step 4: the sum of the steps.} Let $k\ge1$ be an integer. We apply~\eqref{eq:onestep} with
$\vartheta'=\vartheta-1/k$ for each $\vartheta$ in $\{1/k,2/k,\dots,1\}$ and add the $k$ inequalities. By Step~1 the
left sides add up to $V_Q(p)-V_Q(q)$, and
\[V_Q(p)-V_Q(q)\ \le\ \sum_{i=1}^n\omega_i\cdot\frac1k\sum_{\vartheta\in\{1/k,\dots,1\}}\E_Q\bigl(\hat v_i-\tilt{p_i}(\vartheta\omega_i)\bigr)_+
+\frac1{8k}\sum_{i=1}^n\omega_i^2 .\]

The function $\vartheta\mapsto\E_Q(\hat v_i-\tilt{p_i}(\vartheta\omega_i))_+$ is nonincreasing by Step~1, so
its value at $\vartheta$ is at most $k$ times its integral over $[\vartheta-1/k,\vartheta]$, and the inner sum
with its factor $1/k$ is at most the integral over $[0,1]$. Letting $k\to\infty$ we obtain
\begin{equation}\label{eq:integral}
V_Q(p)-V_Q(q)\ \le\ \sum_{i=1}^n\omega_i\int_0^1\E_Q\bigl(\hat v_i-\tilt{p_i}(\vartheta\omega_i)\bigr)_+\,\dd\vartheta .
\end{equation}

\emph{Step 5: the integral.} Let $v\in[0,1]$, $0<p<1$ and $\omega\ge0$. The formulas for
$\ln\tilt p(y)$ and $\ln(1-\tilt p(y))$ in Step~2 give
\[\Dbin v{\tilt p(y)}=\Dbin vp-v\,y+\ln\bigl(1-p+p\,\ee^{y}\bigr),\]
and by~\eqref{eq:tilt} the derivative of this function of $y$ is $\tilt p(y)-v$.

The function
$y\mapsto D^+(v\Vert\tilt p(y))$ equals $\Dbin v{\tilt p(y)}$ as long as $\tilt p(y)<v$, and it is $0$
from there on. Where $\tilt p(y)=v$, both $\Dbin v{\tilt p(y)}$ and its derivative are $0$. So
$y\mapsto D^+(v\Vert\tilt p(y))$ is continuously differentiable with the derivative
$-(v-\tilt p(y))_+$, and
\begin{equation}\label{eq:Dplus}
D^+(v\Vert p)-D^+\bigl(v\,\Vert\,\tilt p(\omega)\bigr)=\int_0^{\omega}\bigl(v-\tilt p(y)\bigr)_+\,\dd y
=\omega\int_0^1\bigl(v-\tilt p(\vartheta\omega)\bigr)_+\,\dd\vartheta .
\end{equation}
We apply this with $v=\hat v_i$, $p=p_i$ and $\omega=\omega_i$, for which $\tilt{p_i}(\omega_i)=q_i$,
and take the expectation under $Q$. The right side of~\eqref{eq:integral} becomes
$\sum_i\E_Q[D^+(\hat v_i\Vert p_i)-D^+(\hat v_i\Vert q_i)]$, which is the first inequality
of~\eqref{eq:biases}.

\emph{Step 6: the second inequality of~\eqref{eq:biases}.} Since $\tilt p(\vartheta\omega)\ge p$ for
$\vartheta\ge0$ and $\omega\ge0$, the integrand on the right of~\eqref{eq:Dplus} is at most $(v-p)_+$.
Hence $D^+(v\Vert p)-D^+(v\Vert\tilt p(\omega))\le\omega\,(v-p)_+$, and with $v=\hat v_i$, $p=p_i$,
$\omega=\omega_i$ this is the second inequality, term by term.

\emph{Step 7: the equality in~\eqref{eq:biases}.} Let $g$ be the density of $Q$ with respect to
$\mup$, with the sections $g_1$, $g_0$ in the direction $i$, and let $x\subseteq[n]\setminus\{i\}$.
With $\mup(x)$ the mass of $x$ on the cube of the coordinates other than $i$,
\[Q(X_{-i}=x)=\mup(x)\,\bigl(p_i\,g_1(x)+r_i\,g_0(x)\bigr),\qquad Q(X=x\cup\{i\})=\mup(x)\,p_i\,g_1(x).\]
If the first of these is positive, then on the event $\{X_{-i}=x\}$
\[\hat v_i=\frac{p_i\,g_1(x)}{p_i\,g_1(x)+r_i\,g_0(x)},\qquad
\hat v_i-p_i=\frac{p_i\,r_i\,\bigl(g_1(x)-g_0(x)\bigr)}{p_i\,g_1(x)+r_i\,g_0(x)} .\]

We multiply the positive part by $Q(X_{-i}=x)$ and sum over $x$; the points with $Q(X_{-i}=x)=0$
have $g_1(x)=g_0(x)=0$ and may be included. This gives
\[\E_Q(\hat v_i-p_i)_+=\sum_x\mup(x)\,p_i\,r_i\,\bigl(g_1(x)-g_0(x)\bigr)_+=r_i\,p_i\,\E_{-i}(g_1-g_0)_+\by{Definition~\ref{def:variation}}{=}r_i\,B_i(Q).\]

\emph{Step 8: the biases $q_i=p_i+\rho\,p_ir_i$.} Here $q_i=p_i\,(1+\rho\,r_i)$ and
$1-q_i=r_i\,(1-\rho\,p_i)$, so that $p_i\le q_i<1$ and
$q_ir_i/(p_i(1-q_i))=(1+\rho\,r_i)/(1-\rho\,p_i)$. By $\ln(1+y)\le y$ with $y=\rho\,r_i$, and by the inequality
$\ln\bigl(1/(1-y)\bigr)\le y/(1-y)$ of~\eqref{eq:logbounds} with $y=\rho\,p_i$,
\[\omega_i=\ln(1+\rho\,r_i)+\ln\frac1{1-\rho\,p_i}\ \le\ \rho\,r_i+\frac{\rho\,p_i}{1-\rho\,p_i}
\ \by{$p_i\le1$}{\le}\ \frac{\rho\,(r_i+p_i)}{1-\rho}=\frac{\rho}{1-\rho}\ \by{$\rho=L^{-2}\le1/2$}{\le}\ 2\rho .\]

With $r_i\le1$, the chain~\eqref{eq:biases} gives
\[V_Q(p)-V_Q(q)\ \by{\eqref{eq:biases}}{\le}\ \sum_{i=1}^n\omega_i\,r_i\,B_i(Q)\ \by{$\omega_i\le2\rho$}{\le}\ 2\rho\sum_{i=1}^nB_i(Q)=2\rho\,B(Q).\qedhere\]
\end{proof}

\begin{proof}[Proof that part~(i) of Proposition~\ref{prop:small} implies part~(ii)]
Let $p\in(0,p_0(L))^n$ and $q_i=p_i+\rho\,p_ir_i$. Then
\[V_Q(p)\by{Proposition~\ref{prop:biases}}{\le}V_Q(q)+2\rho\,B(Q)\by{part~(i)}{\le}\frac{E(Q)}{s}+2\rho\,B(Q).\qedhere\]
\end{proof}
\section{Relative entropy to mixtures with fixed coordinates}\label{sec:splitting}

From here to the end of the proof of Proposition~\ref{prop:small}(i) we fix a number $L\ge1024$, the
numbers $\gamma$, $a$, $\rho$, $s$ of~\eqref{eq:parameters}, and
\[t=1-a,\qquad\eta=s\,\gamma .\]

We also fix $n\ge1$ and biases $p\in(0,p_0(L))^n$, where $p_0(L)=\min\bigl(1/2,\,p_*(\rho)\bigr)$ is
the bound on the biases of Proposition~\ref{prop:small} and $p_*(\rho)$ is the number that the scalar
inequality, Lemma~\ref{lem:scalar}, provides for $\eps=\rho$.

For $u\ge0$ put
$q_i(u)=p_i+u\,p_ir_i$, where $r_i=1-p_i$. The raised biases are $q_i=q_i(\rho)$, and the numbers
$q_i(\rho^2)$ occur from Section~\ref{sec:onecoordinate} on.

For the proof of Proposition~\ref{prop:small}(i) a positive test $h$ at the biases $q$ is fixed. To each set $J$ of coordinates and each distribution $P$ on the cube of the other coordinates we assign the number~\eqref{eq:objective}, which is $t\,\Phi(P)-E(P)-\eta\abs J$ plus $s$ times the mean under $P$ of $\ln h(x\cup J)$. Here $E(P)$ is the energy of Definition~\ref{def:energy} on that cube.

The number $\Phi(P)$, defined in~\eqref{eq:Zmix}, is the least relative entropy of $P$ with respect to a mixture of the measures $\mupin S$ in which $\mupin S$ is discounted by the factor $\ee^{-a\abs S}$. This number $\Phi(P)$ lies between $0$ and the relative entropy $D(P)=\Dbin P{\mup}$.

The claim is that the number~\eqref{eq:objective} is at most $0$ for every pair $(J,P)$; at the pair of the empty set and $Q$, where the term $t\,\Phi(Q)$ is nonnegative, this gives $\E_Q\ln h\le E(Q)/s$, the inequality of Proposition~\ref{prop:small}(i) for the test $h$.

There is a pair $(J,P)$ at which~\eqref{eq:objective} is largest and for which $\Phi(P)=D(P)$, the density $g$ of $P$ with respect to $\mup$ is positive and increasing, and the means of $g$ with coordinates fixed to one satisfy the bounds~\eqref{eq:moments} (Lemmas~\ref{lem:maximizer}, \ref{lem:positive}, \ref{lem:increasing} and~\ref{lem:moments}). This pair satisfies a first-order condition, the identity~\eqref{eq:stationarity}.

In Section~\ref{sec:onecoordinate} the coordinates outside $J$ are listed one after another in an order, and $v_i$ denotes the conditional probability under $P$ that the coordinate $i$ is present, given the coordinates before $i$ in the order.

By the chain rule $D(P)=\sum_i\E_P\Dbin{v_i}{p_i}$; the strong part of the relative entropy is $\Dstr=\sum_i\E_P\bigl[1_{\{v_i>q_i\}}\Dbin{v_i}{p_i}\bigr]$, and its weak part is $D(P)-\Dstr$.

Each coordinate $i$ in the order has a weight function $w^{(i)}\ge0$, defined in~\eqref{eq:testweights}, which is positive exactly at the points at which the coordinate $i$ is present and $v_i$ exceeds $q_i(\rho^2)$. In $w^{(i)}$ an increasing function of $v_i$ is lowered by a number $\tau_i$, the threshold of the coordinate $i$, and cut off at zero. For each $i$ the maximality of the pair and the identity~\eqref{eq:stationarity} are applied to the distribution with density proportional to $w^{(i)}g$.

The total $\Wtot=\sum_i\E_Pw^{(i)}$ enters the sum of the resulting inequalities with a factor of about $L$ on one side (Lemma~\ref{lem:gain}) and with a factor of about $1$ on the other side (Proposition~\ref{prop:onecoordinate}).

Over a uniformly random order of the coordinates outside $J$, the other terms of this second side have a mean that is at most a multiple of the energy minus a multiple of the mean of the weak part (Proposition~\ref{prop:summation}, whose proof rests on the scalar inequality, Lemma~\ref{lem:scalar}).

Since the mean of $\Wtot$ is at least $(1-2\rho)^2$ times the mean of $\Dstr$, the outcome is the inequality~\eqref{eq:order}, $t\,D(P)+s\,\Dstr\le E(P)$ for some order.

Finally the random point $X$ with the distribution $P$ is enlarged to a random point $Y\supseteq X$ in which the coordinate $i$ has the conditional probability $\max(v_i,q_i)$ given the coordinates of $X$ and of $Y$ before $i$. The relative entropy of the distribution of $Y$ with respect to the product measure with the biases $q$ is at most $\Dstr$. The constraint~\eqref{eq:tests} at the biases $q$ for the set $J$ then yields~\eqref{eq:jensenend}, which says that the mean under $P$ of $\ln h(x\cup J)$ is at most $\Dstr+\gamma\abs J$.

Since $\Phi(P)=D(P)$ and $\eta=s\gamma$, the inequalities~\eqref{eq:order} and~\eqref{eq:jensenend} together say that~\eqref{eq:objective} is at most $0$ at the maximizing pair.

The bound $p_i\le1/2$ is used in Lemma~\ref{lem:gain}. The bound $p_i<p_*(\rho)$ is used in
Proposition~\ref{prop:summation}, through Lemma~\ref{lem:scalar}. The statements of this section and of
Section~\ref{sec:maximizer} hold for all biases in $(0,1)$.

Energies, relative entropies and densities are taken with respect to the product measure
$\mup$ with the biases $p$, even when a test is constrained at the biases $q$. The exceptions show $q$ in the notation or in the words that introduce them: the integral $\Mpin[q,]{S}(h)$ and, in
the proof of Proposition~\ref{prop:small}(i), the mean $\E_{\mu_q}$, the relative entropies
$\Dbin{\,\cdot\,}{\mu_q}$ and $\Dbin{\,\cdot\,}{q_i}$, and the density $f$ of $\Law(Y)$ with respect to $\mu_q$.

Lemma~\ref{lem:parameters} collects numerical inequalities among the parameters. In parts~(c) and~(d) the numbers $b$, $b_k$ and $b_*$ are exponents in bounds
$\Mpin S(g)\le\ee^{b\abs S}$ for the means of a density $g$ with coordinates fixed to one
(Lemma~\ref{lem:moments}). In part~(e) the integer $k$ is the number of elements of a set $S$, and in
part~(f) the number $z$ is $1-p_i/v_i$ for a conditional probability $v_i$ (Lemma~\ref{lem:gain}).

The
term $\tfrac4{75}\rho$ of part~(g) comes from the function
$\Urho(y)=(2+\rho)\,(\ee^{y}-1-y)-y^3/75$ of Section~\ref{sec:pairing}: for $0\le y\le2\rho$ the term
$y^3/75$ that is subtracted in it is at most $\tfrac4{75}\rho\,(\ee^{y}-1-y)$, which is used in the proof of
Lemma~\ref{lem:weakstrong}.

\begin{lemma}\label{lem:parameters}%
Let $L\ge1024$, let $\gamma,a,\rho,s$ be as in~\eqref{eq:parameters}, and put $t=1-a$, $\eta=s\gamma$ and
$b_*=16L\eta$. Then:
\begin{enumerate}
\item[(a)] $0<s\le L/2$, hence $\eta\le\tfrac12L\,\ee^{-L}$, and $16L^3\ee^{-L}\le1$;
\item[(b)] $1-\ee^{-a}-at-\eta\ \ge\ a^2/2-\eta\ >\ 0$;
\item[(c)] $-\ln(1-\eta-tb)\le4\eta+(1-a/4)\,b$ for every $0\le b\le a$;
\item[(d)] $b_*\le a/2$, and the numbers $b_0=a$, $b_{k+1}=4\eta+(1-a/4)\,b_k$ decrease to $b_*$;
\item[(e)] $\ee^{b_*(k+1)}-1\le32L^2\eta\,\ee^{ak}$ for every integer $k\ge0$;
\item[(f)] $\ln\bigl(\tfrac12\bigl(1+z/(32L^2\eta)\bigr)\bigr)\ge L-12\ln L$ for every $z\ge1/(2L^6)$;
\item[(g)] $\bigl(2+\rho-\tfrac4{75}\rho\bigr)(1-\rho)\ge(2+\rho)\,t$;
\item[(h)] $(2+\rho)(s+t)\ \le\ L-20\ln L+4\ \le\ \bigl[t(L-12\ln L)-(1+a)\bigr](1-2\rho)^2$.
\end{enumerate}
\end{lemma}

Part~(a) is used in the proofs of parts~(b), (d), (f) and~(h) and in the paragraphs before
Lemma~\ref{lem:moments}, and it gives $s>0$. Part~(b) is used in the proof of part~(c) and in
Lemmas~\ref{lem:maximizer} and~\ref{lem:moments}.

Parts~(c) and~(d) are used in Lemma~\ref{lem:moments}, part~(d) also in the proof of part~(e), and
parts~(d), (e) and~(f) in Lemma~\ref{lem:gain}. Part~(g) is used in Lemma~\ref{lem:weakstrong}, and part~(h) in
the derivation of~\eqref{eq:order} at the end of Section~\ref{sec:pairing}.

\begin{proof}
\emph{Part (a).} The function $L\mapsto L-20\ln L$ has derivative $1-20/L>0$ for $L>20$, and its value at
$L=1024$ is $1024-200\ln2>885$, so $s>0$; and $s\le L/2$ because $\ln L>0$. The function $L\mapsto L^3\ee^{-L}$
decreases for $L>3$, and $16\cdot1024^3=2^{34}<\ee^{24}<\ee^{1024}$.

\emph{Part (b).} Since $\ee^{-a}\le1-a+a^2/2$ and $at=a-a^2$, we have $1-\ee^{-a}-at\ge(a-a^2/2)-(a-a^2)=a^2/2$.
By part~(a), $\eta\le\tfrac12L\ee^{-L}<1/(2L^2)=a^2/2$, because $L^3\ee^{-L}<1$.

\emph{Part (c).} Put $z=\eta+tb$. By part~(b), $\eta<a^2/2$, so $z\le\eta+a\le2a\le1/512$. The series
$-\ln(1-z)=\sum_{k\ge1}z^k/k$ gives $-\ln(1-z)\le z+z^2/(2(1-z))$. Since $t\le1$, $\eta\le a^2\le a$ and
$b\le a$,
\[z^2\by{$t\le1$}{\le}(\eta+b)^2=\eta^2+2\eta b+b^2\by{$\eta,\,b\le a$}{\le}\eta a+2\eta a+ab=a\,(3\eta+b).\]
Hence $z^2/(2(1-z))\le\tfrac{512}{1022}\,a\,(3\eta+b)\le3\eta+\tfrac34ab$, and
\[-\ln(1-z)\ \le\ \eta+tb+3\eta+\tfrac34ab\ =\ 4\eta+\bigl(1-a+\tfrac34a\bigr)b\ =\ 4\eta+(1-a/4)\,b .\]

\emph{Part (d).} By part~(a), $b_*=16Ls\,\ee^{-L}\le8L^2\ee^{-L}\le1/(2L)=a/2$. The number $b_*$ is the fixed
point of the recursion, because $(a/4)\,b_*=4\eta$. Therefore $b_{k+1}-b_*=(1-a/4)(b_k-b_*)$, and
$b_k-b_*=(1-a/4)^k(a-b_*)$ is positive and decreases to $0$.

\emph{Part (e).} We use $\ee^x-1\le x\,\ee^x$ for $x\ge0$ and then $b_*\le a/2$:
\[\ee^{b_*(k+1)}-1\ \le\ b_*(k+1)\,\ee^{a(k+1)/2}\ =\ 16L\eta\cdot(k+1)\,\ee^{a(1-k)/2}\cdot\ee^{ak}.\]
The function $x\mapsto(x+1)\,\ee^{a(1-x)/2}$ on $[0,\infty)$ is largest at $x+1=2/a=2L$, where it equals
$2L\,\ee^{a-1}\le2L$. This gives the bound $32L^2\eta\,\ee^{ak}$.

\emph{Part (f).} For $z\ge1/(2L^6)$ we have
$\tfrac12\bigl(1+z/(32L^2\eta)\bigr)\ge z/(64L^2\eta)\ge1/(128L^8\eta)\ge\ee^{L}/(64L^9)$, the last step by
$\eta\le\tfrac12L\ee^{-L}$. The logarithm of the right side is $L-9\ln L-6\ln2$, and $6\ln2\le3\ln L$.

\emph{Part (g).} The left side is at least $2(1-\rho)=2-2\rho$. The right side is
$(2+\rho)(1-a)\le2-2a+\rho$. And $2-2\rho\ge2-2a+\rho$ because $3\rho=3/L^2\le2/L=2a$.

\emph{Part (h).} For the first inequality, $2s=L-20\ln L$ and $2t\le2$, so
\[(2+\rho)(s+t)\ \le\ L-20\ln L+2+\rho\,(s+t)\ \by{part~(a)}{\le}\ L-20\ln L+2+\frac{L/2+1}{L^2}\ \le\ L-20\ln L+4 .\]

For the second, expanding $t=1-1/L$ gives
\[t(L-12\ln L)-(1+a)=L-12\ln L-2+\frac{12\ln L-1}{L}\ \ge\ L-12\ln L-2 ,\]
and $(1-2\rho)^2\ge1-4/L^2$. Since $0<L-12\ln L-2\le L$, the right side of~(h) is at least
\[\bigl(L-12\ln L-2\bigr)\Bigl(1-\frac4{L^2}\Bigr)=L-12\ln L-2-\frac{4\,(L-12\ln L-2)}{L^2}\ \ge\ L-12\ln L-2-\frac4L .\]
This lower bound is at least $L-20\ln L+4$ because $8\ln L\ge6+4/L$.
\end{proof}

Let $T\subseteq[n]$ be a set of coordinates. In the applications $T=[n]\setminus J$ for a set $J$ of
coordinates that are fixed to one, and the elements of $T$ are called the \emph{free coordinates}.

On the
cube $\cube T$ the measure $\mup$ is the product measure with the biases $p_i$, $i\in T$. For $S\subseteq T$ the measure $\mupin S$ is the distribution of $x\cup S$ when $x$ has the
distribution $\mup$, and $\Mpin S(f)$ is the integral of a function $f$ under $\mupin S$.

Let $P$ be a probability distribution on $\cube T$ and $g$ its density with respect to $\mup$, so that
$g(x)=P(x)/\mup(x)$. We write $D(P)=\Dbin P{\mup}=\E_P\ln g$ for its relative entropy.

For a probability vector $\lambda=(\lambda_S)_{S\subseteq T}$ on the subsets of $T$ put
\begin{equation}\label{eq:Zmix}%
\Zmix(x)=\sum_{S\subseteq T}\lambda_S\,\ee^{-a\abs S}\,\frac{1_{\{S\subseteq x\}}}{p_S},\qquad p_S=\prod_{i\in S}p_i,\qquad
\Phi(P)=\min_\lambda\,\E_P\ln\frac{g}{\Zmix},
\end{equation}
where the minimum is over the probability vectors $\lambda$. The entries $\lambda_S$ are the coefficients of a
mixture, like the probabilities $\lambda_S=\Pr(J=S)$ of Section~\ref{sec:coupling}.

The exponent of the discount
$\ee^{-a\abs S}$ is the number $a=1/L$ of the edge cost; the tests~\eqref{eq:tests} have the exponent $\gamma$.

The measure $\mupin S$ gives a point $x\supseteq S$ the mass $\mup(x)/p_S$, and the other points the mass
zero. Thus $1_{\{S\subseteq x\}}/p_S$ is the density of $\mupin S$ with respect to $\mup$, and for every
function $f$ on $\cube T$
\begin{equation}\label{eq:pinnedmean}
\Mpin S(f)=\int f(x)\,\frac{1_{\{S\subseteq x\}}}{p_S}\,\dd\mup(x)=\int_{\cube{T\setminus S}}f(x\cup S)\,\dd\mup(x),
\end{equation}
where the last integral is with respect to the product measure on $\cube{T\setminus S}$. Consequently
$\Zmix$ is the density with respect to $\mup$ of the measure $\sum_S\lambda_S\,\ee^{-a\abs S}\mupin S$, a
mixture of the measures $\mupin S$ in which the component with the coordinates of $S$ fixed to one is
discounted by the factor $\ee^{-a\abs S}$.

The total mass of the mixture is
\begin{equation}\label{eq:Zmass}
\int\Zmix\,\dd\mup=\sum_{S\subseteq T}\lambda_S\,\ee^{-a\abs S}\ \le\ 1 .
\end{equation}

A second formula concerns the removal of one coordinate from $S$. Let $i\in S$, let $x$ range over
$\cube{T\setminus\{i\}}$, let $f_1,f_0$ be the sections of $f$ in direction $i$, and let $\E_{-i}$ be the
mean over $\cube{T\setminus\{i\}}$ under the product measure.

The function
$1_{\{S\setminus\{i\}\subseteq x\}}/p_{S\setminus\{i\}}$ is the density of the product measure on
$\cube{T\setminus\{i\}}$ with the coordinates of $S\setminus\{i\}$ fixed to one. Under this measure the
mean of $f_1$ is $\Mpin S(f)$ and the mean of $p_if_1+r_if_0$ is $\Mpin{S\setminus\{i\}}(f)$. Solving for
the mean of $f_0$ and subtracting gives
\begin{equation}\label{eq:removecoordinate}
\E_{-i}\Bigl[\frac{1_{\{S\setminus\{i\}\subseteq x\}}}{p_{S\setminus\{i\}}}\,(f_1-f_0)\Bigr]
=\Mpin S(f)-\frac{\Mpin{S\setminus\{i\}}(f)-p_i\,\Mpin S(f)}{r_i}
=\frac{\Mpin S(f)-\Mpin{S\setminus\{i\}}(f)}{r_i}.
\end{equation}

The expression $\E_P\ln(g/\Zmix)$ in~\eqref{eq:Zmix} is a relative entropy with respect to a measure of
mass at most one. For a function $f\ge0$ on $\cube T$ with $\int f\,\dd\mup\le1$ let $f\mup$ be the
measure with the density $f$ with respect to $\mup$. We write $\Dbin P{f\mup}=\E_P\ln(g/f)$, the mean
under $P$ of the logarithm of the density ratio. The mean is over the points $x$ with $P(x)>0$, and the
term of a point with $f(x)=0$ is $+\infty$.

By Jensen's inequality for the logarithm, and then by $f\ge0$ and $\int f\,\dd\mup\le1$,
\begin{equation}\label{eq:entropylower}
-\Dbin P{f\mup}=\E_P\ln\frac fg\by{Jensen}{\le}\ln\E_P\frac fg=\ln\sum_{x:\,P(x)>0}f(x)\,\mup(x)\ \le\ \ln\int f\,\dd\mup\ \le\ 0 .
\end{equation}
With this notation $\Phi(P)=\min_\lambda\Dbin P{\Zmix\mup}$.

For a minimizing $\lambda$ the measure $\Zmix\mup$ is the reverse information projection of $P$ on the
convex set of the measures of this form.

Li proved the following for a probability measure $P$ and a convex set of probability
measures, all with densities with respect to a common $\sigma$-finite measure. Suppose that the relative entropy of
$P$ has a finite infimum over the set. Then there is a unique measure of mass at most one with three properties.

Along every sequence of measures of the set for which the relative entropy of $P$ tends to the infimum, the logarithms of the densities converge in $L^1(P)$ to the logarithm of the density of this measure. The relative entropy of $P$ with respect to it equals the infimum. The density of $P$ with respect to it has mean
at most one under every measure of the set~\cite{Li} (as restated in~\cite[Theorem~1]{LGH}).

This measure is called the reverse information projection of $P$ on the set. Its mass can be less than one, and then it does not belong to the set~\cite[Example~2]{LGH}.

Gr\"unwald, de Heide and Koolen treat the case in which the set consists of the mixtures of a family of probability
measures, $P$ has full support and the infimum is finite. They prove that the density of $P$ with respect to the projection then has the largest mean
logarithm under $P$ among the nonnegative functions of mean at most one under every measure of the set, and that this
mean logarithm is the infimum~\cite[Theorem~1]{GHK} (as restated in~\cite[Theorem~2]{LGH}).

Larsson, Ramdas and Ruf take an arbitrary nonempty set of probability measures and an arbitrary probability measure $P$. They consider the functions with values in $[0,\infty]$ that have mean at most one under every measure of the set.

Larsson, Ramdas and Ruf prove that one of these functions, positive almost surely under $P$, has the following property: the ratio of each of them to it, with $\infty/\infty=1$, has mean at most one under $P$~\cite[Definition~2.1 and Theorem~2.6]{LRR}. By Jensen's inequality the logarithm of each ratio then has mean at most zero under $P$.

Lemmas~\ref{lem:split}
and~\ref{lem:sections} contain, in our setting, the statements on the mean of the density and on the largest mean logarithm, and we include their short proofs.

\begin{lemma}\label{lem:split}
(i) The minimum in~\eqref{eq:Zmix} is attained, and $0\le\Phi(P)\le D(P)$.
(ii) For every function $f\ge0$ on $\cube T$ with $\Mpin S(f)\le\ee^{a\abs S}$ for every $S\subseteq T$,
\begin{equation}\label{eq:split}%
\Phi(P)\ \ge\ \E_P\ln f .
\end{equation}
(iii) If the density $g$ of $P$ satisfies $\Mpin S(g)\le\ee^{a\abs S}$ for every $S\subseteq T$, then $\Phi(P)=D(P)$.
\end{lemma}

\begin{proof}
\emph{Part (i).} The probability vectors $\lambda$ form a compact simplex. For each point $x$ the number
$\Zmix(x)$ is a linear function of $\lambda$ with values in $[0,\infty)$, so $\lambda\mapsto-\ln\Zmix(x)$
is continuous with values in $(-\infty,\infty]$. The function
\[\lambda\ \longmapsto\ \E_P\ln\frac g{\Zmix}=\sum_{x:\,P(x)>0}P(x)\,\bigl(\ln g(x)-\ln\Zmix(x)\bigr)\]
is a finite sum of such functions with positive coefficients, plus a constant. It is therefore lower
semicontinuous with values in $(-\infty,\infty]$, and such a function attains its minimum on a compact set.

At the vector $\lambda$ that gives the coefficient one to the empty set we have $\Zmix=1$, and the value of the
function is $\E_P\ln g=D(P)$. Hence $\Phi(P)\le D(P)$.

For every $\lambda$ the measure $\Zmix\mup$ has
mass at most one by~\eqref{eq:Zmass}, so $\Dbin P{\Zmix\mup}\ge0$ by~\eqref{eq:entropylower}. Hence $\Phi(P)\ge0$.

\emph{Part (ii).} Let $f\ge0$ satisfy $\Mpin S(f)\le\ee^{a\abs S}$ for every $S\subseteq T$, and let
$\lambda$ be any probability vector. By the first formula for $\Mpin S(f)$ in~\eqref{eq:pinnedmean},
\begin{equation}\label{eq:fZmass}
\begin{aligned}
\int f\,\Zmix\,\dd\mup&\by{\eqref{eq:Zmix}}{=}\sum_{S\subseteq T}\lambda_S\,\ee^{-a\abs S}\int f(x)\,\frac{1_{\{S\subseteq x\}}}{p_S}\,\dd\mup(x)\\
&\by{\eqref{eq:pinnedmean}}{=}\sum_{S\subseteq T}\lambda_S\,\ee^{-a\abs S}\,\Mpin S(f)\ \le\ \sum_{S\subseteq T}\lambda_S=1 .
\end{aligned}
\end{equation}

We show that $\E_P\ln(g/\Zmix)\ge\E_P\ln f$; the minimum over $\lambda$ then gives~\eqref{eq:split}. If
$\Zmix$ vanishes at a point of positive $P$-mass, the left side is $+\infty$. If $f$ vanishes at such a
point, the right side is $-\infty$. In the remaining case all logarithms are finite, and
\begin{align*}
\E_P\ln f-\E_P\ln\frac g{\Zmix}=\E_P\ln\frac{f\,\Zmix}{g}&\by{Jensen}{\le}\ln\E_P\frac{f\,\Zmix}{g}
=\ln\sum_{x:\,P(x)>0}f(x)\,\Zmix(x)\,\mup(x)\\*
&\ \by{$f\,\Zmix\ge0$}{\le}\ \ln\int f\,\Zmix\,\dd\mup\by{\eqref{eq:fZmass}}{\le}0 .
\end{align*}

\emph{Part (iii).} If $g$ satisfies the bounds of part~(ii), then~\eqref{eq:split} with $f=g$ gives
$\Phi(P)\ge\E_P\ln g=D(P)$, and $\Phi(P)\le D(P)$ by part~(i).
\end{proof}

A minimizer $\lambda$ splits $P$ into distributions on smaller cubes, one for each set $S$ with
$\lambda_S>0$, and each of them satisfies the bounds of Lemma~\ref{lem:split}(iii) on its cube.

\begin{lemma}\label{lem:sections}%
Let $\lambda$ be a minimizer in~\eqref{eq:Zmix} and $\hat g=g/\Zmix$, with $\hat g=0$ where $g=0$. Then
$\Mpin S(\hat g)\le\ee^{a\abs S}$ for every $S\subseteq T$, with equality when $\lambda_S>0$. For $\lambda_S>0$ let
$P^S$ be the measure on $\cube{T\setminus S}$ with density $x\mapsto\ee^{-a\abs S}\hat g(x\cup S)$ with respect to
$\mup$. Then $P^S$ is a probability distribution, its density $f$ satisfies $\Mpin{S'}(f)\le\ee^{a\abs{S'}}$ for every
$S'\subseteq T\setminus S$, and $P$ is the mixture, with the coefficients $\lambda_S$, of the distributions of
$X^S\cup S$, where $X^S$ has the distribution $P^S$.
\end{lemma}

\begin{proof}
\emph{Step 1: $\Zmix$ is positive where $g$ is.} By Lemma~\ref{lem:split}(i) the minimum
$\Phi(P)=\E_P\ln(g/\Zmix)$ is finite, and this mean is $+\infty$ if $\Zmix$ vanishes at a point of positive
$P$-mass. Hence $\Zmix(x)>0$ wherever $g(x)>0$, the function $\hat g$ is nonnegative with finite values,
and
\begin{equation}\label{eq:ghat}
g=\hat g\,\Zmix\qquad\text{at every point of }\cube T .
\end{equation}

\emph{Step 2: the derivative towards the unit mass at $S$.} Fix $S\subseteq T$ and $0\le\eps<1$. Multiply
every coefficient of $\lambda$ by $1-\eps$ and then add $\eps$ to the coefficient of $S$. The result is a
probability vector, and the density of its mixture is
$(1-\eps)\,\Zmix+\eps\,\ee^{-a\abs S}\,1_{\{S\subseteq x\}}/p_S$.

Since $\lambda$ is a minimizer, the
function
\[\eps\ \longmapsto\ \E_P\ln\frac{g}{(1-\eps)\,\Zmix+\eps\,\ee^{-a\abs S}\,1_{\{S\subseteq x\}}/p_S}\qquad(0\le\eps<1)\]
is smallest at $\eps=0$. By Step~1 the denominator is positive at every point of positive $P$-mass, so
the function is differentiable. Since $P(x)=g(x)\,\mup(x)$, and by the definition of $\hat g$, the derivative of this function at $\eps=0$ is
\[-\E_P\,\frac{\ee^{-a\abs S}\,1_{\{S\subseteq x\}}/p_S-\Zmix}{\Zmix}
=1-\ee^{-a\abs S}\sum_{x:\,P(x)>0}\frac{g(x)}{\Zmix(x)}\,\frac{1_{\{S\subseteq x\}}}{p_S}\,\mup(x)
\by{\eqref{eq:pinnedmean}}{=}1-\ee^{-a\abs S}\,\Mpin S(\hat g).\]

A function on $[0,1)$ that is smallest
at $0$ has a nonnegative derivative there. Therefore $\Mpin S(\hat g)\le\ee^{a\abs S}$, for every
$S\subseteq T$.

\emph{Step 3: equality when $\lambda_S>0$.} The average of the numbers $\ee^{-a\abs S}\Mpin S(\hat g)$ with
the coefficients $\lambda_S$ is
\[\sum_{S\subseteq T}\lambda_S\,\ee^{-a\abs S}\,\Mpin S(\hat g)\by{\eqref{eq:Zmix}, \eqref{eq:pinnedmean}}{=}\int\hat g\,\Zmix\,\dd\mup
\by{\eqref{eq:ghat}}{=}\int g\,\dd\mup=1 .\]
By Step~2 each of these numbers is at most $1$. An average of numbers that are at most $1$ equals $1$ only
if every number with a positive coefficient equals $1$. Hence $\Mpin S(\hat g)=\ee^{a\abs S}$ whenever
$\lambda_S>0$.

\emph{Step 4: the distributions $P^S$.} Let $\lambda_S>0$ and $f(x)=\ee^{-a\abs S}\,\hat g(x\cup S)$ for
$x\in\cube{T\setminus S}$. By the second formula in~\eqref{eq:pinnedmean},
\[\int_{\cube{T\setminus S}}f\,\dd\mup=\ee^{-a\abs S}\,\Mpin S(\hat g)\by{Step 3}{=}1 ,\]
so $P^S$ is a probability distribution.

Let $S'\subseteq T\setminus S$. Fixing the coordinates of $S'$ to
one in $f$ fixes those of $S\cup S'$ to one in $\hat g$, and Step~2 for the set $S\cup S'$ gives
\[\Mpin{S'}(f)=\ee^{-a\abs S}\,\Mpin{S\cup S'}(\hat g)\ \by{Step 2}{\le}\ \ee^{-a\abs S}\,\ee^{a(\abs S+\abs{S'})}=\ee^{a\abs{S'}} .\]

Let $X^S$ have the distribution $P^S$. For a point $x\in\cube T$ with $S\subseteq x$ we have
$\mup(x)=p_S\,\mup(x\setminus S)$, where the last factor is the mass of $x\setminus S$ under the product
measure on $\cube{T\setminus S}$. The set $X^S\cup S$ therefore equals $x$ with probability
\[1_{\{S\subseteq x\}}\,f(x\setminus S)\,\mup(x\setminus S)=\ee^{-a\abs S}\,\frac{1_{\{S\subseteq x\}}}{p_S}\,\hat g(x)\,\mup(x).\]
The sum of these probabilities with the coefficients $\lambda_S$ is
$\Zmix(x)\,\hat g(x)\,\mup(x)=g(x)\,\mup(x)=P(x)$, by the definition of $\Zmix$ and by~\eqref{eq:ghat}.
\end{proof}

The comparison of the energy of $P$ with the energies of the distributions $P^S$ rests on the convexity
and the homogeneity of the edge cost. We first treat the function
$\psi(y,z)=\abs{y-z}-\min(y,z)\,\abs{\ln(y/z)}$ of Definition~\ref{def:energy}, with its boundary values
$\psi(y,0)=\psi(0,y)=y$.

\begin{lemma}\label{lem:psi}%
The function $\psi$ is convex and positively homogeneous of degree one on $[0,\infty)^2$, and continuously
differentiable on $(0,\infty)^2$, with
\begin{equation}\label{eq:psiderivative}
\partial_1\psi(y,z)=\begin{cases}1-z/y,&y\ge z,\\ \ln(y/z),&y<z,\end{cases}\qquad
\partial_2\psi(y,z)=\begin{cases}-\ln(y/z),&y\ge z,\\ 1-y/z,&y<z.\end{cases}
\end{equation}
In particular $y\,\partial_1\psi(y,z)\ge y-z$ for all $y,z>0$.
\end{lemma}

\begin{proof}
\emph{Step 1: the function $u\mapsto\psi(1,u)$.} For $u>0$ the definition gives
\[\psi(1,u)=\begin{cases}1-u+u\ln u,&0<u\le1,\\ u-1-\ln u,&u\ge1,\end{cases}\qquad
\frac{\dd}{\dd u}\,\psi(1,u)=\begin{cases}\ln u,&0<u\le1,\\ 1-1/u,&u\ge1.\end{cases}\]
The two formulas for the derivative agree at $u=1$, where both vanish, so $u\mapsto\psi(1,u)$ is
continuously differentiable on $(0,\infty)$. Its derivative increases on $(0,1]$ and on $[1,\infty)$, the
second derivative being $1/u$ for $u<1$ and $1/u^2$ for $u>1$. Hence $u\mapsto\psi(1,u)$ is convex on
$(0,\infty)$. It vanishes with its derivative at $u=1$, so it is nonnegative. As $u\to0$ it tends to
$1=\psi(1,0)$, so it is continuous and convex on $[0,\infty)$.

\emph{Step 2: homogeneity and continuity.} When $y$ and $z$ are multiplied by the same positive number,
$\abs{y-z}$ and $\min(y,z)$ are multiplied by this number and $\ln(y/z)$ is unchanged, and the boundary
values $\psi(y,0)=\psi(0,y)=y$ are multiplied by it as well. So $\psi$ is positively homogeneous of degree
one, and
\begin{equation}\label{eq:psiperspective}
\psi(y,z)=y\,\psi(1,z/y)\qquad(y>0,\ z\ge0).
\end{equation}

By~\eqref{eq:psiperspective} and Step~1, $\psi$ is nonnegative and continuous at every point with $y>0$.
Since $\psi(y,z)=\psi(z,y)$, the same holds at every point with $z>0$. At the origin $\psi$ is continuous
because $0\le\psi(y,z)\le\abs{y-z}$.

\emph{Step 3: convexity.} Let $y,y'>0$ and $z,z'\ge0$. The number $(z+z')/(y+y')$ is the mean of $z/y$ and
$z'/y'$ with the coefficients $y/(y+y')$ and $y'/(y+y')$. By the convexity of
$u\mapsto\psi(1,u)$,
\[\psi(y+y',z+z')\by{\eqref{eq:psiperspective}}{=}(y+y')\,\psi\Bigl(1,\frac{z+z'}{y+y'}\Bigr)\ \le\ y\,\psi\Bigl(1,\frac zy\Bigr)+y'\,\psi\Bigl(1,\frac{z'}{y'}\Bigr)
\by{\eqref{eq:psiperspective}}{=}\psi(y,z)+\psi(y',z') .\]
By continuity this inequality holds for all $y,y',z,z'\ge0$. For $0\le\eps\le1$ it gives, with the
homogeneity,
\[\psi\bigl((1-\eps)y+\eps y',(1-\eps)z+\eps z'\bigr)\ \le\ \psi\bigl((1-\eps)y,(1-\eps)z\bigr)+\psi(\eps y',\eps z')
=(1-\eps)\,\psi(y,z)+\eps\,\psi(y',z') ,\]
which is the convexity of $\psi$ on $[0,\infty)^2$.

\emph{Step 4: the derivatives.} Let $y,z>0$ and $u=z/y$. Differentiating~\eqref{eq:psiperspective},
\[\partial_1\psi(y,z)=\psi(1,u)-u\,\frac{\dd}{\dd u}\,\psi(1,u),\qquad\partial_2\psi(y,z)=\frac{\dd}{\dd u}\,\psi(1,u).\]

For $y\ge z$ we have $u\le1$, and Step~1 gives $\partial_1\psi(y,z)=1-u+u\ln u-u\ln u=1-z/y$ and
$\partial_2\psi(y,z)=\ln u=-\ln(y/z)$. For $y<z$ we have $u>1$, and Step~1 gives
$\partial_1\psi(y,z)=u-1-\ln u-u\,(1-1/u)=-\ln u=\ln(y/z)$ and $\partial_2\psi(y,z)=1-1/u=1-y/z$. These formulas
are~\eqref{eq:psiderivative}. The partial derivatives are continuous on $(0,\infty)^2$ because
$u\mapsto\psi(1,u)$ is continuously differentiable.

\emph{Step 5: the last assertion.} For $y\ge z$, \eqref{eq:psiderivative} gives
$y\,\partial_1\psi(y,z)=y-z$. For $y<z$ it gives $y\,\partial_1\psi(y,z)=y\ln(y/z)$, and
$\ln(y/z)\ge1-z/y$ because $\ln u\ge1-1/u$ for every $u>0$.
\end{proof}

The edge cost $\ecost(y,z)=\psi(y,z)+a\,(\sqrt y-\sqrt z)^2$ of Definition~\ref{def:energy} has the same
properties as the function $\psi$. The function $(\sqrt y-\sqrt z)^2=y+z-2\sqrt{yz}$ is continuous and positively homogeneous of
degree one on $[0,\infty)^2$, and it is convex because the geometric mean $\sqrt{yz}$ is concave. Hence
$\ecost$ is continuous, convex and positively homogeneous of degree one on $[0,\infty)^2$. It is
continuously differentiable on $(0,\infty)^2$, with
\begin{equation}\label{eq:ederivative}
\partial_1\ecost(y,z)=\partial_1\psi(y,z)+a\Bigl(1-\sqrt{z/y}\Bigr),\qquad
\partial_2\ecost(y,z)=\partial_2\psi(y,z)+a\Bigl(1-\sqrt{y/z}\Bigr).
\end{equation}

Two relations follow for $y,z>0$ and $y',z'\ge0$. The first is Euler's identity for a function that is positively homogeneous of degree one. The second is
the tangent inequality
$\ecost(y',z')\ge\ecost(y,z)+(y'-y)\,\partial_1\ecost(y,z)+(z'-z)\,\partial_2\ecost(y,z)$ of the convex
function $\ecost$, in which the three terms without $y'$ and $z'$ cancel by Euler's identity:
\begin{equation}\label{eq:eulertangent}
\ecost(y,z)\by{Euler}{=}y\,\partial_1\ecost(y,z)+z\,\partial_2\ecost(y,z),\qquad
\ecost(y',z')\ \by{convexity}{\ge}\ y'\,\partial_1\ecost(y,z)+z'\,\partial_2\ecost(y,z).
\end{equation}

\begin{proposition}\label{prop:splitting}
With $\lambda$ and $P^S$ as in Lemma~\ref{lem:sections},
\begin{equation}\label{eq:splitting}%
\Phi(P)=\sum_S\lambda_S\bigl(D(P^S)+a\abs S\bigr),\qquad
E(P)\ \ge\ \sum_S\lambda_S\bigl(E(P^S)+(1-\ee^{-a})\abs S\bigr).
\end{equation}
\end{proposition}

In~\eqref{eq:splitting} the sums are over the sets $S\subseteq T$ with $\lambda_S>0$, and $D(P^S)$ and
$E(P^S)$ are the relative entropy and the energy on the cube $\cube{T\setminus S}$.

The energy of a
nonnegative function $f$ on a cube $\cube T$ is $E(f)=\sum_{i\in T}p_i\,\E_{-i}\,\ecost(f_1,f_0)$, as in
Definition~\ref{def:energy}, with the sections $f_1,f_0$ in direction $i$ and the mean $\E_{-i}$ on
$\cube{T\setminus\{i\}}$ that were used for~\eqref{eq:removecoordinate}; and $E(P)$ is the energy of the
density of $P$.

\begin{proof}
Let $\hat g=g/\Zmix$ be as in Lemma~\ref{lem:sections}.

\emph{Step 1: the identity for $\Phi$.} Since $\lambda$ is a minimizer,
$\Phi(P)=\E_P\ln(g/\Zmix)=\E_P\ln\hat g$. By Lemma~\ref{lem:sections}, $P$ is the mixture with the coefficients
$\lambda_S$ of the distributions of $X^S\cup S$.

The density of $P^S$ at a point $x$ is
$\ee^{-a\abs S}\,\hat g(x\cup S)$, so $\ln\hat g(X^S\cup S)$ is $a\abs S$ plus the logarithm of the density
of $P^S$ at $X^S$, and the mean of this sum is $a\abs S+D(P^S)$. Hence
\[\Phi(P)=\sum_S\lambda_S\,\E\ln\hat g\bigl(X^S\cup S\bigr)=\sum_S\lambda_S\bigl(a\abs S+D(P^S)\bigr).\]

\emph{Step 2: the energies of the distributions $P^S$ as one mean.} Fix a coordinate $i\in T$, let $x$
range over $\cube{T\setminus\{i\}}$, and write $\hat g_1,\hat g_0$ and $Z_1,Z_0$ for the sections of
$\hat g$ and of $\Zmix$ in direction $i$.

The sets $S$ with $S\subseteq x$ do not contain $i$. The sets
$S$ with $S\subseteq x\cup\{i\}$ are these sets and the sets $S\ni i$ with $S\setminus\{i\}\subseteq x$.
By the definition of $\Zmix$ in~\eqref{eq:Zmix},
\begin{equation}\label{eq:Zsections}
Z_0=\sum_{S\not\ni i}\lambda_S\,\ee^{-a\abs S}\,\frac{1_{\{S\subseteq x\}}}{p_S},\qquad
Z_1-Z_0=\sum_{S\ni i}\lambda_S\,\ee^{-a\abs S}\,\frac{1_{\{S\setminus\{i\}\subseteq x\}}}{p_S}\ \ge\ 0 .
\end{equation}

Let $\lambda_S>0$ and $i\notin S$. At a point $x'\in\cube{T\setminus(S\cup\{i\})}$ the sections in
direction $i$ of the density of $P^S$ are $\ee^{-a\abs S}\,\hat g_1(x'\cup S)$ and
$\ee^{-a\abs S}\,\hat g_0(x'\cup S)$. Since $\ecost$ is positively homogeneous, the coordinate $i$
contributes to $E(P^S)$ the amount
\[p_i\int_{\cube{T\setminus(S\cup\{i\})}}\ee^{-a\abs S}\,\ecost(\hat g_1,\hat g_0)(x'\cup S)\,\dd\mup(x')
\by{\eqref{eq:pinnedmean}}{=}p_i\,\E_{-i}\Bigl[\ee^{-a\abs S}\,\frac{1_{\{S\subseteq x\}}}{p_S}\,\ecost(\hat g_1,\hat g_0)\Bigr],\]
where~\eqref{eq:pinnedmean} is used on the cube $\cube{T\setminus\{i\}}$.

We multiply by $\lambda_S$, sum
over $S$ and over $i\in T\setminus S$, and exchange the two sums. By the formula for $Z_0$
in~\eqref{eq:Zsections},
\begin{equation}\label{eq:sumenergies}
\sum_S\lambda_S\,E(P^S)=\sum_{i\in T}p_i\,\E_{-i}\bigl[Z_0\,\ecost(\hat g_1,\hat g_0)\bigr].
\end{equation}

The sections of $g=\hat g\,\Zmix$ in direction $i$ are $Z_1\hat g_1$ and $Z_0\hat g_0$
by~\eqref{eq:ghat}, so
\begin{equation}\label{eq:energysplitP}
E(P)=\sum_{i\in T}p_i\,\E_{-i}\,\ecost\bigl(Z_1\hat g_1,Z_0\hat g_0\bigr).
\end{equation}

\emph{Step 3: the tangent inequality.} We claim that for all numbers $Z_1\ge Z_0\ge0$ and
$\hat g_1,\hat g_0\ge0$,
\begin{equation}\label{eq:tangentsplit}
\ecost\bigl(Z_1\hat g_1,Z_0\hat g_0\bigr)-Z_0\,\ecost(\hat g_1,\hat g_0)\ \ge\
(Z_1-Z_0)\Bigl[\hat g_1-\hat g_0+a\bigl(\hat g_1-\sqrt{\hat g_1\hat g_0}\bigr)\Bigr].
\end{equation}
Let first $\hat g_1,\hat g_0>0$. We use the second relation of~\eqref{eq:eulertangent} at the point
$(y,z)=(\hat g_1,\hat g_0)$ with $(y',z')=(Z_1\hat g_1,Z_0\hat g_0)$, and then the first relation. With
the derivatives taken at $(\hat g_1,\hat g_0)$,
\begin{align*}
\ecost\bigl(Z_1\hat g_1,Z_0\hat g_0\bigr)&\ \by{\eqref{eq:eulertangent}}{\ge}\ Z_1\hat g_1\,\partial_1\ecost+Z_0\hat g_0\,\partial_2\ecost\\*
&\ =\ Z_0\bigl(\hat g_1\,\partial_1\ecost+\hat g_0\,\partial_2\ecost\bigr)+(Z_1-Z_0)\,\hat g_1\,\partial_1\ecost\\*
&\ \by{\eqref{eq:eulertangent}}{=}\ Z_0\,\ecost(\hat g_1,\hat g_0)+(Z_1-Z_0)\,\hat g_1\,\partial_1\ecost(\hat g_1,\hat g_0).
\end{align*}

By the last assertion of Lemma~\ref{lem:psi},
\[\hat g_1\,\partial_1\ecost(\hat g_1,\hat g_0)\by{\eqref{eq:ederivative}}{=}\hat g_1\,\partial_1\psi(\hat g_1,\hat g_0)+a\bigl(\hat g_1-\sqrt{\hat g_1\hat g_0}\bigr)
\ \ge\ \hat g_1-\hat g_0+a\bigl(\hat g_1-\sqrt{\hat g_1\hat g_0}\bigr).\]
Multiplying by $Z_1-Z_0\ge0$ gives~\eqref{eq:tangentsplit} for $\hat g_1,\hat g_0>0$.

Both sides
of~\eqref{eq:tangentsplit} are continuous functions of $(\hat g_1,\hat g_0)$ on $[0,\infty)^2$, so the
inequality also holds when $\hat g_1$ or $\hat g_0$ vanishes.

\emph{Step 4: the contribution of each set $S$ that contains $i$.} We apply~\eqref{eq:tangentsplit} at every
point $x\in\cube{T\setminus\{i\}}$, which is allowed because $Z_1\ge Z_0$ by~\eqref{eq:Zsections}. We
multiply by $p_i$, take the mean $\E_{-i}$ and sum over $i$. By~\eqref{eq:energysplitP}
and~\eqref{eq:sumenergies} the result is
\begin{multline}\label{eq:splittwosums}
E(P)-\sum_S\lambda_S\,E(P^S)\ \ge\ \sum_{i\in T}p_i\,\E_{-i}\bigl[(Z_1-Z_0)(\hat g_1-\hat g_0)\bigr]\\*
+a\sum_{i\in T}p_i\,\E_{-i}\Bigl[(Z_1-Z_0)\bigl(\hat g_1-\sqrt{\hat g_1\hat g_0}\bigr)\Bigr].
\end{multline}

In the first sum on the right we insert the formula~\eqref{eq:Zsections} for $Z_1-Z_0$. For $i\in S$ we
have $p_i/p_S=1/p_{S\setminus\{i\}}$, so the term of the coordinate $i$ and of a set $S\ni i$ is
\[\lambda_S\,\ee^{-a\abs S}\,\E_{-i}\Bigl[\frac{1_{\{S\setminus\{i\}\subseteq x\}}}{p_{S\setminus\{i\}}}\,(\hat g_1-\hat g_0)\Bigr]
\by{\eqref{eq:removecoordinate}}{=}\lambda_S\,\ee^{-a\abs S}\,\frac{\Mpin S(\hat g)-\Mpin{S\setminus\{i\}}(\hat g)}{r_i}.\]

Only sets with $\lambda_S>0$ contribute. For such a set Lemma~\ref{lem:sections} gives
$\Mpin S(\hat g)=\ee^{a\abs S}$, and for the set $S\setminus\{i\}$ it gives
$\Mpin{S\setminus\{i\}}(\hat g)\le\ee^{a(\abs S-1)}$. So the term is at least
\[\lambda_S\,\ee^{-a\abs S}\,\frac{\ee^{a\abs S}-\ee^{a\abs S-a}}{r_i}=\lambda_S\,\frac{1-\ee^{-a}}{r_i}\ \by{$0<r_i<1$}{\ge}\ \lambda_S\,(1-\ee^{-a}).\]

Each set $S$ occurs once for each of its $\abs S$ elements $i$, and therefore
\begin{equation}\label{eq:splitfirstsum}
\sum_{i\in T}p_i\,\E_{-i}\bigl[(Z_1-Z_0)(\hat g_1-\hat g_0)\bigr]\ \ge\ (1-\ee^{-a})\sum_S\lambda_S\abs S .
\end{equation}

\emph{Step 5: the term with the coefficient $a$.} For all $\hat g_1,\hat g_0\ge0$,
\[\hat g_1-\sqrt{\hat g_1\hat g_0}-\tfrac12\,(\hat g_1-\hat g_0)=\tfrac12\bigl(\sqrt{\hat g_1}-\sqrt{\hat g_0}\bigr)^2\ \ge\ 0 .\]
Since $Z_1-Z_0\ge0$, the second sum on the right of~\eqref{eq:splittwosums} is at least half the first sum,
and the first sum is nonnegative by~\eqref{eq:splitfirstsum}. The second sum can therefore be dropped,
and~\eqref{eq:splittwosums} with~\eqref{eq:splitfirstsum} gives the inequality in~\eqref{eq:splitting}.
\end{proof}
\section{Properties of a maximizer}\label{sec:maximizer}

From here to the end of the proof of Proposition~\ref{prop:small}(i) we fix a positive function $h$ on
$\cube n$ that is a test at the biases $q$ in the sense of Definition~\ref{def:tests}: the function $h$
is increasing, and
\[\Mpin[q,]{S}(h)\ \le\ \ee^{\gamma\abs S}\qquad\text{for every }S\subseteq[n].\]

For a set $J\subseteq[n]$ let $h_J(x)=h(x\cup J)$ for $x\in\cube{[n]\setminus J}$. The function $h_J$ is
positive and increasing.

A \emph{pair} $(J,P)$ consists of a set $J\subseteq[n]$ and a probability distribution $P$ on the cube
$\cube{[n]\setminus J}$ of the coordinates outside $J$.

To a pair we assign the number
\begin{equation}\label{eq:objective}%
t\,\Phi(P)-E(P)-\eta\abs J+s\,\E_P\ln h_J .
\end{equation}
The first term is $t$ times the functional $\Phi$ of~\eqref{eq:Zmix} on the cube $\cube{[n]\setminus J}$,
that is, with $T=[n]\setminus J$. The second term is the energy
$E(P)=\sum_{i\notin J}p_i\,\E_{-i}\,\ecost(g_1,g_0)$ on the same cube, where $g$ is the density of $P$
with respect to $\mup$. The third term charges $\eta=s\gamma$ for each coordinate of $J$. The fourth term
is $s$ times the mean under $P$ of the logarithm of the test with the coordinates of $J$ fixed to one,
and it is finite because $h>0$.

In~\eqref{eq:objective} the functional $\Phi$ stands in place of the relative entropy $D$ so that a maximizing pair can be taken whose density $g$ satisfies the bounds $\Mpin S(g)\le\ee^{a\abs S}$ on its means with coordinates fixed to one (Lemma~\ref{lem:maximizer}).

The factor $t=1-a$ is smaller than $1$; this makes the density of the maximizing pair increasing (Lemma~\ref{lem:increasing}) and, with Lemma~\ref{lem:parameters}(b), ensures that the splitting of Proposition~\ref{prop:splitting} does not lower the value on average.

The charge $\eta=s\gamma$ for a coordinate of $J$ is $s$ times the allowance $\gamma$ that the constraint~\eqref{eq:tests} gives for a fixed coordinate, and the two cancel at the end of Step~1 of the proof of Proposition~\ref{prop:small}(i).

For a distribution $Q$ on $\cube n$ the value of~\eqref{eq:objective} at the pair $(\emptyset,Q)$ is
$t\,\Phi(Q)-E(Q)+s\,\E_Q\ln h$, and $\Phi(Q)\ge0$ by Lemma~\ref{lem:split}(i). An upper bound $0$
for~\eqref{eq:objective} over all pairs therefore gives $\E_Q\ln h\le E(Q)/s$ for the positive test $h$;
the passage from positive tests to all tests is Step~3 of the proof of Proposition~\ref{prop:small}(i),
at the end of Section~\ref{sec:pairing}.

We say that a pair $(J,P)$ \emph{satisfies the bounds on the means} if the density $g$ of $P$ satisfies
$\Mpin S(g)\le\ee^{a\abs S}$ for every set $S$ of coordinates outside $J$.

\begin{lemma}\label{lem:maximizer}%
The functional~\eqref{eq:objective} attains its supremum over all pairs $(J,P)$, and it does so at a pair whose
density $g$ satisfies $\Mpin S(g)\le\ee^{a\abs S}$ for every set $S$ of coordinates outside $J$. For such a pair
$\Phi(P)=D(P)$.
\end{lemma}

\begin{proof}
\emph{Step 1: splitting does not lower the value on average.} Let $(J,P)$ be any pair and
$T=[n]\setminus J$. Let $\lambda$ be a minimizer in~\eqref{eq:Zmix}, and for $\lambda_S>0$ let $P^S$ be
the distribution of Lemma~\ref{lem:sections}. It is a distribution on
$\cube{T\setminus S}=\cube{[n]\setminus(J\cup S)}$, so $(J\cup S,P^S)$ is a pair.

By
Lemma~\ref{lem:sections} this pair satisfies the bounds on the means, so $\Phi(P^S)=D(P^S)$ by
Lemma~\ref{lem:split}(iii), and the value of~\eqref{eq:objective} at $(J\cup S,P^S)$ is
\[t\,D(P^S)-E(P^S)-\eta\,(\abs J+\abs S)+s\,\E_{P^S}\ln h_{J\cup S} .\]

We average these values with the coefficients $\lambda_S$. For the last term,
$h_{J\cup S}(x)=h_J(x\cup S)$, and by Lemma~\ref{lem:sections} $P$ is the mixture, with the coefficients $\lambda_S$, of the distributions of $X^S\cup S$, where $X^S$
has the distribution $P^S$. Hence
\[\sum_S\lambda_S\,\E_{P^S}\ln h_{J\cup S}=\sum_S\lambda_S\,\E\ln h_J\bigl(X^S\cup S\bigr)\by{Lemma~\ref{lem:sections}}{=}\E_P\ln h_J .\]

For the first two terms, Proposition~\ref{prop:splitting} gives
\[\sum_S\lambda_S\,D(P^S)=\Phi(P)-a\sum_S\lambda_S\abs S,\qquad
\sum_S\lambda_S\,E(P^S)\ \le\ E(P)-(1-\ee^{-a})\sum_S\lambda_S\abs S .\]
We multiply the identity by $t$ and the inequality by $-1$, and we add the terms with $\eta$ and with
$h$:
\begin{multline*}
\sum_S\lambda_S\Bigl[t\,D(P^S)-E(P^S)-\eta\,(\abs J+\abs S)+s\,\E_{P^S}\ln h_{J\cup S}\Bigr]\\*
\ge\ t\,\Phi(P)-E(P)-\eta\abs J+s\,\E_P\ln h_J+\bigl(1-\ee^{-a}-at-\eta\bigr)\sum_S\lambda_S\abs S .
\end{multline*}

By Lemma~\ref{lem:parameters}(b), $1-\ee^{-a}-at-\eta>0$. So the average of the values at the pairs
$(J\cup S,P^S)$ is at least the value at $(J,P)$. Hence for some set $S$ with $\lambda_S>0$ the value at
$(J\cup S,P^S)$ is at least the value at $(J,P)$.

\emph{Step 2: a compact family of pairs.} By Step~1 the value at any pair is at most the value at some
pair that satisfies the bounds on the means. The supremum of~\eqref{eq:objective} over all pairs therefore equals its
supremum over the pairs that satisfy the bounds on the means.

Fix $J\subseteq[n]$. The distributions $P$ on $\cube{[n]\setminus J}$ for which $(J,P)$ satisfies the
bounds on the means form a closed subset of the simplex of all distributions on this cube, because each bound
$\Mpin S(g)\le\ee^{a\abs S}$ is a linear inequality in $P$ that allows equality. This subset is compact, and it contains
$\mup$.

On this subset $\Phi(P)=D(P)$ by Lemma~\ref{lem:split}(iii), so~\eqref{eq:objective} equals
\[t\,D(P)-E(P)-\eta\abs J+s\,\E_P\ln h_J .\]
This expression is a continuous function of $P$ on the simplex, because each of its terms is. The relative entropy $D(P)$ is the sum over the
points $x$ of the terms $P(x)\ln\bigl(P(x)/\mup(x)\bigr)$, and each term is continuous in $P$ with the
convention $0\ln0=0$. The energy is continuous because $\ecost$ is continuous on $[0,\infty)^2$ and the
density is linear in $P$. The mean $\E_P\ln h_J$ is linear in $P$ with finite coefficients because
$h>0$.

A continuous function attains its maximum on a compact set, and there are finitely many sets $J$.
Hence~\eqref{eq:objective} attains its maximum over the pairs that satisfy the bounds on the means, at some pair
$(J,P)$. By the first paragraph of this step, the value at this pair is the supremum over all pairs.

The
last assertion of the lemma is Lemma~\ref{lem:split}(iii).
\end{proof}

From here to the end of the proof of Proposition~\ref{prop:small}(i), $(J,P)$ is a pair as in
Lemma~\ref{lem:maximizer}. It maximizes~\eqref{eq:objective} over all pairs, the density $g$ of $P$
satisfies $\Mpin S(g)\le\ee^{a\abs S}$ for every set $S$ of coordinates outside $J$, and $\Phi(P)=D(P)$.
The comparisons that follow use the maximality of $(J,P)$ among all pairs, whether or not they satisfy the
bounds on the means.

As in Section~\ref{sec:splitting}, the coordinates outside $J$ are the free coordinates,
and in the rest of this section $T=[n]\setminus J$ denotes their set.

If $J=[n]$, the cube of the free coordinates has one point. This case is settled directly in the proof
of Proposition~\ref{prop:small}(i), at the end of Section~\ref{sec:pairing}. From here on we assume
$J\ne[n]$, so that the set $T$ of the free coordinates is nonempty.

For a coordinate $i\in T$, an \emph{$i$-edge} consists of the two points $x\cup\{i\}$ and
$x$ for some $x\in\cube{T\setminus\{i\}}$, its upper and its lower end, as in
Section~\ref{sec:coupling}. The sections $f_1$ and $f_0$ of a function $f$ in direction $i$ give the
values of $f$ at the upper and at the lower ends of the $i$-edges.

\begin{lemma}\label{lem:positive}%
The density $g$ is positive at every point of the cube of the free coordinates. For every distribution $\tilde P$
on that cube, $\E_{\tilde P}\ln g\le\Phi(\tilde P)\le D(\tilde P)$, with equality in both places at $\tilde P=P$.
\end{lemma}

\begin{proof}
\emph{Step 1: a zero of $g$ next to a positive value.} Suppose that $g$ vanishes at some point of
$\cube T$. The density $g$ is positive at some other point, and any two points of the cube are joined by
a path on which consecutive points differ in one coordinate. Hence there are two points $x'$ and $x''$ that
differ in exactly one coordinate $j$, with $g(x')=0<g(x'')$.

Let $f=1_{\{x'\}}/\mup(x')$ be the density of
the unit mass at $x'$. For $0<\eps<1$ let $P_\eps$ be the distribution with the density
$g_\eps=(1-\eps)\,g+\eps f$, the mixture of $P$ with a mass $\eps$ at $x'$. We compare the values
of~\eqref{eq:objective} at $(J,P_\eps)$ and at $(J,P)$, term by term.

\emph{Step 2: the energy falls by a multiple of $\sqrt\eps$.} Since $(\sqrt y-\sqrt z)^2=y+z-2\sqrt{yz}$,
the energy of a nonnegative function $\tilde f$ on $\cube T$ is
\[E(\tilde f)=\sum_{i\in T}p_i\,\E_{-i}\bigl[\psi(\tilde f_1,\tilde f_0)+a\,(\tilde f_1+\tilde f_0)\bigr]
-2a\sum_{i\in T}p_i\,\E_{-i}\sqrt{\tilde f_1\tilde f_0}\, .\]

The first sum is a convex function of $\tilde f$, by Lemma~\ref{lem:psi}. Its value at
$g_\eps=(1-\eps)g+\eps f$ is therefore at most $1-\eps$ times its value at $g$ plus $\eps$ times its
value at $f$.

In the second sum, $g_\eps\ge(1-\eps)\,g$ at every point, so on every edge the geometric mean
$\sqrt{g_{\eps,1}\,g_{\eps,0}}$ is at least $(1-\eps)\sqrt{g_1g_0}$.

On the edge $\{x',x''\}$, which is a
$j$-edge, the geometric mean for $g$ is $0$, while $g_\eps(x')=\eps/\mup(x')$ and
$g_\eps(x'')=(1-\eps)\,g(x'')$, so the geometric mean for $g_\eps$ is
$\sqrt{\eps(1-\eps)\,g(x'')/\mup(x')}$. This edge has the factor $p_j\,\mup(x'\setminus\{j\})$ in the
second sum, where $\mup(x'\setminus\{j\})$ is the mass of the point $x'\setminus\{j\}$ under the product
measure on $\cube{T\setminus\{j\}}$. The edge contributes $0$ to the second sum for $g$, so the second sum
for $g_\eps$ is at least $1-\eps$ times the second sum for $g$ plus the term of this edge.

For the density $f$ the geometric mean is $0$ on every edge, because $f$ vanishes
at all points but one; so the first sum at $f$ equals $E(f)$. Together,
\begin{equation}\label{eq:energydrop}
E(g_\eps)\ \le\ (1-\eps)\,E(g)+\eps\,E(f)-2a\,p_j\,\mup(x'\setminus\{j\})\,\sqrt{\frac{g(x'')}{\mup(x')}}\ \sqrt{\eps\,(1-\eps)}\, .
\end{equation}

\emph{Step 3: the test term changes by a multiple of $\eps$.} The mean $\E_{P_\eps}\ln h_J$ is linear in
the distribution, so
\[s\,\E_{P_\eps}\ln h_J-s\,\E_P\ln h_J=s\,\eps\,\bigl(\ln h_J(x')-\E_P\ln h_J\bigr),\]
and the bracket is finite because $h>0$.

\emph{Step 4: $\Phi$ falls by at most a multiple of $\eps\ln(1/\eps)$.} The function $(1-\eps)\,g+\eps$
satisfies the bounds of Lemma~\ref{lem:split}(ii): for every set $S$ of free coordinates,
\[\Mpin S\bigl((1-\eps)\,g+\eps\bigr)=(1-\eps)\,\Mpin S(g)+\eps\ \by{Lemma~\ref{lem:maximizer}}{\le}\ (1-\eps)\,\ee^{a\abs S}+\eps\ \le\ \ee^{a\abs S}.\]
We apply~\eqref{eq:split} to the distribution $P_\eps$ with this function. Since $P_\eps$ is the mixture
of $P$ and of the unit mass at $x'$, and $g(x')=0$,
\begin{align*}
\Phi(P_\eps)&\ \by{\eqref{eq:split}}{\ge}\ \E_{P_\eps}\ln\bigl((1-\eps)\,g+\eps\bigr)
=(1-\eps)\,\E_P\ln\bigl((1-\eps)\,g+\eps\bigr)+\eps\ln\eps\\*
&\ \ge\ (1-\eps)\,\E_P\ln\bigl((1-\eps)\,g\bigr)+\eps\ln\eps
=(1-\eps)\,D(P)+(1-\eps)\ln(1-\eps)+\eps\ln\eps .
\end{align*}
Here $(1-\eps)\ln(1-\eps)\ge-\eps$, because $\ln\bigl(1/(1-\eps)\bigr)\le\eps/(1-\eps)$. Since
$\Phi(P)=D(P)$,
\begin{equation}\label{eq:Phidrop}
\Phi(P_\eps)-\Phi(P)\ \ge\ -\eps\,\bigl(D(P)+1+\ln(1/\eps)\bigr).
\end{equation}

\emph{Step 5: contradiction.} By Steps~2 to~4, the value of~\eqref{eq:objective} at $(J,P_\eps)$ minus
its value at $(J,P)$ is at least
\begin{multline*}
2a\,p_j\,\mup(x'\setminus\{j\})\,\sqrt{\frac{g(x'')}{\mup(x')}}\ \sqrt{\eps\,(1-\eps)}\\*
-\eps\,\Bigl[t\,\bigl(D(P)+1+\ln(1/\eps)\bigr)+E(f)-E(g)-s\,\bigl(\ln h_J(x')-\E_P\ln h_J\bigr)\Bigr].
\end{multline*}
Here~\eqref{eq:Phidrop} is multiplied by $t>0$, the energy enters~\eqref{eq:objective} with the sign
minus, and ${(1-\eps)}E(g)-E(g)=-\eps\,E(g)$ in~\eqref{eq:energydrop}.

The coefficient of
$\sqrt{\eps(1-\eps)}$ is positive and does not depend on $\eps$. Divided by $\sqrt\eps$, the first line
tends to this coefficient as $\eps\to0$, and the second line tends to $0$, because
$\sqrt\eps\,\ln(1/\eps)\to0$. So the difference is positive for small $\eps$, and the pair $(J,P_\eps)$
has a larger value than $(J,P)$. This contradicts the choice of $(J,P)$. Hence $g>0$ on $\cube T$.

\emph{Step 6: the two inequalities.} Let $\tilde P$ be a distribution on $\cube T$. The density $g$
satisfies the bounds of Lemma~\ref{lem:split}(ii), so~\eqref{eq:split} for the distribution $\tilde P$
with $f=g$ gives $\Phi(\tilde P)\ge\E_{\tilde P}\ln g$, and this mean is finite because $g>0$. The
inequality $\Phi(\tilde P)\le D(\tilde P)$ is Lemma~\ref{lem:split}(i). At $\tilde P=P$ the three numbers
are equal, because $\E_P\ln g=D(P)$.
\end{proof}

Lemma~\ref{lem:positive} replaces $\Phi$ by a linear function in the comparisons with distributions on
the cube of the free coordinates. Let $\tilde P$ be such a distribution. By
Lemma~\ref{lem:positive} and $t>0$, and then because the value of~\eqref{eq:objective} at $(J,\tilde P)$
is at most its value at $(J,P)$,
\begin{equation}\label{eq:linearized}
\begin{aligned}
t\,\E_{\tilde P}\ln g-E(\tilde P)+s\,\E_{\tilde P}\ln h_J&\ \by{Lemma~\ref{lem:positive}}{\le}\ t\,\Phi(\tilde P)-E(\tilde P)+s\,\E_{\tilde P}\ln h_J\\
&\ \by{Lemma~\ref{lem:maximizer}}{\le}\ t\,D(P)-E(P)+s\,\E_P\ln h_J .
\end{aligned}
\end{equation}
The middle expression is the value of~\eqref{eq:objective} at $(J,\tilde P)$ plus $\eta\abs J$, and the
right side is the value at $(J,P)$ plus $\eta\abs J$, because $\Phi(P)=D(P)$.

At $\tilde P=P$ the left
side equals the right side, because $\E_P\ln g=D(P)$. Thus $P$ maximizes the left side
of~\eqref{eq:linearized} over all distributions $\tilde P$ on the cube of the free coordinates.
Lemmas~\ref{lem:increasing} and~\ref{lem:stationarity} are consequences of this maximality.

\emph{Upward averaging.} The following operation is defined on any cube with its product measure
$\mup$, and we use the operation on the cube $\cube T$ of the free coordinates.

Let $f\ge0$ be a function on the
cube and $i$ one of its coordinates. We write
$\E_if=p_if_1+r_if_0$ for the mean of $f$ over the coordinate $i$ alone, a function of the other
coordinates; here $f_1,f_0$ are the sections of $f$ in direction $i$.

The function $\Uavg_if$ is defined
through its sections in direction $i$:
\begin{equation}\label{eq:Uavg}
(\Uavg_if)_1=\max\bigl(f_1,\E_if\bigr),\qquad(\Uavg_if)_0=\min\bigl(f_0,\E_if\bigr).
\end{equation}
On an $i$-edge with $f_1\ge f_0$ we have $f_0\le\E_if\le f_1$, and the two values of $f$ are unchanged. On
an $i$-edge with $f_1<f_0$ we have $f_1<\E_if<f_0$, and both values are replaced by the mean
$p_if_1+r_if_0$.

The map $\Uavg_i$ has a relative for Boolean functions. Liu and Meng make a Boolean function increasing,
under the product measure with one bias $p$ for all coordinates, one direction at a time.

In a direction $i$
they replace every decreasing pair of values $(f_1,f_0)=(0,1)$ by $(1,1)$, with probability $1-p$, or
every such pair by $(0,0)$, with probability $p$. Liu and Meng prove that the expected distance to every
increasing function does not increase~\cite[Lemma~3.1]{LM}. With $p_i$ in place of $p$, the
map $\Uavg_i$ is the mean of their two outcomes, applied to densities.

The
inequality~\eqref{eq:contraction} of Lemma~\ref{lem:averaging} below is the form with positive parts of the lemma of Crandall and
Tartar~\cite{CT} (as restated in~\cite{ChL}), by which a map that preserves order and integral is
nonexpansive in $L^1$.

\begin{lemma}\label{lem:averaging}%
Let $\mup$ be the product measure with any biases in $(0,1)$ on the cube of a finite set of coordinates,
and let $i$ be one of these coordinates.
The map $\Uavg_i$ preserves order, is positively homogeneous, and preserves the integral with respect to $\mup$.
Let $f=(f_1,f_0)$ and $\tilde f=(\tilde f_1,\tilde f_0)$ be two pairs of nonnegative numbers, read as
functions of the coordinate $i$ alone, so that $\E_i$ of such a function is a number. Then
\begin{equation}\label{eq:contraction}
\E_i\bigl(\Uavg_if-\Uavg_i\tilde f\bigr)_+\ \le\ \E_i\bigl(f-\tilde f\bigr)_+ .
\end{equation}
Consequently, for every coordinate $j\ne i$, every continuous convex positively homogeneous function $\tilde\psi$ on
$[0,\infty)^2$ and every $f\ge0$ on the cube,
\begin{equation}\label{eq:noincrease}
\E_{-j}\,\tilde\psi\bigl((\Uavg_if)_1,(\Uavg_if)_0\bigr)\ \le\ \E_{-j}\,\tilde\psi(f_1,f_0),
\end{equation}
where $f_1$, $f_0$ and the sections of $\Uavg_if$ are now the sections in direction $j$.
\end{lemma}

\begin{proof}
\emph{Step 1: the three properties.} Let $f\le\tilde f$ at every point. Then $\E_if\le\E_i\tilde f$, and
by~\eqref{eq:Uavg}
\begin{align*}
(\Uavg_if)_1&=\max\bigl(f_1,\E_if\bigr)\ \le\ \max\bigl(\tilde f_1,\E_i\tilde f\bigr)=(\Uavg_i\tilde f)_1,\\*
(\Uavg_if)_0&=\min\bigl(f_0,\E_if\bigr)\ \le\ \min\bigl(\tilde f_0,\E_i\tilde f\bigr)=(\Uavg_i\tilde f)_0 .
\end{align*}
These two inequalities show that $\Uavg_i$ preserves order.

When $f$ is multiplied by a number $z\ge0$, every term
in~\eqref{eq:Uavg} is multiplied by $z$, so $\Uavg_i(zf)=z\,\Uavg_if$.

The mean over the coordinate $i$
is preserved, because the middle expression of the next display is $p_if_1+r_if_0$ when $f_1\ge f_0$ and $p_i\,\E_if+r_i\,\E_if$ when
$f_1<f_0$:
\[\E_i\,\Uavg_if=p_i\max\bigl(f_1,\E_if\bigr)+r_i\min\bigl(f_0,\E_if\bigr)=\E_if .\]
The mean over the other coordinates then gives $\int\Uavg_if\,\dd\mup=\int f\,\dd\mup$.

\emph{Step 2: the contraction~\eqref{eq:contraction}.} Let $f,\tilde f\ge0$ be functions of the coordinate
$i$ alone, and let $f\vee\tilde f$ be their maximum at each point. Since $f\le f\vee\tilde f$ and
$\tilde f\le f\vee\tilde f$, Step~1 gives $\Uavg_if\le\Uavg_i(f\vee\tilde f)$ and
$\Uavg_i\tilde f\le\Uavg_i(f\vee\tilde f)$. The function $\Uavg_i(f\vee\tilde f)-\Uavg_i\tilde f$ is therefore
nonnegative and at least $\Uavg_if-\Uavg_i\tilde f$, that is,
\[\bigl(\Uavg_if-\Uavg_i\tilde f\bigr)_+\ \le\ \Uavg_i(f\vee\tilde f)-\Uavg_i\tilde f .\]

We take the mean over the coordinate $i$, use that $\Uavg_i$ preserves this mean, and use $f\vee\tilde f-\tilde f=(f-\tilde f)_+$ in the last step:
\[\E_i\bigl(\Uavg_if-\Uavg_i\tilde f\bigr)_+\ \le\ \E_i\,\Uavg_i(f\vee\tilde f)-\E_i\,\Uavg_i\tilde f
\by{Step 1}{=}\E_i\bigl(f\vee\tilde f-\tilde f\bigr)=\E_i\bigl(f-\tilde f\bigr)_+ .\]

\emph{Step 3: linear functions and the functions $(y'y-z'z)_+$.} Let again $f,\tilde f\ge0$ be functions of the coordinate $i$
alone. For a function $\tilde\psi$ on $[0,\infty)^2$ we consider the inequality
\begin{equation}\label{eq:pairXi}
\E_i\,\tilde\psi\bigl(\Uavg_if,\Uavg_i\tilde f\bigr)\ \le\ \E_i\,\tilde\psi\bigl(f,\tilde f\bigr),
\end{equation}
where $\tilde\psi(f,\tilde f)$ is the function of the coordinate $i$ with the two values $\tilde\psi(f_1,\tilde f_1)$
and $\tilde\psi(f_0,\tilde f_0)$.

For $\tilde\psi(y,z)=y$ and for $\tilde\psi(y,z)=z$ the two sides of~\eqref{eq:pairXi} are
equal, because $\Uavg_i$ preserves the mean over the coordinate $i$.

For $\tilde\psi(y,z)=(y'y-z'z)_+$ with
numbers $y',z'\ge0$, \eqref{eq:pairXi} is the contraction~\eqref{eq:contraction} for the functions $y'f$
and $z'\tilde f$, because $y'\,\Uavg_if=\Uavg_i(y'f)$ and $z'\,\Uavg_i\tilde f=\Uavg_i(z'\tilde f)$ by
homogeneity.

The two sides of~\eqref{eq:pairXi} are linear in $\tilde\psi$. Consequently~\eqref{eq:pairXi} holds for every
function $\tilde\psi$ that is a sum of a linear function of $(y,z)$ and of functions $(y'y-z'z)_+$ with
nonnegative coefficients.

\emph{Step 4: a convex function as a limit of such sums.} Let $\tilde\psi$ be continuous, convex and positively
homogeneous on $[0,\infty)^2$. For an integer $k\ge2$ put
\begin{multline}\label{eq:Xik}
\tilde\psi_k(y,z)=\tilde\psi(0,1)\,(y+z)+k\Bigl[\tilde\psi\bigl(\tfrac1k,1-\tfrac1k\bigr)-\tilde\psi(0,1)\Bigr]\,y\\*
+\sum_{l=1}^{k-1}\Bigl[\tilde\psi\bigl(\tfrac{l+1}k,1-\tfrac{l+1}k\bigr)-2\,\tilde\psi\bigl(\tfrac lk,1-\tfrac lk\bigr)
+\tilde\psi\bigl(\tfrac{l-1}k,1-\tfrac{l-1}k\bigr)\Bigr]\,\bigl((k-l)\,y-l\,z\bigr)_+ .
\end{multline}

Each bracket under the sum in~\eqref{eq:Xik} is nonnegative, because $\tilde\psi$ is convex and the point
$(\frac lk,1-\frac lk)$ is the midpoint of the points with $l-1$ and $l+1$ in place of $l$. By Step~3,
\eqref{eq:pairXi} holds for $\tilde\psi_k$.

On the segment $z=1-y$, $0\le y\le1$, we have $(k-l)\,y-l\,z=ky-l$. Hence $y\mapsto\tilde\psi_k(y,1-y)$ is
continuous, it is affine on each interval $[\frac lk,\frac{l+1}k]$, and its value at $y=0$ is $\tilde\psi(0,1)$.
Its slope on $[0,\frac1k]$ is $k\,[\tilde\psi(\frac1k,1-\frac1k)-\tilde\psi(0,1)]$, the slope of the chord of
$y\mapsto\tilde\psi(y,1-y)$ over this interval.

At the point $\frac lk$ the slope of $y\mapsto\tilde\psi_k(y,1-y)$ increases by $k$ times the
bracket with the index $l$, which is the difference of the slopes of the chords of $y\mapsto\tilde\psi(y,1-y)$
over $[\frac lk,\frac{l+1}k]$ and over $[\frac{l-1}k,\frac lk]$.

By induction on $l$, the slope of
$y\mapsto\tilde\psi_k(y,1-y)$ on $[\frac lk,\frac{l+1}k]$ is the slope of the chord of $y\mapsto\tilde\psi(y,1-y)$ over
the same interval. The two functions agree at $y=0$, so they agree at every point $\frac lk$. Between
two consecutive ones of these points, $\tilde\psi_k(y,1-y)$ lies between the values of $\tilde\psi$ at the two points.
Therefore $\tilde\psi_k(y,1-y)$ differs from $\tilde\psi(y,1-y)$ by at most the largest difference between two values of
$y\mapsto\tilde\psi(y,1-y)$ at points whose distance is at most $1/k$.

The continuous function $y\mapsto\tilde\psi(y,1-y)$ is uniformly continuous on $[0,1]$. Hence
$\tilde\psi_k(y,1-y)\to\tilde\psi(y,1-y)$ as $k\to\infty$, for every $y\in[0,1]$.

Every term of~\eqref{eq:Xik} is positively
homogeneous, and so is $\tilde\psi$. Hence for $(y,z)\ne(0,0)$
\[\tilde\psi_k(y,z)=(y+z)\,\tilde\psi_k\Bigl(\frac y{y+z},\frac z{y+z}\Bigr)\ \longrightarrow\
(y+z)\,\tilde\psi\Bigl(\frac y{y+z},\frac z{y+z}\Bigr)=\tilde\psi(y,z),\]
and $\tilde\psi_k(0,0)=0=\tilde\psi(0,0)$.

Each side of~\eqref{eq:pairXi} is a sum of two values of the function, so
the inequality~\eqref{eq:pairXi} for $\tilde\psi_k$ gives in the limit the inequality~\eqref{eq:pairXi} for
$\tilde\psi$.

\emph{Step 5: the inequality~\eqref{eq:noincrease}.} Let $f\ge0$ be a function on the cube and
$j\ne i$. Fix the coordinates other than $i$ and $j$. The sections $f_1$ and $f_0$ of $f$ in direction
$j$ are then two functions of the coordinate $i$ alone.

The map $\Uavg_i$ acts on each $i$-edge
separately, so the sections of $\Uavg_if$ in direction $j$ are $\Uavg_i(f_1)$ and $\Uavg_i(f_0)$.
By~\eqref{eq:pairXi} for the two functions $f_1$ and $f_0$,
\[\E_i\,\tilde\psi\bigl((\Uavg_if)_1,(\Uavg_if)_0\bigr)\ \le\ \E_i\,\tilde\psi(f_1,f_0).\]

The mean $\E_{-j}$ is the mean over the coordinate $i$ followed by the mean over the coordinates other
than $i$ and $j$. Taking the second of these two means gives~\eqref{eq:noincrease}.
\end{proof}

An $i$-edge is \emph{decreasing} if the values $g_1$ and $g_0$ of $g$ at its upper and its
lower end satisfy $g_1<g_0$. The function $g$ is increasing exactly when no $i$-edge, for any free
coordinate $i$, is decreasing.

\begin{lemma}\label{lem:increasing}%
The density $g$ is increasing.
\end{lemma}

\begin{proof}
\emph{Step 1: the direction $\Uavg_ig-g$.} Fix a free coordinate $i$. By Lemma~\ref{lem:averaging} the
function $\Uavg_ig$ is nonnegative with integral $1$. For $0<\eps\le1$ let $P_\eps$ be the distribution
with the density $g_\eps=g+\eps\,(\Uavg_ig-g)$.

The inequality between the two ends
of~\eqref{eq:linearized}, for $\tilde P=P_\eps$, reads after rearranging
\begin{equation}\label{eq:incstart}
t\,\bigl(\E_{P_\eps}\ln g-\E_P\ln g\bigr)+s\,\bigl(\E_{P_\eps}\ln h_J-\E_P\ln h_J\bigr)\ \le\ E(g_\eps)-E(g).
\end{equation}

On an $i$-edge with $g_1\ge g_0$ the functions $\Uavg_ig$ and $g$ agree. On a decreasing
edge both values of $\Uavg_ig$ are $p_ig_1+r_ig_0$, so
\begin{equation}\label{eq:Uavgshift}
(\Uavg_ig)_1-g_1=r_i\,(g_0-g_1),\qquad(\Uavg_ig)_0-g_0=-p_i\,(g_0-g_1).
\end{equation}

The upper end of the edge has the mass $p_i$ and the lower end the mass $r_i$. Hence for every function
$\tilde f$ on $\cube T$, with sections $\tilde f_1,\tilde f_0$ in direction $i$,
\begin{equation}\label{eq:Uavgtransport}
\int(\Uavg_ig-g)\,\tilde f\,\dd\mup=p_i\,r_i\,\E_{-i}\bigl[(g_0-g_1)_+\,(\tilde f_1-\tilde f_0)\bigr].
\end{equation}

\emph{Step 2: the two terms on the left of~\eqref{eq:incstart}.} Both terms are linear in $P_\eps$, and
by~\eqref{eq:Uavgtransport} with $\tilde f=\ln g$ and with $\tilde f=\ln h_J$,
\begin{align*}
\E_{P_\eps}\ln g-\E_P\ln g&=\eps\int(\Uavg_ig-g)\ln g\,\dd\mup\by{\eqref{eq:Uavgtransport}}{=}-\eps\,p_i\,r_i\,\E_{-i}\bigl[(g_0-g_1)_+\,\ln(g_0/g_1)\bigr],\\*
\E_{P_\eps}\ln h_J-\E_P\ln h_J&\by{\eqref{eq:Uavgtransport}}{=}\eps\,p_i\,r_i\,\E_{-i}\bigl[(g_0-g_1)_+\,\bigl(\ln h_{J,1}-\ln h_{J,0}\bigr)\bigr]\ \ge\ 0 ,
\end{align*}
where $h_{J,1},h_{J,0}$ are the sections of $h_J$ in direction $i$, and $h_{J,1}\ge h_{J,0}$ because $h_J$
is increasing.

\emph{Step 3: the energy in the directions $j\ne i$.} Let $j\ne i$ be a free coordinate and take
sections in direction $j$. Since $\ecost$ is convex and $g_\eps=(1-\eps)\,g+\eps\,\Uavg_ig$,
\[\E_{-j}\,\ecost(g_{\eps,1},g_{\eps,0})\ \le\ (1-\eps)\,\E_{-j}\,\ecost(g_1,g_0)+\eps\,\E_{-j}\,\ecost\bigl((\Uavg_ig)_1,(\Uavg_ig)_0\bigr)
\by{\eqref{eq:noincrease}}{\le}\E_{-j}\,\ecost(g_1,g_0),\]
where~\eqref{eq:noincrease} is used with $\tilde\psi=\ecost$.

The part of the energy that belongs to the
direction $j$ is thus at most as large for $g_\eps$ as for $g$, and
\begin{equation}\label{eq:incenergy}
E(g_\eps)-E(g)\ \le\ p_i\,\E_{-i}\bigl[\ecost(g_{\eps,1},g_{\eps,0})-\ecost(g_1,g_0)\bigr],
\end{equation}
with sections in direction $i$ on the right.

\emph{Step 4: the energy in direction $i$ on a decreasing edge.} On an $i$-edge with
$g_1\ge g_0$ the bracket in~\eqref{eq:incenergy} is $0$. On a decreasing edge, by~\eqref{eq:Uavgshift},
\[(g_{\eps,1},g_{\eps,0})=\bigl(g_1+\eps\,r_i\,(g_0-g_1),\ g_0-\eps\,p_i\,(g_0-g_1)\bigr),\]
and $g_1,g_0>0$ by Lemma~\ref{lem:positive}. The bracket is therefore differentiable in $\eps$ at $\eps=0$, with
the derivative $(g_0-g_1)\,\bigl[r_i\,\partial_1\ecost(g_1,g_0)-p_i\,\partial_2\ecost(g_1,g_0)\bigr]$.

For
$g_1<g_0$, Lemma~\ref{lem:psi} gives $\partial_1\psi(g_1,g_0)=\ln(g_1/g_0)$ and
$\partial_2\psi(g_1,g_0)=1-g_1/g_0$. The part of the derivative that comes from $\psi$ is therefore
\[(g_0-g_1)\,\Bigl[r_i\ln\frac{g_1}{g_0}-p_i\Bigl(1-\frac{g_1}{g_0}\Bigr)\Bigr]\ \by{$g_1<g_0$}{\le}\ -r_i\,(g_0-g_1)\ln\frac{g_0}{g_1} .\]

By~\eqref{eq:ederivative} the part that comes from $a(\sqrt y-\sqrt z)^2$ is
\[a\,(g_0-g_1)\,\Bigl[r_i\Bigl(1-\sqrt{g_0/g_1}\Bigr)-p_i\Bigl(1-\sqrt{g_1/g_0}\Bigr)\Bigr]\ \le\ 0 ,\]
because $\sqrt{g_0/g_1}>1>\sqrt{g_1/g_0}$.

With the factor $p_i$ of~\eqref{eq:incenergy}, a decreasing
edge contributes at most $-p_i\,r_i\,(g_0-g_1)\ln(g_0/g_1)$ to the derivative of the right side
of~\eqref{eq:incenergy} at $\eps=0$.

\emph{Step 5: there is no decreasing $i$-edge.} We divide~\eqref{eq:incstart} by $\eps$ and let $\eps\to0$. By Step~2 the
left side, divided by $\eps$, is at least $-t\,p_i\,r_i\,\E_{-i}[(g_0-g_1)_+\ln(g_0/g_1)]$ for every
$\eps$.

By~\eqref{eq:incenergy} the right side of~\eqref{eq:incstart}, divided by $\eps$, is at most a quantity that tends to
the derivative computed in Step~4, and this derivative is at most
$-p_i\,r_i\,\E_{-i}[(g_0-g_1)_+\ln(g_0/g_1)]$. Hence
\[(1-t)\,p_i\,r_i\,\E_{-i}\bigl[(g_0-g_1)_+\,\ln(g_0/g_1)\bigr]\ \le\ 0 .\]
Here $1-t=a>0$, the function under the mean is nonnegative, and it is positive on every decreasing edge.
Every point of $\cube{T\setminus\{i\}}$ has positive mass, so there is no decreasing
$i$-edge. This holds for every free coordinate $i$, and $g$ is increasing.
\end{proof}

By Lemma~\ref{lem:positive} the two values $(g_1,g_0)$ of $g$ on an edge form a point of $(0,\infty)^2$,
where $\ecost$ is continuously differentiable. For a function $f\ge0$ on the cube of the free coordinates
put
\begin{equation}\label{eq:Eprime}
E'_P[f]=\sum_ip_i\,\E_{-i}\bigl[\partial_1\ecost(g_1,g_0)\,f_1+\partial_2\ecost(g_1,g_0)\,f_0\bigr],
\end{equation}
where the sum is over the free coordinates and the sections are in direction $i$.

By the chain rule,
$E'_P[f]$ is the derivative at $\eps=0$ of $\eps\mapsto E(g+\eps f)$, the derivative at $g$ of the energy
in the direction $f$. It is linear in $f$, and Euler's identity~\eqref{eq:eulertangent} on every edge gives
\begin{equation}\label{eq:Eprimeg}
E'_P[g]=\sum_ip_i\,\E_{-i}\,\ecost(g_1,g_0)=E(P).
\end{equation}

\begin{lemma}\label{lem:stationarity}
For every probability distribution $\tilde P$ on the cube of the free coordinates, with density $f$,
\begin{equation}\label{eq:stationarity}%
t\,\E_{\tilde P}\ln g+s\,\E_{\tilde P}\ln h_J-E'_P[f]\ =\ \Lambda,\qquad \Lambda=t\,D(P)+s\,\E_P\ln h_J-E(P).
\end{equation}
\end{lemma}

We call~\eqref{eq:stationarity} the \emph{stationarity identity}.

\begin{proof}
For a real number $\eps$ put $g_\eps=g+\eps\,(f-g)$. The integral of $g_\eps$ is $1$. For
$0\le\eps\le1$ we have $g_\eps=(1-\eps)\,g+\eps f\ge0$, and for $\eps<0$ we have
$g_\eps\ge g+\eps f>0$ as soon as $\abs\eps\max f<\min g$, where $\min g>0$ by Lemma~\ref{lem:positive}. Hence
there is an open interval around $0$ on which $g_\eps$ is the density of a distribution $P_\eps$.

By~\eqref{eq:linearized} for $\tilde P=P_\eps$, the function
\[\eps\ \longmapsto\ t\,\E_{P_\eps}\ln g-E(g_\eps)+s\,\E_{P_\eps}\ln h_J\]
on this interval is largest at $\eps=0$, where $P_\eps=P$ and its value is $\Lambda$. The first and the
third term are affine in $\eps$, with the derivatives $t\,(\E_{\tilde P}\ln g-\E_P\ln g)$ and
$s\,(\E_{\tilde P}\ln h_J-\E_P\ln h_J)$. By the chain rule the derivative of $E(g_\eps)$ at $\eps=0$ is
\[\sum_ip_i\,\E_{-i}\bigl[\partial_1\ecost(g_1,g_0)\,(f_1-g_1)+\partial_2\ecost(g_1,g_0)\,(f_0-g_0)\bigr]
=E'_P[f]-E'_P[g]\by{\eqref{eq:Eprimeg}}{=}E'_P[f]-E(P).\]

A differentiable function on an open interval has derivative $0$ at a point where it is largest. Hence
\[t\,\bigl(\E_{\tilde P}\ln g-\E_P\ln g\bigr)-\bigl(E'_P[f]-E(P)\bigr)+s\,\bigl(\E_{\tilde P}\ln h_J-\E_P\ln h_J\bigr)=0 ,\]
and since $\E_P\ln g=D(P)$ this is~\eqref{eq:stationarity}.
\end{proof}

By Lemma~\ref{lem:maximizer} the integrals of $g$ with coordinates fixed to one satisfy
$\Mpin S(g)\le\ee^{a\abs S}$. The stationarity identity~\eqref{eq:stationarity} improves the exponent $a$ to
$b_*=16L\eta$, which is at most $8L^2\ee^{-L}$ by Lemma~\ref{lem:parameters}(a).

For a nonempty set $S$ of
free coordinates let $\Pcond S$ be the distribution of $X\setminus S$ when $X$ has the distribution $P$
conditioned on $S\subseteq X$. Then $\Pcond S$ is a distribution on $\cube{T\setminus S}$, and its density with respect
to $\mup$ is $x\mapsto g(x\cup S)/\Mpin S(g)$, by~\eqref{eq:pinnedmean}; here $\Mpin S(g)>0$ because $g>0$.
The distribution $\Pcond S$ is in general different from the component $P^S$ of
Lemma~\ref{lem:sections}.

\begin{lemma}\label{lem:moments}
For every set $S$ of free coordinates,
\begin{equation}\label{eq:moments}%
\Mpin S(g)\ \le\ \ee^{b_*\abs S},\qquad b_*=16\,L\,\eta .
\end{equation}
\end{lemma}

\begin{proof}
Steps~1 to~4 prove the following statement. Let $0\le b\le a$, and suppose that
$\Mpin S(g)\le\ee^{b\abs S}$ for every set $S$ of free coordinates. Then
\begin{equation}\label{eq:momentstep}
\Mpin S(g)\ \le\ \ee^{(4\eta+(1-a/4)\,b)\abs S}\qquad\text{for every set $S$ of free coordinates.}
\end{equation}

Step~5 iterates this statement. In Steps~1 to~3 the number $b$ is as in this statement and $S$ is a
nonempty set of free coordinates.

\emph{Step 1: comparison with the pair $(J\cup S,\Pcond S)$.} Let $\tilde P$ be the distribution $P$
conditioned on $S\subseteq X$, a distribution on $\cube T$. It is the distribution of $X'\cup S$ when $X'$
has the distribution $\Pcond S$, and its density with respect to $\mup$ is
\begin{equation}\label{eq:conddensity}
f(x)=\frac{1_{\{S\subseteq x\}}}{p_S\,\Mpin S(g)}\;g(x).
\end{equation}

The pair $(J\cup S,\Pcond S)$ has at most the value of the pair $(J,P)$ in~\eqref{eq:objective}. Since
$h_{J\cup S}(x)=h_J(x\cup S)$, we have $\E_{\Pcond S}\ln h_{J\cup S}=\E_{\tilde P}\ln h_J$. With
$\Phi(P)=D(P)$ the value at $(J,P)$ is $\Lambda-\eta\abs J$, where $\Lambda$ is the constant
of~\eqref{eq:stationarity}, and the value at $(J\cup S,\Pcond S)$ contains the term
$-\eta\,(\abs J+\abs S)$. The comparison therefore reads
\begin{equation}\label{eq:momentcomparisonraw}
t\,\Phi(\Pcond S)-E(\Pcond S)+s\,\E_{\tilde P}\ln h_J\ \le\ \Lambda+\eta\abs S .
\end{equation}

We bound $\Phi(\Pcond S)$ from below by Lemma~\ref{lem:split}(ii) on the cube $\cube{T\setminus S}$, with
the function $x\mapsto\ee^{-b\abs S}\,g(x\cup S)$. This function satisfies the bounds of that lemma: for
$S'\subseteq T\setminus S$, by the hypothesis for the set $S\cup S'$ and by $b\le a$,
\[\Mpin{S'}\bigl(\ee^{-b\abs S}\,g(\,\cdot\cup S)\bigr)\by{\eqref{eq:pinnedmean}}{=}\ee^{-b\abs S}\,\Mpin{S\cup S'}(g)\ \le\ \ee^{-b\abs S}\,\ee^{b(\abs S+\abs{S'})}
=\ee^{b\abs{S'}}\ \le\ \ee^{a\abs{S'}} .\]
Hence $\Phi(\Pcond S)\ge\E_{\Pcond S}\ln\bigl(\ee^{-b\abs S}\,g(\,\cdot\cup S)\bigr)=\E_{\tilde P}\ln g-b\abs S$.
Inserting this bound in~\eqref{eq:momentcomparisonraw}, with $t>0$, gives
\begin{equation}\label{eq:momentcomparison}%
t\,\E_{\tilde P}\ln g+s\,\E_{\tilde P}\ln h_J-E(\Pcond S)\ \le\ \Lambda+\abs S\,(\eta+t\,b).
\end{equation}

\emph{Step 2: the derivative $E'_P[f]$, coordinate by coordinate.} By~\eqref{eq:stationarity} for
$\tilde P$, the left side of~\eqref{eq:momentcomparison} equals $\Lambda+E'_P[f]-E(\Pcond S)$. Therefore
\begin{equation}\label{eq:Eprimebound}
E'_P[f]-E(\Pcond S)\ \le\ \abs S\,(\eta+t\,b).
\end{equation}
We compute the contribution of each free coordinate $i$ to $E'_P[f]$ in~\eqref{eq:Eprime}, with $x$
ranging over $\cube{T\setminus\{i\}}$.

Let $i\notin S$. In~\eqref{eq:conddensity} the factor in front of $g(x)$ has the same value at the two
ends of an $i$-edge, so $f_1$ and $f_0$ are $g_1$ and $g_0$ times this value.

By Euler's
identity~\eqref{eq:eulertangent} and the homogeneity of $\ecost$,
\[\partial_1\ecost(g_1,g_0)\,f_1+\partial_2\ecost(g_1,g_0)\,f_0\by{\eqref{eq:eulertangent}}{=}\frac{1_{\{S\subseteq x\}}}{p_S\,\Mpin S(g)}\;\ecost(g_1,g_0)
=\frac{1_{\{S\subseteq x\}}}{p_S}\;\ecost\Bigl(\frac{g_1}{\Mpin S(g)},\frac{g_0}{\Mpin S(g)}\Bigr).\]
By~\eqref{eq:pinnedmean} on the cube $\cube{T\setminus\{i\}}$, the mean $\E_{-i}$ of the right side is
the mean over $\cube{T\setminus(S\cup\{i\})}$ of the edge cost of the two sections in direction $i$ of the
density of $\Pcond S$. The coordinates $i\notin S$ thus contribute to $E'_P[f]$ exactly $E(\Pcond S)$.

Let $i\in S$. Then $f_0=0$, because the lower end of an $i$-edge does not contain $S$, and
$f_1=1_{\{S\setminus\{i\}\subseteq x\}}\,g_1/(p_S\,\Mpin S(g))$. With $p_i/p_S=1/p_{S\setminus\{i\}}$ the
contribution of $i$ is
\[\frac1{\Mpin S(g)}\;\E_{-i}\Bigl[\frac{1_{\{S\setminus\{i\}\subseteq x\}}}{p_{S\setminus\{i\}}}\;g_1\,\partial_1\ecost(g_1,g_0)\Bigr].\]

By~\eqref{eq:ederivative} and the last assertion of Lemma~\ref{lem:psi}, and because $g_1\ge g_0$ by
Lemma~\ref{lem:increasing},
\[g_1\,\partial_1\ecost(g_1,g_0)\by{\eqref{eq:ederivative}}{=}g_1\,\partial_1\psi(g_1,g_0)+a\bigl(g_1-\sqrt{g_1g_0}\bigr)\ \by{Lemma~\ref{lem:psi}}{\ge}\ g_1-g_0 .\]
The contribution of $i\in S$ is therefore at least
\[\frac1{\Mpin S(g)}\;\E_{-i}\Bigl[\frac{1_{\{S\setminus\{i\}\subseteq x\}}}{p_{S\setminus\{i\}}}\,(g_1-g_0)\Bigr]
\by{\eqref{eq:removecoordinate}}{=}\frac{\Mpin S(g)-\Mpin{S\setminus\{i\}}(g)}{r_i\,\Mpin S(g)} .\]

Adding the contributions of all free coordinates and using~\eqref{eq:Eprimebound},
\begin{equation}\label{eq:momentsum}
\sum_{i\in S}\frac{\Mpin S(g)-\Mpin{S\setminus\{i\}}(g)}{r_i\,\Mpin S(g)}\ \le\ E'_P[f]-E(\Pcond S)\ \by{\eqref{eq:Eprimebound}}{\le}\ \abs S\,(\eta+t\,b).
\end{equation}

\emph{Step 3: one coordinate can be removed.} The smallest of the $\abs S$ terms on the left
of~\eqref{eq:momentsum} is at most their mean. Hence there is $i\in S$ with the first inequality of the next display, and the second holds because $0<r_i<1$ and $\eta+t\,b\ge0$:
\[1-\frac{\Mpin{S\setminus\{i\}}(g)}{\Mpin S(g)}\ \by{\eqref{eq:momentsum}}{\le}\ r_i\,(\eta+t\,b)\ \le\ \eta+t\,b .\]
Here $\eta+t\,b<1$, because $\eta<a^2/2$ by
Lemma~\ref{lem:parameters}(b) and $t\,b\le a=1/L$. Taking logarithms and using Lemma~\ref{lem:parameters}(c),
\begin{equation}\label{eq:momentremove}
\ln\frac{\Mpin S(g)}{\Mpin{S\setminus\{i\}}(g)}\ \le\ -\ln(1-\eta-t\,b)\ \by{Lemma~\ref{lem:parameters}(c)}{\le}\ 4\eta+(1-a/4)\,b .
\end{equation}

\emph{Step 4: removing the coordinates one at a time.} We prove~\eqref{eq:momentstep} by induction on
$\abs S$. For the empty set, $\Mpin\emptyset(g)=\int g\,\dd\mup=1$.

Let $S$ be nonempty and
suppose~\eqref{eq:momentstep} holds for the sets with $\abs S-1$ elements. With the coordinate $i$ of Step~3,
\[\Mpin S(g)\by{\eqref{eq:momentremove}}{\le}\ee^{4\eta+(1-a/4)\,b}\,\Mpin{S\setminus\{i\}}(g)\ \le\ \ee^{4\eta+(1-a/4)\,b}\,\ee^{(4\eta+(1-a/4)\,b)(\abs S-1)} ,\]
which is~\eqref{eq:momentstep} for $S$.

\emph{Step 5: iteration.} Let $b_0=a$ and $b_{k+1}=4\eta+(1-a/4)\,b_k$, as in Lemma~\ref{lem:parameters}(d).
By that lemma the numbers $b_k$ decrease to $b_*$, so $0\le b_k\le a$ for every $k$.

The pair $(J,P)$
satisfies the bounds on the means, which is the hypothesis of the statement of Steps~1 to~4 for $b=b_0$. If the hypothesis
holds for $b=b_k$, then~\eqref{eq:momentstep} is the hypothesis for $b=b_{k+1}$. By induction,
$\Mpin S(g)\le\ee^{b_k\abs S}$ for every $k$ and every set $S$ of free coordinates, and the limit
$k\to\infty$ gives~\eqref{eq:moments}.
\end{proof}
\section{The first-order condition for one coordinate}\label{sec:onecoordinate}

The standing assumptions are those fixed in Sections~\ref{sec:splitting} and~\ref{sec:maximizer}: the
parameters $\gamma$, $a$, $\rho$, $s$, $t=1-a$ and $\eta=s\gamma$ that belong to the fixed number
$L\ge1024$, the biases $p_i<p_0(L)$, which are at most $1/2$, the raised biases $q_i=q_i(\rho)$, the
positive test $h$ at the biases $q$, and the maximizing pair $(J,P)$ of Lemma~\ref{lem:maximizer} with
$J\ne[n]$.

The density $g$ of this pair on the cube of the free coordinates, the coordinates outside $J$, is
positive by Lemma~\ref{lem:positive} and increasing by Lemma~\ref{lem:increasing}.

A function $w\ge0$ on the cube of the free coordinates with $\E_Pw>0$ defines a second probability
distribution $wP/\E_Pw$ on the same cube. The comparison of the pair $(J,P)$ with this distribution is
the following inequality, in which $\Phi$ is the functional of~\eqref{eq:Zmix} and $E'_P$ the
derivative~\eqref{eq:Eprime} of the energy.

\begin{lemma}\label{lem:weights}%
Let $w\ge0$ be a function on the cube of the free coordinates with $\E_Pw>0$, and $\tilde P=wP/\E_Pw$. Then
\begin{equation}\label{eq:weights}%
t\,\bigl(\E_P[w]\,\Phi(\tilde P)-\E_P[w\ln g]\bigr)\ \le\ E(wg)-E'_P[wg].
\end{equation}
\end{lemma}

\begin{proof}
The distribution $\tilde P$ has the density $f=wg/\E_Pw$ with respect to $\mup$. By
Lemma~\ref{lem:maximizer} the pair
$(J,P)$ maximizes~\eqref{eq:objective} among all pairs, so the value of~\eqref{eq:objective} at
$(J,\tilde P)$ is at most its value at $(J,P)$.

The term $\eta\abs J$ is the same in both values, and
$\Phi(P)=D(P)$ by Lemma~\ref{lem:maximizer}. The density $f$ need not satisfy the bounds
$\Mpin S(f)\le\ee^{a\abs S}$ of that lemma. So Lemma~\ref{lem:split}(iii) is not available for $\tilde P$,
and the value at $(J,\tilde P)$ keeps $\Phi(\tilde P)$. Hence
\[
t\,\Phi(\tilde P)-E(\tilde P)+s\,\E_{\tilde P}\ln h_J\ \le\ t\,D(P)-E(P)+s\,\E_P\ln h_J\ =\ \Lambda,
\]
where $\Lambda$ is the constant of~\eqref{eq:stationarity}.

The stationarity
identity~\eqref{eq:stationarity} for the same distribution $\tilde P$ reads
\[
t\,\E_{\tilde P}\ln g+s\,\E_{\tilde P}\ln h_J-E'_P[f]\ =\ \Lambda .
\]
Subtracting the identity from the inequality removes the two terms with $h_J$ and the constant $\Lambda$:
\[
t\,\bigl(\Phi(\tilde P)-\E_{\tilde P}\ln g\bigr)\ \le\ E(\tilde P)-E'_P[f]\ =\ E(f)-E'_P[f].
\]
We multiply by $\E_Pw$. On the left, $\E_P[w]\,\E_{\tilde P}\ln g=\E_P[w\ln g]$. On the right, $E$ is
positively homogeneous of degree one, because the edge cost $\ecost$ is, and $E'_P$ is linear
by~\eqref{eq:Eprime}; so $\E_P[w]\,E(f)=E(wg)$ and $\E_P[w]\,E'_P[f]=E'_P[wg]$. These identities
give~\eqref{eq:weights}.
\end{proof}

Lemma~\ref{lem:weights} is applied to one function $w$ for each free coordinate, the weight function of
that coordinate. The weight functions are built from conditional probabilities along an order of the
coordinates.

Fix an order $\prec$ of the free coordinates; $j\prec i$ means that $j$ comes before $i$, and the words
before and after refer to this order.

From here on $T$ denotes a set of free coordinates that is
named where it is used; in Section~\ref{sec:maximizer} it was the set of all the free coordinates. For such a set $T$
and a configuration $\sigma\in\cube T$ we write $\mup(\sigma)=\prod_{k\in T}p_k^{\sigma_k}r_k^{1-\sigma_k}$ for the probability
under $\mup$ that the coordinates of $T$ form the configuration $\sigma$.

For a function $f$ of the free
coordinates, $\langle f\rangle_T(\sigma)$ is the mean of $f$ under $\mup$ over the coordinates outside
$T$, with the coordinates of $T$ held equal to $\sigma$. Thus $\langle f\rangle_T$ is a function on
$\cube T$, and $\langle f\rangle_T=f$ when $f$ depends only on coordinates of $T$.

If $X$ is a random point
with the distribution $P$ and $X_T$ is the configuration of its coordinates in $T$, then
\begin{equation}\label{eq:marginal}
\Pr\nolimits_P(X_T=\sigma)=\mup(\sigma)\,\gav T(\sigma)\qquad(\sigma\in\cube T),
\end{equation}
so $\gav T$ is the density of the distribution of $X_T$ with respect to $\mup$.

Let $X_{\prec i}$ be the configuration of the coordinates of $X$ before $i$, and let
\[
v_i=\Pr\nolimits_P\bigl(X_i=1\mid X_{\prec i}\bigr),
\]
a function of $X_{\prec i}$.

The conditional probability $v_i$ is taken given the coordinates before $i$ only, while the conditional
probability $\hat v_i$ of Section~\ref{sec:coupling} is taken given all the other coordinates.

To
compute $v_i$, let $T$ be the set of the coordinates before $i$ and let
$g_1,g_0$ be the sections of $g$ in direction $i$. Then
$\gav T=p_i\langle g_1\rangle_T+r_i\langle g_0\rangle_T$, and by~\eqref{eq:marginal}, at
$X_{\prec i}=\sigma$,
\begin{equation}\label{eq:forecast}
v_i=\frac{p_i\,\langle g_1\rangle_T(\sigma)}{\gav T(\sigma)}
=\frac{p_i\,\langle g_1\rangle_T(\sigma)}{p_i\,\langle g_1\rangle_T(\sigma)+r_i\,\langle g_0\rangle_T(\sigma)} .
\end{equation}

Since $g$ is increasing, $g_1\ge g_0$ at every point, hence
$\langle g_1\rangle_T\ge\langle g_0\rangle_T$; and $\langle g_0\rangle_T>0$ because $g>0$. Therefore
\begin{equation}\label{eq:forecastrange}
p_i\ \le\ v_i\ <\ 1 .
\end{equation}

For $0<p<1$ and $p\le v\le1$ put
\[
\xi_p(v)=\sqrt{\frac{\Dbin vp}{v}},\qquad \Dbin vp=v\ln\frac vp+(1-v)\ln\frac{1-v}{1-p},
\]
where $\Dbin vp$ is the relative entropy of two biases that was defined before
Proposition~\ref{prop:biases}, and $\Dbin1p=\ln(1/p)$.

\begin{lemma}\label{lem:xi}%
For $0<p<1$ the function $\xi_p$ is continuous and increasing on $[p,1]$, with $\xi_p(p)=0$ and
$0\le\xi_p'(v)\le1/(\sqrt2\,v\sqrt{1-v})$ for $p<v<1$.
\end{lemma}

\begin{proof}
\emph{Step 1: continuity and monotonicity.} For $p\le v<1$,
\begin{equation}\label{eq:xisquare}
\xi_p(v)^2=\frac{\Dbin vp}{v}=\ln\frac vp+\frac{1-v}{v}\,\ln\frac{1-v}{1-p}.
\end{equation}
The right side vanishes at $v=p$, and as $v\to1$ its second term tends to $0$, so the right side tends to
$\ln(1/p)=\xi_p(1)^2$. Hence $\xi_p^2$ is continuous on $[p,1]$ with $\xi_p(p)=0$.

Differentiating the two
terms of~\eqref{eq:xisquare},
\[
\frac{\dd}{\dd v}\,\xi_p(v)^2=\frac1v+\Bigl(-\frac1{v^2}\ln\frac{1-v}{1-p}-\frac1v\Bigr)
=\frac1{v^2}\,\ln\frac{1-p}{1-v}\qquad(p<v<1).
\]
The right side is positive for $v>p$. So $\xi_p^2$ is increasing on $[p,1]$, and so is its nonnegative
square root $\xi_p$.

For $p<v<1$ we have $\xi_p(v)>0$ and
\begin{equation}\label{eq:xiprime}
\xi_p'(v)=\frac1{2\,\xi_p(v)}\cdot\frac1{v^2}\,\ln\frac{1-p}{1-v}\ \ge\ 0 .
\end{equation}

\emph{Step 2: a lower bound for $\xi_p$.} As a function of $v$, the relative entropy $\Dbin vp$ vanishes
at $v=p$ together with its derivative $\ln(v/p)-\ln((1-v)/(1-p))$, and its second derivative is
$1/v+1/(1-v)=1/(v(1-v))$.

By Taylor's formula with integral remainder, and because $y\le v$ and $1-y\le1-p$ on the range of integration, for $p<v<1$,
\[
\Dbin vp=\int_p^v\frac{v-y}{y\,(1-y)}\,\dd y\ \ge\ \frac1{v\,(1-p)}\int_p^v(v-y)\,\dd y=\frac{(v-p)^2}{2\,v\,(1-p)} .
\]
Dividing by $v$ and taking the square root,
\[
\xi_p(v)\ \ge\ \frac{v-p}{v\,\sqrt{2\,(1-p)}} .
\]

\emph{Step 3: an upper bound for the logarithm.} Put $y=\tfrac12\ln\bigl((1-p)/(1-v)\bigr)>0$. Then
\[
2\sinh y=\sqrt{\frac{1-p}{1-v}}-\sqrt{\frac{1-v}{1-p}}=\frac{(1-p)-(1-v)}{\sqrt{(1-p)(1-v)}}=\frac{v-p}{\sqrt{(1-p)(1-v)}},
\]
and $2y\le2\sinh y$ gives
\[
\ln\frac{1-p}{1-v}\ \le\ \frac{v-p}{\sqrt{(1-p)(1-v)}} .
\]

\emph{Step 4: the bound for the derivative.} Inserting the bounds of Steps~2 and~3
into~\eqref{eq:xiprime},
\[
\xi_p'(v)\ \le\ \frac{v\,\sqrt{2\,(1-p)}}{2\,(v-p)}\cdot\frac1{v^2}\cdot\frac{v-p}{\sqrt{(1-p)(1-v)}}
=\frac1{\sqrt2\,v\,\sqrt{1-v}} .\qedhere
\]
\end{proof}

\emph{The weight functions.} For each free coordinate $i$ put
\[
\qclip i=p_i+\rho^2\,p_ir_i,\qquad \tau_i=\xi_{p_i}\bigl(\qclip i\bigr).
\]

The number $\qclip i$ is the value at $u=\rho^2$ of the function $q_i(u)=p_i+u\,p_ir_i$ of
Section~\ref{sec:splitting}, whose value at $u=\rho$ is the raised bias $q_i$. The number $\qclip i$ lies in $(p_i,1)$,
because $0<\rho^2p_ir_i<r_i$. We call $\tau_i$ the \emph{threshold} of the coordinate $i$.

The
\emph{weight function} of the coordinate $i$ and the total of the weight functions are
\begin{equation}\label{eq:testweights}%
w^{(i)}=X_i\,\bigl(\xi_{p_i}(v_i)-\tau_i\bigr)_+^2,\qquad \Wtot=\sum_i\E_P\,w^{(i)} .
\end{equation}
Here $w^{(i)}$ is read as a function on the cube of the free coordinates: its value at a point $x$ is
$x_i\,(\xi_{p_i}(v_i)-\tau_i)_+^2$ with $v_i$ computed at the configuration of the coordinates of $x$ before
$i$. The sum is over the free coordinates. The weight functions and $\Wtot$ depend on the order.

The weight function $w^{(i)}$ is a clipped form of the contribution of the coordinate $i$ to the relative entropy
of $P$. Since $\E_P[X_i\mid X_{\prec i}]=v_i$, the mean of $X_i\,\xi_{p_i}(v_i)^2$ under $P$ is
$\E_P\Dbin{v_i}{p_i}$, and by the chain rule for relative entropy~\eqref{eq:chainrule} the sum of these means over $i$ is $D(P)$.

In $w^{(i)}$ the number $\xi_{p_i}(v_i)$, the square root of $\Dbin{v_i}{p_i}/v_i$, is lowered by the
threshold $\tau_i$ and cut off at zero.

By
Lemma~\ref{lem:xi}, $w^{(i)}$ is positive exactly at the points where the coordinate $i$ is present and
its conditional probability $v_i$ exceeds $\qclip i$, and the distribution $w^{(i)}P/\E_Pw^{(i)}$ is
carried by these points. On them the ratio $p_i/v_i$ is below one by a definite amount, and Lemma~\ref{lem:gain} turns
this amount into the lower bound $t\,(L-12\ln L)\,\E_Pw^{(i)}$ for the left side of~\eqref{eq:weights}. The
threshold is there to provide this bound.

The weight functions are cut at
$\qclip i$, and in Proposition~\ref{prop:summation} the relative entropy $D(P)$ is split at the larger number $q_i$. By
Lemma~\ref{lem:weakstrong}(ii) the gap between the two numbers costs only the factor $(1-2\rho)^2$ on the part of
$D(P)$ that comes from the conditional probabilities $v_i>q_i$; this is the second inequality
of~\eqref{eq:summation}.

If $\E_Pw^{(i)}=0$, then $w^{(i)}$ vanishes at every point, because $P$ gives every point positive mass.
Such a weight function contributes zero to $\Wtot$, and Lemma~\ref{lem:weights} is applied only to the others.

\begin{lemma}\label{lem:gain}%
For every $i$ with $\E_Pw^{(i)}>0$, the distribution $\tilde P=w^{(i)}P/\E_Pw^{(i)}$ satisfies
$\Phi(\tilde P)-\E_{\tilde P}\ln g\ \ge\ L-12\ln L$.
\end{lemma}

\begin{proof}
Let $T$ be the set of the coordinates before $i$, and let $g_1,g_0$ be the sections of $g$ in direction
$i$. For a set $S$ of free coordinates, $\Sprec i=S\cap T$ is the set of the coordinates of $S$ before $i$.

The quotient $p_i/v_i$ is a function of the configuration $\sigma\in\cube T$ of the coordinates before
$i$. Its values lie in $(0,1]$ by~\eqref{eq:forecastrange}, and by~\eqref{eq:forecast}
\begin{equation}\label{eq:ratio}
\frac{p_i}{v_i}\,\langle g_1\rangle_T=\gav T .
\end{equation}

\emph{Step 1: a bound for the integrals with coordinates fixed to one.} We show that for every set $S$ of
free coordinates
\begin{equation}\label{eq:gain}%
\Mpin S\bigl(g\,X_i\,(1-p_i/v_i)\bigr)\ \le\ \Mpin{S\cup\{i\}}(g)-\Mpin{\Sprec i}(g)\ \le\ \ee^{b_*(\abs S+1)}-1\ \le\ 32L^2\eta\,\ee^{a\abs S},
\end{equation}
where $g\,X_i\,(1-p_i/v_i)$ is the function whose value at a point $x$ is $g(x)\,x_i\,(1-p_i/v_i)$, with
$v_i$ computed at the coordinates of $x$ before $i$. Here $\Mpin S(f)$ is, as in Section~\ref{sec:splitting}, the integral of $f$ under the measure
$\mupin S$ with the coordinates of $S$ fixed to one, and $b_*=16L\eta$ is the exponent of
Lemma~\ref{lem:moments}.

For the first inequality put $S'=S\cup\{i\}$. Under $\mupin S$ the coordinate $i$ is present with
probability $p_i$ if $i\notin S$ and with probability one if $i\in S$, and given that it is present the
point has the distribution $\mupin{S'}$. Since $g\,(1-p_i/v_i)\ge0$,
\begin{align*}
\Mpin S\bigl(g\,X_i\,(1-p_i/v_i)\bigr)&=\mupin S(X_i=1)\;\Mpin{S'}\bigl(g\,(1-p_i/v_i)\bigr)\\
&\le\ \Mpin{S'}\bigl(g\,(1-p_i/v_i)\bigr)=\Mpin{S'}(g)-\Mpin{S'}\bigl(g\,p_i/v_i\bigr).
\end{align*}

It remains to show that $\Mpin{S'}(g\,p_i/v_i)\ge\Mpin{\Sprec i}(g)$. Write $\mupin{\Sprec i}(\sigma)$ for
the probability under $\mupin{\Sprec i}$ that the coordinates of $T$ form the configuration $\sigma$.

Under $\mupin{S'}$ the configuration of the coordinates of $T$ has the same distribution as under
$\mupin{\Sprec i}$, the coordinate
$i$ is present, and the coordinates after $i$ are independent of those of $T$: those in $S$ are present
and the others keep their biases.

Given $\sigma$, the mean of $g$ under $\mupin{S'}$ is therefore the mean
of the function $g_1(\sigma,\cdot\,)$ of the coordinates after $i$ under the product measure with the
coordinates of $S$ after $i$ fixed to one. This function is increasing, and fixing coordinates to one
replaces a random point of the product measure by a larger one. So the mean is at least the mean under the
product measure, which is $\langle g_1\rangle_T(\sigma)$.

The factor $p_i/v_i$ depends on $\sigma$ only and
is positive. Under $\mupin{\Sprec i}$ the coordinates outside $T$ have the product
measure and are independent of those of $T$, so that $\gav T(\sigma)$ is the mean of $g$ given $\sigma$. Hence
\[
\Mpin{S'}\bigl(g\,p_i/v_i\bigr)\ \ge\ \sum_{\sigma\in\cube T}\mupin{\Sprec i}(\sigma)\,\frac{p_i}{v_i}\,\langle g_1\rangle_T(\sigma)
\by{\eqref{eq:ratio}}{=}\sum_{\sigma\in\cube T}\mupin{\Sprec i}(\sigma)\,\gav T(\sigma)=\Mpin{\Sprec i}(g).
\]
This lower bound proves the first inequality of~\eqref{eq:gain}.

For the second inequality, $g$ is increasing and has mean one under $\mup$, so
$\Mpin{\Sprec i}(g)\ge\Mpin{\emptyset}(g)=1$; and
$\Mpin{S'}(g)\le\ee^{b_*\abs{S'}}\le\ee^{b_*(\abs S+1)}$ by Lemma~\ref{lem:moments}. The third inequality
is Lemma~\ref{lem:parameters}(e) with $k=\abs S$.

\emph{Step 2: a function that satisfies the bounds of Lemma~\ref{lem:split}(ii).} Put
\[
f=\frac g2\,\Bigl(1+\frac{X_i\,(1-p_i/v_i)}{32L^2\eta}\Bigr).
\]
Then $f\ge g/2>0$, and $b_*\le a/2$ by Lemma~\ref{lem:parameters}(d). For every set $S$ of free coordinates
\[
\Mpin S(f)=\frac12\,\Mpin S(g)+\frac{\Mpin S\bigl(g\,X_i\,(1-p_i/v_i)\bigr)}{64L^2\eta}
\ \by{Lemma~\ref{lem:moments}, \eqref{eq:gain}}{\le}\ \frac12\,\ee^{b_*\abs S}+\frac12\,\ee^{a\abs S}\ \le\ \ee^{a\abs S}.
\]
So Lemma~\ref{lem:split}(ii), applied to the distribution $\tilde P$ on the
cube of the free coordinates, gives $\Phi(\tilde P)\ge\E_{\tilde P}\ln f$.

Since $g>0$, the mean
$\E_{\tilde P}\ln g$ is finite, and
\begin{equation}\label{eq:gainmean}
\Phi(\tilde P)-\E_{\tilde P}\ln g\ \ge\ \E_{\tilde P}\ln\frac fg
=\E_{\tilde P}\ln\Bigl[\frac12\Bigl(1+\frac{X_i\,(1-p_i/v_i)}{32L^2\eta}\Bigr)\Bigr].
\end{equation}

\emph{Step 3: on the support of $w^{(i)}$ we have $1-p_i/v_i\ge1/(2L^6)$.} At a point with $w^{(i)}>0$
the coordinate $i$ is present and $\xi_{p_i}(v_i)>\tau_i=\xi_{p_i}(\qclip i)$. Both $v_i$ and $\qclip i$
lie in $[p_i,1]$, where $\xi_{p_i}$ is increasing by Lemma~\ref{lem:xi}. Hence
$v_i>\qclip i=p_i\,(1+\rho^2r_i)$, and
\[
1-\frac{p_i}{v_i}\ >\ 1-\frac1{1+\rho^2r_i}=\frac{\rho^2r_i}{1+\rho^2r_i}.
\]
The assumption $p_i\le1/2$ gives $r_i\ge1/2$, and the function
$y\mapsto y/(1+y)$ is increasing, so with $\rho^2=L^{-4}$, and with $2L^6\ge2L^4+1$ for the last step,
\[
\frac{\rho^2r_i}{1+\rho^2r_i}\ \ge\ \frac{\rho^2/2}{1+\rho^2/2}=\frac1{2L^4+1}\ \ge\ \frac1{2L^6}.
\]

\emph{Step 4: the lower bound for the right side of~\eqref{eq:gainmean}.} By Step~3 and Lemma~\ref{lem:parameters}(f) with $z=1-p_i/v_i$, at every point
of the support of $w^{(i)}$
\[
\ln\Bigl[\frac12\Bigl(1+\frac{X_i\,(1-p_i/v_i)}{32L^2\eta}\Bigr)\Bigr]\ \ge\ L-12\ln L .
\]
The distribution $\tilde P$ is carried by this support, so the right side of~\eqref{eq:gainmean} is at
least $L-12\ln L$.
\end{proof}

\emph{The edge remainder.} The right side of~\eqref{eq:weights} is a sum over the edges of the cube, by the
identity~\eqref{eq:integrand} below, and the term of an edge contains the following function. For
$0<u\le1$ and $w_1,w_0\ge0$ put
\begin{equation}\label{eq:psirem}%
\psirem u(w_1,w_0)=\psi(w_1,u\,w_0)-(1-u)\,w_1-u\,w_0\ln u .
\end{equation}

We call $\psirem u$ the \emph{edge remainder}: it is what remains of $\psi$ at the point
$(w_1,u\,w_0)$ when the tangent of $\psi$ at the point $(1,u)$ is subtracted.
By~\eqref{eq:psiderivative} the partial derivatives of $\psi$ at $(1,u)$ are $1-u$ and $\ln u$, and
since $\psi$ is positively homogeneous its tangent at $(1,u)$ is the linear function
$(y,z)\mapsto(1-u)\,y+(\ln u)\,z$.

The edge remainder is continuous in $(w_1,w_0)$ on $[0,\infty)^2$,
because $\psi$ is, and $\psirem1=\psi$.

Let $w\ge0$ be a function on the cube of the free coordinates. For a free coordinate $j$ let $g_1,g_0$ and
$w_1,w_0$ be the sections of $g$ and of $w$ in direction $j$, and let $u=g_0/g_1$. The ratio $u$ is a
function of the coordinates other than $j$ with values in $(0,1]$, because $g$ is positive and increasing.
Then
\begin{equation}\label{eq:integrand}%
E(wg)-E'_P[wg]=\sum_jp_j\,\E_{-j}\Bigl[g_1\,\psirem u(w_1,w_0)+a\,\sqrt{g_1g_0}\,\bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2\Bigr],
\end{equation}
the sum being over the free coordinates.

To prove~\eqref{eq:integrand}, we use that the sections of $wg$ in direction $j$ are $w_1g_1$ and
$w_0g_0$. By Definition~\ref{def:energy} and~\eqref{eq:Eprime} the left side of~\eqref{eq:integrand} is the
sum over $j$ of $p_j\,\E_{-j}$ of
\begin{equation}\label{eq:bracket}
\ecost(w_1g_1,w_0g_0)-\partial_1\ecost(g_1,g_0)\,w_1g_1-\partial_2\ecost(g_1,g_0)\,w_0g_0 .
\end{equation}
The edge cost is $\ecost(y,z)=\psi(y,z)+a\,(\sqrt y-\sqrt z)^2$.

For the part with $\psi$ we use Lemma~\ref{lem:psi}. The function $\psi$ is positively homogeneous, so
$\psi(w_1g_1,w_0g_0)=g_1\,\psi(w_1,u\,w_0)$. At the point $(g_1,g_0)$, where $g_1\ge g_0>0$, the
formulas~\eqref{eq:psiderivative} give $\partial_1\psi=1-g_0/g_1=1-u$ and
$\partial_2\psi=-\ln(g_1/g_0)=\ln u$. With $g_0=u\,g_1$ for the first equality, the part of~\eqref{eq:bracket} that comes from $\psi$ is therefore
\begin{align*}
g_1\,\psi(w_1,u\,w_0)-(1-u)\,w_1g_1-(\ln u)\,w_0g_0
&=g_1\bigl[\psi(w_1,u\,w_0)-(1-u)\,w_1-u\,w_0\ln u\bigr]\\
&\by{\eqref{eq:psirem}}{=}g_1\,\psirem u(w_1,w_0).
\end{align*}

For the second part, the function $(\sqrt y-\sqrt z)^2=y+z-2\sqrt{yz}$ has the partial derivatives
$1-\sqrt{z/y}$ and $1-\sqrt{y/z}$. Its contribution to~\eqref{eq:bracket} is
\begin{align*}
&\bigl(\sqrt{w_1g_1}-\sqrt{w_0g_0}\bigr)^2-\bigl(1-\sqrt{g_0/g_1}\bigr)\,w_1g_1-\bigl(1-\sqrt{g_1/g_0}\bigr)\,w_0g_0\\
&\qquad=-2\sqrt{w_1w_0\,g_1g_0}+w_1\sqrt{g_1g_0}+w_0\sqrt{g_1g_0}
=\sqrt{g_1g_0}\,\bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2 .
\end{align*}
Adding the two parts, the second with the factor $a$, gives the integrand of~\eqref{eq:integrand}.

The next lemma states three facts. The value of the edge remainder at $w_0=0$ is used in the proof of
Proposition~\ref{prop:onecoordinate}. Its concavity in $u$ is used in the proof of Lemma~\ref{lem:cost}, to
average over coordinates. The two bounds~\eqref{eq:remainder} are used in Section~\ref{sec:scalar}.

\begin{lemma}\label{lem:remainder}%
For all $0<u\le1$ and $w_1,w_0\ge0$,
\begin{equation}\label{eq:remainder}%
\psirem u(w_1,w_0)\ \le\ \begin{cases}2u\,\bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2,&w_0\le w_1,\\[1mm]
u\Bigl(1-\dfrac{\ln u}{1-u}\Bigr)\bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2,&w_0\ge w_1,\end{cases}
\end{equation}
where the factor $1-\ln u/(1-u)$ is read as $2$ at $u=1$. Also $\psirem u(w_1,0)=u\,w_1$, and for fixed
$w_1,w_0$ the function $u\mapsto\psirem u(w_1,w_0)$ is concave on $(0,1]$.
\end{lemma}

\begin{proof}
\emph{Step 1: two formulas for the edge remainder.} By Definition~\ref{def:energy},
$\psi(y,z)=y-z-z\ln(y/z)$ for $y\ge z>0$ and $\psi(y,z)=z-y-y\ln(z/y)$ for $0<y\le z$. Let $w_1,w_0>0$.
If $u\,w_0\le w_1$, the first formula applies to $\psi(w_1,u\,w_0)$, the terms $\pm\,u\,w_0\ln u$ cancel,
and
\begin{equation}\label{eq:remlinear}
\begin{aligned}
\psirem u(w_1,w_0)&=w_1-u\,w_0-u\,w_0\ln\frac{w_1}{u\,w_0}-(1-u)\,w_1-u\,w_0\ln u\\
&=u\,\Bigl[w_1-w_0-w_0\ln\frac{w_1}{w_0}\Bigr].
\end{aligned}
\end{equation}

If $u\,w_0\ge w_1$, the second formula applies and
\begin{equation}\label{eq:remcurved}
\psirem u(w_1,w_0)=u\,(w_1+w_0)-2w_1-w_1\ln\frac{u\,w_0}{w_1}-u\,w_0\ln u .
\end{equation}

\emph{Step 2: a zero argument and equal arguments.} Since $\psi(y,0)=\psi(0,y)=y$, we have
$\psirem u(w_1,0)=w_1-(1-u)\,w_1=u\,w_1$. This is the value stated in the lemma, and it is at most
$2u\,w_1$, which is the first bound of~\eqref{eq:remainder} at $w_0=0$.

Next,
$\psirem u(0,w_0)=u\,w_0-u\,w_0\ln u=u\,w_0\,(1-\ln u)$. For $u<1$ this is at most
$u\,w_0\,(1-\ln u/(1-u))$, because $-\ln u\ge0$ and $1/(1-u)\ge1$; for $u=1$ it equals $w_0\le2w_0$. This
is the second bound of~\eqref{eq:remainder} at $w_1=0$.

If $w_1=w_0>0$, then
$\psirem u(w_1,w_0)=0$ by~\eqref{eq:remlinear}, and both bounds hold.

For the two bounds we may therefore assume that $w_1,w_0>0$ and $w_1\ne w_0$. Put
\[
\zeta=\sqrt{w_0/w_1},\qquad\text{so that}\qquad w_0=\zeta^2w_1,\qquad \bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2=w_1\,(1-\zeta)^2,\qquad\zeta\ne1 .
\]

\emph{Step 3: the case $w_0\le w_1$.} Here $\zeta<1$ and $u\,w_0\le w_1$, so by~\eqref{eq:remlinear}
\begin{equation}\label{eq:quotientone}
\frac{\psirem u(w_1,w_0)}{u\,\bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2}=f(\zeta),\qquad
f(\zeta)=\frac{1-\zeta^2+2\zeta^2\ln\zeta}{(1-\zeta)^2}.
\end{equation}

We show that the function $f$ is nondecreasing on $(0,1)$ and on $(1,\infty)$ and tends to $2$ as
$\zeta\to1$. Its numerator $1-\zeta^2+2\zeta^2\ln\zeta$ has the first derivative $4\zeta\ln\zeta$ and the
second derivative $4\ln\zeta+4$. At $\zeta=1$ the numerator and its first derivative vanish and its second
derivative is $4$, while $(1-\zeta)^2$ has the second derivative $2$; so $f(\zeta)\to2$.

Differentiating
the quotient,
\[
f'(\zeta)=\frac{4\zeta\ln\zeta\,(\zeta-1)-2\,(1-\zeta^2+2\zeta^2\ln\zeta)}{(\zeta-1)^3}
=\frac{2\,(\zeta^2-1-2\zeta\ln\zeta)}{(\zeta-1)^3}.
\]
The function $\zeta^2-1-2\zeta\ln\zeta$ vanishes at $\zeta=1$ and has the derivative
$2\,(\zeta-1-\ln\zeta)\ge0$, so it has the sign of $\zeta-1$, which is also the sign of $(\zeta-1)^3$.
Hence $f'\ge0$ on $(0,1)$ and on $(1,\infty)$. Consequently $f\le2$ on $(0,1)$, and~\eqref{eq:quotientone} gives the
first bound of~\eqref{eq:remainder}.

\emph{Step 4: the case $w_0\ge w_1$ with $u<1$.} Here $\zeta>1$. We keep $u$ fixed and regard the quotient
on the left of~\eqref{eq:quotientone} as a function of $\zeta\in(1,\infty)$.

For $1<\zeta\le u^{-1/2}$ we
have $u\,w_0\le w_1$, the quotient equals $f(\zeta)$ as in Step~3, and it is nondecreasing.

For
$\zeta\ge u^{-1/2}$ we have $u\,w_0\ge w_1$, and~\eqref{eq:remcurved} with $w_0=\zeta^2w_1$ gives
\begin{equation}\label{eq:quotienttwo}
\frac{\psirem u(w_1,w_0)}{u\,\bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2}
=\frac{u\,\zeta^2\,(1-\ln u)-2+u-\ln u-2\ln\zeta}{u\,(\zeta-1)^2}.
\end{equation}
The numerator on the right has the derivative $2u\,\zeta\,(1-\ln u)-2/\zeta$ with respect to $\zeta$. The
derivative of the quotient~\eqref{eq:quotienttwo} is therefore
\[
\frac{\bigl(2u\,\zeta\,(1-\ln u)-2/\zeta\bigr)(\zeta-1)-2\,\bigl(u\,\zeta^2\,(1-\ln u)-2+u-\ln u-2\ln\zeta\bigr)}{u\,(\zeta-1)^3}
=\frac{2\,\tilde f(\zeta)}{u\,(\zeta-1)^3},
\]
where the terms $\pm\,2u\,\zeta^2(1-\ln u)$ have cancelled and
\[
\tilde f(\zeta)=1-u+\ln u+2\ln\zeta+\frac1\zeta-u\,\zeta\,(1-\ln u).
\]

The function $\tilde f$ has three properties on $[u^{-1/2},\infty)$. First,
\[
\tilde f\bigl(u^{-1/2}\bigr)=1-u+\ln u-\ln u+\sqrt u-\sqrt u\,(1-\ln u)=1-u+\sqrt u\,\ln u\ >\ 0 :
\]
the function $y\mapsto1-y^2+2y\ln y$ vanishes at $y=1$ and has the derivative $2\,(\ln y-y+1)<0$ on
$(0,1)$, so it is positive on $(0,1)$, and its value at $y=\sqrt u$ is $1-u+\sqrt u\ln u$. Second,
\[
\tilde f(1/u)=1-u+\ln u-2\ln u+u-(1-\ln u)=0 .
\]
Third, $\tilde f''(\zeta)=-2/\zeta^2+2/\zeta^3=-2\,(\zeta-1)/\zeta^3<0$, so $\tilde f$ is strictly concave.

A concave function on an interval is at least the smaller of its two values at the endpoints. On
$[u^{-1/2},1/u]$ this gives $\tilde f\ge0$. If $\tilde f(\zeta)>0$ for some $\zeta>1/u$, the same fact on
$[u^{-1/2},\zeta]$ would give $\tilde f(1/u)>0$; so $\tilde f\le0$ on $[1/u,\infty)$.

Since
$u\,(\zeta-1)^3>0$, the quotient is nondecreasing on $[u^{-1/2},1/u]$ and nonincreasing on $[1/u,\infty)$.
Together with its monotonicity on $(1,u^{-1/2}]$ and its continuity at $u^{-1/2}$, this shows that on
$(1,\infty)$ the quotient is largest at $\zeta=1/u$. By~\eqref{eq:quotienttwo} its value there is
\begin{align*}
\frac{(1-\ln u)/u-2+u+\ln u}{u\,(1/u-1)^2}
&=\frac{1-\ln u-2u+u^2+u\ln u}{(1-u)^2}\\
&=\frac{(1-u)^2-(1-u)\ln u}{(1-u)^2}=1-\frac{\ln u}{1-u}.
\end{align*}
So on $(1,\infty)$ the quotient is at most this value, which is the second bound of~\eqref{eq:remainder} for $u<1$. Equality holds when $\zeta=1/u$, that is,
when $w_0=w_1/u^2$.

\emph{Step 5: the case $w_0\ge w_1$ with $u=1$.} The function $\psirem1=\psi$ is symmetric. The first
bound, applied with the two arguments exchanged, gives
$\psi(w_1,w_0)=\psi(w_0,w_1)\le2\,(\sqrt{w_0}-\sqrt{w_1})^2$, which is the second bound with the factor
read as $2$.

\emph{Step 6: concavity in $u$.} Fix $w_1,w_0\ge0$. If $w_0=0$, then $\psirem u(w_1,0)=u\,w_1$ is linear
in $u$. If $w_1=0<w_0$, then $\psirem u(0,w_0)=u\,w_0\,(1-\ln u)$ has the second derivative $-w_0/u<0$.

Let
$w_1,w_0>0$. On the part of $(0,1]$ where $u\le w_1/w_0$, formula~\eqref{eq:remlinear} shows that
$\psirem u(w_1,w_0)$ is linear in $u$ with the slope $w_1-w_0-w_0\ln(w_1/w_0)$. On the part where
$u\ge w_1/w_0$, formula~\eqref{eq:remcurved} gives
\[
\frac{\partial}{\partial u}\,\psirem u(w_1,w_0)=w_1-\frac{w_1}{u}-w_0\ln u,\qquad
\frac{\partial^2}{\partial u^2}\,\psirem u(w_1,w_0)=\frac{w_1-u\,w_0}{u^2}\ \le\ 0 .
\]
At $u=w_1/w_0$ this first derivative equals $w_1-w_0-w_0\ln(w_1/w_0)$, the slope of the linear part. So the
derivative of $u\mapsto\psirem u(w_1,w_0)$ is continuous and nonincreasing on $(0,1]$, and the function is
concave.
\end{proof}

For the weight functions~\eqref{eq:testweights} the square roots $\sqrt{w_1}$ and $\sqrt{w_0}$ of the
two values on an edge are two values of
a function $(\xi_p(\cdot)-\tau)_+$. The next two lemmas compare the squared difference of two such
values with a relative entropy and with a squared Hellinger distance. The first is used in the proof of
Lemma~\ref{lem:scalar}, the second in Proposition~\ref{prop:onecoordinate}.

\begin{lemma}\label{lem:directed}%
For $0<p<1$ and all $v_1,v_0\in[p,1]$,
\begin{equation}\label{eq:directed}%
v_0\,\bigl(\xi_p(v_1)-\xi_p(v_0)\bigr)^2\ \le\ \Dbin{v_0}{v_1}.
\end{equation}
Here $\Dbin{v_0}{1}$ is read as $+\infty$ for $v_0<1$ and as $0$ for $v_0=1$.
The inequality remains true when both values of $\xi_p$ are replaced by $(\xi_p(\cdot)-\tau)_+$ with one
$\tau\ge0$.
\end{lemma}

\begin{proof}
\emph{Step 1: relative entropies in terms of the odds.} For $y\ge0$ put
\[
\oddsent(y)=y\ln y-(1+y)\ln(1+y),\qquad\oddsent(0)=0 .
\]
For $y>0$ we have $\oddsent'(y)=\ln\bigl(y/(1+y)\bigr)$ and
$\oddsent''(y)=1/y-1/(1+y)=1/\bigl(y\,(1+y)\bigr)$, so $\oddsent$ is convex and $\oddsent''$ is positive
and decreasing.

For $y\ge0$ and $z>0$ let
\[
\oddsent(y\mid z)=\oddsent(y)-\oddsent(z)-\oddsent'(z)\,(y-z)
\]
be the gap at $y$ between $\oddsent$ and its tangent at $z$, the Bregman divergence of the convex
function $\oddsent$ between the points $y$ and $z$; the bar separates its two arguments.

We claim that for $0<v\le1$ and $0<p<1$
\begin{equation}\label{eq:odds}
\frac{\Dbin vp}{v}=\oddsent\Bigl(\frac{1-v}{v}\,\Bigm|\,\frac{1-p}{p}\Bigr).
\end{equation}
Put $y=(1-v)/v$ and $z=(1-p)/p$. Then $1+y=1/v$, and
\[
\oddsent(y)=\frac{1-v}{v}\,\ln\frac{1-v}{v}+\frac1v\,\ln v=\ln v+\frac{1-v}{v}\,\ln(1-v),
\]
where the last term is read as $0$ at $v=1$. In the same way
$\oddsent(z)=\ln p+\frac{1-p}{p}\ln(1-p)$, and $\oddsent'(z)=\ln\bigl(z/(1+z)\bigr)=\ln(1-p)$. Hence
\begin{align*}
\oddsent(y\mid z)&=\ln\frac vp+\frac{1-v}{v}\,\ln(1-v)-\frac{1-p}{p}\,\ln(1-p)-\ln(1-p)\,\Bigl[\frac{1-v}{v}-\frac{1-p}{p}\Bigr]\\
&=\ln\frac vp+\frac{1-v}{v}\,\ln\frac{1-v}{1-p},
\end{align*}
which is $\Dbin vp/v$, because $\Dbin vp=v\ln(v/p)+(1-v)\ln\bigl((1-v)/(1-p)\bigr)$ for all $v$ and $p$
in $(0,1)$; at $v=1$ both sides of~\eqref{eq:odds} equal $\ln(1/p)$.

\emph{Step 2: two inequalities for the gaps.} We show that
\begin{align}
\sqrt{\oddsent(y\mid y'')}&\ \le\ \sqrt{\oddsent(y\mid y')}+\sqrt{\oddsent(y'\mid y'')}&&\text{for all }0<y\le y'\le y'',\label{eq:triangle}\\
\oddsent(y\mid y')&\ \le\ \oddsent(y'\mid y)&&\text{for all }0<y\le y'.\label{eq:asymmetry}
\end{align}
Let $0<y\le y'$. By Taylor's formula with integral remainder, applied at $y'$ and at $y$,
\begin{equation}\label{eq:gapintegrals}
\oddsent(y\mid y')=\int_y^{y'}(z-y)\,\oddsent''(z)\,\dd z,\qquad
\oddsent(y'\mid y)=\int_y^{y'}(y'-z)\,\oddsent''(z)\,\dd z .
\end{equation}

To prove~\eqref{eq:asymmetry} we subtract the two integrals, and then substitute $z\mapsto y+y'-z$ on the upper half of the interval, which
changes the sign of the factor $y+y'-2z$:
\begin{align*}
\oddsent(y'\mid y)-\oddsent(y\mid y')&=\int_y^{y'}(y+y'-2z)\,\oddsent''(z)\,\dd z\\*
&=\int_y^{(y+y')/2}(y+y'-2z)\,\bigl[\oddsent''(z)-\oddsent''(y+y'-z)\bigr]\,\dd z .
\end{align*}
On the lower half $y+y'-2z\ge0$ and $z\le y+y'-z$, so the
bracket is nonnegative because $\oddsent''$ is decreasing. The integral is therefore nonnegative.

To prove~\eqref{eq:triangle} let also $y''\ge y'$. We expand the three gaps. The values $\oddsent(y)$, $\oddsent(y')$ and
$\oddsent(y'')$ cancel, and
\begin{align}
\oddsent(y\mid y'')-\oddsent(y\mid y')-\oddsent(y'\mid y'')
&=-\oddsent'(y'')\,(y-y'')+\oddsent'(y')\,(y-y')+\oddsent'(y'')\,(y'-y'')\notag\\
&=(y'-y)\,\bigl(\oddsent'(y'')-\oddsent'(y')\bigr).\label{eq:threepoint}
\end{align}

We bound the two subtracted gaps on the left from below. Since $\oddsent''(z)\ge\oddsent''(y')$ on
$[y,y']$, the first formula of~\eqref{eq:gapintegrals} gives
\[
\oddsent(y\mid y')\ \ge\ \oddsent''(y')\int_y^{y'}(z-y)\,\dd z=\tfrac12\,\oddsent''(y')\,(y'-y)^2 .
\]

For the other gap we claim that
\[
\oddsent(y'\mid y'')\ \ge\ \frac{\bigl(\oddsent'(y'')-\oddsent'(y')\bigr)^2}{2\,\oddsent''(y')} .
\]
Both sides vanish at $y''=y'$. The derivative of the left side with respect to $y''$ is
$-\oddsent'(y'')-\oddsent''(y'')\,(y'-y'')+\oddsent'(y'')=\oddsent''(y'')\,(y''-y')$. The derivative of the
right side is $\bigl(\oddsent'(y'')-\oddsent'(y')\bigr)\,\oddsent''(y'')/\oddsent''(y')$, and
$\oddsent'(y'')-\oddsent'(y')\le(y''-y')\,\oddsent''(y')$ because $\oddsent''\le\oddsent''(y')$ on
$[y',y'']$. So the derivative of the right side is at most that of the left side, and the claim follows.

The product of the two lower bounds is
$\oddsent(y\mid y')\,\oddsent(y'\mid y'')\ge\tfrac14\,(y'-y)^2\,(\oddsent'(y'')-\oddsent'(y'))^2$.
Hence
\begin{align*}
\oddsent(y\mid y'')&\by{\eqref{eq:threepoint}}{=}\oddsent(y\mid y')+\oddsent(y'\mid y'')+(y'-y)\,\bigl(\oddsent'(y'')-\oddsent'(y')\bigr)\\
&\ \le\ \oddsent(y\mid y')+\oddsent(y'\mid y'')+2\sqrt{\oddsent(y\mid y')\,\oddsent(y'\mid y'')}
=\Bigl(\sqrt{\oddsent(y\mid y')}+\sqrt{\oddsent(y'\mid y'')}\Bigr)^2 ,
\end{align*}
which is~\eqref{eq:triangle}.

\emph{Step 3: the inequality for $v_1,v_0\in[p,1)$.} Write $v_1\vee v_0$ and $v_1\wedge v_0$ for the
larger and the smaller of the two numbers, and put
\[
y=\frac{1-v_1\vee v_0}{v_1\vee v_0},\qquad y'=\frac{1-v_1\wedge v_0}{v_1\wedge v_0},\qquad y''=\frac{1-p}{p}.
\]
Then $0<y\le y'\le y''$, because $p\le v_1\wedge v_0\le v_1\vee v_0<1$.

By~\eqref{eq:odds},
$\xi_p(v_1\vee v_0)^2=\oddsent(y\mid y'')$ and $\xi_p(v_1\wedge v_0)^2=\oddsent(y'\mid y'')$, and
$\xi_p(v_1\vee v_0)\ge\xi_p(v_1\wedge v_0)$ by Lemma~\ref{lem:xi}. So~\eqref{eq:triangle} gives
\[
\bigl\lvert\xi_p(v_1)-\xi_p(v_0)\bigr\rvert=\sqrt{\oddsent(y\mid y'')}-\sqrt{\oddsent(y'\mid y'')}\ \le\ \sqrt{\oddsent(y\mid y')} .
\]
By~\eqref{eq:odds} with $v_1\vee v_0$ and $v_1\wedge v_0$ in the places of $v$ and $p$, this reads
\begin{equation}\label{eq:directedsym}
\bigl(\xi_p(v_1)-\xi_p(v_0)\bigr)^2\ \le\ \oddsent(y\mid y')=\frac{\Dbin{v_1\vee v_0}{v_1\wedge v_0}}{v_1\vee v_0}.
\end{equation}
If $v_0\ge v_1$, the right side is $\Dbin{v_0}{v_1}/v_0$. If $v_0<v_1$, then $y$ is formed with $v_1$ and
$y'$ with $v_0$, and by~\eqref{eq:asymmetry} and~\eqref{eq:odds}
\[
\oddsent(y\mid y')\ \by{\eqref{eq:asymmetry}}{\le}\ \oddsent(y'\mid y)\by{\eqref{eq:odds}}{=}\frac{\Dbin{v_0}{v_1}}{v_0}.
\]
In both cases~\eqref{eq:directed} follows from~\eqref{eq:directedsym}.

\emph{Step 4: the endpoint $1$.} If $v_1=1>v_0$, the right side of~\eqref{eq:directed} is $+\infty$. If
$v_1=v_0=1$, both sides vanish. If $v_0=1>v_1$, we let $v_0$ tend to $1$ in~\eqref{eq:directed}: the left
side is continuous in $v_0$ by Lemma~\ref{lem:xi}, and
$\Dbin{v_0}{v_1}=v_0\ln(v_0/v_1)+(1-v_0)\ln\bigl((1-v_0)/(1-v_1)\bigr)$ tends to
$\ln(1/v_1)=\Dbin1{v_1}$.

\emph{Step 5: clipping.} For $\tau\ge0$ and real numbers $y,z$ we have
$\lvert(y-\tau)_+-(z-\tau)_+\rvert\le\lvert y-z\rvert$. Replacing $\xi_p(v_1)$ and $\xi_p(v_0)$ by
$(\xi_p(v_1)-\tau)_+$ and $(\xi_p(v_0)-\tau)_+$ therefore does not increase the left side
of~\eqref{eq:directed}.
\end{proof}

\begin{lemma}\label{lem:hellinger}%
For $0<p<1$ and all $v_1,v_0\in[p,1]$,
\begin{equation}\label{eq:hellinger}%
\sqrt{v_1v_0}\,\bigl(\xi_p(v_1)-\xi_p(v_0)\bigr)^2\ \le\ 2\Bigl[\bigl(\sqrt{v_1}-\sqrt{v_0}\bigr)^2+\bigl(\sqrt{1-v_1}-\sqrt{1-v_0}\bigr)^2\Bigr].
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: a change of variable.} Every $v\in(0,1]$ is of the form $v=1/\cosh^2y$ with exactly one
$y\ge0$, and then
\[
\sqrt{1-v}=\tanh y,\qquad \frac{\dd v}{\dd y}=-\frac{2\sinh y}{\cosh^3y}=-2\,v\,\sqrt{1-v}.
\]

The values $v\in[p,1]$ correspond to a closed interval of values $y$ that starts at $0$. On this interval
the function $y\mapsto\xi_p(1/\cosh^2y)$ is continuous, and at the interior points, where $p<v<1$, the
chain rule and Lemma~\ref{lem:xi} bound its derivative:
\[
\Bigl\lvert\frac{\dd}{\dd y}\,\xi_p\bigl(1/\cosh^2y\bigr)\Bigr\rvert=\xi_p'(v)\cdot2\,v\,\sqrt{1-v}\ \le\ \sqrt2 .
\]
Hence, for $v_1=1/\cosh^2y$ and $v_0=1/\cosh^2z$ in $[p,1]$, with $y,z\ge0$,
\begin{equation}\label{eq:lipschitz}
\bigl(\xi_p(v_1)-\xi_p(v_0)\bigr)^2\ \le\ 2\,(y-z)^2 .
\end{equation}

\emph{Step 2: the right side of~\eqref{eq:hellinger}.} Expanding the two squares and inserting
$\sqrt{v_1v_0}=1/(\cosh y\cosh z)$ and $\sqrt{(1-v_1)(1-v_0)}=\tanh y\tanh z$,
\begin{align*}
\bigl(\sqrt{v_1}-\sqrt{v_0}\bigr)^2+\bigl(\sqrt{1-v_1}-\sqrt{1-v_0}\bigr)^2
&=2-2\sqrt{v_1v_0}-2\sqrt{(1-v_1)(1-v_0)}\\
&=2-\frac{2\,(1+\sinh y\sinh z)}{\cosh y\cosh z}\\
&=2\sqrt{v_1v_0}\,\bigl(\cosh y\cosh z-\sinh y\sinh z-1\bigr)\\
&=2\sqrt{v_1v_0}\,\bigl(\cosh(y-z)-1\bigr).
\end{align*}

Since $\cosh(y-z)-1\ge(y-z)^2/2$, the sum of the two squares is at least $\sqrt{v_1v_0}\,(y-z)^2$.
With~\eqref{eq:lipschitz},
\[
\sqrt{v_1v_0}\,\bigl(\xi_p(v_1)-\xi_p(v_0)\bigr)^2\ \le\ 2\sqrt{v_1v_0}\,(y-z)^2
\ \le\ 2\Bigl[\bigl(\sqrt{v_1}-\sqrt{v_0}\bigr)^2+\bigl(\sqrt{1-v_1}-\sqrt{1-v_0}\bigr)^2\Bigr].\qedhere
\]
\end{proof}

We add the inequalities~\eqref{eq:weights} for the weight functions $w^{(i)}$, and the result, Proposition~\ref{prop:onecoordinate}, is stated with the following notation. For a nonnegative function $f$
on the cube of the free coordinates put
\[
\Epsi(f)=\sum_ip_i\,\E_{-i}\,\psi(f_1,f_0),\qquad \EHel(f)=\sum_ip_i\,\E_{-i}\bigl(\sqrt{f_1}-\sqrt{f_0}\bigr)^2,
\]
with the sections in direction $i$, and $\Epsi(P)=\Epsi(g)$, $\EHel(P)=\EHel(g)$. These are the two
parts of the energy that come from $\psi$ and from $(\sqrt y-\sqrt z)^2$, so that $E=\Epsi+a\,\EHel$.

\begin{proposition}\label{prop:onecoordinate}%
For every order $\prec$ of the free coordinates,
\begin{equation}\label{eq:onecoordinate}
\bigl[t(L-12\ln L)-(1+a)\bigr]\,\Wtot\ \le\ 2a\,\EHel(P)+\sum_i\sum_{j\prec i}p_j\,\E_{-j}\Bigl[g_1\,\psirem u\bigl(w^{(i)}_1,w^{(i)}_0\bigr)\Bigr],
\end{equation}
where in the term $(i,j)$ the sections are in direction $j$ and $u=g_0/g_1$.
\end{proposition}

\begin{proof}
\emph{Step 1: the left sides of~\eqref{eq:weights}.} Let $i$ be a free coordinate with $\E_Pw^{(i)}>0$,
and $\tilde P=w^{(i)}P/\E_Pw^{(i)}$. Since $\E_P[w^{(i)}\ln g]=\E_P[w^{(i)}]\,\E_{\tilde P}\ln g$,
Lemma~\ref{lem:weights} and Lemma~\ref{lem:gain} give
\[
t\,(L-12\ln L)\,\E_Pw^{(i)}\by{Lemma~\ref{lem:gain}}{\le}t\,\E_P[w^{(i)}]\,\bigl(\Phi(\tilde P)-\E_{\tilde P}\ln g\bigr)
\by{\eqref{eq:weights}}{\le}E\bigl(w^{(i)}g\bigr)-E'_P\bigl[w^{(i)}g\bigr].
\]
If $\E_Pw^{(i)}=0$, the weight function $w^{(i)}$ vanishes identically and the two outer members are zero. Summing
over $i$,
\begin{equation}\label{eq:sumweights}
t\,(L-12\ln L)\,\Wtot\ \le\ \sum_i\Bigl(E\bigl(w^{(i)}g\bigr)-E'_P\bigl[w^{(i)}g\bigr]\Bigr).
\end{equation}

\emph{Step 2: the right sides, edge by edge.} By~\eqref{eq:integrand}, applied to each $w^{(i)}$, the right
side of~\eqref{eq:sumweights} is
\begin{equation}\label{eq:doublesum}
\sum_i\sum_jp_j\,\E_{-j}\Bigl[g_1\,\psirem u\bigl(w^{(i)}_1,w^{(i)}_0\bigr)+a\,\sqrt{g_1g_0}\,\Bigl(\sqrt{w^{(i)}_1}-\sqrt{w^{(i)}_0}\Bigr)^2\Bigr],
\end{equation}
where in the term $(i,j)$ the sections are in direction $j$ and $u=g_0/g_1$.

\emph{Step 3: the terms with $j\succ i$ vanish.} The weight function $w^{(i)}$ depends only on the coordinate $i$
and on the coordinates before $i$. For $j\succ i$ its two sections in direction $j$ are therefore equal.
For equal sections the second term in~\eqref{eq:doublesum} is zero, and $\psirem u(w_1,w_1)=0$: for
$w_1>0$ by~\eqref{eq:remlinear}, and $\psirem u(0,0)=0$.

\emph{Step 4: the terms with $j=i$ add up to at most $(1+a)\,\Wtot$.} In direction $i$ the sections of
$w^{(i)}$ are $w^{(i)}_0=0$ and $w^{(i)}_1=(\xi_{p_i}(v_i)-\tau_i)_+^2$. By Lemma~\ref{lem:remainder},
$\psirem u(w^{(i)}_1,0)=u\,w^{(i)}_1$, and $g_1u=g_0$. The integrand of the term $(i,i)$
in~\eqref{eq:doublesum} is therefore
\[
g_0\,w^{(i)}_1+a\,\sqrt{g_1g_0}\,w^{(i)}_1\ \le\ (1+a)\,g_1\,w^{(i)}_1,
\]
because $g_0\le g_1$.

Since $w^{(i)}$ vanishes where the coordinate $i$ is absent,
\[
p_i\,\E_{-i}\bigl[g_1\,w^{(i)}_1\bigr]=\E_{\mup}\bigl[g\,w^{(i)}\bigr]=\E_Pw^{(i)} .
\]
So the term $(i,i)$ is at most $(1+a)\,\E_Pw^{(i)}$, and the sum of these terms over $i$ is at most
$(1+a)\,\Wtot$.

\emph{Step 5: the terms with the Hellinger factor and $j\prec i$ add up to at most $2a\,\EHel(P)$.} Fix a
free coordinate $j$ and let $g_1,g_0$ be the sections of $g$ in direction $j$. We show that
\begin{equation}\label{eq:hellingersum}%
\sum_{i\succ j}\E_{-j}\Bigl[\sqrt{g_1g_0}\,\Bigl(\sqrt{w^{(i)}_1}-\sqrt{w^{(i)}_0}\Bigr)^2\Bigr]\ \le\ 2\,\E_{-j}\bigl(\sqrt{g_1}-\sqrt{g_0}\bigr)^2 .
\end{equation}
Multiplying~\eqref{eq:hellingersum} by $a\,p_j$ and summing over $j$ then gives the bound $2a\,\EHel(P)$.

Let $i$ be a free coordinate other than $j$, let $T$ be a set of free coordinates that contains
neither $i$ nor $j$, and let $\sigma\in\cube T$. The averages $\langle g_1\rangle_{T\cup\{i\}}$ and $\langle g_0\rangle_{T\cup\{i\}}$
are functions of $\sigma$ and of the coordinate $x_i$, and
\begin{equation}\label{eq:spliti}
\langle g_1\rangle_T(\sigma)=p_i\,\langle g_1\rangle_{T\cup\{i\}}(\sigma,1)+r_i\,\langle g_1\rangle_{T\cup\{i\}}(\sigma,0),
\end{equation}
and the same with $g_0$.

Let $v_1$ and $v_0$ be the conditional probabilities under $P$ that $X_i=1$,
given that the coordinates of $T$ form the configuration $\sigma$ and that $X_j=1$, respectively
$X_j=0$.

The subscripts $1$ and $0$ of $v_1$ and $v_0$ refer to the value of $X_j$, as for the sections of a function in
direction $j$. They cannot be taken for the index of a coordinate, as in $v_i$, because in
Sections~\ref{sec:splitting} to~\ref{sec:scalar} a coordinate is always named by a letter.

By~\eqref{eq:marginal}, applied to the sets $T\cup\{i,j\}$ and $T\cup\{j\}$,
\begin{equation}\label{eq:branches}
v_1=\frac{p_i\,\langle g_1\rangle_{T\cup\{i\}}(\sigma,1)}{\langle g_1\rangle_T(\sigma)},\qquad
v_0=\frac{p_i\,\langle g_0\rangle_{T\cup\{i\}}(\sigma,1)}{\langle g_0\rangle_T(\sigma)} .
\end{equation}

The identity~\eqref{eq:spliti} and the formulas~\eqref{eq:branches} hold for every set $T$ of free
coordinates that contains neither $i$ nor $j$, and Section~\ref{sec:pairing} uses them in this generality.

Now let $i\succ j$, and let $T$ be the set of the coordinates before $i$ other than $j$. Then $v_1$ and
$v_0$ are the two values of $v_i$ at the configurations of the coordinates before $i$ that consist of
$\sigma$ and of $X_j=1$, respectively $X_j=0$. So $v_1,v_0\in[p_i,1)$ by~\eqref{eq:forecastrange}, and the
sections of $w^{(i)}$ in direction $j$ are
\[
w^{(i)}_1=X_i\,\bigl(\xi_{p_i}(v_1)-\tau_i\bigr)_+^2,\qquad w^{(i)}_0=X_i\,\bigl(\xi_{p_i}(v_0)-\tau_i\bigr)_+^2 .
\]
They depend on $\sigma$ and $x_i$ only, and they vanish for $x_i=0$.

Taking the mean over the coordinates
after $i$ first, we get
\begin{multline}\label{eq:hellcost}
\E_{-j}\Bigl[\sqrt{g_1g_0}\,\Bigl(\sqrt{w^{(i)}_1}-\sqrt{w^{(i)}_0}\Bigr)^2\Bigr]\\
=\sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,\bigl\langle\sqrt{g_1g_0}\bigr\rangle_{T\cup\{i\}}(\sigma,1)\,
\Bigl[\bigl(\xi_{p_i}(v_1)-\tau_i\bigr)_+-\bigl(\xi_{p_i}(v_0)-\tau_i\bigr)_+\Bigr]^2 .
\end{multline}

By the inequality of Cauchy and Schwarz for the mean over
the coordinates after $i$, and then by~\eqref{eq:branches},
\[
p_i\,\bigl\langle\sqrt{g_1g_0}\bigr\rangle_{T\cup\{i\}}(\sigma,1)
\ \le\ \sqrt{p_i\langle g_1\rangle_{T\cup\{i\}}(\sigma,1)\cdot p_i\langle g_0\rangle_{T\cup\{i\}}(\sigma,1)}
=\sqrt{\langle g_1\rangle_T(\sigma)\,\langle g_0\rangle_T(\sigma)}\ \sqrt{v_1v_0}.
\]

The subtraction of the common threshold $\tau_i$ followed by the positive part does not increase
distances, so the squared bracket in~\eqref{eq:hellcost} is at most $(\xi_{p_i}(v_1)-\xi_{p_i}(v_0))^2$.

Finally Lemma~\ref{lem:hellinger} with $p=p_i$ bounds $\sqrt{v_1v_0}\,(\xi_{p_i}(v_1)-\xi_{p_i}(v_0))^2$.
Together, the term of $\sigma$ in~\eqref{eq:hellcost} is at most
\begin{equation}\label{eq:hellterm}
2\,\mup(\sigma)\,\sqrt{\langle g_1\rangle_T\,\langle g_0\rangle_T}\,
\Bigl[\bigl(\sqrt{v_1}-\sqrt{v_0}\bigr)^2+\bigl(\sqrt{1-v_1}-\sqrt{1-v_0}\bigr)^2\Bigr],
\end{equation}
with the averages evaluated at $\sigma$.

The bracket in~\eqref{eq:hellterm} equals $2-2\sqrt{v_1v_0}-2\sqrt{(1-v_1)(1-v_0)}$.
By~\eqref{eq:branches} and~\eqref{eq:spliti}, $(1-v_1)\,\langle g_1\rangle_T=r_i\,\langle g_1\rangle_{T\cup\{i\}}(\sigma,0)$,
and the same with $g_0$ and $v_0$. Hence
\begin{align*}
\sqrt{\langle g_1\rangle_T\,\langle g_0\rangle_T}\ \sqrt{v_1v_0}&=p_i\,\sqrt{\langle g_1\rangle_{T\cup\{i\}}(\sigma,1)\,\langle g_0\rangle_{T\cup\{i\}}(\sigma,1)},\\
\sqrt{\langle g_1\rangle_T\,\langle g_0\rangle_T}\ \sqrt{(1-v_1)(1-v_0)}&=r_i\,\sqrt{\langle g_1\rangle_{T\cup\{i\}}(\sigma,0)\,\langle g_0\rangle_{T\cup\{i\}}(\sigma,0)} .
\end{align*}
The two right sides, added and summed over $\sigma$ with the probabilities $\mup(\sigma)$, give the mean of
$\sqrt{\langle g_1\rangle_{T\cup\{i\}}\langle g_0\rangle_{T\cup\{i\}}}$ over the coordinates of
$T\cup\{i\}$.

Summing~\eqref{eq:hellterm} over $\sigma$ therefore gives
\begin{equation}\label{eq:hellstep}
\E_{-j}\Bigl[\sqrt{g_1g_0}\,\Bigl(\sqrt{w^{(i)}_1}-\sqrt{w^{(i)}_0}\Bigr)^2\Bigr]\ \le\
4\,\Bigl[\E_{-j}\sqrt{\langle g_1\rangle_T\langle g_0\rangle_T}-\E_{-j}\sqrt{\langle g_1\rangle_{T\cup\{i\}}\langle g_0\rangle_{T\cup\{i\}}}\Bigr],
\end{equation}
where the factor $4$ is the product of the factor $2$ in~\eqref{eq:hellterm} and the factor $2$ common to
the three terms $2-2\sqrt{v_1v_0}-2\sqrt{(1-v_1)(1-v_0)}$ of the bracket in~\eqref{eq:hellterm}.

The right side of~\eqref{eq:hellstep} is twice an increase of a squared Hellinger distance, by the following identity. For every set $T'$ of
free coordinates other than $j$,
\[
\E_{-j}\Bigl(\sqrt{\langle g_1\rangle_{T'}}-\sqrt{\langle g_0\rangle_{T'}}\Bigr)^2
=\E_{-j}\,g_1+\E_{-j}\,g_0-2\,\E_{-j}\sqrt{\langle g_1\rangle_{T'}\langle g_0\rangle_{T'}},
\]
because $\E_{-j}\langle g_1\rangle_{T'}=\E_{-j}\,g_1$ and likewise for $g_0$. The left side is the squared
Hellinger distance between the measures $g_1\mup$ and $g_0\mup$ restricted to the coordinates of $T'$.

The
first two terms on the right do not depend on $T'$, so~\eqref{eq:hellstep} reads
\begin{multline}\label{eq:hellincrease}
\E_{-j}\Bigl[\sqrt{g_1g_0}\,\Bigl(\sqrt{w^{(i)}_1}-\sqrt{w^{(i)}_0}\Bigr)^2\Bigr]\\
\le\ 2\,\Bigl[\E_{-j}\Bigl(\sqrt{\langle g_1\rangle_{T\cup\{i\}}}-\sqrt{\langle g_0\rangle_{T\cup\{i\}}}\Bigr)^2
-\E_{-j}\Bigl(\sqrt{\langle g_1\rangle_T}-\sqrt{\langle g_0\rangle_T}\Bigr)^2\Bigr].
\end{multline}

Now let $i_1\prec i_2\prec\cdots$ be the coordinates after $j$ in their order, let $T_0$ be the set of the
coordinates before $j$, and $T_k=T_0\cup\{i_1,\dots,i_k\}$. For $i=i_k$ the set of the coordinates before
$i$ other than $j$ is $T_{k-1}$, and $T_{k-1}\cup\{i_k\}=T_k$. The sum of~\eqref{eq:hellincrease} over
$i\succ j$ therefore telescopes.

The last of the sets $T_k$ consists of all the free coordinates other
than $j$, and for this set $\langle g_1\rangle_{T_k}=g_1$ and $\langle g_0\rangle_{T_k}=g_0$. Hence
\[
\sum_{i\succ j}\E_{-j}\Bigl[\sqrt{g_1g_0}\,\Bigl(\sqrt{w^{(i)}_1}-\sqrt{w^{(i)}_0}\Bigr)^2\Bigr]\ \le\
2\,\E_{-j}\bigl(\sqrt{g_1}-\sqrt{g_0}\bigr)^2-2\,\E_{-j}\Bigl(\sqrt{\langle g_1\rangle_{T_0}}-\sqrt{\langle g_0\rangle_{T_0}}\Bigr)^2 ,
\]
and the subtracted term is nonnegative. This proves~\eqref{eq:hellingersum}.

\emph{Step 6: the inequality~\eqref{eq:onecoordinate}.} By Steps~2 to~5, the right side of~\eqref{eq:sumweights} is at most
\[
(1+a)\,\Wtot+2a\,\EHel(P)+\sum_i\sum_{j\prec i}p_j\,\E_{-j}\Bigl[g_1\,\psirem u\bigl(w^{(i)}_1,w^{(i)}_0\bigr)\Bigr].
\]
Moving $(1+a)\,\Wtot$ to the left side of~\eqref{eq:sumweights} gives~\eqref{eq:onecoordinate}.
\end{proof}
\section{Averaging over orders and the end of the proof for small biases}\label{sec:pairing}

The sum on the right of~\eqref{eq:onecoordinate} runs over the pairs $j\prec i$. In the term $(i,j)$ the
weight function of the coordinate $i$ is evaluated on the $j$-edges; we call $i$ the \emph{tested}
coordinate and $j$ the \emph{hidden} coordinate of the term.

The terms are bounded two at a time: the term
$(i,j)$ of an order is added to the term $(j,i)$ of the order in which $i$ and $j$ have exchanged their
places. For the sum of the two terms, the bound is the scalar inequality, Lemma~\ref{lem:scalar}.

The
bounds for all pairs and all orders add up to an estimate for the mean over the orders
of the total $\Wtot$ of the weight functions, Proposition~\ref{prop:summation}, and the proof of
Proposition~\ref{prop:small}(i) ends with this estimate.

The notation and the standing assumptions are those of Section~\ref{sec:onecoordinate}. The number
$L\ge1024$ is fixed, with the numbers $\gamma=\ee^{-L}$, $a=1/L$, $\rho=L^{-2}$ and $s=(L-20\ln L)/2$
of~\eqref{eq:parameters} and with $t=1-a$ and $\eta=s\gamma$.

The biases $p_i$ are smaller than the number
$p_0(L)=\min\bigl(1/2,p_*(\rho)\bigr)$ of Proposition~\ref{prop:small}, where $p_*(\rho)$ is the number that
Lemma~\ref{lem:scalar} gives for $\eps=\rho$; we write $r_i=1-p_i$, and $q_i=q_i(\rho)$ are the
raised biases, where $q_i(u)=p_i+u\,p_ir_i$ as in Section~\ref{sec:splitting}.

The function $h$ is the positive test at the biases $q$ that enters the number~\eqref{eq:objective}
assigned to a pair, and $(J,P)$ is a pair at which this number is largest, with the properties of
Lemma~\ref{lem:maximizer} and with $J\ne[n]$.

The free coordinates are the coordinates outside $J$, and
$g$ is the density of $P$ with respect to $\mup$ on the cube of the free coordinates; it is positive by
Lemma~\ref{lem:positive} and increasing by Lemma~\ref{lem:increasing}.

For a set $T$ of free coordinates
and a configuration $\sigma\in\cube T$, the number $\mup(\sigma)$ is the probability of $\sigma$ under
$\mup$, and $\langle f\rangle_T(\sigma)$ is the mean of a function $f$ under $\mup$ over the coordinates
outside $T$, with the coordinates of $T$ held equal to $\sigma$; both are defined
before~\eqref{eq:marginal}.

For an order $\prec$ of the free coordinates, $v_i$ is the conditional probability under $P$ that
$X_i=1$, given the configuration $X_{\prec i}$ of the coordinates before $i$. The conditional probability $v_i$ is given
by~\eqref{eq:forecast}, and $p_i\le v_i<1$ by~\eqref{eq:forecastrange}.

The function
$\xi_p(v)=\sqrt{\Dbin vp/v}$, in which $\Dbin vp$ is the relative entropy of the bias $v$ with respect to
the bias $p$, is defined before Lemma~\ref{lem:xi}; by that lemma it is increasing on $[p,1]$, with
$\xi_p(p)=0$.

The threshold of the coordinate $i$ is $\tau_i=\xi_{p_i}(\qclip i)$, where
$\qclip i=p_i+\rho^2\,p_ir_i$ is the value at $u=\rho^2$ of the function $q_i(u)$. The
weight function of the coordinate $i$ and the total of the weight functions are
$w^{(i)}=X_i\,(\xi_{p_i}(v_i)-\tau_i)_+^2$ and $\Wtot=\sum_i\E_Pw^{(i)}$, as in~\eqref{eq:testweights}.

The edge remainder $\psirem u(w_1,w_0)$, a function of a ratio $0<u\le1$ and of two numbers
$w_1,w_0\ge0$, is defined in~\eqref{eq:psirem}.

The energy is $E=\Epsi+a\,\EHel$, where the two parts
$\Epsi$ and $\EHel$, defined before Proposition~\ref{prop:onecoordinate}, are formed with $\psi$ and with
$(\sqrt y-\sqrt z)^2$.

The inequality~\eqref{eq:onecoordinate} of Proposition~\ref{prop:onecoordinate} is the starting point.
The identity~\eqref{eq:spliti} and the formulas~\eqref{eq:branches} are used with it. The identity relates the averages of a section of $g$ over the coordinates outside a set $T$ and outside $T\cup\{i\}$. The formulas give the conditional probabilities of a
coordinate $i$ when a configuration of $T$ and the value of a second coordinate are given.

For the scalar inequality, Lemma~\ref{lem:scalar}, put
\begin{equation}\label{eq:potentials}%
\Psi(y)=\ee^y-1-y,\qquad \Uzero(y)=2\Psi(y)-\frac{y^3}{75},\qquad U_\eps=\Uzero+\eps\Psi,\qquad \Usharp=U''-U',
\end{equation}
where $\eps>0$ and $U$ is any twice differentiable function on $[0,\infty)$. The formulas for $\Psi$,
$\Uzero$ and $U_\eps$ define these three functions for all real $y$.

The function $\Psi$ and
the function $\psi$ of Definition~\ref{def:energy} are related by $\psi(y,z)=z\,\Psi\bigl(\ln(y/z)\bigr)$
for $y\ge z>0$; the computation is~\eqref{eq:potentialPsi}.

The functions of~\eqref{eq:potentials} have the
following properties:
\begin{equation}\label{eq:Ubounds}
\begin{gathered}
\Uzero^\sharp(y)=2+\frac2{25}\Bigl(\frac{y^2}2-y\Bigr)\ \ge\ 1.96\qquad\text{for all real }y,\\
1.96\,\Psi(y)\ \le\ \Uzero(y)\ \le\ 2\,\Psi(y)\qquad\text{for }y\ge0 .
\end{gathered}
\end{equation}
For the first, $\Uzero'(y)=2(\ee^y-1)-y^2/25$ and $\Uzero''(y)=2\ee^y-2y/25$, so
$\Uzero^\sharp(y)=2-2y/25+y^2/25$; and $y^2/2-y\ge-1/2$, with equality at $y=1$, so
$\Uzero^\sharp\ge2-1/25=1.96$.

The upper bound for $\Uzero$ holds because $y^3\ge0$ for $y\ge0$. For the
lower bound put $f=\Uzero-1.96\,\Psi$. Since $\Psi''-\Psi'=1$, we have $f''-f'=\Uzero^\sharp-1.96\ge0$,
that is, $(\ee^{-y}f'(y))'=\ee^{-y}\,(f''(y)-f'(y))\ge0$. As $f'(0)=0$, this inequality gives $f'\ge0$ on
$[0,\infty)$, and $f(0)=0$ then gives $f\ge0$ there.

By~\eqref{eq:Ubounds}, for every $\eps>0$,
\begin{equation}\label{eq:Uepsbounds}
0\ \le\ (1.96+\eps)\,\Psi(y)\ \le\ U_\eps(y)\ \le\ (2+\eps)\,\Psi(y)\qquad(y\ge0).
\end{equation}

The cubic term $-y^3/75$ of $\Uzero$ makes $\Uzero^\sharp(y)=2+\frac2{25}\bigl(\frac{y^2}2-y\bigr)$ grow
quadratically in $y$. The proof of Lemma~\ref{lem:scalar} in Section~\ref{sec:scalar} uses this growth in
Lemma~\ref{lem:diagonal}, which compares the two sides of the limiting inequality~\eqref{eq:pairpos}
at two equal arguments, and in Lemma~\ref{lem:onesided}, where an argument is large.

For $0<p<1$ and real $y$ let
\[
\tilt p(y)=\frac{p\,\ee^y}{1-p+p\,\ee^y}
\]
be the bias $p$ tilted by $y$; it is the number $v\in(0,1)$ with $\ln\bigl(v\,(1-p)/(p\,(1-v))\bigr)=y$. For
$y\ge0$ it lies in $[p,1)$, and we put $\xihat p(y)=\xi_p(\tilt p(y))$.

For $0<p<1$, real numbers
$y_i,y_j\ge0$ and $d\le\min(y_i,y_j)$, and a threshold $\tau\ge0$ put
\begin{equation}\label{eq:scalarobjects}%
\begin{gathered}
v_0=\tilt p(y_i),\qquad v_1=\tilt p(y_i-d),\qquad \dtil=-\ln\bigl(1-v_0+v_0\,\ee^{-d}\bigr),\\
w_1=\bigl(\xihat p(y_i-d)-\tau\bigr)_+^2,\qquad w_0=\bigl(\xihat p(y_i)-\tau\bigr)_+^2,\\
\Cost_p(y_i,y_j,d)=\ee^{y_j-d}\,\psirem u(w_1,w_0)\ \text{ at }u=\ee^{d-y_j},\\
\Gain_{p,U}(y_i,y_j,d)=U(y_j-d)+\frac{1-v_0}{v_0}\,U(y_j)-\frac1{v_0}\,U(y_j-\dtil).
\end{gathered}
\end{equation}
Here $\psirem u$ is the edge remainder~\eqref{eq:psirem}, and $y_i$, $y_j$ and $d$ are real variables; their
indices refer to the two coordinates to which they are applied in~\eqref{eq:fourvalues}, a tested coordinate $i$
and a hidden coordinate $j$.

The numbers $v_0$ and $v_1$ stand for the conditional probabilities of the tested
coordinate when the hidden coordinate is absent and present, and $w_0$ and $w_1$ for the corresponding values of
the weight function of the tested coordinate.

The function $\Cost_p$ is a bound for
the term of the tested coordinate on the edges of the hidden one in~\eqref{eq:onecoordinate}, and $\Gain_{p,U}$ is the increase of a
potential of the hidden coordinate; Lemmas~\ref{lem:cost} and~\ref{lem:potential} make this precise.
We call $\Cost_p$ the \emph{cost} and $\Gain_{p,U}$ the \emph{gain}.

The function $\Cost_p$ depends on the threshold $\tau$ as well, through $w_1$ and $w_0$, and the statements
in which it occurs name the threshold.

The objects of~\eqref{eq:scalarobjects} are well defined. Since $y_i-d\ge0$, the number $v_1$ lies in $[p,1)$ and
$\xihat p(y_i-d)$ is defined. Since $d\le y_j$, the ratio $u=\ee^{d-y_j}$ lies in $(0,1]$. The number
$\ee^{-\dtil}$ is the mean of $1$ and $\ee^{-d}$ with the coefficients $1-v_0$ and $v_0$, so $\dtil$ lies between
$0$ and $d$; hence $y_j-\dtil\ge\min(y_j,y_j-d)\ge0$, and the three arguments of $U$ in $\Gain_{p,U}$ are
nonnegative.

Inserting $v_0=\tilt p(y_i)$ and $1-v_0=(1-p)/(1-p+p\,\ee^{y_i})$ in the definition of
$\dtil$, and comparing with $v_1=\tilt p(y_i-d)$, we get
\begin{equation}\label{eq:dtil}
\ee^{-\dtil}=\frac{1-p+p\,\ee^{y_i-d}}{1-p+p\,\ee^{y_i}},\qquad
\frac{v_0}{v_1}=\ee^{d-\dtil},\qquad \frac{1-v_0}{1-v_1}=\ee^{-\dtil}.
\end{equation}

For $U=\Psi$ the function $\Gain_{p,U}$ is a relative entropy and does not depend on $y_j$:
\begin{equation}\label{eq:gainPsi}
\Gain_{p,\Psi}(y_i,y_j,d)=d-\frac{\dtil}{v_0}=\frac{\Dbin{v_0}{v_1}}{v_0}.
\end{equation}

To see the first equality, insert $\Psi(y)=\ee^y-1-y$ in the definition of $\Gain_{p,\Psi}$ and collect
the three kinds of terms. The constants add up to $-1-(1-v_0)/v_0+1/v_0=0$. By the definition of $\dtil$ the exponentials add up to
\[
\ee^{y_j}\,\Bigl[\ee^{-d}+\frac{1-v_0}{v_0}-\frac{\ee^{-\dtil}}{v_0}\Bigr]
=\frac{\ee^{y_j}}{v_0}\,\bigl[v_0\,\ee^{-d}+1-v_0-\ee^{-\dtil}\bigr]=0 .
\]
The linear terms add up to
\[
-(y_j-d)-\frac{1-v_0}{v_0}\,y_j+\frac{y_j-\dtil}{v_0}=d-\frac{\dtil}{v_0}.
\]

For the second equality we use~\eqref{eq:dtil}:
\[
\frac{\Dbin{v_0}{v_1}}{v_0}=\ln\frac{v_0}{v_1}+\frac{1-v_0}{v_0}\,\ln\frac{1-v_0}{1-v_1}
=(d-\dtil)-\frac{1-v_0}{v_0}\,\dtil=d-\frac{\dtil}{v_0}.
\]

\emph{The four values and the slopes.} Let $i$ and $j$ be two different free
coordinates and let $T$ be a set of free coordinates that contains neither of them.

For a configuration
$\sigma\in\cube T$ the averaged density $\gav{T\cup\{i,j\}}$ has four values at $\sigma$, one for each
choice of the coordinates $x_i$ and $x_j$. We write them with the value of $x_i$ first:
\[
g_{00},\qquad g_{10},\qquad g_{01},\qquad g_{11},\qquad\text{where}\quad g_{x_ix_j}=\gav{T\cup\{i,j\}}(\sigma,x_i,x_j).
\]

Since $g$ is positive and increasing, the four values are positive, $g_{00}\le g_{10}\le g_{11}$ and
$g_{00}\le g_{01}\le g_{11}$.

The \emph{slopes} in the directions $i$ and $j$ and the
\emph{interaction slope} are
\[
y_i=\ln\frac{g_{10}}{g_{00}},\qquad y_j=\ln\frac{g_{01}}{g_{00}},\qquad d=y_i+y_j-\ln\frac{g_{11}}{g_{00}},
\]
so that
\begin{equation}\label{eq:fourvalues}
\begin{gathered}
g_{10}=g_{00}\,\ee^{y_i},\qquad g_{01}=g_{00}\,\ee^{y_j},\qquad g_{11}=g_{00}\,\ee^{y_i+y_j-d},\\
y_i,\,y_j\ \ge\ 0,\qquad d\ \le\ \min(y_i,y_j).
\end{gathered}
\end{equation}
The inequalities hold because $g_{10}\ge g_{00}$, $g_{01}\ge g_{00}$, because $g_{11}\ge g_{10}$ means
$y_j-d\ge0$, and because $g_{11}\ge g_{01}$ means $y_i-d\ge0$.

The four values and the three slopes depend on
$\sigma$, on $T$ and on the pair of coordinates. When the roles of $i$ and $j$ are exchanged, $g_{10}$ and $g_{01}$ change
places, $y_i$ and $y_j$ change places, and $d$ stays the same.

Let $g_1,g_0$ be the sections of $g$ in direction $j$. Their averages over the coordinates outside
$T\cup\{i\}$ are
\[
\langle g_1\rangle_{T\cup\{i\}}(\sigma,x_i)=g_{x_i1},\qquad\langle g_0\rangle_{T\cup\{i\}}(\sigma,x_i)=g_{x_i0}.
\]

By~\eqref{eq:spliti} and~\eqref{eq:fourvalues},
\begin{equation}\label{eq:rows}
\begin{aligned}
\langle g_0\rangle_T(\sigma)&\by{\eqref{eq:spliti}}{=}r_i\,g_{00}+p_i\,g_{10}\by{\eqref{eq:fourvalues}}{=}g_{00}\,\bigl(1-p_i+p_i\,\ee^{y_i}\bigr),\\
\langle g_1\rangle_T(\sigma)&\by{\eqref{eq:spliti}}{=}r_i\,g_{01}+p_i\,g_{11}\by{\eqref{eq:fourvalues}}{=}g_{00}\,\ee^{y_j}\,\bigl(1-p_i+p_i\,\ee^{y_i-d}\bigr).
\end{aligned}
\end{equation}

By~\eqref{eq:branches}, the conditional probabilities under $P$ that $X_i=1$, given that the coordinates
of $T$ form the configuration $\sigma$ and that $X_j=0$, respectively $X_j=1$, are therefore
\begin{equation}\label{eq:branchtilt}
v_0=\frac{p_i\,g_{10}}{r_i\,g_{00}+p_i\,g_{10}}=\tilt{p_i}(y_i),\qquad
v_1=\frac{p_i\,g_{11}}{r_i\,g_{01}+p_i\,g_{11}}=\tilt{p_i}(y_i-d).
\end{equation}
These are the numbers $v_0,v_1$ of~\eqref{eq:scalarobjects} for $p=p_i$.

By~\eqref{eq:rows}
and~\eqref{eq:dtil}, the logarithm of the ratio of the two averaged sections is
\begin{equation}\label{eq:rowratio}
\ln\frac{\langle g_1\rangle_T(\sigma)}{\langle g_0\rangle_T(\sigma)}\by{\eqref{eq:rows}}{=}y_j+\ln\frac{1-p_i+p_i\,\ee^{y_i-d}}{1-p_i+p_i\,\ee^{y_i}}\by{\eqref{eq:dtil}}{=}y_j-\dtil,
\end{equation}
with $\dtil$ as in~\eqref{eq:scalarobjects} for $p=p_i$.

Lemma~\ref{lem:cost} bounds the term $(i,j)$ of~\eqref{eq:onecoordinate} by a sum over the configurations of
the coordinates before the tested coordinate, the hidden coordinate left out. The coordinates after the
tested one are averaged.

\begin{lemma}\label{lem:cost}%
Let $\prec$ be an order of the free coordinates, let $j\prec i$, and let $T$ be the set of the coordinates
before $i$ other than $j$. Then
\begin{equation}\label{eq:hiddencost}
p_j\,\E_{-j}\Bigl[g_1\,\psirem u\bigl(w^{(i)}_1,w^{(i)}_0\bigr)\Bigr]\ \le\
\sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,p_j\,g_{10}\,\Cost_{p_i}(y_i,y_j,d).
\end{equation}
On the left $w^{(i)}$ is the weight function~\eqref{eq:testweights}, the sections are in direction $j$ and
$u=g_0/g_1$. On the right $g_{10}$, $y_i$, $y_j$ and $d$ are the quantities~\eqref{eq:fourvalues} at $\sigma$,
and $\Cost_{p_i}$ is formed with the threshold $\tau_i=\xi_{p_i}(\qclip i)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the two values of the weight function on an edge.} A point of the cube of the free coordinates other than $j$
consists of a configuration $\sigma\in\cube T$, of the coordinate $x_i$, and of a configuration $x'$ of the
coordinates after $i$.

As in Step~5 of the proof of Proposition~\ref{prop:onecoordinate}, the sections of
$w^{(i)}$ in direction $j$ are $x_i\,(\xi_{p_i}(v_1)-\tau_i)_+^2$ and $x_i\,(\xi_{p_i}(v_0)-\tau_i)_+^2$,
where $v_1,v_0$ are the conditional probabilities~\eqref{eq:branches}.

By~\eqref{eq:branchtilt},
$\xi_{p_i}(v_1)=\xihat{p_i}(y_i-d)$ and $\xi_{p_i}(v_0)=\xihat{p_i}(y_i)$. So
\[
w^{(i)}_1=x_i\,w_1,\qquad w^{(i)}_0=x_i\,w_0,
\]
where $w_1,w_0$ are the numbers of~\eqref{eq:scalarobjects} for $p=p_i$, $\tau=\tau_i$ and the slopes at
$\sigma$. The numbers $w_1,w_0$ depend on $\sigma$ only.

\emph{Step 2: only the points with $x_i=1$ contribute.} For $x_i=0$ both sections of $w^{(i)}$ vanish and
$\psirem u(0,0)=0$. Taking the mean over $\sigma$, then over $x_i$, then over $x'$,
\begin{equation}\label{eq:costsplit}
\E_{-j}\Bigl[g_1\,\psirem u\bigl(w^{(i)}_1,w^{(i)}_0\bigr)\Bigr]
=\sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,\Bigl\langle g_1\,\psirem{g_0/g_1}(w_1,w_0)\Bigr\rangle_{T\cup\{i\}}(\sigma,1),
\end{equation}
where the average on the right is over the configurations $x'$, with the coordinates of $T$ equal to
$\sigma$ and $x_i=1$.

\emph{Step 3: Jensen's inequality for the average over $x'$.} Fix $\sigma$ and $x_i=1$. The function
$(y,z)\mapsto y\,\psirem{z/y}(w_1,w_0)$ of two numbers $0<z\le y$ is the perspective of the function
$u\mapsto\psirem u(w_1,w_0)$, which is concave on $(0,1]$ by Lemma~\ref{lem:remainder}. We need Jensen's
inequality for the perspective at the pair $(g_1,g_0)$ of functions of $x'$.

The means
of $g_1$ and of $g_0$ over $x'$ are $\langle g_1\rangle_{T\cup\{i\}}(\sigma,1)=g_{11}$ and
$\langle g_0\rangle_{T\cup\{i\}}(\sigma,1)=g_{10}$. The function $g_1/g_{11}$ of $x'$ is therefore a
probability density with respect to the product measure on the configurations $x'$, and under the
probability measure with this density the mean of the ratio $g_0/g_1$ is $g_{10}/g_{11}$. The ratio takes
values in $(0,1]$, because $g$ is positive and increasing. Jensen's inequality for the concave function
$u\mapsto\psirem u(w_1,w_0)$ and this probability measure gives
\[
\Bigl\langle g_1\,\psirem{g_0/g_1}(w_1,w_0)\Bigr\rangle_{T\cup\{i\}}(\sigma,1)
=g_{11}\,\Bigl\langle\frac{g_1}{g_{11}}\,\psirem{g_0/g_1}(w_1,w_0)\Bigr\rangle_{T\cup\{i\}}(\sigma,1)
\ \le\ g_{11}\,\psirem{g_{10}/g_{11}}(w_1,w_0).
\]

\emph{Step 4: the bound in the slopes.} By~\eqref{eq:fourvalues}, $g_{11}=g_{10}\,\ee^{y_j-d}$ and
$g_{10}/g_{11}=\ee^{d-y_j}$. Hence
\[
g_{11}\,\psirem{g_{10}/g_{11}}(w_1,w_0)=g_{10}\,\ee^{y_j-d}\,\psirem u(w_1,w_0)\Big|_{u=\ee^{d-y_j}}\by{\eqref{eq:scalarobjects}}{=}g_{10}\,\Cost_{p_i}(y_i,y_j,d).
\]
Inserting this bound in~\eqref{eq:costsplit} and multiplying by $p_j$ gives~\eqref{eq:hiddencost}.
\end{proof}

To the hidden coordinate $j$, to a set $T$ of free coordinates that
does not contain $j$, and to a function $U$ on $[0,\infty)$ we attach the number
\begin{equation}\label{eq:potential}
\Pi_j(T)=p_j\sum_{\sigma\in\cube T}\mup(\sigma)\,\langle g_0\rangle_T(\sigma)\;
U\Bigl(\ln\frac{\langle g_1\rangle_T(\sigma)}{\langle g_0\rangle_T(\sigma)}\Bigr),
\end{equation}
where $g_1,g_0$ are the sections of $g$ in direction $j$.

We call $\Pi_j(T)$ the \emph{potential} of the
coordinate $j$ when the coordinates of $T$ are revealed. The argument of $U$ is nonnegative because
$\langle g_1\rangle_T\ge\langle g_0\rangle_T>0$.

The potential depends on the function $U$ as well:
Lemma~\ref{lem:potential} holds for every $U$, and from Step~3 of the proof of
Proposition~\ref{prop:summation} on, $U$ is the function $U_\eps$ with $\eps=\rho$.

\begin{lemma}\label{lem:potential}%
Let $i$ and $j$ be two different free coordinates, let $T$ be a set of free coordinates that contains
neither, and let $U$ be a function on $[0,\infty)$. Then
\begin{equation}\label{eq:increment}
\Pi_j(T\cup\{i\})-\Pi_j(T)=\sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,p_j\,g_{10}\,\Gain_{p_i,U}(y_i,y_j,d),
\end{equation}
where $g_{10}$, $y_i$, $y_j$ and $d$ are the quantities~\eqref{eq:fourvalues} at $\sigma$.
\end{lemma}

\begin{proof}
Fix $\sigma\in\cube T$. A configuration of the coordinates of $T\cup\{i\}$ that extends $\sigma$ is
$(\sigma,1)$, with $\mup(\sigma,1)=\mup(\sigma)\,p_i$, or $(\sigma,0)$, with
$\mup(\sigma,0)=\mup(\sigma)\,r_i$.

At $(\sigma,1)$ the two averaged sections are
$\langle g_0\rangle_{T\cup\{i\}}=g_{10}$ and $\langle g_1\rangle_{T\cup\{i\}}=g_{11}$, and the logarithm
of their ratio is $y_j-d$ by~\eqref{eq:fourvalues}. At $(\sigma,0)$ they are $g_{00}$ and $g_{01}$, and the
logarithm of their ratio is $y_j$. Before $i$ is revealed, $\langle g_0\rangle_T(\sigma)=r_i\,g_{00}+p_i\,g_{10}$
by~\eqref{eq:rows}, and the logarithm of the ratio is $y_j-\dtil$ by~\eqref{eq:rowratio}.

The configurations
that extend $\sigma$ therefore contribute to $\Pi_j(T\cup\{i\})-\Pi_j(T)$ the amount
\[
p_j\,\mup(\sigma)\,\Bigl[p_i\,g_{10}\,U(y_j-d)+r_i\,g_{00}\,U(y_j)-\bigl(r_i\,g_{00}+p_i\,g_{10}\bigr)\,U(y_j-\dtil)\Bigr].
\]
By~\eqref{eq:branchtilt}, $r_i\,g_{00}/(p_i\,g_{10})=(1-v_0)/v_0$ and
$(r_i\,g_{00}+p_i\,g_{10})/(p_i\,g_{10})=1/v_0$. The bracket is therefore
\[
p_i\,g_{10}\,\Bigl[U(y_j-d)+\frac{1-v_0}{v_0}\,U(y_j)-\frac1{v_0}\,U(y_j-\dtil)\Bigr]=p_i\,g_{10}\,\Gain_{p_i,U}(y_i,y_j,d).
\]
Summing over $\sigma$ gives~\eqref{eq:increment}.
\end{proof}

For $U=\Psi$ the summand of~\eqref{eq:potential} is
$\mup(\sigma)\,\psi\bigl(\langle g_1\rangle_T(\sigma),\langle g_0\rangle_T(\sigma)\bigr)$, because for
$y\ge z>0$
\begin{equation}\label{eq:potentialPsi}
z\,\Psi\Bigl(\ln\frac yz\Bigr)=y-z-z\ln\frac yz=\psi(y,z).
\end{equation}

The function $\psi$ is convex by Lemma~\ref{lem:psi}. So for $U=\Psi$ a convex function of the two averaged
values is followed as coordinates are revealed, and its
increments are Jensen gaps. The proof of Wu's inequality as presented in~\cite[Section~5.1]{Chafai} is
similar; that inequality is described after Theorem~\ref{thm:sharp} in the Introduction.

The costs of Lemma~\ref{lem:cost} and the gains of Lemma~\ref{lem:potential} are compared by the scalar
inequality, which is proved in Section~\ref{sec:scalar} and is used once, in the proof of
Proposition~\ref{prop:summation}, with $\eps=\rho$.

\begin{lemma}\label{lem:scalar}%
For every $\eps>0$ there is $p_*(\eps)>0$ such that for all $p_i,p_j\in(0,p_*(\eps))$, all $y_i,y_j\ge0$, all
$d\le\min(y_i,y_j)$ and all thresholds $\tau_i,\tau_j\ge0$ (the first used in $\Cost_{p_i}$, the second in $\Cost_{p_j}$),
\begin{equation}\label{eq:scalar}%
\ee^{y_i}\,\Cost_{p_i}(y_i,y_j,d)+\ee^{y_j}\,\Cost_{p_j}(y_j,y_i,d)\ \le\
\ee^{y_i}\,\Gain_{p_i,U_\eps}(y_i,y_j,d)+\ee^{y_j}\,\Gain_{p_j,U_\eps}(y_j,y_i,d).
\end{equation}
\end{lemma}

Let a coordinate have the bias $p$ and the raised bias $q=p+\rho\,pr$. We call a conditional probability
$v\ge p$ of this coordinate \emph{weak} when $v\le q$ and \emph{strong} when $v>q$.

Lemma~\ref{lem:weakstrong} bounds the relative entropy $\Dbin vp$ in the two cases: in the weak case
through the function $U_\eps$ of~\eqref{eq:potentials} with $\eps=\rho$, and in the strong case through
the weight function with the threshold $\xi_p(q(\rho^2))$, where $q(\rho^2)=p+\rho^2pr$. Step~7 of the proof of
Proposition~\ref{prop:summation} uses the first bound and Step~1 the second.

\begin{lemma}\label{lem:weakstrong}%
Let $0<p<1$, $r=1-p$, $q=p+\rho\,pr$ and $q(\rho^2)=p+\rho^2pr$, and let $\Urho=\Uzero+\rho\,\Psi$. For
$p\le v<1$ let $y=\ln\bigl(v\,r/(p\,(1-v))\bigr)\ge0$, so that $v=\tilt p(y)$.
\begin{enumerate}
\item[(i)] If $p\le v\le q$, then $y\le2\rho$ and, with the parameter $t=1-a$,
\begin{equation}\label{eq:weak}
v\,\ee^{-y}\,\Urho(y)\ \ge\ (2+\rho)\,t\,\Dbin vp .
\end{equation}
\item[(ii)] If $q<v<1$, then $\xi_p\bigl(q(\rho^2)\bigr)\le2\rho\,\xi_p(v)$, and consequently
\begin{equation}\label{eq:strong}
v\,\bigl(\xi_p(v)-\xi_p(q(\rho^2))\bigr)_+^2\ \ge\ (1-2\rho)^2\,\Dbin vp .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the relative entropy as a function of the ratio $u=\ee^{-y}$.} Put
$u=\ee^{-y}=p\,(1-v)/(v\,r)\in(0,1]$. When $v$ is the conditional probability $v_j$ of a coordinate $j$ given the
coordinates before it, $u$ is again the ratio of the two sections of a density across an edge, as in
Section~\ref{sec:onecoordinate}. Here the density is $g$ averaged over the coordinates after $j$, and the
edge is a $j$-edge.

Solving $u=p\,(1-v)/(v\,r)$ for $v$ gives
\begin{equation}\label{eq:vofu}
v=\frac{p}{p+r\,u},\qquad 1-v=\frac{r\,u}{p+r\,u},\qquad 1-u=\frac{v-p}{v\,r}=\frac1r\Bigl(1-\frac pv\Bigr).
\end{equation}

By~\eqref{eq:xisquare} and~\eqref{eq:vofu},
\[
\xi_p(v)^2=\frac{\Dbin vp}{v}=\ln\frac vp+\frac{1-v}{v}\,\ln\frac{1-v}{r}=f(u),\qquad
f(u)=-\ln(p+r\,u)+\frac{r\,u}{p}\,\ln\frac{u}{p+r\,u}.
\]
Since $p+r=1$ we have $f(1)=0$. The derivatives of $f$ are
\begin{align*}
f'(u)&=-\frac{r}{p+r\,u}+\frac rp\,\ln\frac{u}{p+r\,u}+\frac{r\,u}{p}\Bigl(\frac1u-\frac{r}{p+r\,u}\Bigr)=\frac rp\,\ln\frac{u}{p+r\,u},\\
f''(u)&=\frac rp\Bigl(\frac1u-\frac{r}{p+r\,u}\Bigr)=\frac{r}{u\,(p+r\,u)},
\end{align*}
so $f'(1)=0$, and $f''$ is positive and decreasing on $(0,1]$.

By Taylor's formula with integral
remainder at the point $1$,
\begin{equation}\label{eq:fintegral}
f(u)=\int_u^1(z-u)\,f''(z)\,\dd z=\int_u^1\frac{z-u}{z}\cdot\frac{r}{p+r\,z}\,\dd z .
\end{equation}

\emph{Step 2: a weak conditional probability has $u\ge1-\rho$ and $y\le2\rho$.} Let $p\le v\le q$. Then
$v\le q=p\,(1+\rho\,r)$ and $1-v\ge1-q=r\,(1-\rho\,p)$, and $(1-\rho)(1+\rho\,r)=1-\rho\,p-\rho^2r\le1-\rho\,p$. These relations give the two inequalities of
\[
u=\frac{p\,(1-v)}{v\,r}\ \ge\ \frac{1-\rho\,p}{1+\rho\,r}\ \ge\ 1-\rho .
\]
Since $\rho\le1/2$,
\[
y=-\ln u\ \le\ -\ln(1-\rho)\ \by{$\ln x\le x-1$}{\le}\ \frac{\rho}{1-\rho}\ \le\ 2\rho .
\]

\emph{Step 3: for a weak conditional probability, $\Dbin vp\le v\,\ee^{-y}\,\Psi(y)/(1-\rho)$.} The function
$u\mapsto\psi(1,u)=1-u+u\ln u$ on $(0,1]$ vanishes at $u=1$ together with its derivative $\ln u$, and its
second derivative is $1/u$. Hence $\psi(1,u)=\int_u^1(z-u)/z\,\dd z$.

In~\eqref{eq:fintegral} the factor
$r/(p+r\,z)$ is at most $r/(p+r\,u)=r\,v/p$ on the range of integration, by~\eqref{eq:vofu}. Therefore
\[
f(u)\ \le\ \frac{r\,v}{p}\,\psi(1,u).
\]

For a weak conditional probability, $r\,v/p\le r\,(1+\rho\,r)\le1+\rho\le1/(1-\rho)$. And
$\psi(1,\ee^{-y})=1-\ee^{-y}-y\,\ee^{-y}=\ee^{-y}\,\Psi(y)$. Together,
\[
\Dbin vp=v\,f(u)\ \le\ v\cdot\frac{r\,v}{p}\,\psi(1,u)\ \le\ \frac{v\,\psi(1,u)}{1-\rho}=\frac{v\,\ee^{-y}\,\Psi(y)}{1-\rho}.
\]

\emph{Step 4: proof of (i).} For $0\le y\le2\rho$ we have $y^3\le2\rho\,y^2\le4\rho\,\Psi(y)$, because
$\Psi(y)\ge y^2/2$. Hence
\[
\Urho(y)=(2+\rho)\,\Psi(y)-\frac{y^3}{75}\ \ge\ \Bigl(2+\rho-\frac{4\rho}{75}\Bigr)\,\Psi(y).
\]
With Step~3 and Lemma~\ref{lem:parameters}(g),
\begin{align*}
v\,\ee^{-y}\,\Urho(y)&\ \ge\ \Bigl(2+\rho-\frac{4\rho}{75}\Bigr)\,v\,\ee^{-y}\,\Psi(y)
\ \by{Step 3}{\ge}\ \Bigl(2+\rho-\frac{4\rho}{75}\Bigr)(1-\rho)\,\Dbin vp\\
&\ \by{Lemma~\ref{lem:parameters}(g)}{\ge}\ (2+\rho)\,t\,\Dbin vp .
\end{align*}
This is~\eqref{eq:weak}.

\emph{Step 5: the quotient $f(u)/(1-u)^2$ is nonincreasing in $u$.} The substitution $z=1-(1-u)\,z'$ in
the first integral of~\eqref{eq:fintegral} gives $z-u=(1-u)(1-z')$ and
\[
\frac{f(u)}{(1-u)^2}=\int_0^1(1-z')\,f''\bigl(1-(1-u)\,z'\bigr)\,\dd z'\qquad(0<u<1).
\]
For fixed $z'\in[0,1]$ the point $1-(1-u)\,z'$ does not decrease when $u$ increases, and $f''$ is
decreasing. So the integrand does not increase when $u$ increases.

\emph{Step 6: proof of (ii).} Let $q<v<1$, and let $u'$ be the ratio that belongs to $q(\rho^2)$ in the
way $u$ belongs to $v$. Since $q(\rho^2)<q<v$, we have $u<u'<1$, and Step~5 gives
$f(u')/(1-u')^2\le f(u)/(1-u)^2$. By Step~1 and the last formula of~\eqref{eq:vofu} this reads
\[
\frac{\xi_p\bigl(q(\rho^2)\bigr)^2}{\xi_p(v)^2}=\frac{f(u')}{f(u)}\ \le\ \Bigl(\frac{1-u'}{1-u}\Bigr)^2,\qquad
\frac{1-u'}{1-u}=\frac{1-p/q(\rho^2)}{1-p/v}.
\]
Here $1-p/q(\rho^2)=\rho^2r/(1+\rho^2r)$, and $1-p/v>1-p/q=\rho\,r/(1+\rho\,r)$. Hence
\[
\frac{1-u'}{1-u}\ \le\ \frac{\rho^2r}{1+\rho^2r}\cdot\frac{1+\rho\,r}{\rho\,r}=\rho\,\frac{1+\rho\,r}{1+\rho^2r}\ \le\ \rho\,(1+\rho)\ \le\ 2\rho ,
\]
and $\xi_p(q(\rho^2))\le2\rho\,\xi_p(v)$. Then
$\xi_p(v)-\xi_p(q(\rho^2))\ge(1-2\rho)\,\xi_p(v)\ge0$, and~\eqref{eq:strong} follows:
\[
v\,\bigl(\xi_p(v)-\xi_p(q(\rho^2))\bigr)_+^2\ \ge\ (1-2\rho)^2\,v\,\xi_p(v)^2=(1-2\rho)^2\,\Dbin vp .\qedhere
\]
\end{proof}

From here on the order of the free coordinates is uniformly random, and a bar denotes the mean over the
orders. The conditional probabilities $v_j$, the weight functions $w^{(j)}$ and their total $\Wtot$
of~\eqref{eq:testweights} depend on the order.

For every order, the chain rule for the relative entropy with respect to the product measure
$\mup$ gives
\begin{equation}\label{eq:chainrule}
D(P)=\sum_j\E_P\,\Dbin{v_j}{p_j},
\end{equation}
because $v_j$ is the conditional probability under $P$ that $X_j=1$ given the coordinates before $j$.

\begin{proposition}\label{prop:summation}%
Let $\overline{\Wtot}$, $\overline{\Dstr}$, $\overline{\Dwk}$ be the means over a uniformly random order of the
free coordinates of $\Wtot$ and of
\[\Dstr=\sum_j\E_P\bigl[1_{\{v_j>q_j\}}\Dbin{v_j}{p_j}\bigr],\qquad \Dwk=D(P)-\Dstr .\]
Then, with $a=1/L$ and $t=1-a$,
\begin{equation}\label{eq:summation}
\bigl[t(L-12\ln L)-(1+a)\bigr]\,\overline{\Wtot}\ \le\ (2+\rho)\,E(P)-(2+\rho)\,t\,\overline{\Dwk},
\qquad \overline{\Wtot}\ \ge\ (1-2\rho)^2\,\overline{\Dstr}.
\end{equation}
\end{proposition}

\begin{proof}
By~\eqref{eq:chainrule}, for every order
\begin{equation}\label{eq:Dwk}
\Dwk=\sum_j\E_P\bigl[1_{\{v_j\le q_j\}}\Dbin{v_j}{p_j}\bigr].
\end{equation}

\emph{Step 1: the second inequality of~\eqref{eq:summation}.} Fix an order. The factor
$(\xi_{p_i}(v_i)-\tau_i)_+^2$ of $w^{(i)}$ is a function of $X_{\prec i}$, and
$\E_P[X_i\mid X_{\prec i}]=v_i$. In the mean of $w^{(i)}$ under $P$ we drop the nonnegative contribution of the event $\{v_i\le q_i\}$,
and on the event $\{v_i>q_i\}$ we apply
Lemma~\ref{lem:weakstrong}(ii) with $p=p_i$ and $v=v_i$; here
$\tau_i=\xi_{p_i}(\qclip i)$ and $v_i<1$ by~\eqref{eq:forecastrange}. Hence
\[
\Wtot=\sum_i\E_P\Bigl[v_i\,\bigl(\xi_{p_i}(v_i)-\tau_i\bigr)_+^2\Bigr]
\ \by{\eqref{eq:strong}}{\ge}\ \sum_i\E_P\Bigl[1_{\{v_i>q_i\}}\,(1-2\rho)^2\,\Dbin{v_i}{p_i}\Bigr]=(1-2\rho)^2\,\Dstr .
\]
Taking the mean over the orders gives
$\overline{\Wtot}\ge(1-2\rho)^2\,\overline{\Dstr}$.

\emph{Step 2: one order.} We call an order $\prec$ together with two free coordinates $j\prec i$ a
\emph{triple} $(\prec,i,j)$; its tested coordinate is $i$, its hidden coordinate is $j$, and its set $T$ is
the set of the coordinates before $i$ other than $j$.

For every order,
Proposition~\ref{prop:onecoordinate} and Lemma~\ref{lem:cost} give
\begin{multline}\label{eq:perorder}
\bigl[t(L-12\ln L)-(1+a)\bigr]\,\Wtot\\
\le\ 2a\,\EHel(P)+\sum_i\sum_{j\prec i}\ \sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,p_j\,g_{10}\,\Cost_{p_i}(y_i,y_j,d),
\end{multline}
where in the term $(i,j)$ the set $T$ is that of the triple $(\prec,i,j)$, and $g_{10}$, $y_i$, $y_j$, $d$
are the quantities~\eqref{eq:fourvalues} at $\sigma$.

\emph{Step 3: the inequality for a pair of coordinates.} From here on the potentials~\eqref{eq:potential}
are formed with $U=\Urho=\Uzero+\rho\Psi$.

Let $i$ and $j$ be two different free coordinates and $T$ a set
of free coordinates that contains neither. We show that
\begin{multline}\label{eq:pairsum}
\sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,p_j\,\Bigl[g_{10}\,\Cost_{p_i}(y_i,y_j,d)+g_{01}\,\Cost_{p_j}(y_j,y_i,d)\Bigr]\\
\le\ \bigl[\Pi_j(T\cup\{i\})-\Pi_j(T)\bigr]+\bigl[\Pi_i(T\cup\{j\})-\Pi_i(T)\bigr],
\end{multline}
where $\Cost_{p_i}$ is formed with the threshold $\tau_i$ and $\Cost_{p_j}$ with $\tau_j$.

Fix $\sigma$.
By~\eqref{eq:fourvalues} the slopes satisfy $y_i,y_j\ge0$ and $d\le\min(y_i,y_j)$. The biases $p_i$ and
$p_j$ are smaller than the number $p_0(L)=\min\bigl(1/2,p_*(\rho)\bigr)$ of Proposition~\ref{prop:small},
hence smaller than $p_*(\rho)$.
So the scalar inequality, Lemma~\ref{lem:scalar}, applies with $\eps=\rho$ and the thresholds
$\tau_i,\tau_j$.

We
multiply~\eqref{eq:scalar} by $\mup(\sigma)\,p_i\,p_j\,g_{00}$ and use $g_{00}\,\ee^{y_i}=g_{10}$ and
$g_{00}\,\ee^{y_j}=g_{01}$:
\begin{multline*}
\mup(\sigma)\,p_ip_j\,\Bigl[g_{10}\,\Cost_{p_i}(y_i,y_j,d)+g_{01}\,\Cost_{p_j}(y_j,y_i,d)\Bigr]\\
\le\ \mup(\sigma)\,p_ip_j\,\Bigl[g_{10}\,\Gain_{p_i,\Urho}(y_i,y_j,d)+g_{01}\,\Gain_{p_j,\Urho}(y_j,y_i,d)\Bigr].
\end{multline*}

We sum over $\sigma$. By Lemma~\ref{lem:potential} the sum of the first terms on the right is
$\Pi_j(T\cup\{i\})-\Pi_j(T)$. The same lemma with the roles of $i$ and $j$ exchanged, which exchanges
$g_{10}$ with $g_{01}$ and $y_i$ with $y_j$ and keeps $d$, shows that the sum of the second terms is
$\Pi_i(T\cup\{j\})-\Pi_i(T)$. These two formulas prove~\eqref{eq:pairsum}.

\emph{Step 4: the exchange of two coordinates in the order.} Let $(\prec,i,j)$ be a triple, and let
$\prec'$ be the order obtained from $\prec$ by exchanging the places of $i$ and $j$. In $\prec'$ the
coordinate $i$ stands at the earlier of the two places, so $i\prec'j$ and $(\prec',j,i)$ is a triple, with
the tested coordinate $j$ and the hidden coordinate $i$.

The map $(\prec,i,j)\mapsto(\prec',j,i)$ is its
own inverse, so it is a bijection of the set of all triples onto itself, and it has no fixed point.

The
coordinates that stand before the later of the two places, other than $i$ and $j$, are the same in both
orders. So the two triples have the same set $T$, hence the same configurations $\sigma$, the same numbers
$\mup(\sigma)$ and the same four values~\eqref{eq:fourvalues}, with the roles of $i$ and $j$ exchanged.

The set of all triples is thus divided into pairs $\{(\prec,i,j),(\prec',j,i)\}$. For such a pair, the
two sums over $\sigma$ that belong to the two triples in~\eqref{eq:perorder} add up to the left side
of~\eqref{eq:pairsum}. The two brackets on the right of~\eqref{eq:pairsum} are, for each of the two triples,
the potential of its hidden coordinate with its tested coordinate adjoined to $T$, minus the potential
without the tested coordinate.

Adding~\eqref{eq:pairsum} over the pairs gives
\begin{equation}\label{eq:alltriples}
\sum_{(\prec,i,j)}\ \sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,p_j\,g_{10}\,\Cost_{p_i}(y_i,y_j,d)
\ \le\ \sum_{(\prec,i,j)}\bigl[\Pi_j(T\cup\{i\})-\Pi_j(T)\bigr],
\end{equation}
where both sums are over all triples and $T$ is the set of the triple.

\emph{Step 5: the sum over the tested coordinates telescopes.} Fix an order $\prec$ and a free
coordinate $j$. Let $i_1\prec i_2\prec\cdots$ be the coordinates after $j$ in their order, let $T_0$ be the
set of the coordinates before $j$, and $T_k=T_0\cup\{i_1,\dots,i_k\}$.

The set of the triple
$(\prec,i_k,j)$ is $T_{k-1}$, and $T_{k-1}\cup\{i_k\}=T_k$. The last of the sets $T_k$ is the set
$[n]\setminus(J\cup\{j\})$ of all the free coordinates other than $j$. Hence
\begin{equation}\label{eq:telescope}
\sum_{i\succ j}\bigl[\Pi_j(T\cup\{i\})-\Pi_j(T)\bigr]=\Pi_j\bigl([n]\setminus(J\cup\{j\})\bigr)-\Pi_j(T_0),
\end{equation}
where in the term of $i$ the set $T$ is that of the triple $(\prec,i,j)$.

\emph{Step 6: the first term of~\eqref{eq:telescope}.} For $T=[n]\setminus(J\cup\{j\})$ the averages
$\langle g_1\rangle_T$ and $\langle g_0\rangle_T$ are the sections $g_1$ and $g_0$ themselves, and the sum
over $\sigma$ with the factors $\mup(\sigma)$ is the mean $\E_{-j}$.

By~\eqref{eq:Uepsbounds} with $\eps=\rho$
and~\eqref{eq:potentialPsi},
\begin{align*}
\Pi_j\bigl([n]\setminus(J\cup\{j\})\bigr)&=p_j\,\E_{-j}\Bigl[g_0\,\Urho\Bigl(\ln\frac{g_1}{g_0}\Bigr)\Bigr]\\
&\by{\eqref{eq:Uepsbounds}}{\le}\ (2+\rho)\,p_j\,\E_{-j}\Bigl[g_0\,\Psi\Bigl(\ln\frac{g_1}{g_0}\Bigr)\Bigr]\by{\eqref{eq:potentialPsi}}{=}(2+\rho)\,p_j\,\E_{-j}\,\psi(g_1,g_0).
\end{align*}
The sum of the right sides over $j$ is $(2+\rho)\,\Epsi(P)$, where $\Epsi$ is the part of the energy that
comes from $\psi$, as defined before Proposition~\ref{prop:onecoordinate}.

\emph{Step 7: the subtracted term of~\eqref{eq:telescope}.} Let $\sigma\in\cube{T_0}$ be a configuration
of the coordinates before $j$. By~\eqref{eq:forecast}, with $j$ in the place of $i$,
$v_j=p_j\,\langle g_1\rangle_{T_0}/\gav{T_0}$ and $1-v_j=r_j\,\langle g_0\rangle_{T_0}/\gav{T_0}$ at
$\sigma$.

Let $y$ be the slope in direction $j$ of the density averaged over the
coordinates after $j$:
\[
y=\ln\frac{\langle g_1\rangle_{T_0}(\sigma)}{\langle g_0\rangle_{T_0}(\sigma)}=\ln\frac{v_j\,r_j}{p_j\,(1-v_j)} .
\]
It depends on $\sigma$ and on $j$, and it is the number $y$ of Lemma~\ref{lem:weakstrong} for $p=p_j$ and
$v=v_j$.

By~\eqref{eq:marginal},
\[
\Pr\nolimits_P\bigl(X_{T_0}=\sigma\bigr)\,v_j\,\ee^{-y}
=\mup(\sigma)\,\gav{T_0}(\sigma)\cdot\frac{p_j\,\langle g_1\rangle_{T_0}(\sigma)}{\gav{T_0}(\sigma)}\cdot\frac{\langle g_0\rangle_{T_0}(\sigma)}{\langle g_1\rangle_{T_0}(\sigma)}
=\mup(\sigma)\,p_j\,\langle g_0\rangle_{T_0}(\sigma).
\]
Comparing with the definition~\eqref{eq:potential},
\begin{equation}\label{eq:subtracted}
\Pi_j(T_0)=\sum_{\sigma\in\cube{T_0}}\Pr\nolimits_P\bigl(X_{T_0}=\sigma\bigr)\,v_j\,\ee^{-y}\,\Urho(y)
=\E_P\bigl[v_j\,\ee^{-y}\,\Urho(y)\bigr].
\end{equation}

By~\eqref{eq:Uepsbounds}, $\Urho\ge0$ on $[0,\infty)$, so the integrand in~\eqref{eq:subtracted} is
nonnegative and we may restrict the mean to the event $\{v_j\le q_j\}$. On this event Lemma~\ref{lem:weakstrong}(i) gives
$v_j\,\ee^{-y}\,\Urho(y)\ge(2+\rho)\,t\,\Dbin{v_j}{p_j}$. Hence, with~\eqref{eq:Dwk},
\[
\sum_j\Pi_j(T_0)\ \by{\eqref{eq:weak}}{\ge}\ (2+\rho)\,t\sum_j\E_P\bigl[1_{\{v_j\le q_j\}}\Dbin{v_j}{p_j}\bigr]\by{\eqref{eq:Dwk}}{=}(2+\rho)\,t\,\Dwk .
\]

\emph{Step 8: the first inequality of~\eqref{eq:summation}.} We take the mean over the orders. A sum over all triples, divided by the number
of orders, is the mean over the orders of the sum over $i$ and $j\prec i$, where the set $T$ is that of the
triple $(\prec,i,j)$. The last step below uses $2a\le(2+\rho)\,a$, $\EHel(P)\ge0$ and $E=\Epsi+a\,\EHel$:
\begin{align*}
&\bigl[t(L-12\ln L)-(1+a)\bigr]\,\overline{\Wtot}\\
&\qquad\by{\eqref{eq:perorder}}{\le}2a\,\EHel(P)+\overline{\sum_i\sum_{j\prec i}\ \sum_{\sigma\in\cube T}\mup(\sigma)\,p_i\,p_j\,g_{10}\,\Cost_{p_i}(y_i,y_j,d)}\\
&\qquad\by{\eqref{eq:alltriples}}{\le}2a\,\EHel(P)+\overline{\sum_i\sum_{j\prec i}\bigl[\Pi_j(T\cup\{i\})-\Pi_j(T)\bigr]}\\
&\qquad\by{\eqref{eq:telescope}}{=}2a\,\EHel(P)+\overline{\sum_j\Bigl[\Pi_j\bigl([n]\setminus(J\cup\{j\})\bigr)-\Pi_j(T_0)\Bigr]}\\
&\qquad\by{Steps 6, 7}{\le}2a\,\EHel(P)+(2+\rho)\,\Epsi(P)-(2+\rho)\,t\,\overline{\Dwk}\\
&\qquad\ \le\ (2+\rho)\,E(P)-(2+\rho)\,t\,\overline{\Dwk}.\qedhere
\end{align*}
\end{proof}

Proposition~\ref{prop:summation} and Lemma~\ref{lem:parameters}(h) bound the relative entropy of $P$ by
its energy. By Lemma~\ref{lem:parameters}(h),
\[
\bigl[t(L-12\ln L)-(1+a)\bigr]\,(1-2\rho)^2\ \ge\ L-20\ln L+4\ \ge\ (2+\rho)(s+t),
\]
and the middle member is positive because $L-20\ln L=2s>0$. In particular the bracket is positive.

We
multiply the second inequality of~\eqref{eq:summation} by the bracket and combine it with the first:
\begin{align*}
(2+\rho)(s+t)\,\overline{\Dstr}&\ \by{Lemma~\ref{lem:parameters}(h)}{\le}\ \bigl[t(L-12\ln L)-(1+a)\bigr]\,(1-2\rho)^2\,\overline{\Dstr}\\
&\ \by{\eqref{eq:summation}}{\le}\ \bigl[t(L-12\ln L)-(1+a)\bigr]\,\overline{\Wtot}\ \by{\eqref{eq:summation}}{\le}\ (2+\rho)\,E(P)-(2+\rho)\,t\,\overline{\Dwk}.
\end{align*}
Dividing the two outer members by $2+\rho$ and moving the term with $\overline{\Dwk}$ to the left gives
\[
(s+t)\,\overline{\Dstr}+t\,\overline{\Dwk}\ \le\ E(P).
\]

Since $\Dstr+\Dwk=D(P)$ for every order, $\overline{\Dstr}+\overline{\Dwk}=D(P)$, and we obtain
\[
t\,D(P)+s\,\overline{\Dstr}\ \le\ E(P).
\]

The numbers $D(P)$ and $E(P)$ do not depend on the order, and $\Dstr\le\overline{\Dstr}$ for at least one
order. For such an order, with $t=1-a$,
\begin{equation}\label{eq:order}%
t\,D(P)+s\,\Dstr\ \le\ E(P).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:small}(i)]
Let $L\ge1024$, let $p_0(L)=\min\bigl(1/2,p_*(\rho)\bigr)$ with $p_*(\cdot)$ as in Lemma~\ref{lem:scalar},
let $n\ge1$ and $p\in(0,p_0(L))^n$, and let $Q$ be a probability distribution on $\cube n$. These are the
assumptions on $L$, $n$ and $p$ made at the beginning of Section~\ref{sec:splitting}, so
Lemma~\ref{lem:maximizer} and the statements that follow it apply.

\emph{Step 1: for a positive test the maximum of~\eqref{eq:objective} is at most zero.} Let $h$ be a
positive test at the raised biases $q_i=p_i+\rho\,p_ir_i$, let $h_J(x)=h(x\cup J)$, and let $(J,P)$ be a
maximizing pair as in Lemma~\ref{lem:maximizer}: a pair at which the number
$t\,\Phi(P)-E(P)-\eta\abs J+s\,\E_P\ln h_J$ of~\eqref{eq:objective} is largest, where $\Phi$ is the
functional of~\eqref{eq:Zmix} and $\eta=s\gamma$.

Suppose first that $J=[n]$. Then the cube of the free coordinates has one point, $P$ is the unit mass at
it, $\Phi(P)=0$ and $E(P)=0$, and $h_J$ is the number $h([n])$. The value of~\eqref{eq:objective} at
$(J,P)$ is $s\ln h([n])-\eta\,n$. The constraint~\eqref{eq:tests} at the biases $q$ for the set $S=[n]$
reads $h([n])\le\ee^{\gamma n}$, and $\eta=s\gamma$. So the value is at most $s\gamma n-\eta n=0$.

Suppose now that $J\ne[n]$. Then Sections~\ref{sec:onecoordinate} and~\ref{sec:pairing} apply to $(J,P)$,
and we fix an order $\prec$ of the free coordinates for which~\eqref{eq:order} holds.

Let $X$ be a random
point with the distribution $P$. We define a second random point $Y$ of the cube of the free
coordinates: given $X$, its coordinates $Y_i$ are independent, with
\[
\Pr(Y_i=1\mid X)=\begin{cases}1,&X_i=1,\\[1mm](q_i-v_i)_+/(1-v_i),&X_i=0,\end{cases}
\]
where $v_i$ is computed at $X_{\prec i}$. The quotient lies in $[0,1)$ because $v_i<1$
by~\eqref{eq:forecastrange} and $q_i<1$. By construction $Y\supseteq X$.

Given $X$ the coordinates of $Y$ are independent, and the conditional distribution of each $Y_k$ depends
only on $X_k$ and on $X_{\prec k}$. Hence, given $X_{\prec i}$, the random objects $Y_{\prec i}$ and $X_i$
are conditionally independent, so that $\Pr(X_i=1\mid X_{\prec i},Y_{\prec i})=v_i$; and given $X_i$ and
$X_{\prec i}$ the coordinate $Y_i$ is independent of $Y_{\prec i}$. Consequently
\begin{equation}\label{eq:couplingprob}
\Pr\bigl(Y_i=1\mid X_{\prec i},\,Y_{\prec i}\bigr)=v_i+(1-v_i)\,\frac{(q_i-v_i)_+}{1-v_i}=\max(v_i,q_i),
\end{equation}
and $\Pr(Y_i=1\mid Y_{\prec i})=\E\bigl[\max(v_i,q_i)\mid Y_{\prec i}\bigr]$.

Let $\mu_q$ be the product measure with the biases $q_i$ on the cube of the free coordinates, and
$\Law(Y)$ the distribution of $Y$.

By the chain rule for the relative entropy with respect to a product
measure, by Jensen's inequality for the convex function $v\mapsto\Dbin v{q_i}$, and
by~\eqref{eq:couplingprob},
\begin{align*}
\Dbin{\Law(Y)}{\mu_q}&\by{chain rule}{=}\sum_i\E\,\Dbin{\Pr(Y_i=1\mid Y_{\prec i})}{q_i}\\
&\by{Jensen, \eqref{eq:couplingprob}}{\le}\sum_i\E_P\,\Dbin{\max(v_i,q_i)}{q_i}=\sum_i\E_P\bigl[1_{\{v_i>q_i\}}\,\Dbin{v_i}{q_i}\bigr].
\end{align*}

For $p\le q\le v$ in $(0,1)$ the difference
\[\Dbin vp-\Dbin vq=v\ln\frac qp+(1-v)\ln\frac{1-q}{1-p}\]
is an affine function of $v$ with the slope
$\ln\bigl(q\,(1-p)/(p\,(1-q))\bigr)\ge0$, and its value at $v=q$ is $\Dbin qp\ge0$. So
$\Dbin vq\le\Dbin vp$ for $v\ge q$, and
\begin{equation}\label{eq:couplingbound}
\Dbin{\Law(Y)}{\mu_q}\ \le\ \sum_i\E_P\bigl[1_{\{v_i>q_i\}}\,\Dbin{v_i}{p_i}\bigr]=\Dstr .
\end{equation}

The function $h_J$ is increasing and $Y\supseteq X$, so
\[
\E_P\ln h_J=\E\ln h_J(X)\ \le\ \E\ln h_J(Y).
\]

Let $f$ be the density of $\Law(Y)$ with respect to $\mu_q$. The following display is the computation of Step~1 of the proof of Proposition~\ref{prop:coupling}, at the biases $q$.
By Jensen's inequality for the logarithm, and then because $\E[h_J(Y)/f(Y)]$ is the integral of $h_J$ under $\mu_q$ over the points where $f>0$,
\begin{align*}
\E\ln h_J(Y)=\E\ln\frac{h_J(Y)}{f(Y)}+\E\ln
f(Y)&\ \by{Jensen}{\le}\ \ln\E\,\frac{h_J(Y)}{f(Y)}+\Dbin{\Law(Y)}{\mu_q}\\*
&\ \le\ \ln\E_{\mu_q}h_J+\Dbin{\Law(Y)}{\mu_q}.
\end{align*}

The mean
$\E_{\mu_q}h_J$ is $\Mpin[q,]{J}(h)$, the integral of $h$ under $\mu_q$ with the coordinates of $J$ fixed
to one, and the constraint~\eqref{eq:tests} at the biases $q$ for the set $S=J$ says that it is at most
$\ee^{\gamma\abs J}$. With~\eqref{eq:couplingbound},
\begin{equation}\label{eq:jensenend}
\E_P\ln h_J\ \le\ \Dstr+\gamma\abs J .
\end{equation}

By Lemma~\ref{lem:maximizer}, $\Phi(P)=D(P)$. With $\eta=s\gamma$ for the equality, the value of~\eqref{eq:objective} at $(J,P)$ is therefore
\begin{align*}
t\,D(P)-E(P)-\eta\abs J+s\,\E_P\ln h_J&\by{\eqref{eq:jensenend}}{\le}t\,D(P)-E(P)-\eta\abs J+s\,\Dstr+s\gamma\abs J\\
&\ =\ t\,D(P)+s\,\Dstr-E(P)\by{\eqref{eq:order}}{\le}0 .
\end{align*}

\emph{Step 2: comparison with the pair $(\emptyset,Q)$.} The pair that consists of the empty set and the
distribution $Q$ on $\cube n$ is one of the pairs among which~\eqref{eq:objective} is maximized, and
$h_\emptyset=h$. By Step~1,
\[
t\,\Phi(Q)-E(Q)+s\,\E_Q\ln h\ \le\ 0 .
\]
Since $\Phi(Q)\ge0$ by Lemma~\ref{lem:split}(i) and $s>0$, this gives $\E_Q\ln h\le E(Q)/s$ for every
positive test $h$ at the biases $q$.

\emph{Step 3: all tests.} Let $h$ be a test at the biases $q$ and $0<\eps<1$. The function
$(1-\eps)\,h+\eps$ is positive and increasing, and for every set $S$
\[
\Mpin[q,]{S}\bigl((1-\eps)\,h+\eps\bigr)=(1-\eps)\,\Mpin[q,]{S}(h)+\eps\ \by{\eqref{eq:tests}}{\le}\ (1-\eps)\,\ee^{\gamma\abs S}+\eps\ \le\ \ee^{\gamma\abs S}.
\]
So it is a positive test at the biases $q$, and Step~2 applies to it. Since
$(1-\eps)\,h+\eps\ge(1-\eps)\,h$,
\[
\E_Q\ln h\ \le\ \E_Q\ln\bigl((1-\eps)\,h+\eps\bigr)-\ln(1-\eps)\ \by{Step 2}{\le}\ \frac{E(Q)}s-\ln(1-\eps).
\]

Letting $\eps\to0$ gives $\E_Q\ln h\le E(Q)/s$ for every test $h$ at the biases $q$, and the supremum
over these tests is $V_Q(q)\le E(Q)/s$.
\end{proof}

In both cases of Step~1 of the proof of Proposition~\ref{prop:small}(i), the only
constraint~\eqref{eq:tests} on the positive test $h$ that is used is the one for the set $S=J$ of the
maximizing pair. The monotonicity of $h$ is used as well, in two places: in Step~2 of the proof of
Lemma~\ref{lem:increasing}, and in the inequality $\E\ln h_J(X)\le\E\ln h_J(Y)$ of that Step~1.
\section{Proof of the scalar inequality}\label{sec:scalar}
The two sides of the scalar inequality~\eqref{eq:scalar} of Lemma~\ref{lem:scalar} are compared with the
number $\Psi(-d)$, which is positive for $d\ne0$; the case $d=0$ is Step~1 of the proof of
Lemma~\ref{lem:scalar} at the end of this section.

When the two biases tend to zero and the slopes stay in a bounded set, each cost divided
by $\Psi(-d)$ has an explicit bound for its limit superior and each gain divided by $\Psi(-d)$ has an
explicit limit. The inequality between these bounds and limits is proved in
Propositions~\ref{prop:pairneg} and~\ref{prop:pairpos}.

When a slope is large and the bias is at most $\ee^{-483}$, each cost is at most the gain with the same
bias and with $U=\Uzero$ (Proposition~\ref{prop:largeslopes}).

The term $\eps\Psi$ of $U_\eps$ makes the inequality between the
limits strict, and a compactness argument then gives the number $p_*(\eps)$.

Throughout this section $0<p<1$, the threshold $\tau\ge0$ is arbitrary, and $(y_i,y_j,d)$ is a triple of
real numbers with $y_i,y_j\ge0$ and $d\le\min(y_i,y_j)$; we call such a triple \emph{admissible}.

The
numbers $v_0$, $v_1$, $\dtil$, $w_1$, $w_0$, the cost $\Cost_p$ and the gain $\Gain_{p,U}$ are those
of~\eqref{eq:scalarobjects}, and we omit their arguments when these are $(y_i,y_j,d)$.

We write
\[
z_i=y_i-\max(d,0),\qquad z_j=y_j-\max(d,0),\qquad \Delta=\bigl(\sqrt{w_1}-\sqrt{w_0}\bigr)^2
\]
for the two \emph{reduced slopes} and for the squared difference of the roots of the two values $w_1$
and $w_0$ of the weight function.

The
reduced slopes are nonnegative, the two numbers $y_i-d$ and $y_i$ are $z_i$ and $z_i+\abs d$ in some
order, and the interval with the endpoints $y_j-d$ and $y_j$ is $[z_j,z_j+\abs d]$.

The parameters $s$ and $t$ of the earlier sections play no part in this section, and the
letters $s$ and $t$ serve here for variables of integration and for auxiliary numbers that are defined
in the proof in which they occur.

The two inequalities between the limits are~\eqref{eq:pairneg}, for negative $d$, and~\eqref{eq:pairpos},
for positive $d$. Each is an inequality between explicit functions of the reduced slopes $z_i,z_j\ge0$
and of a number $b\ge0$ in the place of $\abs d$. Its left side is $\ee^{z_i}$ times the bound for the
first cost of~\eqref{eq:scalar} plus $\ee^{z_j}$ times the bound for the second cost, and its right side
is the same combination of the limits of the two gains with $\Uzero$ in the place of $U_\eps$.

The factors $\ee^{y_i}$ and $\ee^{y_j}$ of~\eqref{eq:scalar} are $\ee^{z_i}$ and $\ee^{z_j}$ times
$\ee^{\max(d,0)}$, a positive factor common to the four terms of~\eqref{eq:scalar}.

The limits of the gains are the means $\Umean{+}{b}(z)$ and $\Umean{-}{b}(z)$ of~\eqref{eq:means}, which
average the function $\Uzero^\sharp$ of~\eqref{eq:Ubounds} over the interval $[z,z+b]$ with two
probability densities.

In the bounds for the costs, the function
$\Xib b(z)$ of~\eqref{eq:Xi} bounds the quotient $\Delta/\Psi(-\abs d)$ in the limit, at $z=z_i$ and
$b=\abs d$.

For negative $d$ the numbers $\Psi(-\abs d)$ and $\Psi(-d)$ are different, and
$\Psi(-\abs d)/\Psi(-d)\le3/(3+\abs d)$ by~\eqref{eq:psielem}. The bound~\eqref{eq:costneg} uses this
inequality: its right side $6/(3+b+2z)$ is $3/(3+b)$ times $2\,\Xib b(z)$.

The quotient of the cost by $\Delta$ is at most $2$ for negative $d$; for positive $d$ it is
at most $\Ups(z_j)$ for every bias and at most $(1+z_j)\,\Upst b(z_i)$ in the limit, with the functions
$\Ups$ and $\Upst b$ of~\eqref{eq:Upsilon}.

Lemmas~\ref{lem:gapform} to~\ref{lem:costlimit} treat the limit of small
biases: for biases that tend to zero and admissible triples that converge, with arbitrary thresholds,
Lemma~\ref{lem:gainlimit} gives the limits of the gains and Lemma~\ref{lem:costlimit} the bounds for the
costs.

The two signs of the interaction slope $d$ are then treated separately, and in both cases an
exchange of the two arguments (Lemma~\ref{lem:exchange}) leaves a comparison at one reduced slope. For
$d<0$ this comparison is the bound~\eqref{eq:negscalar}, and for $d>0$ it is Lemma~\ref{lem:diagonal}, the
comparison of the two sides of~\eqref{eq:pairpos} at two equal arguments $z_i=z_j$.

The polynomial $\Poly(z,b)$ occurs in the proof of Lemma~\ref{lem:diagonal}: it is the
difference of the two sides of that lemma after multiplication by the denominators.

For large
slopes, Lemma~\ref{lem:onesided} and Proposition~\ref{prop:largeslopes} show that each cost is at most
the gain with the same bias and with $U=\Uzero$ when the bias is at most $\ee^{-483}$ and
$\max(y_i,y_j,\abs d)\ge508$.

The proof of Lemma~\ref{lem:scalar} is by contradiction. Suppose that~\eqref{eq:scalar} fails for
triples at biases that tend to zero. These triples are bounded by
Proposition~\ref{prop:largeslopes}, and a subsequence of them converges. By~\eqref{eq:pairneg}
or~\eqref{eq:pairpos} the gains exceed the costs in the limit, because the term $\eps\Psi$ of $U_\eps$
adds $\eps$ to the limit of each gain.

Some of the numerical constants are the values at which two bounds of this section are equal. One is the
coefficient $2$ of $\Psi$ in $\Uzero$; the equality is described after
Proposition~\ref{prop:pairpos}. A second is the pair of coefficients $\frac{22}{25}$ and $\frac3{25}$
of~\eqref{eq:costpos}: with them the right side of~\eqref{eq:costpos}, at the point given in the paragraph
after the proof of Lemma~\ref{lem:costlimit}, equals the lower bound~\eqref{eq:meanplusb} for the mean $\Umean{+}{b}$. A third is the
number $27$ of Lemma~\ref{lem:onesided}, the positive root of $\Uzero^\sharp(z)=2+z$.

The numbers $1.42$ and $78$
of Lemma~\ref{lem:onesided} and the numbers $\ee^{-483}$ and $508$ of Proposition~\ref{prop:largeslopes}
are choices of convenience: Lemma~\ref{lem:onesided} is used only in the proof of that proposition. The
proof of Lemma~\ref{lem:scalar} uses the proposition only to bound the slopes, and any two numbers with
the property stated in the proposition serve there.

As noted with the definitions~\eqref{eq:scalarobjects}, the numbers $v_0=\tilt p(y_i)$ and
$v_1=\tilt p(y_i-d)$ lie in $[p,1)$, the number $\dtil$ lies between $0$ and $d$, and the ratio
$u=\ee^{d-y_j}$ in the definition of $\Cost_p$ lies in $(0,1]$.

Since
$\ee^{-\dtil}=(1-v_0)+v_0\,\ee^{-d}$ is the mean of $1$ and $\ee^{-d}$ with the positive coefficients
$1-v_0$ and $v_0$, the number $\dtil$ lies strictly between $0$ and $d$ when $d\ne0$.

The tilt
$\tilt p(y)=p\,\ee^{y}/(1-p+p\,\ee^{y})$ is increasing in $y$, with $\tilt p(0)=p$ and
\begin{equation}\label{eq:tiltodds}
\frac{\tilt p(y)}{1-\tilt p(y)}=\frac{p\,\ee^{y}}{1-p},\qquad 1-\tilt p(y)=\frac{1-p}{1-p+p\,\ee^{y}} .
\end{equation}
Hence $v_1<v_0$ when $d>0$ and $v_1>v_0$ when $d<0$.

The logarithms of the last two identities
of~\eqref{eq:dtil} are
\begin{equation}\label{eq:logratios}
\ln\frac{v_0}{v_1}=d-\dtil,\qquad \ln\frac{1-v_0}{1-v_1}=-\dtil .
\end{equation}

We use four elementary bounds for the function $\Psi(y)=\ee^{y}-1-y$: for every $y\ge0$,
\begin{equation}\label{eq:psielem}
\tfrac12\,y^2\,\ee^{-y}\ \le\ \Psi(-y)\ \le\ \tfrac12\,y^2,\qquad
\Psi(y)\ \ge\ \tfrac12\,y^2+\tfrac16\,y^3,\qquad
\bigl(1-\ee^{-y}\bigr)^2\ \le\ 2\,\Psi(-y).
\end{equation}
The bound for $\Psi(y)$ is read off the exponential series. In each of the other three inequalities the
two sides are equal at $y=0$, and their derivatives are in the asserted order for $y\ge0$: the derivative
of $\Psi(-y)-\tfrac12y^2\ee^{-y}$ is $\ee^{-y}\bigl(\ee^{y}-1-y+\tfrac12y^2\bigr)\ge0$, the derivative
$1-\ee^{-y}$ of $\Psi(-y)$ is at most $y$, and the derivative $2\,\ee^{-y}(1-\ee^{-y})$ of
$(1-\ee^{-y})^2$ is at most $2\,(1-\ee^{-y})$. In particular $\Psi(-d)>0$ for every $d\ne0$.

The first lemma writes the gain as an integral of $\Usharp=U''-U'$ against a nonnegative density on the
interval $[z_j,z_j+\abs d]$.

\begin{lemma}\label{lem:gapform}
Let $U$ be a twice continuously differentiable function on $[0,\infty)$, let $0<p<1$, and let
$(y_i,y_j,d)$ be admissible. Then
\begin{equation}\label{eq:gapform}
\Gain_{p,U}(y_i,y_j,d)=\int_0^{d-\dtil}\bigl(1-\ee^{-s}\bigr)\,\Usharp(y_j-d+s)\,\dd s
+\frac{1-v_0}{v_0}\int_0^{-\dtil}\bigl(1-\ee^{-s}\bigr)\,\Usharp(y_j+s)\,\dd s ,
\end{equation}
where an integral from $0$ to a negative number is read as minus the integral over the reversed interval.
Moreover:
\begin{enumerate}
\item[(a)] $\Gain_{p,\Psi}(y_i,y_j,d)=\Psi(\dtil-d)+\frac{1-v_0}{v_0}\,\Psi(\dtil)$; this number is positive
when $d\ne0$, and it is zero when $d=0$;
\item[(b)] the number $\Gain_{p,U}$ lies between $\Gain_{p,\Psi}$ times the smallest value and
$\Gain_{p,\Psi}$ times the largest value of $\Usharp$ on the interval $[z_j,z_j+\abs d]$;
\item[(c)] $\Gain_{p,U_\eps}=\Gain_{p,\Uzero}+\eps\,\Gain_{p,\Psi}$ for every $\eps\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the gain is a Jensen gap in the variable $\ee^{y}$.} In this proof $f$ is the function
$f(t)=U(\ln t)$ of $t\ge1$. Then
\[
f'(t)=\frac{U'(\ln t)}{t},\qquad f''(t)=\frac{U''(\ln t)-U'(\ln t)}{t^{2}}=\frac{\Usharp(\ln t)}{t^{2}} .
\]

The points $\ee^{y_j-d}$ and $\ee^{y_j}$, with the coefficients $v_0$ and $1-v_0$, have the mean
$\ee^{y_j}\bigl((1-v_0)+v_0\,\ee^{-d}\bigr)=\ee^{y_j-\dtil}$. Multiplying the definition of
$\Gain_{p,U}$ in~\eqref{eq:scalarobjects} by $v_0$ gives
\[
v_0\,\Gain_{p,U}=v_0\,f\bigl(\ee^{y_j-d}\bigr)+(1-v_0)\,f\bigl(\ee^{y_j}\bigr)-f\bigl(\ee^{y_j-\dtil}\bigr).
\]

\emph{Step 2: Taylor's formula at the mean.} For every $t_1\ge1$, Taylor's formula with integral remainder
at the point $\ee^{y_j-\dtil}$ reads
\[
f(t_1)=f\bigl(\ee^{y_j-\dtil}\bigr)+f'\bigl(\ee^{y_j-\dtil}\bigr)\,\bigl(t_1-\ee^{y_j-\dtil}\bigr)
+\int_{\ee^{y_j-\dtil}}^{t_1}(t_1-t)\,f''(t)\,\dd t .
\]

We take $t_1=\ee^{y_j-d}$ and $t_1=\ee^{y_j}$, multiply by $v_0$ and $1-v_0$, and add. The constant terms
add up to $f(\ee^{y_j-\dtil})$, and the linear terms cancel because $\ee^{y_j-\dtil}$ is the mean of the
two points. With Step~1,
\[
v_0\,\Gain_{p,U}=v_0\int_{\ee^{y_j-\dtil}}^{\ee^{y_j-d}}\bigl(\ee^{y_j-d}-t\bigr)\,f''(t)\,\dd t
+(1-v_0)\int_{\ee^{y_j-\dtil}}^{\ee^{y_j}}\bigl(\ee^{y_j}-t\bigr)\,f''(t)\,\dd t .
\]

\emph{Step 3: logarithmic variables.} In the first integral we substitute $t=\ee^{y_j-d+s}$, so that
$\dd t=t\,\dd s$ and $s$ runs from $d-\dtil$ to $0$. By Step~1 the integrand becomes
\[
\bigl(\ee^{y_j-d}-\ee^{y_j-d+s}\bigr)\,\frac{\Usharp(y_j-d+s)}{\ee^{2(y_j-d+s)}}\,\ee^{y_j-d+s}\,\dd s
=\bigl(\ee^{-s}-1\bigr)\,\Usharp(y_j-d+s)\,\dd s .
\]
Exchanging the limits of integration changes the sign, and the first integral equals the first integral
of~\eqref{eq:gapform}. The substitution $t=\ee^{y_j+s}$, with $s$ from $-\dtil$ to $0$, treats the second
integral in the same way. Dividing by $v_0$ gives~\eqref{eq:gapform}.

\emph{Step 4: the two densities are nonnegative.} In the first integral of~\eqref{eq:gapform} the variable $s$
runs between $0$ and $d-\dtil$. If $d-\dtil\ge0$, the factor $1-\ee^{-s}$ is nonnegative on $[0,d-\dtil]$.
If $d-\dtil<0$, the integral equals $\int_{d-\dtil}^{0}(\ee^{-s}-1)\,\Usharp(y_j-d+s)\,\dd s$, and
$\ee^{-s}-1\ge0$ on $[d-\dtil,0]$.

In both cases the first term of~\eqref{eq:gapform} is the integral of
$\Usharp$ against a nonnegative density over points between $y_j-d$ and $y_j-\dtil$. In the same way the
second term is the integral of $\Usharp$ against a nonnegative density over points between $y_j-\dtil$
and $y_j$. All these points lie in $[z_j,z_j+\abs d]$, because $\dtil$ lies between $0$ and $d$.

\emph{Step 5: parts (a), (b), (c).} For $U=\Psi$ we have $\Psi''-\Psi'=\ee^{y}-(\ee^{y}-1)=1$, and
$\int_0^{t}(1-\ee^{-s})\,\dd s=t-1+\ee^{-t}=\Psi(-t)$ for every real $t$. So~\eqref{eq:gapform} gives
$\Gain_{p,\Psi}=\Psi(\dtil-d)+\frac{1-v_0}{v_0}\Psi(\dtil)$, and this number is the total mass of the two densities
of Step~4. Since $\Psi$ is positive except at $0$, and $\dtil\ne0$ exactly when $d\ne0$, the number
$\Gain_{p,\Psi}$ is positive for $d\ne0$ and zero for $d=0$.

Part~(b) follows: $\Gain_{p,U}$ is the
integral of $\Usharp$ against nonnegative densities of total mass $\Gain_{p,\Psi}$ that are carried by
$[z_j,z_j+\abs d]$.

Part~(c) holds because $\Gain_{p,U}$ is linear in $U$ and $U_\eps=\Uzero+\eps\Psi$.
\end{proof}

By~\eqref{eq:gainPsi} the number in part~(a) is the relative entropy $\Dbin{v_0}{v_1}$ divided by $v_0$.

The square roots of $w_1$ and $w_0$ are values of the function $\xihat p(y)=\xi_p(\tilt p(y))$,
clipped at $\tau$, where $\xi_p(v)=\sqrt{\Dbin vp/v}$; a number $t$ clipped at $\tau$ is the number
$(t-\tau)_+$, the positive part of its difference with the threshold.

As $p\to0$ the function $\xihat p$
tends to
\[
\xizero(y)=\sqrt{\Psi(-y)}\qquad(y\ge0),
\]
and the next lemma makes the convergence explicit. Its proof uses two bounds for the logarithm: for
every $s\ge0$,
\begin{equation}\label{eq:logelem}
s\ \le\ (1+s)\ln(1+s)\ \le\ s+\tfrac12\,s^2,\qquad s-\tfrac12\,s^2\ \le\ \ln(1+s)\ \le\ s .
\end{equation}
In each chain the three members are equal at $s=0$, and their derivatives are in the asserted order:
$1\le1+\ln(1+s)\le1+s$ in the first chain and $1-s\le1/(1+s)\le1$ in the second.

\begin{lemma}\label{lem:xihat}
Let $0<p<1$. For every $y\ge0$,
\begin{equation}\label{eq:xihatformula}
\xihat p(y)^2=y-\frac{(1-p+p\,\ee^{y})\,\ln(1-p+p\,\ee^{y})}{p\,\ee^{y}} .
\end{equation}
Moreover:
\begin{enumerate}
\item[(a)] $0\le\Psi(-y)-\xihat p(y)^2\le p\,(\cosh y-1)$ for every $y\ge0$;
\item[(b)] the function $y\mapsto\xihat p(y)^2$ is differentiable on $[0,\infty)$, and for every $y\ge0$
\[
\Bigl(1-\tfrac p2\,(\ee^{y}+1)\Bigr)\bigl(1-\ee^{-y}\bigr)\ \le\ \frac{\dd}{\dd y}\,\xihat p(y)^2
=\frac{1-p}{p}\,\ee^{-y}\,\ln\bigl(1-p+p\,\ee^{y}\bigr)\ \le\ 1-\ee^{-y};
\]
in particular $\xihat p$ is increasing on $[0,\infty)$, and $\xihat p(0)=0$;
\item[(c)] for all $0\le y'\le y$ with $p\,\ee^{2y}\le\frac12$,
\[
\Bigl\lvert\bigl(\xihat p(y)-\xihat p(y')\bigr)-\bigl(\xizero(y)-\xizero(y')\bigr)\Bigr\rvert\ \le\ p\,\ee^{2y}\,(y-y').
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the formula.} Let $v=\tilt p(y)$. By~\eqref{eq:tiltodds},
$v/p=\ee^{y}/(1-p+p\,\ee^{y})$ and ${(1-v)/(1-p)}=1/(1-p+p\,\ee^{y})$. Hence
\[
\Dbin vp=v\ln\frac vp+(1-v)\ln\frac{1-v}{1-p}=v\,y-\ln\bigl(1-p+p\,\ee^{y}\bigr),
\]
and dividing by $v=p\,\ee^{y}/(1-p+p\,\ee^{y})$ gives~\eqref{eq:xihatformula}.

\emph{Step 2: part (a).} Put $s=p\,(\ee^{y}-1)\ge0$, so that $1+s=1-p+p\,\ee^{y}$ and
$s/(p\,\ee^{y})=1-\ee^{-y}$. Dividing the first chain of~\eqref{eq:logelem} by $p\,\ee^{y}$ gives
\[
1-\ee^{-y}\ \le\ \frac{(1-p+p\,\ee^{y})\ln(1-p+p\,\ee^{y})}{p\,\ee^{y}}\ \le\ \bigl(1-\ee^{-y}\bigr)\Bigl(1+\tfrac p2\,(\ee^{y}-1)\Bigr).
\]
We subtract this from $y$ and use~\eqref{eq:xihatformula} and $y-(1-\ee^{-y})=\Psi(-y)$:
\[
\Psi(-y)-\tfrac p2\,\bigl(1-\ee^{-y}\bigr)\bigl(\ee^{y}-1\bigr)\ \le\ \xihat p(y)^2\ \le\ \Psi(-y).
\]
Since $(1-\ee^{-y})(\ee^{y}-1)=\ee^{y}+\ee^{-y}-2=2\,(\cosh y-1)$, this is part~(a).

\emph{Step 3: part (b).} The function $y\mapsto\ln(1-p+p\,\ee^{y})$ has the derivative $\tilt p(y)$, and
$\tilt p'=\tilt p\,(1-\tilt p)$. By~\eqref{eq:xihatformula},
$\xihat p(y)^2=y-\ln(1-p+p\,\ee^{y})/\tilt p(y)$, so
\[
\frac{\dd}{\dd y}\,\xihat p(y)^2
=1-\frac{\tilt p(y)^2-\ln(1-p+p\,\ee^{y})\,\tilt p(y)\,\bigl(1-\tilt p(y)\bigr)}{\tilt p(y)^2}
=\frac{1-\tilt p(y)}{\tilt p(y)}\,\ln\bigl(1-p+p\,\ee^{y}\bigr),
\]
and $(1-\tilt p(y))/\tilt p(y)=(1-p)\,\ee^{-y}/p$ by~\eqref{eq:tiltodds}. With this identity the display is the formula for the
derivative.

With $s=p\,(\ee^{y}-1)$ as in Step~2, the second chain of~\eqref{eq:logelem} gives
\[
(1-p)\bigl(1-\tfrac s2\bigr)\bigl(1-\ee^{-y}\bigr)\ \le\ \frac{1-p}{p}\,\ee^{-y}\,\ln(1+s)\ \le\ (1-p)\bigl(1-\ee^{-y}\bigr),
\]
and $(1-p)(1-\frac s2)\ge1-p-\frac s2=1-\frac p2(\ee^{y}+1)$. The derivative is positive for $y>0$, so
$\xihat p^{\,2}$ and $\xihat p$ are increasing, and~\eqref{eq:xihatformula} gives $\xihat p(0)^2=0$.

\emph{Step 4: part (c).} Let $0<t\le y$, where $p\,\ee^{2y}\le\frac12$. Both $\xihat p(t)$ and
$\xizero(t)$ are positive, and the derivatives of $\xihat p$ and $\xizero$ at $t$ are the derivatives of
their squares divided by $2\,\xihat p(t)$ and by $2\,\xizero(t)$. Hence
\[
\frac{\xihat p'(t)}{\xizero'(t)}=\frac{\frac{\dd}{\dd t}\,\xihat p(t)^2}{1-\ee^{-t}}\cdot\frac{\xizero(t)}{\xihat p(t)} .
\]
By part~(b) the first factor lies in $[1-\frac p2\,(\ee^{t}+1),1]$, and this interval is contained in
$[1-p\,\ee^{t},1]$ because $\frac12(\ee^{t}+1)\le\ee^{t}$.

For the second factor we compare $\cosh t-1$
with $\Psi(-t)$: the coefficient $1/(2k)!$ of $t^{2k}$ in $\cosh t-1$ is at most the coefficient
$1/(2\,(2k-2)!)$ of $t^{2k}$ in $\frac12t^2\ee^{t}$, so
$\cosh t-1\le\frac12t^2\,\ee^{t}\le\ee^{2t}\,\Psi(-t)$ by~\eqref{eq:psielem}. Moreover $(1-s)^{-1/2}\le1+s$ for $0\le s\le\frac12$, because
$(1+s)^2(1-s)=1+s\,(1-s-s^2)\ge1$ there. With part~(a), and with this inequality in the last step,
\[
\bigl(1-p\,\ee^{2t}\bigr)\,\xizero(t)^2\ \le\ \xihat p(t)^2\ \le\ \xizero(t)^2,
\qquad\text{so}\qquad 1\ \le\ \frac{\xizero(t)}{\xihat p(t)}\ \le\ \bigl(1-p\,\ee^{2t}\bigr)^{-1/2}\ \le\ 1+p\,\ee^{2t}.
\]

The quotient $\xihat p'(t)/\xizero'(t)$ is the product of a
number in $[1-p\,\ee^{t},1]$ and a number in ${[1,1+p\,\ee^{2t}]}$, where $1-p\,\ee^{t}>0$ and
$\ee^{t}\le\ee^{2t}\le\ee^{2y}$. It therefore lies in
$[1-p\,\ee^{2y},1+p\,\ee^{2y}]$. By~\eqref{eq:psielem},
$0<\xizero'(t)=(1-\ee^{-t})/(2\sqrt{\Psi(-t)})\le1/\sqrt2$, and so
\[
\bigl\lvert\xihat p'(t)-\xizero'(t)\bigr\rvert\ \le\ p\,\ee^{2y}\qquad(0<t\le y).
\]

The function $\xihat p-\xizero$ is continuous on $[y',y]$ and differentiable on $(y',y)$, and the mean
value theorem gives part~(c).
\end{proof}

By Lemma~\ref{lem:gapform}(b) every gain $\Gain_{p,U}$ is the number $\Gain_{p,\Psi}$ times a number
between the smallest and the largest value of $\Usharp$ on $[z_j,z_j+\abs d]$. The next lemma compares
$\Gain_{p,\Psi}$ with $\Psi(-d)$.

\begin{lemma}\label{lem:gainpsi}
Let $0<p\le\frac12$ and let $(y_i,y_j,d)$ be admissible. Then
\begin{equation}\label{eq:gainpsi}
\bigl(1-2p\,\ee^{y_i+2\abs d}\bigr)\,\Psi(-d)\ \le\ \Gain_{p,\Psi}(y_i,y_j,d)\ \le\ \Psi(-d).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The upper bound.} Since $\ee^{-\dtil}=1-v_0\,(1-\ee^{-d})$, the identity~\eqref{eq:gainPsi} gives
\[
\Gain_{p,\Psi}=d-\frac{\dtil}{v_0}=d+\frac1{v_0}\,\ln\bigl(1-v_0\,(1-\ee^{-d})\bigr).
\]
The number $s=v_0\,(1-\ee^{-d})$ is less than $1$, and $\ln(1-s)\le-s$. Hence
$\Gain_{p,\Psi}\le d-(1-\ee^{-d})=\Psi(-d)$, which is the upper bound.

For the lower bound, by~\eqref{eq:tiltodds} and
$p\le\frac12$ we have $v_0\le v_0/(1-v_0)=p\,\ee^{y_i}/(1-p)\le2p\,\ee^{y_i}$.

\emph{The lower bound for $d\ge0$.} Here $0\le s\le v_0<1$. The series
$-\ln(1-s)=\sum_{k\ge1}s^{k}/k$ gives $-\ln(1-s)\le s+\frac12s^2\sum_{k\ge0}s^{k}=s+s^2/(2\,(1-s))$, and
therefore
\begin{align*}
\Gain_{p,\Psi}=d+\frac{\ln(1-s)}{v_0}
&\ \ge\ d-\frac{s}{v_0}-\frac{s^2}{2\,v_0\,(1-s)}\\*
&\ \by{$s\le v_0$}{\ge}\ d-\bigl(1-\ee^{-d}\bigr)-\frac{v_0\,(1-\ee^{-d})^2}{2\,(1-v_0)}\\*
&\ \by{\eqref{eq:psielem}}{\ge}\ \Psi(-d)\,\Bigl(1-\frac{v_0}{1-v_0}\Bigr)
\ \by{\eqref{eq:tiltodds}}{\ge}\ \bigl(1-2p\,\ee^{y_i}\bigr)\,\Psi(-d).
\end{align*}
The last member is at least the left side of~\eqref{eq:gainpsi}, because $\ee^{y_i}\le\ee^{y_i+2\abs d}$ and $\Psi(-d)\ge0$.

\emph{The lower bound for $d<0$.} Here $-s=v_0\,(\ee^{\abs d}-1)\ge0$, and
$\ln(1+t)\ge t-\frac12t^2$ for $t\ge0$ by~\eqref{eq:logelem}. With $t=-s$,
\[
\Gain_{p,\Psi}\ \ge\ d+\bigl(\ee^{\abs d}-1\bigr)-\frac{v_0}2\,\bigl(\ee^{\abs d}-1\bigr)^2
=\Psi(\abs d)-\frac{v_0}2\,\bigl(\ee^{\abs d}-1\bigr)^2 .
\]

Since $\ee^{\abs d}-1\le\abs d\,\ee^{\abs d}$ and $\Psi(\abs d)\ge\frac12d^2$ by~\eqref{eq:psielem}, we have
$(\ee^{\abs d}-1)^2\le2\,\ee^{2\abs d}\,\Psi(\abs d)$. So
$\Gain_{p,\Psi}\ge(1-v_0\,\ee^{2\abs d})\,\Psi(\abs d)\ge(1-2p\,\ee^{y_i+2\abs d})\,\Psi(-d)$, because
$\Psi(\abs d)=\Psi(-d)$ for $d<0$.
\end{proof}

The limits of the gains are means of the function
$\Uzero^\sharp(y)=2+\frac2{25}\bigl(\frac12y^2-y\bigr)$ of~\eqref{eq:Ubounds}, whose quadratic growth is
used in the bound~\eqref{eq:meanplusc} and in parts~(c) and~(e) of Lemma~\ref{lem:onesided}.

For $b>0$ and
$z\ge0$ put
\begin{equation}\label{eq:means}
\begin{aligned}
\Umean{+}{b}(z)&=\frac1{\Psi(-b)}\int_0^{b}\bigl(1-\ee^{-s}\bigr)\,\Uzero^\sharp(z+s)\,\dd s,\\
\Umean{-}{b}(z)&=\frac1{\Psi(b)}\int_0^{b}\bigl(\ee^{b-s}-1\bigr)\,\Uzero^\sharp(z+s)\,\dd s,
\end{aligned}
\end{equation}
and put $\Umean{+}{0}(z)=\Umean{-}{0}(z)=\Uzero^\sharp(z)$. The superscript is the sign of the interaction
slope $d$ for which the mean occurs as a limit in Lemma~\ref{lem:gainlimit}(c): the sign $+$ for $d>0$
and the sign $-$ for $d<0$.

Since
$\int_0^{b}(1-\ee^{-s})\,\dd s=\Psi(-b)$ and $\int_0^{b}(\ee^{b-s}-1)\,\dd s=\Psi(b)$, the two functions
$(1-\ee^{-s})/\Psi(-b)$ and $(\ee^{b-s}-1)/\Psi(b)$ of $s$
in~\eqref{eq:means} are probability densities on $[0,b]$, and $\Umean{+}{b}(z)$ and $\Umean{-}{b}(z)$ are
means of $\Uzero^\sharp$ over the interval $[z,z+b]$.

In the next lemma and later in this section, sequences are indexed by $k$, and the limit of a convergent
sequence $(y_{i,k})_{k\ge1}$ is written $y_{i,\infty}$; the same convention applies to $y_{j,k}$, $d_k$,
$z_{i,k}$ and $z_{j,k}$.

\begin{lemma}\label{lem:gainlimit}
Let $p_k\in(0,1)$ with $p_k\to0$, and let $(y_{i,k},y_{j,k},d_k)$ be admissible triples that converge to
$(y_{i,\infty},y_{j,\infty},d_\infty)$.
\begin{enumerate}
\item[(a)] For every twice continuously differentiable function $U$ on $[0,\infty)$,
\[
\Gain_{p_k,U}(y_{i,k},y_{j,k},d_k)\ \longrightarrow\ U(y_{j,\infty}-d_\infty)-U(y_{j,\infty})+\bigl(1-\ee^{-d_\infty}\bigr)\,U'(y_{j,\infty}).
\]
\item[(b)] If $d_k\ne0$ for every $k$, then $\Gain_{p_k,\Psi}(y_{i,k},y_{j,k},d_k)/\Psi(-d_k)\to1$.
\item[(c)] Suppose that either $d_k>0$ for every $k$ or $d_k<0$ for every $k$, and put
$z_{j,\infty}=y_{j,\infty}-\max(d_\infty,0)$. Then
\[
\frac{\Gain_{p_k,\Uzero}(y_{i,k},y_{j,k},d_k)}{\Psi(-d_k)}\ \longrightarrow\
\begin{cases}\Umean{+}{\abs{d_\infty}}(z_{j,\infty})&\text{if }d_k>0\text{ for every }k,\\[1mm]
\Umean{-}{\abs{d_\infty}}(z_{j,\infty})&\text{if }d_k<0\text{ for every }k.\end{cases}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We omit the index $k$. The convergent sequences are bounded. By~\eqref{eq:tiltodds},
$v_0\le v_0/(1-v_0)=p\,\ee^{y_i}/(1-p)$, which tends to $0$.

\emph{Part (a).} We have $\dtil=-\ln\bigl(1-v_0\,(1-\ee^{-d})\bigr)$, and $-\ln(1-s)/s\to1$ as $s\to0$.
Since $v_0\,(1-\ee^{-d})\to0$, it follows that $\dtil\to0$ and $\dtil/v_0\to1-\ee^{-d_\infty}$.

The
definition of the gain in~\eqref{eq:scalarobjects} can be written as
\[
\Gain_{p,U}=U(y_j-d)-U(y_j)+\frac{U(y_j)-U(y_j-\dtil)}{v_0}.
\]
By the mean value theorem $U(y_j)-U(y_j-\dtil)=\dtil\,U'(t)$ for some $t$ between $y_j-\dtil$ and $y_j$,
and $t\to y_{j,\infty}$. Since $U$ and $U'$ are continuous, the right side of the display tends to
$U(y_{j,\infty}-d_\infty)-U(y_{j,\infty})+(1-\ee^{-d_\infty})\,U'(y_{j,\infty})$.

\emph{Part (b).} For large $k$ we have $p\le\frac12$, and~\eqref{eq:gainpsi} places
$\Gain_{p,\Psi}/\Psi(-d)$ between $1-2p\,\ee^{y_i+2\abs d}$ and $1$. The lower bound tends to $1$.

\emph{Part (c) when $d_\infty\ne0$.} For every $y\ge0$ and every real $d\le y$, an integration by parts
gives the first line of the following display, and the second line is the first minus
\mbox{$\int_0^{d}(1-\ee^{-s})\,\Uzero'(y-d+s)\,\dd s$}:
\begin{align*}
\int_0^{d}\bigl(1-\ee^{-s}\bigr)\,\Uzero''(y-d+s)\,\dd s&=\bigl(1-\ee^{-d}\bigr)\,\Uzero'(y)-\int_0^{d}\ee^{-s}\,\Uzero'(y-d+s)\,\dd s,\\
\int_0^{d}\bigl(1-\ee^{-s}\bigr)\,\Uzero^\sharp(y-d+s)\,\dd s&=\bigl(1-\ee^{-d}\bigr)\,\Uzero'(y)-\int_0^{d}\Uzero'(y-d+s)\,\dd s\\
&=\Uzero(y-d)-\Uzero(y)+\bigl(1-\ee^{-d}\bigr)\,\Uzero'(y).
\end{align*}

By part~(a) with
$U=\Uzero$ and by $\Psi(-d_k)\to\Psi(-d_\infty)>0$, the quotient in part~(c) therefore tends to
\[
\frac1{\Psi(-d_\infty)}\int_0^{d_\infty}\bigl(1-\ee^{-s}\bigr)\,\Uzero^\sharp(y_{j,\infty}-d_\infty+s)\,\dd s .
\]

If $d_\infty>0$, then $y_{j,\infty}-d_\infty=z_{j,\infty}$ and the limit is $\Umean{+}{d_\infty}(z_{j,\infty})$.
If $d_\infty<0$, put $b=\abs{d_\infty}$, so that $z_{j,\infty}=y_{j,\infty}$; the substitution $s=t-b$
turns the integral into
\[
\int_{b}^{0}\bigl(1-\ee^{b-t}\bigr)\,\Uzero^\sharp(z_{j,\infty}+t)\,\dd t=\int_0^{b}\bigl(\ee^{b-t}-1\bigr)\,\Uzero^\sharp(z_{j,\infty}+t)\,\dd t,
\]
and $\Psi(-d_\infty)=\Psi(b)$, so the limit is $\Umean{-}{b}(z_{j,\infty})$.

\emph{Part (c) when $d_\infty=0$.} Here $z_{j,\infty}=y_{j,\infty}$, and the asserted limit is
$\Uzero^\sharp(y_{j,\infty})$. By Lemma~\ref{lem:gapform}(b) the quotient
$\Gain_{p,\Uzero}/\Gain_{p,\Psi}$ lies between the smallest and the largest value of $\Uzero^\sharp$ on
the interval with the endpoints $y_j-d$ and $y_j$. Both endpoints tend to $y_{j,\infty}$, and
$\Uzero^\sharp$ is continuous, so $\Gain_{p,\Uzero}/\Gain_{p,\Psi}\to\Uzero^\sharp(y_{j,\infty})$.
Part~(b) gives the same limit for $\Gain_{p,\Uzero}/\Psi(-d)$.
\end{proof}

Several means in this section are estimated by comparing two densities whose quotient is monotone.

\begin{lemma}\label{lem:monotoneratio}
Let $b>0$, and let $f$ and $\tilde f$ be probability densities on $[0,b]$ that are continuous and positive
on $(0,b)$. If the quotient $\tilde f/f$ is nonincreasing on $(0,b)$, then
\[
\int_0^{b}s\,\tilde f(s)\,\dd s\ \le\ \int_0^{b}s\,f(s)\,\dd s .
\]
If $\tilde f/f$ is nondecreasing on $(0,b)$, the inequality is reversed.
\end{lemma}

\begin{proof}
Let $s_0=\int_0^{b}s\,f(s)\,\dd s$, a point of $(0,b)$. Since $\int_0^{b}(s-s_0)\,f(s)\,\dd s=0$,
\[
\int_0^{b}s\,\tilde f(s)\,\dd s-s_0=\int_0^{b}(s-s_0)\,\tilde f(s)\,\dd s
=\int_0^{b}(s-s_0)\,\Bigl[\frac{\tilde f(s)}{f(s)}-\frac{\tilde f(s_0)}{f(s_0)}\Bigr]\,f(s)\,\dd s .
\]
If $\tilde f/f$ is nonincreasing, the bracket is nonpositive for $s>s_0$ and nonnegative for $s<s_0$, so
the integrand is nonpositive. If $\tilde f/f$ is nondecreasing, the integrand is nonnegative.
\end{proof}

We apply the lemma with three densities $f$ on $[0,b]$: the constant $1/b$, with mean $b/2$; the density
$2s/b^2$, with mean $2b/3$; and the density $2\,(b-s)/b^2$, with mean $b/3$.

For $b\ge0$ and $z\ge0$ put
\begin{equation}\label{eq:Xi}
\Xib b(z)=\frac{3+b}{3+b+2z}.
\end{equation}

\begin{lemma}\label{lem:rootdiff}
For all $z\ge0$ and $b\ge0$,
\begin{equation}\label{eq:rootdiff}%
\bigl(\xizero(z+b)-\xizero(z)\bigr)^2\ \le\ \Xib b(z)\,\Psi(-b).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: a series with nonnegative coefficients.} We claim that for every $y\ge0$
\begin{equation}\label{eq:series}
5\,\ee^{2y}-4\,(1+y+y^2)\,\ee^{y}-1-2y\ \ge\ 0,
\end{equation}
with strict inequality for $y>0$.

The coefficient of $y^{k}/k!$ in $\ee^{2y}$ is $2^{k}$. In
$(1+y+y^2)\,\ee^{y}$ it is $1+k+k(k-1)=1+k^2$, because the coefficients of $y^{k}$ in $y\,\ee^{y}$ and in
$y^2\ee^{y}$ are $k/k!$ and $k(k-1)/k!$. The coefficient of $y^{k}/k!$ on the left of~\eqref{eq:series}
is therefore $5\cdot2^{k}-4\,(1+k^2)$, reduced by $1$ for $k=0$ and by $2$ for $k=1$. Its values for
$k=0,1,2,3,4$ are
\[
5-4-1=0,\qquad 10-8-2=0,\qquad 20-20=0,\qquad 40-40=0,\qquad 80-68=12 .
\]

For $k\ge4$ we argue by induction: if $5\cdot2^{k}\ge4\,(1+k^2)$, then
\[
5\cdot2^{k+1}\ \ge\ 8\,(1+k^2)=4\,\bigl(1+(k+1)^2\bigr)+4\,(k^2-2k)\ \ge\ 4\,\bigl(1+(k+1)^2\bigr).
\]
So all coefficients are nonnegative and the coefficient of $y^4$ is positive.

\emph{Step 2: the function $y\mapsto(3+2y)\,\xizero'(y)^2$ is decreasing on $(0,\infty)$.} For $y>0$ we
have $\xizero'(y)=(1-\ee^{-y})/(2\,\xizero(y))$, so that
$4\,(3+2y)\,\xizero'(y)^2=(3+2y)\,(1-\ee^{-y})^2/\Psi(-y)$. The function $\Psi(-y)=\ee^{-y}-1+y$ has the
derivatives $1-\ee^{-y}$ and $\ee^{-y}$, and
\[
\frac{\dd}{\dd y}\frac{(3+2y)\,(1-\ee^{-y})^2}{\Psi(-y)}
=\frac{1-\ee^{-y}}{\Psi(-y)^2}\Bigl[2\,(1-\ee^{-y})\,\Psi(-y)+2\,(3+2y)\,\ee^{-y}\,\Psi(-y)-(3+2y)\,(1-\ee^{-y})^2\Bigr].
\]

The three terms in the bracket are
\begin{align*}
2\,(1-\ee^{-y})\,(\ee^{-y}-1+y)&=-2+2y+4\,\ee^{-y}-2y\,\ee^{-y}-2\,\ee^{-2y},\\
2\,(3+2y)\,\ee^{-y}\,(\ee^{-y}-1+y)&=-6\,\ee^{-y}+2y\,\ee^{-y}+4y^2\,\ee^{-y}+6\,\ee^{-2y}+4y\,\ee^{-2y},\\
-(3+2y)\,(1-\ee^{-y})^2&=-3-2y+6\,\ee^{-y}+4y\,\ee^{-y}-3\,\ee^{-2y}-2y\,\ee^{-2y},
\end{align*}
and their sum is
\[
-5+4\,(1+y+y^2)\,\ee^{-y}+(1+2y)\,\ee^{-2y}=-\ee^{-2y}\,\bigl[5\,\ee^{2y}-4\,(1+y+y^2)\,\ee^{y}-1-2y\bigr].
\]
By Step~1 this sum is negative for $y>0$, and the factor $(1-\ee^{-y})/\Psi(-y)^2$ is positive.

\emph{Step 3: a bound for a quotient of derivatives.} The function $\xizero'$ is positive on $(0,\infty)$.
Its square is the product of the two positive decreasing functions $(3+2y)\,\xizero'(y)^2$ and
$1/(3+2y)$, so $\xizero'$ is decreasing.

For $z\ge0$ and $s>0$, Step~2 at the points $s\le z+s$ gives
$(3+2s+2z)\,\xizero'(z+s)^2\le(3+2s)\,\xizero'(s)^2$, that is,
\begin{equation}\label{eq:derivratio}
\xizero'(z+s)\ \le\ \sqrt{\Xib{2s}(z)}\;\xizero'(s).
\end{equation}

\emph{Step 4: averaging.} Let $b>0$; for $b=0$ both sides of~\eqref{eq:rootdiff} vanish. Since
$\xizero(0)=0$ and $0<\xizero'\le1/\sqrt2$ on $(0,\infty)$ by~\eqref{eq:psielem}, we have
$\int_0^{b}\xizero'(s)\,\dd s=\xizero(b)$, and the function $f(s)=\xizero'(s)/\xizero(b)$ is a probability
density on $[0,b]$; in the rest of this proof $f$ is this density.

By~\eqref{eq:derivratio},
\[
\xizero(z+b)-\xizero(z)=\int_0^{b}\xizero'(z+s)\,\dd s\ \le\ \xizero(b)\int_0^{b}f(s)\,\sqrt{\Xib{2s}(z)}\;\dd s .
\]
The Cauchy--Schwarz inequality for the density $f$ gives
\[
\Bigl(\int_0^{b}f(s)\,\sqrt{\Xib{2s}(z)}\;\dd s\Bigr)^2\ \le\ \int_0^{b}f(s)\,\Xib{2s}(z)\,\dd s .
\]

The function $s\mapsto\Xib{2s}(z)=1-2z/(3+2s+2z)$ is nondecreasing and concave on $[0,\infty)$. By
Jensen's inequality the last integral is at most $\Xib{2s_0}(z)$, where $s_0=\int_0^{b}s\,f(s)\,\dd s$.

The density $f$ is decreasing by Step~3, so its quotient by the constant density $1/b$ is nonincreasing,
and Lemma~\ref{lem:monotoneratio} gives $s_0\le b/2$. Then $\Xib{2s_0}(z)\le\Xib b(z)$. Together,
\begin{align*}
\bigl(\xizero(z+b)-\xizero(z)\bigr)^2
&\ \by{\eqref{eq:derivratio}}{\le}\ \xizero(b)^2\,\Bigl(\int_0^{b}f(s)\,\sqrt{\Xib{2s}(z)}\;\dd s\Bigr)^2\\*
&\ \by{Cauchy--Schwarz}{\le}\ \xizero(b)^2\int_0^{b}f(s)\,\Xib{2s}(z)\,\dd s\\*
&\ \by{Jensen}{\le}\ \xizero(b)^2\;\Xib{2s_0}(z)\ \le\ \xizero(b)^2\;\Xib b(z)=\Xib b(z)\,\Psi(-b).\qedhere
\end{align*}
\end{proof}

The next lemma gives lower bounds for the means~\eqref{eq:means}, explicit functions of $z$ and $b$. The
bound~\eqref{eq:meanminus} is used in Proposition~\ref{prop:pairneg}, and the three bounds for
$\Umean{+}{b}$ are used in Lemma~\ref{lem:diagonal}.

\begin{lemma}\label{lem:kernels}
The densities and the means of~\eqref{eq:means} satisfy the following bounds.
\begin{enumerate}
\item[(a)] For every $b>0$,
\[
\frac b2\ \le\ \frac1{\Psi(-b)}\int_0^{b}s\,\bigl(1-\ee^{-s}\bigr)\,\dd s\ \le\ \frac{2b}3,\qquad
\frac1{\Psi(b)}\int_0^{b}s\,\bigl(\ee^{b-s}-1\bigr)\,\dd s\ \le\ \frac b3 .
\]
\item[(b)] For all $z\ge0$ and $b\ge0$,
\begin{align}
\Umean{-}{b}(z)&\ \ge\ 2-\tfrac2{25}\,\min\bigl(\tfrac12,\ z+\tfrac b3\bigr),\label{eq:meanminus}\\
\Umean{+}{b}(z)&\ \ge\ 2-\tfrac2{25}\,\bigl(z+\tfrac{2b}3\bigr),\label{eq:meanplusa}\\
\Umean{+}{b}(z)&\ \ge\ \tfrac{49}{25},\label{eq:meanplusb}\\
\Umean{+}{b}(z)&\ \ge\ 2+\tfrac2{25}\,\Bigl(\tfrac12\bigl(z+\tfrac b2\bigr)^2-z-\tfrac b2\Bigr)\qquad\text{if }z+\tfrac b2\ge1.\label{eq:meanplusc}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (a).} The density $(1-\ee^{-s})/\Psi(-b)$ is increasing in $s$, so its quotient by the
constant density is nondecreasing, and by Lemma~\ref{lem:monotoneratio} its mean is at least $b/2$. Its
quotient by the density $2s/b^2$ is a constant multiple of $(1-\ee^{-s})/s$. This function is the mean of
$\ee^{-t}$ over $0\le t\le s$, which is nonincreasing in $s$; so the mean of the density $(1-\ee^{-s})/\Psi(-b)$ is at most $2b/3$.

The
quotient of the density $(\ee^{b-s}-1)/\Psi(b)$ by the density $2\,(b-s)/b^2$ is a constant multiple of
$(\ee^{t}-1)/t$ at $t=b-s$. The function $(\ee^{t}-1)/t$ is the mean of $\ee^{t'}$ over $0\le t'\le t$,
which is nondecreasing in $t$, hence nonincreasing in $s$; so the mean of the density $(\ee^{b-s}-1)/\Psi(b)$ is at most $b/3$.

\emph{Part (b).} The function $y\mapsto\frac12y^2-y=\frac12(y-1)^2-\frac12$ is convex, it is at least
$-y$ and at least $-\frac12$ on $[0,\infty)$, and it is increasing on $[1,\infty)$.

Let $b>0$, let $f$ be
one of the two densities in~\eqref{eq:means}, and let $s_0$ be its mean. Then
\[
\int_0^{b}f(s)\,\Uzero^\sharp(z+s)\,\dd s=2+\frac2{25}\int_0^{b}f(s)\,\Bigl(\tfrac12(z+s)^2-(z+s)\Bigr)\,\dd s,
\]
and the last integral is at least $-(z+s_0)$, at least $-\frac12$, and, by Jensen's inequality, at least
$\frac12(z+s_0)^2-(z+s_0)$.

For the second density $s_0\le b/3$ by part~(a), and the first two of the three bounds for the integral
give~\eqref{eq:meanminus}.

For the first density $b/2\le s_0\le2b/3$. The first bound
gives~\eqref{eq:meanplusa} and the second gives~\eqref{eq:meanplusb}. If $z+b/2\ge1$, then
$z+s_0\ge z+b/2\ge1$, and the third bound gives~\eqref{eq:meanplusc} because $\frac12y^2-y$ is increasing
on $[1,\infty)$.

For $b=0$ the four inequalities are the same bounds for $\Uzero^\sharp(z)=2+\frac2{25}{\bigl(\frac12z^2-z\bigr)}$.
\end{proof}

The bound~\eqref{eq:meanplusc} grows quadratically in $z+\frac b2$. This growth comes from the term
$\frac2{25}{\bigl(\frac12y^2-y\bigr)}$ of $\Uzero^\sharp$, that is, from the cubic term $-y^3/75$ of
$\Uzero$, and the case~\eqref{eq:diagonalc} of Lemma~\ref{lem:diagonal} rests on this growth.

The bounds for the costs use two more functions. For $z\ge0$ and $b\ge0$ put
\begin{equation}\label{eq:Upsilon}
\Ups(z)=2+\frac z2+\frac{z^2}{12},\qquad \Upst b(z)=2-\frac{b}{3\,\bigl(z+b\vee\frac12\bigr)},
\end{equation}
where $b\vee\frac12$ is the larger of the numbers $b$ and $\frac12$. The cut-off at $\frac12$ serves
Lemma~\ref{lem:monotone}, and the reason for it is given after that lemma.

\begin{lemma}\label{lem:costbounds}
Let $0<p<1$, let $(y_i,y_j,d)$ be admissible with $d\ne0$, and let $\tau\ge0$. Then:
\begin{enumerate}
\item[(a)] $\Delta\le\Gain_{p,\Psi}$ and $\Delta\le\bigl(\xihat p(z_i+\abs d)-\xihat p(z_i)\bigr)^2$;
\item[(b)] if $d<0$, then $w_1\ge w_0$ and $\Cost_p\le2\,\Delta$;
\item[(c)] if $d>0$, then $w_1\le w_0$, and $\Cost_p\le\Ups(z_j)\,\Delta$ and $\Cost_p\le(2+z_j)\,\Delta$;
\item[(d)] if $d>0$, then
\[
\Cost_p\ \le\ (1+z_j)\,\Bigl(2-\frac23\Bigl(1-\frac{\xihat p(z_i)}{\xihat p(z_i+d)}\Bigr)\Bigr)\,\Delta .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the roots of $w_1$ and $w_0$; part (a).} By~\eqref{eq:scalarobjects},
$\sqrt{w_1}=(\xihat p(y_i-d)-\tau)_+$ and $\sqrt{w_0}=(\xihat p(y_i)-\tau)_+$, and $\xihat p$ is
increasing by Lemma~\ref{lem:xihat}(b). If $d<0$, then $y_i-d=z_i+\abs d$ and $y_i=z_i$, so $w_1\ge w_0$.
If $d>0$, then $y_i-d=z_i$ and $y_i=z_i+d$, so $w_1\le w_0$.

The map $t\mapsto(t-\tau)_+$ does not
increase distances, which gives the second inequality of part~(a). For the first, we apply
Lemma~\ref{lem:directed} to $v_1,v_0\in[p,1)$, with both values of $\xi_p$ clipped at $\tau$. Since
$\xi_p(v_1)=\xihat p(y_i-d)$ and $\xi_p(v_0)=\xihat p(y_i)$, the lemma reads $v_0\,\Delta\le\Dbin{v_0}{v_1}$, and
$\Dbin{v_0}{v_1}=v_0\,\Gain_{p,\Psi}$ by~\eqref{eq:gainPsi}.

\emph{Step 2: part (b).} By definition $\Cost_p=\psirem u(w_1,w_0)/u$ with $u=\ee^{d-y_j}$. For $d<0$ we
have $w_0\le w_1$, and the first case of~\eqref{eq:remainder} gives $\psirem u(w_1,w_0)\le2u\,\Delta$.

\emph{Step 3: part (c).} For $d>0$ we have $w_0\ge w_1$ and $u=\ee^{d-y_j}=\ee^{-z_j}$. The second case
of~\eqref{eq:remainder} gives
\[
\Cost_p=\frac{\psirem u(w_1,w_0)}{u}\ \le\ \Bigl(1-\frac{\ln u}{1-u}\Bigr)\,\Delta=\Bigl(1+\frac{z_j}{1-\ee^{-z_j}}\Bigr)\,\Delta ,
\]
where the factor is read as $2$ when $z_j=0$.

It remains to show that for $z>0$
\[
\frac{z}{1-\ee^{-z}}\ \le\ 1+z\qquad\text{and}\qquad 1+\frac{z}{1-\ee^{-z}}\ \le\ \Ups(z);
\]
at $z=0$ the two bounds $2+z$ and $\Ups(z)$ are equal to $2$. The first inequality is
$(1+z)\,\ee^{-z}\le1$. For the second we write
\[
\frac{z}{1-\ee^{-z}}=\frac z2\,\Bigl(1+\frac{1+\ee^{-z}}{1-\ee^{-z}}\Bigr)=\frac z2+\frac z2\,\coth\frac z2 .
\]

For $t>0$ we have $\coth t\le1/t+t/3$. To see this, multiply by $t\sinh t>0$: the inequality becomes
$t\cosh t\le\sinh t+\frac13t^2\sinh t$, and the coefficient of $t^{2k+1}$ in
$\sinh t+\frac13t^2\sinh t-t\cosh t$ is $0$ for $k=0$ and, for $k\ge1$,
\[
\frac1{(2k+1)!}+\frac1{3\,(2k-1)!}-\frac1{(2k)!}=\frac{3+2k\,(2k+1)-3\,(2k+1)}{3\,(2k+1)!}=\frac{4k\,(k-1)}{3\,(2k+1)!}\ \ge\ 0 .
\]
With $t=z/2$ the inequality gives $\frac z2\coth\frac z2\le1+\frac{z^2}{12}$, and hence
$1+z/(1-\ee^{-z})\le2+\frac z2+\frac{z^2}{12}=\Ups(z)$.

\emph{Step 4: a bound for the edge remainder when $w_0\ge w_1$.} We claim that for $0<u\le1$ and
$w_0\ge w_1\ge0$
\begin{equation}\label{eq:remone}
\psirem u(w_1,w_0)\ \le\ u\,(1-\ln u)\,\psi(w_0,w_1).
\end{equation}
If $w_0=0$, both sides vanish. If $w_1=0<w_0$, then by~\eqref{eq:psirem} and $\psi(0,y)=y$ both sides are
equal to $u\,w_0\,(1-\ln u)$.

Let $w_0\ge w_1>0$, and put $z=-\ln u\ge0$ and $t=\ln(w_0/w_1)\ge0$; in Step~6, where the claim is
applied, $z$ is the reduced slope $z_j$. Then
$w_0=w_1\,\ee^{t}$, and $\psi(w_0,w_1)=w_0-w_1-w_1\,t=w_1\,\Psi(t)$, so the right side
of~\eqref{eq:remone} is $w_1\,\ee^{-z}\,(1+z)\,\Psi(t)$.

Suppose first that $u\,w_0\ge w_1$, that is, $z\le t$. By~\eqref{eq:remcurved},
\[
\psirem u(w_1,w_0)=u\,(w_1+w_0)-2w_1-w_1\ln\frac{u\,w_0}{w_1}-u\,w_0\ln u
=w_1\,\ee^{-z}\,\bigl[1+\ee^{t}-2\,\ee^{z}-(t-z)\,\ee^{z}+z\,\ee^{t}\bigr].
\]
Subtracting the bracket from $(1+z)\,\Psi(t)=(1+z)\,(\ee^{t}-1-t)$, the terms with $\ee^{t}$ cancel and
\begin{align*}
(1+z)\,\Psi(t)-\bigl[1+\ee^{t}-2\,\ee^{z}-(t-z)\,\ee^{z}+z\,\ee^{t}\bigr]
&=2\,\ee^{z}-2-z-t-z\,t+(t-z)\,\ee^{z}\\
&=2\,\bigl(\Psi(z)-\tfrac12z^2\bigr)+(t-z)\,\Psi(z).
\end{align*}
Both terms on the right are nonnegative, by~\eqref{eq:psielem} and by $t\ge z$.

Suppose now that $u\,w_0\le w_1$, that is, $z\ge t$. By~\eqref{eq:remlinear},
\[
\psirem u(w_1,w_0)=u\,\Bigl[w_1-w_0-w_0\ln\frac{w_1}{w_0}\Bigr]=w_1\,\ee^{-z}\,\bigl[1-\ee^{t}+t\,\ee^{t}\bigr].
\]
Since $1+z\ge1+t$ and
\[
(1+t)\,\Psi(t)-\bigl[1-\ee^{t}+t\,\ee^{t}\bigr]=2\,\ee^{t}-2-2t-t^2=2\,\bigl(\Psi(t)-\tfrac12t^2\bigr)\ \by{\eqref{eq:psielem}}{\ge}\ 0,
\]
the claim~\eqref{eq:remone} holds in this case as well.

\emph{Step 5: a bound for $\psi(w_0,w_1)$.} We claim that for $w_0\ge w_1\ge0$ with $w_0>0$
\begin{equation}\label{eq:psiroots}
\psi(w_0,w_1)\ \le\ \Bigl(2-\frac23\Bigl(1-\sqrt{\frac{w_1}{w_0}}\Bigr)\Bigr)\,\bigl(\sqrt{w_0}-\sqrt{w_1}\bigr)^2 .
\end{equation}

Put $t=\sqrt{w_1/w_0}\in[0,1]$. Since $\psi$ is positively homogeneous, $\psi(w_0,w_1)=w_0\,\psi(1,t^2)$,
where $\psi(1,t^2)=1-t^2+2t^2\ln t$ for $t>0$ and $\psi(1,0)=1$; and
$(\sqrt{w_0}-\sqrt{w_1})^2=w_0\,(1-t)^2$. So~\eqref{eq:psiroots} is the inequality
$3\,\psi(1,t^2)\le(4+2t)\,(1-t)^2$.

Expanding $(4+2t)(1-t)^2=4-6t+2t^3$, the difference of the two sides is
the function that we call $f$ in this step,
\[
f(t)=(4+2t)\,(1-t)^2-3\,\bigl(1-t^2+2t^2\ln t\bigr)=1-6t+3t^2+2t^3-6t^2\ln t ,
\]
with $f(0)=1$. For $0<t\le1$,
\[
f'(t)=-6+6t^2-12\,t\ln t,\qquad f''(t)=12\,(t-1-\ln t)\ \ge\ 0,
\]
and $f(1)=f'(1)=0$. A convex function that vanishes at $1$ together with its derivative is nonnegative,
so $f\ge0$ on $[0,1]$.

\emph{Step 6: part (d).} Let $d>0$. If $w_0=0$, then $w_1=0$ and $\Cost_p=0$, and the bound holds.

Let
$w_0>0$, that is, $\tau<\xihat p(z_i+d)$. For real numbers $0\le t_1\le t_0$ and $0\le\tau<t_0$ we have
$(t_1-\tau)_+/(t_0-\tau)\le t_1/t_0$: the left side is zero if $t_1\le\tau$, and otherwise the inequality
is $\tau\,t_1\le\tau\,t_0$ after clearing denominators. With $t_1=\xihat p(z_i)$ and
$t_0=\xihat p(z_i+d)$ this gives $\sqrt{w_1/w_0}\le\xihat p(z_i)/\xihat p(z_i+d)$. Therefore, with
$u=\ee^{-z_j}$,
\[
\Cost_p=\frac{\psirem u(w_1,w_0)}{u}\ \by{\eqref{eq:remone}}{\le}\ (1+z_j)\,\psi(w_0,w_1)
\ \by{\eqref{eq:psiroots}}{\le}\ (1+z_j)\,\Bigl(2-\frac23\Bigl(1-\sqrt{\frac{w_1}{w_0}}\Bigr)\Bigr)\,\Delta ,
\]
and replacing $\sqrt{w_1/w_0}$ by the larger number $\xihat p(z_i)/\xihat p(z_i+d)$ gives part~(d).
\end{proof}

The next lemma bounds the limit superior of each cost divided by $\Psi(-d)$ along convergent sequences
of admissible triples. The limit $d_\infty$ of the interaction slopes may be zero, and the thresholds are
arbitrary.

\begin{lemma}\label{lem:costlimit}
Let $p_k\in(0,1)$ with $p_k\to0$, let $(y_{i,k},y_{j,k},d_k)$ be admissible triples that converge to
$(y_{i,\infty},y_{j,\infty},d_\infty)$, and let $\tau_k\ge0$ be arbitrary thresholds, used in
$\Cost_{p_k}(y_{i,k},y_{j,k},d_k)$. Put $z_{i,\infty}=y_{i,\infty}-\max(d_\infty,0)$ and
$z_{j,\infty}=y_{j,\infty}-\max(d_\infty,0)$.
\begin{enumerate}
\item[(a)] If $d_k<0$ for every $k$, then
\begin{equation}\label{eq:costneg}
\limsup_{k\to\infty}\frac{\Cost_{p_k}(y_{i,k},y_{j,k},d_k)}{\Psi(-d_k)}\ \le\ \frac{6}{3+\abs{d_\infty}+2\,z_{i,\infty}} .
\end{equation}
\item[(b)] If $d_k>0$ for every $k$, then
\begin{equation}\label{eq:costpos}%
\limsup_{k\to\infty}\frac{\Cost_{p_k}(y_{i,k},y_{j,k},d_k)}{\Psi(-d_k)}\ \le\
\Xib{d_\infty}(z_{i,\infty})\,\Bigl[\tfrac{22}{25}\,\Ups(z_{j,\infty})+\tfrac3{25}\,(1+z_{j,\infty})\,\Upst{d_\infty}(z_{i,\infty})\Bigr].
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
In this proof we omit the index $k$ and write $b=\abs d$. The sequences $z_i$, $z_j$ and $b$ are bounded
and converge
to $z_{i,\infty}$, $z_{j,\infty}$ and $\abs{d_\infty}$. Hence $p\,\ee^{2(z_i+b)}\to0$, and we consider only
indices with $p\,\ee^{2(z_i+b)}\le\frac12$.

\emph{Step 1: the difference of the roots.} With $y=z_i+b$ and $y'=z_i$ in Lemma~\ref{lem:xihat}(c),
\begin{equation}\label{eq:deltaroot}
\begin{aligned}
\sqrt\Delta\ \by{Lemma~\ref{lem:costbounds}(a)}{\le}\ \xihat p(z_i+b)-\xihat p(z_i)&\ \by{Lemma~\ref{lem:xihat}(c)}{\le}\ \xizero(z_i+b)-\xizero(z_i)+p\,\ee^{2(z_i+b)}\,b\\
&\ \by{Lemma~\ref{lem:rootdiff}}{\le}\ \sqrt{\Xib b(z_i)\,\Psi(-b)}+p\,\ee^{2(z_i+b)}\,b .
\end{aligned}
\end{equation}

\emph{Step 2: part (a).} Here $d=-b$ and $\Psi(-d)=\Psi(b)$. By~\eqref{eq:psielem},
\[
\frac{\Psi(-b)}{\Psi(b)}\ \le\ \frac{\frac12b^2}{\frac12b^2+\frac16b^3}=\frac3{3+b},\qquad \frac{b^2}{\Psi(b)}\ \le\ 2 .
\]
We divide~\eqref{eq:deltaroot} by $\sqrt{\Psi(b)}$ and insert the two bounds of the last display:
\begin{align*}
\frac{\Cost_p}{\Psi(-d)}
&\ \by{Lemma~\ref{lem:costbounds}(b)}{\le}\ \frac{2\,\Delta}{\Psi(b)}
\ \by{\eqref{eq:deltaroot}}{\le}\ 2\,\Bigl(\sqrt{\frac{\Xib b(z_i)\,\Psi(-b)}{\Psi(b)}}+\frac{p\,\ee^{2(z_i+b)}\,b}{\sqrt{\Psi(b)}}\Bigr)^2\\*
&\ \le\ 2\,\Bigl(\sqrt{\frac{3\,\Xib b(z_i)}{3+b}}+\sqrt2\,p\,\ee^{2(z_i+b)}\Bigr)^2
\ \by{\eqref{eq:Xi}}{=}\ 2\,\Bigl(\sqrt{\frac{3}{3+b+2z_i}}+\sqrt2\,p\,\ee^{2(z_i+b)}\Bigr)^2 .
\end{align*}
The right side tends to $6/(3+\abs{d_\infty}+2z_{i,\infty})$.

\emph{Step 3: part (b), the factor $\Delta$.} Here $d=b>0$. By~\eqref{eq:psielem},
$b^2/\Psi(-b)\le2\,\ee^{b}$. Dividing~\eqref{eq:deltaroot} by $\sqrt{\Psi(-b)}$,
\[
\frac{\Delta}{\Psi(-d)}\ \le\ \Bigl(\sqrt{\Xib b(z_i)}+p\,\ee^{2(z_i+b)}\,\sqrt{2\,\ee^{b}}\Bigr)^2,
\]
and the right side tends to $\Xib{d_\infty}(z_{i,\infty})$, because $\Xib b(z)$ is continuous in $(b,z)$.

\emph{Step 4: part (b), the factor in front of $\Delta$.} Both the bound $\Cost_p\le\Ups(z_j)\,\Delta$ of Lemma~\ref{lem:costbounds}(c) and
the bound of Lemma~\ref{lem:costbounds}(d) hold, so $\Cost_p$ is at most the mean of the two right sides
with the coefficients $\frac{22}{25}$ and $\frac3{25}$:
\[
\Cost_p\ \le\ \Bigl[\tfrac{22}{25}\,\Ups(z_j)+\tfrac3{25}\,(1+z_j)\,\Bigl(2-\frac23\Bigl(1-\frac{\xihat p(z_i)}{\xihat p(z_i+d)}\Bigr)\Bigr)\Bigr]\,\Delta .
\]

We show that the limit superior of the inner factor
$2-\frac23\bigl(1-\xihat p(z_i)/\xihat p(z_i+d)\bigr)$ is at most $\Upst{d_\infty}(z_{i,\infty})$. This
factor is at most $2$, and $\Upst0(z)=2$ for every $z$, which settles the case $d_\infty=0$.

Let
$d_\infty>0$. By Lemma~\ref{lem:xihat}(a),
$\xihat p(y)^2\to\Psi(-y)$ uniformly on bounded sets of $y\ge0$, and therefore
\[
\frac{\xihat p(z_i)}{\xihat p(z_i+d)}\ \longrightarrow\ \frac{\xizero(z_{i,\infty})}{\xizero(z_{i,\infty}+d_\infty)}
=\sqrt{\frac{\Psi(-z_{i,\infty})}{\Psi(-z_{i,\infty}-d_\infty)}} ,
\]
the denominator being positive.

To bound this limit we use that the function $\Psi(-y)/y=1-(1-\ee^{-y})/y$ is nondecreasing on
$(0,\infty)$, because $(1-\ee^{-y})/y$ is the mean of $\ee^{-t}$ over $0\le t\le y$. Hence
$\Psi(-z)/\Psi(-z-d)\le z/(z+d)$ for $z>0$ and $d>0$, and for $z=0$ both sides vanish. With
$\sqrt{1-t}\le1-t/2$ for $0\le t\le1$, we get for $z\ge0$ and $d>0$
\[
\frac{\xizero(z)}{\xizero(z+d)}\ \le\ \sqrt{1-\frac{d}{z+d}}\ \le\ 1-\frac{d}{2\,(z+d)} .
\]

The limit of the inner factor is therefore at most
\[
2-\frac23\cdot\frac{d_\infty}{2\,(z_{i,\infty}+d_\infty)}=2-\frac{d_\infty}{3\,(z_{i,\infty}+d_\infty)}
\ \le\ 2-\frac{d_\infty}{3\,\bigl(z_{i,\infty}+d_\infty\vee\frac12\bigr)}\by{\eqref{eq:Upsilon}}{=}\Upst{d_\infty}(z_{i,\infty}).
\]

\emph{Step 5: part (b), the product of the two factors.} The function $\Ups$ is continuous, so the limit superior of the
bracket in Step~4 is at most
$\frac{22}{25}\Ups(z_{j,\infty})+\frac3{25}(1+z_{j,\infty})\,\Upst{d_\infty}(z_{i,\infty})$.

By Step~4 the
quotient $\Cost_p/\Psi(-d)$ is at most the product of this bracket and the quotient $\Delta/\Psi(-d)$ of
Step~3. The two factors are nonnegative and bounded sequences: the inner factor of the bracket lies
between $\frac43$ and $2$, the sequence $z_j$ is bounded, and $\Delta/\Psi(-d)$ is at most the convergent
right side of the display in Step~3.

The limit superior of a product of two nonnegative bounded sequences
is at most the product of their limits superior, and this gives~\eqref{eq:costpos}.
\end{proof}

The coefficients $\frac{22}{25}$ and $\frac3{25}$ of part~(b) add up to $1$. At
$z_{i,\infty}=z_{j,\infty}=0$ and $d_\infty\ge\frac12$ the right side of~\eqref{eq:costpos} is
$\frac{22}{25}\cdot2+\frac3{25}\cdot\frac53=\frac{49}{25}$, the smallest value of $\Uzero^\sharp$ and the
lower bound~\eqref{eq:meanplusb} for the mean $\Umean{+}{b}$. If the second coefficient were smaller and
the first larger by the same amount, this value of the right side would exceed $\frac{49}{25}$.

The bounds of the proof of Lemma~\ref{lem:costlimit} are uniform in the thresholds $\tau_k$, because clipping enters only through
Lemma~\ref{lem:costbounds}, whose bounds hold for every $\tau\ge0$.

By Lemmas~\ref{lem:gainlimit} and~\ref{lem:costlimit}, the inequality~\eqref{eq:scalar} divided by
$\Psi(-d)$ becomes, in the limit of small biases, an inequality between the bounds
\eqref{eq:costneg}, \eqref{eq:costpos} and the means~\eqref{eq:means}, taken at the reduced slopes and
with the factors $\ee^{z_i}$ and $\ee^{z_j}$. The next two propositions prove this inequality, first for
negative and then for positive $d$. Both propositions use an exchange of the two arguments.

\begin{lemma}\label{lem:exchange}
Let $f$ and $\tilde f$ be real functions on $[0,\infty)$ such that $f$ is nonincreasing and
$z\mapsto\ee^{-z}\tilde f(z)$ is nonincreasing. Then for all $z_i,z_j\ge0$
\begin{equation}\label{eq:exchange}
\ee^{z_i}\,f(z_i)\,\tilde f(z_j)+\ee^{z_j}\,f(z_j)\,\tilde f(z_i)\ \le\ \ee^{z_i}\,f(z_j)\,\tilde f(z_j)+\ee^{z_j}\,f(z_i)\,\tilde f(z_i).
\end{equation}
\end{lemma}

\begin{proof}
The right side of~\eqref{eq:exchange} minus the left side is
\[
\ee^{z_i+z_j}\,\bigl(f(z_j)-f(z_i)\bigr)\,\bigl(\ee^{-z_j}\tilde f(z_j)-\ee^{-z_i}\tilde f(z_i)\bigr).
\]
Both differences are nonnegative if $z_j\le z_i$ and nonpositive if $z_j\ge z_i$, so the product is
nonnegative.
\end{proof}

\begin{proposition}\label{prop:pairneg}
For all $z_i,z_j\ge0$ and $b\ge0$,
\begin{equation}\label{eq:pairneg}
\ee^{z_i}\,\frac{6}{3+b+2z_i}+\ee^{z_j}\,\frac{6}{3+b+2z_j}\ \le\ \ee^{z_i}\,\Umean{-}{b}(z_j)+\ee^{z_j}\,\Umean{-}{b}(z_i).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: exchange.} In this proof $f$ is the function $f(z)=6/(3+b+2z)$. It is decreasing, and
$\ee^{-z}$ is decreasing.
Lemma~\ref{lem:exchange} with this $f$ and with $\tilde f=1$ shows that the left side
of~\eqref{eq:pairneg} is at most $\ee^{z_i}f(z_j)+\ee^{z_j}f(z_i)$.

\emph{Step 2: a bound for $f$.} We claim that for every $z\ge0$
\begin{equation}\label{eq:negscalar}
\frac{6}{3+b+2z}\ \le\ 2-\frac2{25}\,\min\Bigl(\frac12,\ z+\frac b3\Bigr).
\end{equation}
Put $t=b+2z$. Since $6/(3+t)=2-2t/(3+t)$, the claim is that $\min(\frac12,z+\frac b3)\le25\,t/(3+t)$. If
$t\le22$, then $3+t\le25$ and $25\,t/(3+t)\ge t\ge z+\frac b3$. If $t>22$, then $25\,t/(3+t)>22>\frac12$,
because $t\mapsto25\,t/(3+t)$ is increasing and equals $22$ at $t=22$.

\emph{Step 3: comparison with the mean.} By~\eqref{eq:negscalar} and~\eqref{eq:meanminus}, $f(z)\le\Umean{-}{b}(z)$ for
every $z\ge0$. Applying this inequality at $z_j$ and at $z_i$ to the bound of Step~1 gives~\eqref{eq:pairneg}.
\end{proof}

For positive $d$ the bound~\eqref{eq:costpos} is a sum of two products, and each is exchanged separately.
The exchange uses the following monotonicity.

\begin{lemma}\label{lem:monotone}
For every $b\ge0$ the functions $z\mapsto\Xib b(z)$ and $z\mapsto\Xib b(z)\,\Upst b(z)$ are nonincreasing on
$[0,\infty)$. The functions $z\mapsto\ee^{-z}\,\Ups(z)$ and $z\mapsto\ee^{-z}\,(1+z)$ are nonincreasing on
$[0,\infty)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the three functions other than $\Xib b\,\Upst b$.} The function $\Xib b(z)=(3+b)/(3+b+2z)$ is nonincreasing in $z$. The derivative of $\ee^{-z}\,\Ups(z)$ is
\[
\ee^{-z}\,\bigl(\Ups'(z)-\Ups(z)\bigr)=\ee^{-z}\,\Bigl(\frac12+\frac z6-2-\frac z2-\frac{z^2}{12}\Bigr)
=-\ee^{-z}\,\Bigl(\frac32+\frac z3+\frac{z^2}{12}\Bigr)\ <\ 0,
\]
and the derivative of $\ee^{-z}\,(1+z)$ is $-z\,\ee^{-z}\le0$.

\emph{Step 2: the product $\Xib b\,\Upst b$.} By~\eqref{eq:Xi} and~\eqref{eq:Upsilon},
\[
\frac{\dd}{\dd z}\,\Xib b(z)=-\frac{2\,\Xib b(z)}{3+b+2z},\qquad \frac{\dd}{\dd z}\,\Upst b(z)=\frac{b}{3\,\bigl(z+b\vee\frac12\bigr)^2},
\]
and therefore
\begin{align*}
\frac{\dd}{\dd z}\,\bigl(\Xib b(z)\,\Upst b(z)\bigr)
&=\frac{\Xib b(z)}{3+b+2z}\,\Bigl[-2\,\Upst b(z)+\frac{b\,(3+b+2z)}{3\,\bigl(z+b\vee\frac12\bigr)^2}\Bigr]\\
&=\frac{\Xib b(z)}{3+b+2z}\,\Bigl[-4+\frac{2b}{3\,\bigl(z+b\vee\frac12\bigr)}+\frac{b\,(3+b+2z)}{3\,\bigl(z+b\vee\frac12\bigr)^2}\Bigr].
\end{align*}

In the last bracket the second term is at most $\frac23$, because $b\le b\vee\frac12\le z+b\vee\frac12$.
The third term is at most $\frac{10}3$, because
\begin{equation}\label{eq:tenbound}
b\,(3+b+2z)\ \le\ 10\,\bigl(z+b\vee\tfrac12\bigr)^2 .
\end{equation}

To prove~\eqref{eq:tenbound} we distinguish two cases. If $b\ge\frac12$, then
\[
10\,(z+b)^2-b\,(3+b+2z)=10\,z^2+18\,b\,z+3\,b\,(3b-1)\ \ge\ 0 .
\]
If $b\le\frac12$, then
\[
10\,\bigl(z+\tfrac12\bigr)^2-b\,(3+b+2z)=10\,z^2+(10-2b)\,z+\tfrac52-3b-b^2\ \ge\ \tfrac52-\tfrac32-\tfrac14\ >\ 0 .
\]

The bracket is therefore at most $-4+\frac23+\frac{10}3=0$, and the derivative is nonpositive.
\end{proof}

The inequality~\eqref{eq:tenbound} is the reason for the cut-off at $\frac12$ in the definition
of $\Upst b$: with $z+b$ in the place of $z+b\vee\frac12$ that inequality is false at $z=0$ for
$0<b<\frac13$, where it reads $b\,(3+b)\le10\,b^2$.

After the exchange, the right side of~\eqref{eq:costpos} occurs with its two arguments equal. The next
lemma, the comparison of the two sides of~\eqref{eq:pairpos} at two equal arguments $z_i=z_j$, bounds the right side of~\eqref{eq:costpos}
by the mean $\Umean{+}{b}$.

\begin{lemma}\label{lem:diagonal}
For $z\ge0$ and $b\ge0$ the number
\begin{equation}\label{eq:diagonalleft}
\Xib b(z)\,\Bigl[\tfrac{22}{25}\,\Ups(z)+\tfrac3{25}\,(1+z)\,\Upst b(z)\Bigr]
\end{equation}
is at most
\begin{subequations}\label{eq:diagonal}%
\begin{align}
&2-\tfrac2{25}\,\bigl(z+\tfrac{2b}3\bigr)&&\text{if }b\le\tfrac12\text{ and }z\le1,\label{eq:diagonala}\\
&\tfrac{49}{25}&&\text{if }b\ge\tfrac12\text{ and }z+\tfrac b2\le1,\label{eq:diagonalb}\\
&2+\tfrac2{25}\,\Bigl(\tfrac12\bigl(z+\tfrac b2\bigr)^2-z-\tfrac b2\Bigr)&&\text{if }b\ge\tfrac12\text{ and }z+\tfrac b2\ge1,\text{ or }b\le\tfrac12\text{ and }z\ge1.\label{eq:diagonalc}
\end{align}
\end{subequations}
Consequently the number~\eqref{eq:diagonalleft} is at most $\Umean{+}{b}(z)$ for all $z\ge0$ and $b\ge0$.
\end{lemma}

\begin{proof}
\emph{Step 1: clearing denominators.} The number~\eqref{eq:diagonalleft} and the three bounds~\eqref{eq:diagonal} are multiplied by the positive number
$300\,(3+b+2z)\,(z+b\vee\frac12)$. The factor $3+b+2z$ cancels the denominator of $\Xib b(z)$ and leaves
$3+b$. Since $300\cdot\frac{22}{25}\,\Ups(z)=528+132\,z+22\,z^2$ and
$300\cdot\frac3{25}\,(1+z)\,\Upst b(z)=72\,(1+z)-12\,b\,(1+z)/(z+b\vee\frac12)$, the product of
$300\,(3+b+2z)\,(z+b\vee\frac12)$ and the number~\eqref{eq:diagonalleft} is
\begin{equation}\label{eq:leftcleared}
(3+b)\,\Bigl[\bigl(z+b\vee\tfrac12\bigr)\,\bigl(600+204\,z+22\,z^2\bigr)-12\,b\,(1+z)\Bigr].
\end{equation}

The three bounds~\eqref{eq:diagonal}, multiplied by $300$, are
\[
600-24\,z-16\,b,\qquad 588,\qquad 600+3\,(2z+b)^2-24\,z-12\,b .
\]

Steps~2 to~5 treat four cases. In each of them $\Poly(z,b)$ denotes the difference of the two sides
after this multiplication: the product of $(3+b+2z)\,(z+b\vee\frac12)$ and the one of these three numbers
that belongs to the case, minus the number~\eqref{eq:leftcleared}. The letter $\Poly$ thus stands for one
polynomial in each step, and the inequality asserted in that step is $\Poly(z,b)\ge0$.

In each case $b\vee\frac12$ is
$b$ or $\frac12$ throughout, so that $\Poly(z,b)\ge0$ is a polynomial inequality, of degree at most four
in $z$. The cases follow the three lower bounds~\eqref{eq:meanplusa}, \eqref{eq:meanplusb}
and~\eqref{eq:meanplusc} for the mean $\Umean{+}{b}(z)$, and the bound~\eqref{eq:meanplusc} is treated
separately for $b\ge\frac12$ and for $b\le\frac12$.

\emph{Step 2: the bound~\eqref{eq:diagonalc} for $b\ge\frac12$ and $z+\frac b2\ge1$.} Here
$b\vee\frac12=b$. The computation of this step uses only $z\ge0$ and $b\ge\frac12$; the condition
$z+\frac b2\ge1$ is needed in Step~6, where the bound~\eqref{eq:diagonalc} is compared with the mean.

We
first expand, in powers of $z$,
\begin{multline}\label{eq:interc}
(3+b+2z)\,\bigl(600+3\,(2z+b)^2-24\,z-12\,b\bigr)-(3+b)\,\bigl(600+204\,z+22\,z^2\bigr)\\*
=3\,b\,(b+3)\,(b-4)+\bigl(18\,b^2-216\,b+516\bigr)\,z+(14\,b-78)\,z^2+24\,z^3 .
\end{multline}
Multiplying by $z+b$ and adding $12\,b\,(3+b)\,(1+z)$ gives
\begin{equation}\label{eq:polyone}
\begin{aligned}
\Poly(z,b)={}&3\,b\,(b-2)^2\,(b+3)+3\,b\,\bigl(7\,b^2-69\,b+172\bigr)\,z\\
&+2\,\bigl(16\,b^2-147\,b+258\bigr)\,z^2+2\,(19\,b-39)\,z^3+24\,z^4 .
\end{aligned}
\end{equation}
The first two terms are nonnegative: the quadratic $7b^2-69b+172$ is positive, because
$69^2=4761<4816=4\cdot7\cdot172$.

Let $b\le2$. The coefficient $2\,(16b^2-147b+258)$ has the derivative $64\,b-294<0$ on $[\frac12,2]$, so
it is at least its value $56$ at $b=2$; and $2\,(19\,b-39)\ge-59$ for $b\ge\frac12$. The last three terms
of~\eqref{eq:polyone} are therefore at least $z^2\,(56-59\,z+24\,z^2)$, which is nonnegative because
$59^2=3481<5376=4\cdot24\cdot56$.

Let $b\ge2$. In terms of $b-2\ge0$ we have $3\,b\,(b-2)^2\,(b+3)=3\,b\,(b+3)\,(b-2)^2$ and
\[
2\,\bigl(16\,b^2-147\,b+258\bigr)=32\,(b-2)^2-166\,(b-2)+56,\qquad 2\,(19\,b-39)=38\,(b-2)-2 .
\]
We drop the nonnegative term with $z$ in~\eqref{eq:polyone} and use
$24\,z^2-2\,z+56=23\,z^2+55+(z-1)^2\ge23\,z^2+55$:
\begin{equation}\label{eq:polyonelarge}
\Poly(z,b)\ \ge\ 3\,b\,(b+3)\,(b-2)^2+z^2\,\Bigl[23\,z^2+38\,(b-2)\,z+32\,(b-2)^2-166\,(b-2)+55\Bigr].
\end{equation}

If $z\le\frac13$, then $3\,b\,(b+3)\ge30\ge270\,z^2$, and omitting the two nonnegative terms $23\,z^2$ and
$38\,(b-2)\,z$ in the bracket we get
\[
\Poly(z,b)\ \by{\eqref{eq:polyonelarge}}{\ge}\ z^2\,\bigl[302\,(b-2)^2-166\,(b-2)+55\bigr]\ \ge\ 0,
\]
because $166^2=27556<66440=4\cdot302\cdot55$.

If $z\ge\frac13$, the inequality between the arithmetic and
the geometric mean gives
\[
3\,b\,(b+3)\,(b-2)^2+23\,z^4\ \ge\ 2\,\sqrt{69\,b\,(b+3)}\;(b-2)\,z^2 .
\]

Now $b\,(b+3)=(b-2+2)\,(b-2+5)\ge(b-2+\sqrt{10})^2$, since the difference is $(7-2\sqrt{10})\,(b-2)$ and
$49>40$. With $2\sqrt{69}\ge16$ and $2\sqrt{690}\ge52$, which hold because $276\ge256$ and $2760\ge2704$,
\[
2\,\sqrt{69\,b\,(b+3)}\ \ge\ 2\sqrt{69}\,(b-2)+2\sqrt{690}\ \ge\ 16\,(b-2)+52 .
\]
Inserting this in~\eqref{eq:polyonelarge}, together with $38\,(b-2)\,z\ge\frac{38}3\,(b-2)$,
\begin{align*}
\Poly(z,b)&\ \ge\ z^2\,\Bigl[\bigl(16+32\bigr)\,(b-2)^2+\bigl(52+\tfrac{38}3-166\bigr)\,(b-2)+55\Bigr]\\
&\ =\ z^2\,\Bigl[48\,(b-2)^2-\tfrac{304}3\,(b-2)+55\Bigr]\ \ge\ 0,
\end{align*}
because $(\frac{304}3)^2=\frac{92416}9<10560=4\cdot48\cdot55$.

\emph{Step 3: the bound~\eqref{eq:diagonalb} for $b\ge\frac12$ and $z+\frac b2\le1$.} Here
$b\vee\frac12=b$, and $\frac12\le b\le2$ and $0\le z\le\frac34$. We first expand
\[
588\,(3+b+2z)-(3+b)\,\bigl(600+204\,z+22\,z^2\bigr)=-12\,(3+b)+(564-204\,b)\,z-22\,(3+b)\,z^2 .
\]
Multiplying by $z+b$ and adding $12\,b\,(3+b)\,(1+z)$, the constant terms cancel and
\begin{equation}\label{eq:polytwo}
\Poly(z,b)=12\,(3-b)\,(16\,b-1)\,z-2\,\bigl(11\,b^2+135\,b-282\bigr)\,z^2-22\,(b+3)\,z^3 .
\end{equation}

The coefficient $12\,(3-b)\,(16\,b-1)$ of $z$ in~\eqref{eq:polytwo} is concave in $b$ and equals $210$ at
$b=\frac12$ and $372$ at
$b=2$, so it is at least $210$ on $[\frac12,2]$. The coefficient $-2\,(11b^2+135b-282)$ is decreasing in
$b$ and equals $-64$ at $b=2$, so it is at least $-64$. And $-22\,(b+3)\ge-110$.

Since $0\le z\le\frac34$,
we have $0\le z^2\le z$ and $0\le z^3\le z$. The term with $z^2$ is therefore at least $-64\,z^2\ge-64\,z$,
whatever the sign of its coefficient, and the term with $z^3$ is at least $-110\,z^3\ge-110\,z$. Hence
\[
\Poly(z,b)\ \by{\eqref{eq:polytwo}}{\ge}\ (210-64-110)\,z=36\,z\ \ge\ 0 .
\]

\emph{Step 4: the bound~\eqref{eq:diagonala} for $b\le\frac12$ and $z\le1$.} Here $b\vee\frac12=\frac12$.
We first expand
\begin{multline*}
(3+b+2z)\,(600-24\,z-16\,b)-(3+b)\,\bigl(600+204\,z+22\,z^2\bigr)\\
=-16\,b\,(3+b)+(516-260\,b)\,z-(114+22\,b)\,z^2 .
\end{multline*}
Multiplying by $z+\frac12$ and adding $12\,b\,(3+b)\,(1+z)$ gives
\begin{equation}\label{eq:polythree}
\Poly(z,b)=4\,b\,(b+3)+\bigl(258-142\,b-4\,b^2\bigr)\,z+(459-271\,b)\,z^2-(114+22\,b)\,z^3 .
\end{equation}

For $0\le b\le\frac12$ the first term of~\eqref{eq:polythree} is nonnegative,
$258-142\,b-4\,b^2\ge258-71-1=186$,
$459-271\,b\ge323$ and $114+22\,b\le125$. For $0\le z\le1$ the last two bounds give
$(459-271\,b)\,z^2-(114+22\,b)\,z^3\ge z^2\,(323-125\,z)\ge0$, and so $\Poly(z,b)\ge0$.

\emph{Step 5: the bound~\eqref{eq:diagonalc} for $b\le\frac12$ and $z\ge1$.} Here $b\vee\frac12=\frac12$.
Multiplying~\eqref{eq:interc} by $z+\frac12$ and adding $12\,b\,(3+b)\,(1+z)$ gives
\begin{equation}\label{eq:polyfour}
\begin{aligned}
\Poly(z,b)={}&\tfrac32\,b\,(b+3)\,(b+4)+\bigl(3\,b^3+18\,b^2-108\,b+258\bigr)\,z\\
&+\bigl(18\,b^2-209\,b+477\bigr)\,z^2+(14\,b-66)\,z^3+24\,z^4 .
\end{aligned}
\end{equation}

For $0\le b\le\frac12$ the first term of~\eqref{eq:polyfour} is nonnegative,
$3b^3+18b^2-108\,b+258\ge258-54>0$,
$18\,b^2-209\,b+477\ge477-\frac{209}2\ge372$ and $14\,b-66\ge-66$. Hence
\[
\Poly(z,b)\ \by{\eqref{eq:polyfour}}{\ge}\ z^2\,\bigl(372-66\,z+24\,z^2\bigr)\ \ge\ 0,
\]
because $66^2=4356<35712=4\cdot24\cdot372$.

\emph{Step 6: comparison with the mean.} By Lemma~\ref{lem:kernels}(b), the mean
$\Umean{+}{b}(z)$ is at least the bound~\eqref{eq:diagonala} and at least the
bound~\eqref{eq:diagonalb} for all $z,b\ge0$, and it is at least the bound~\eqref{eq:diagonalc} whenever
$z+\frac b2\ge1$. The condition $z+\frac b2\ge1$ holds in both cases of~\eqref{eq:diagonalc}.

The four
cases of Steps~2 to~5 cover all $z\ge0$ and $b\ge0$, so the number~\eqref{eq:diagonalleft} is at most
$\Umean{+}{b}(z)$.
\end{proof}

\begin{proposition}\label{prop:pairpos}
For all $z_i,z_j\ge0$ and $b\ge0$,
\begin{multline}\label{eq:pairpos}
\ee^{z_i}\,\Xib b(z_i)\,\Bigl[\tfrac{22}{25}\,\Ups(z_j)+\tfrac3{25}\,(1+z_j)\,\Upst b(z_i)\Bigr]
+\ee^{z_j}\,\Xib b(z_j)\,\Bigl[\tfrac{22}{25}\,\Ups(z_i)+\tfrac3{25}\,(1+z_i)\,\Upst b(z_j)\Bigr]\\
\le\ \ee^{z_i}\,\Umean{+}{b}(z_j)+\ee^{z_j}\,\Umean{+}{b}(z_i).
\end{multline}
\end{proposition}

\begin{proof}
The left side of~\eqref{eq:pairpos} is $\frac{22}{25}$ times
$\ee^{z_i}\,\Xib b(z_i)\,\Ups(z_j)+\ee^{z_j}\,\Xib b(z_j)\,\Ups(z_i)$ plus $\frac3{25}$ times
$\ee^{z_i}\,\Xib b(z_i)\,\Upst b(z_i)\,(1+z_j)+\ee^{z_j}\,\Xib b(z_j)\,\Upst b(z_j)\,(1+z_i)$.

We apply
Lemma~\ref{lem:exchange} to the first sum with $f=\Xib b$ and $\tilde f=\Ups$, and to the second sum with
$f=\Xib b\,\Upst b$ and $\tilde f(z)=1+z$; the hypotheses hold by Lemma~\ref{lem:monotone}. Lemma~\ref{lem:exchange} gives
\begin{align*}
\ee^{z_i}\,\Xib b(z_i)\,\Ups(z_j)+\ee^{z_j}\,\Xib b(z_j)\,\Ups(z_i)&\ \le\ \ee^{z_i}\,\Xib b(z_j)\,\Ups(z_j)+\ee^{z_j}\,\Xib b(z_i)\,\Ups(z_i),\\*
\ee^{z_i}\,\Xib b(z_i)\,\Upst b(z_i)\,(1+z_j)+\ee^{z_j}\,\Xib b(z_j)\,\Upst b(z_j)\,(1+z_i)&\ \le\ \ee^{z_i}\,\Xib b(z_j)\,\Upst b(z_j)\,(1+z_j)\\
&\qquad+\ee^{z_j}\,\Xib b(z_i)\,\Upst b(z_i)\,(1+z_i).
\end{align*}

Adding $\frac{22}{25}$ times the first line and $\frac3{25}$ times the second, the left side
of~\eqref{eq:pairpos} is at most
\[
\ee^{z_i}\,\Xib b(z_j)\,\Bigl[\tfrac{22}{25}\,\Ups(z_j)+\tfrac3{25}\,(1+z_j)\,\Upst b(z_j)\Bigr]
+\ee^{z_j}\,\Xib b(z_i)\,\Bigl[\tfrac{22}{25}\,\Ups(z_i)+\tfrac3{25}\,(1+z_i)\,\Upst b(z_i)\Bigr].
\]
By Lemma~\ref{lem:diagonal} at $z=z_j$ and at $z=z_i$, this is at most
$\ee^{z_i}\,\Umean{+}{b}(z_j)+\ee^{z_j}\,\Umean{+}{b}(z_i)$.
\end{proof}

\emph{Equality at the origin.} At $z_i=z_j=0$ and $b=0$ the two sides of~\eqref{eq:pairneg} are equal, and so are the two sides
of~\eqref{eq:pairpos}. The left side of~\eqref{eq:pairneg} is then $\frac63+\frac63=4$. The left side
of~\eqref{eq:pairpos} is $2\,\bigl[\frac{22}{25}\cdot2+\frac3{25}\cdot2\bigr]=4$, because $\Xib0(0)=1$,
$\Ups(0)=2$ and $\Upst0(0)=2$. Both right sides are $2\,\Uzero^\sharp(0)=4$, because
$\Umean{+}{0}=\Umean{-}{0}=\Uzero^\sharp$.

The value $\Uzero^\sharp(0)=2$ is the coefficient of $\Psi$ in $\Uzero=2\,\Psi-y^3/75$, since
$\Psi''-\Psi'=1$ and the contribution $\frac2{25}\bigl(\frac12y^2-y\bigr)$ of the cubic term vanishes at
$y=0$. With a smaller coefficient of $\Psi$ in $\Uzero$ the right sides of~\eqref{eq:pairneg} and~\eqref{eq:pairpos} would be smaller than $4$ at the
origin, and the two inequalities would fail there.

The strict inequality between the limits at this point
comes from the term $\eps\Psi$ of $U_\eps$, which adds $\eps$ to the limit of each gain in Step~4 of the
proof of Lemma~\ref{lem:scalar}.

For large slopes each cost is compared with the gain that has the same bias and the same
arguments. The next lemma collects the comparisons, which hold for every bias.

\begin{lemma}\label{lem:onesided}
Let $0<p<1$, let $(y_i,y_j,d)$ be admissible with $d\ne0$, and let $\tau\ge0$. Then:
\begin{enumerate}
\item[(a)] $\Cost_p\le(2+z_j)\,\Delta\le(2+z_j)\,\Gain_{p,\Psi}$;
\item[(b)] $\Gain_{p,\Uzero}\ge\frac{49}{25}\,\Gain_{p,\Psi}$, and
$\Gain_{p,\Uzero}\ge\Uzero^\sharp(z_j)\,\Gain_{p,\Psi}$ if $z_j\ge1$;
\item[(c)] if $z_j\ge27$, then $\Cost_p\le\Gain_{p,\Uzero}$;
\item[(d)] if $d<0$ and $\Gain_{p,\Psi}\ge1.42$, then $\Cost_p\le\Gain_{p,\Uzero}$;
\item[(e)] if $d>0$, $z_j\le27$ and $\Gain_{p,\Psi}\ge78$, then $\Cost_p\le\Gain_{p,\Uzero}$;
\item[(f)] if $\xihat p(z_i)^2\ge\frac{25}{196}\,(2+z_j)\,\bigl(\sqrt{\Gain_{p,\Psi}}+\sqrt2\bigr)^2$, then
$\Cost_p\le\Gain_{p,\Uzero}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Parts (a), (b), (c).} By parts~(b), (c) and~(a) of Lemma~\ref{lem:costbounds}, in this order, $\Cost_p\le2\,\Delta$ if $d<0$ and
$\Cost_p\le(2+z_j)\,\Delta$ if $d>0$, and $\Delta\le\Gain_{p,\Psi}$; these three bounds give part~(a) of Lemma~\ref{lem:onesided}.

The function
$\Uzero^\sharp(y)=\frac{49}{25}+\frac1{25}(y-1)^2$ is at least $\frac{49}{25}$, and it is increasing on
$[1,\infty)$, so that for $z_j\ge1$ its smallest value on $[z_j,z_j+\abs d]$ is $\Uzero^\sharp(z_j)$.
Part~(b) is therefore Lemma~\ref{lem:gapform}(b).

For part~(c), let $z_j\ge27$. Then
\[
\Uzero^\sharp(z_j)-(2+z_j)=\frac{z_j^2-2\,z_j}{25}-z_j=\frac{z_j\,(z_j-27)}{25}\ \ge\ 0,
\]
and parts~(a) and~(b) give
$\Cost_p\le(2+z_j)\,\Gain_{p,\Psi}\le\Uzero^\sharp(z_j)\,\Gain_{p,\Psi}\le\Gain_{p,\Uzero}$.

\emph{Part (d).} Let $d<0$. Then $v_1>v_0$ and $d<\dtil<0$, and by~\eqref{eq:logratios} the number
$t=\dtil-d=\ln(v_1/v_0)$ is positive.

We apply Lemma~\ref{lem:directed} with the two numbers $v_1$ and
$v_0$ exchanged and with both values of $\xi_p$ clipped at $\tau$. The lemma reads
$v_1\,\Delta\le\Dbin{v_1}{v_0}$. With $v_1$ and $v_0$ in the places of $v$ and
$p$ in the formula~\eqref{eq:xisquare} for $\Dbin vp/v$, and since $1-v_1<1-v_0$,
\[
\Delta\ \by{Lemma~\ref{lem:directed}}{\le}\ \frac{\Dbin{v_1}{v_0}}{v_1}\by{\eqref{eq:xisquare}}{=}\ln\frac{v_1}{v_0}+\frac{1-v_1}{v_1}\,\ln\frac{1-v_1}{1-v_0}\ \le\ \ln\frac{v_1}{v_0}=t,
\]
and on the other hand $\Gain_{p,\Psi}\ge\Psi(\dtil-d)=\Psi(t)$ by
Lemma~\ref{lem:gapform}(a).

We show that $\Delta\le\frac{49}{50}\,\Gain_{p,\Psi}$. If $t\ge\ln4$, we use
that the function $\frac{49}{50}\,\Psi(t)-t=\frac{49}{50}\,(\ee^{t}-1)-\frac{99}{50}\,t$ has the positive
derivative $\frac{49}{50}\,\ee^{t}-\frac{99}{50}$ on $[\ln4,\infty)$ and the value
$\frac{147}{50}-\frac{99}{50}\ln4>0$ at $t=\ln4$, since $\ln4<1.39<\frac{147}{99}$. Hence
$\Delta\le t\le\frac{49}{50}\,\Psi(t)\le\frac{49}{50}\,\Gain_{p,\Psi}$. If $t<\ln4$, then
$\Delta\le t<1.39<\frac{49}{50}\cdot1.42\le\frac{49}{50}\,\Gain_{p,\Psi}$.

In both cases,
\[
\Cost_p\ \by{Lemma~\ref{lem:costbounds}(b)}{\le}\ 2\,\Delta\ \le\ \tfrac{49}{25}\,\Gain_{p,\Psi}\ \by{part~(b)}{\le}\ \Gain_{p,\Uzero}.
\]

\emph{Part (e).} Let $d>0$. Then $0<\dtil<d$ and $v_0<1$, so
\[
d-\dtil\ \ge\ d-\frac{\dtil}{v_0}\by{\eqref{eq:gainPsi}}{=}\Gain_{p,\Psi}\ \by{hypothesis of~(e)}{\ge}\ 78 .
\]

In~\eqref{eq:gapform} with $U=\Uzero$ the second term is
$\frac{1-v_0}{v_0}\int_{-\dtil}^{0}(\ee^{-s}-1)\,\Uzero^\sharp(y_j+s)\,\dd s$, which is nonnegative because
$\Uzero^\sharp>0$. In the first term $y_j-d=z_j$ and the integrand is positive. Keeping only the upper
half of its range,
\[
\Gain_{p,\Uzero}\ \ge\ \int_{(d-\dtil)/2}^{d-\dtil}\bigl(1-\ee^{-s}\bigr)\,\Uzero^\sharp(z_j+s)\,\dd s .
\]

On this range $s\ge39$, so $1-\ee^{-s}\ge1-\ee^{-39}$, and
$\Uzero^\sharp(z_j+s)\ge\Uzero^\sharp(39)=\frac{49+38^2}{25}=\frac{1493}{25}$ because $\Uzero^\sharp$ is
increasing on $[1,\infty)$. Since $\frac12\cdot\frac{1493}{25}\,(1-\ee^{-39})>29$, and with the first display of part~(e) in the second step, we get
\[
\Gain_{p,\Uzero}\ \ge\ 29\,(d-\dtil)\ \ge\ 29\,\Gain_{p,\Psi}\ \by{$z_j\le27$}{\ge}\ (2+z_j)\,\Gain_{p,\Psi}\ \by{part~(a)}{\ge}\ \Cost_p .
\]

\emph{Part (f), Step 1: an identity for $\xi_p^2$.} For $p\le v\le v'<1$ we claim that
\begin{equation}\label{eq:xidiff}
\xi_p(v')^2-\xi_p(v)^2=\frac{\Dbin{v'}{v}}{v'}+\Bigl(\frac1v-\frac1{v'}\Bigr)\,\ln\frac{1-p}{1-v} .
\end{equation}
By~\eqref{eq:xisquare}, applied three times,
\begin{gather*}
\xi_p(v')^2=\ln\frac{v'}p+\frac{1-v'}{v'}\,\ln\frac{1-v'}{1-p},\qquad
\xi_p(v)^2=\ln\frac{v}p+\frac{1-v}{v}\,\ln\frac{1-v}{1-p},\\
\frac{\Dbin{v'}{v}}{v'}=\ln\frac{v'}v+\frac{1-v'}{v'}\,\ln\frac{1-v'}{1-v} .
\end{gather*}
In the first expression minus the other two, the logarithms of $v'$, $v$ and $p$ cancel, and what remains
is
\[
\frac{1-v'}{v'}\,\ln\frac{1-v}{1-p}-\frac{1-v}{v}\,\ln\frac{1-v}{1-p}=\Bigl(\frac1{v'}-\frac1v\Bigr)\,\ln\frac{1-v}{1-p},
\]
which is the last term of~\eqref{eq:xidiff}.

\emph{Part (f), Step 2: a bound for the last term of~\eqref{eq:xidiff}.} As a function of $v'$, the
relative entropy $\Dbin{v'}{v}$ vanishes at $v'=v$ together with its derivative, and its second derivative
is $1/(v'(1-v'))$. By Taylor's formula with integral remainder,
\[
\Dbin{v'}{v}=\int_v^{v'}\frac{v'-t}{t\,(1-t)}\,\dd t\ \by{$t\,(1-t)\le v'\,(1-v)$}{\ge}\ \frac1{v'\,(1-v)}\int_v^{v'}(v'-t)\,\dd t=\frac{(v'-v)^2}{2\,v'\,(1-v)} ,
\]
so that $(v'-v)/v'\le\sqrt{2\,(1-v)\,\Dbin{v'}{v}/v'}$.

Next, with $t=\frac12\ln\frac1{1-v}\ge0$ we have
$2\sinh t=1/\sqrt{1-v}-\sqrt{1-v}=v/\sqrt{1-v}$, and $2\,t\le2\sinh t$ gives
$\ln\frac{1-p}{1-v}\le\ln\frac1{1-v}\le v/\sqrt{1-v}$.

The product of the two bounds is
\begin{align*}
\Bigl(\frac1v-\frac1{v'}\Bigr)\,\ln\frac{1-p}{1-v}&=\frac{v'-v}{v'}\cdot\frac1v\,\ln\frac{1-p}{1-v}\\*
&\ \le\ \sqrt{\frac{2\,(1-v)\,\Dbin{v'}{v}}{v'}}\cdot\frac1{\sqrt{1-v}}=\sqrt{\frac{2\,\Dbin{v'}{v}}{v'}} .
\end{align*}

\emph{Part (f), Step 3: the two conditional probabilities $v_1$ and $v_0$.} We take for $v$ the smaller and for $v'$ the
larger of $v_1$ and $v_0$, that is, $v=v_1\wedge v_0=\tilt p(z_i)$ and $v'=v_1\vee v_0=\tilt p(z_i+\abs d)$.

We claim that
\begin{equation}\label{eq:largerentropy}
\frac{\Dbin{v_1\vee v_0}{v_1\wedge v_0}}{v_1\vee v_0}\ \le\ \frac{\Dbin{v_0}{v_1}}{v_0}\by{\eqref{eq:gainPsi}}{=}\Gain_{p,\Psi}.
\end{equation}
If $d>0$, then $v_0>v_1$ and the two sides of the inequality are the
same number.

If $d<0$, then $v_1>v_0$, so that $(1-v_1)/v_1<(1-v_0)/v_0$. Let
$\oddsent(\cdot\mid\cdot)$ be the function defined in Step~1 of the proof of Lemma~\ref{lem:directed}.
The identity~\eqref{eq:odds}, with $v_1$ and $v_0$ and then with $v_0$ and $v_1$ in the places of $v$ and
$p$, and the inequality~\eqref{eq:asymmetry}, with $y=(1-v_1)/v_1$ and $y'=(1-v_0)/v_0$, give
\[
\frac{\Dbin{v_1}{v_0}}{v_1}\ \by{\eqref{eq:odds}}{=}\ \oddsent\Bigl(\frac{1-v_1}{v_1}\Bigm|\frac{1-v_0}{v_0}\Bigr)
\ \by{\eqref{eq:asymmetry}}{\le}\ \oddsent\Bigl(\frac{1-v_0}{v_0}\Bigm|\frac{1-v_1}{v_1}\Bigr)\ \by{\eqref{eq:odds}}{=}\ \frac{\Dbin{v_0}{v_1}}{v_0} .
\]

With $v=v_1\wedge v_0$ and $v'=v_1\vee v_0$ as at the start of this step,
\begin{align*}
\xihat p(z_i+\abs d)^2-\xihat p(z_i)^2=\xi_p(v')^2-\xi_p(v)^2
&\ \by{\eqref{eq:xidiff}}{=}\ \frac{\Dbin{v'}{v}}{v'}+\Bigl(\frac1v-\frac1{v'}\Bigr)\,\ln\frac{1-p}{1-v}\\*
&\ \by{Step 2}{\le}\ \frac{\Dbin{v'}{v}}{v'}+\sqrt{\frac{2\,\Dbin{v'}{v}}{v'}}\\*
&\ \by{\eqref{eq:largerentropy}}{\le}\ \Gain_{p,\Psi}+\sqrt{2\,\Gain_{p,\Psi}} .
\end{align*}

\emph{Part (f), Step 4: the cost is at most the gain.} The hypothesis of part~(f) gives $\xihat p(z_i)>0$. Since
$\xihat p(z_i+\abs d)\ge\xihat p(z_i)$,
\[
\sqrt\Delta\ \by{Lemma~\ref{lem:costbounds}(a)}{\le}\ \xihat p(z_i+\abs d)-\xihat p(z_i)
=\frac{\xihat p(z_i+\abs d)^2-\xihat p(z_i)^2}{\xihat p(z_i+\abs d)+\xihat p(z_i)}
\ \by{Step 3}{\le}\ \frac{\Gain_{p,\Psi}+\sqrt{2\,\Gain_{p,\Psi}}}{2\,\xihat p(z_i)} ,
\]
that is,
\[
\Delta\ \le\ \frac{\bigl(\sqrt{\Gain_{p,\Psi}}+\sqrt2\bigr)^2}{4\,\xihat p(z_i)^2}\;\Gain_{p,\Psi}\ \by{hypothesis of~(f)}{\le}\ \frac{49}{25\,(2+z_j)}\,\Gain_{p,\Psi},
\]
and with parts~(a) and~(b),
$\Cost_p\le(2+z_j)\,\Delta\le\frac{49}{25}\,\Gain_{p,\Psi}\le\Gain_{p,\Uzero}$.
\end{proof}

Parts~(c) and~(e) use the quadratic growth of $\Uzero^\sharp$: it outweighs the factor
$2+z_j$ of part~(a). The first use of this growth is in the bound~\eqref{eq:meanplusc}.

The number $\frac{25}{196}$ of part~(f) is $\frac14$ divided by the constant $\frac{49}{25}$ of part~(b).

\begin{proposition}\label{prop:largeslopes}
Let $0<p\le\ee^{-483}$, let $\tau\ge0$, and let $(y_i,y_j,d)$ be admissible with
$\max(y_i,y_j,\abs d)\ge508$. Then
\[
\Cost_p(y_i,y_j,d)\ \le\ \Gain_{p,\Uzero}(y_i,y_j,d).
\]
\end{proposition}

\begin{proof}
Both sides vanish when $d=0$, by the computation in Step~1 of the proof of Lemma~\ref{lem:scalar}, which
uses only the definitions~\eqref{eq:scalarobjects} and the formulas~\eqref{eq:psirem}
and~\eqref{eq:remlinear}; so let $d\ne0$. We assume that
$\Cost_p>\Gain_{p,\Uzero}$ and show that
$\max(y_i,y_j,\abs d)<508$.

\emph{Step 1: three bounds.} By Lemma~\ref{lem:onesided}(c), $z_j<27$. By part~(d) of that
lemma if $d<0$, and by part~(e) with $z_j<27$ if $d>0$, $\Gain_{p,\Psi}<78$. By part~(f),
\[
\xihat p(z_i)^2\ <\ \tfrac{25}{196}\,(2+z_j)\,\bigl(\sqrt{\Gain_{p,\Psi}}+\sqrt2\bigr)^2\ <\ \tfrac{25}{196}\cdot29\cdot\bigl(\sqrt{78}+\sqrt2\bigr)^2\ <\ 389 ,
\]
because $(\sqrt{78}+\sqrt2)^2=80+4\sqrt{39}<105$ and $25\cdot29\cdot105=76125<76244=389\cdot196$.
The first of these two inequalities is $4\sqrt{39}<25$, which holds because $16\cdot39=624<625=25^2$.

\emph{Step 2: $z_i<400$.} Since $p\le\ee^{-483}$,
\[
\xihat p(400)^2\ \by{Lemma~\ref{lem:xihat}(a)}{\ge}\ \Psi(-400)-p\,(\cosh400-1)\ \ge\ 399-\ee^{-483}\,\ee^{400}\ >\ 389 .
\]
Since $\xihat p$ is increasing, Step~1 gives $z_i<400$.

\emph{Step 3: $z_i+\abs d<481$.} By Lemma~\ref{lem:gapform}(a) and~\eqref{eq:logratios},
$\Gain_{p,\Psi}\ge\Psi(\dtil-d)$ and $\dtil-d=\ln(v_1/v_0)$. The function $\Psi$ is decreasing on
$(-\infty,0]$ and increasing on $[0,\infty)$, with $\Psi(-79)=78+\ee^{-79}>78$ and $\Psi(79)>78$. Since
$\Gain_{p,\Psi}<78$, we get $\abs{\ln(v_1/v_0)}<79$, that is,
$v_1\vee v_0<\ee^{79}\,(v_1\wedge v_0)$.

Moreover, since $p\le\frac12$,
\[
v_1\wedge v_0=\tilt p(z_i)\ \by{\eqref{eq:tiltodds}}{\le}\ \frac{p\,\ee^{z_i}}{1-p}\ \by{Step 2}{\le}\ 2\,p\,\ee^{400},\qquad\text{so}\qquad
v_1\vee v_0\ \le\ 2\,p\,\ee^{479}\ \le\ 2\,\ee^{-4}\ <\ \tfrac12 .
\]
Now $v_1\vee v_0=\tilt p(z_i+\abs d)$, and~\eqref{eq:tiltodds} gives
\[
\ee^{z_i+\abs d}=\frac{1-p}{p}\cdot\frac{v_1\vee v_0}{1-v_1\vee v_0}\ \le\ \frac{2\,(v_1\vee v_0)}{p}\ \le\ 4\,\ee^{479},
\]
so $z_i+\abs d\le479+\ln4<481$.

\emph{Step 4: the bounds for the three slopes.} We have $y_i\le z_i+\abs d<481$ and $\abs d<481$, and
$y_j\le z_j+\abs d<27+481=508$.
\end{proof}

In this proof the bound $\ee^{-483}$ on the bias is used in Steps~2 and~3, and $508$ is the sum of the
bound $27$ for $z_j$ and the bound $481$ for $z_i+\abs d$.

\begin{proof}[Proof of Lemma~\ref{lem:scalar}]
Fix $\eps>0$, and suppose that no number $p_*(\eps)>0$ has the property stated in the lemma. Then for
every integer $k\ge1$ there are biases $p_{i,k},p_{j,k}\in(0,1/k)$, an admissible triple
$(y_{i,k},y_{j,k},d_k)$ and thresholds $\tau_{i,k},\tau_{j,k}\ge0$ for which~\eqref{eq:scalar} fails, that
is,
\begin{multline}\label{eq:violation}
\ee^{y_{i,k}}\,\Bigl[\Gain_{p_{i,k},U_\eps}(y_{i,k},y_{j,k},d_k)-\Cost_{p_{i,k}}(y_{i,k},y_{j,k},d_k)\Bigr]\\
+\ee^{y_{j,k}}\,\Bigl[\Gain_{p_{j,k},U_\eps}(y_{j,k},y_{i,k},d_k)-\Cost_{p_{j,k}}(y_{j,k},y_{i,k},d_k)\Bigr]\ <\ 0 .
\end{multline}
The threshold is $\tau_{i,k}$ in the first cost and $\tau_{j,k}$ in the second. The triple
$(y_{j,k},y_{i,k},d_k)$ is admissible as well, and its reduced slopes are $z_{j,k}$ and $z_{i,k}$, in this
order.

\emph{Step 1: $d_k\ne0$.} If $d=0$, then $v_1=v_0$, $w_1=w_0$ and $\dtil=0$. The definition of the gain
in~\eqref{eq:scalarobjects} gives $\Gain_{p,U}=\bigl(1+\frac{1-v_0}{v_0}-\frac1{v_0}\bigr)\,U(y_j)=0$. Also
$\psirem u(w_0,w_0)=0$, by~\eqref{eq:remlinear} if $w_0>0$ and by~\eqref{eq:psirem} if $w_0=0$, so
$\Cost_p=0$. The left side of~\eqref{eq:violation} would vanish. Hence $d_k\ne0$ for every $k$.

\emph{Step 2: the slopes are bounded.} Let $k\ge\ee^{483}$, so that $p_{i,k},p_{j,k}\le\ee^{-483}$. Suppose
that $\max(y_{i,k},y_{j,k},\abs{d_k})\ge508$. This maximum is the same for the two triples, and
Proposition~\ref{prop:largeslopes} applies to both. For the first triple,
\[
\Cost_{p_{i,k}}(y_{i,k},y_{j,k},d_k)\ \by{Proposition~\ref{prop:largeslopes}}{\le}\ \Gain_{p_{i,k},\Uzero}(y_{i,k},y_{j,k},d_k)\ \by{Lemma~\ref{lem:gapform}(c), (a)}{\le}\ \Gain_{p_{i,k},U_\eps}(y_{i,k},y_{j,k},d_k),
\]
and the same for the second bracket of~\eqref{eq:violation}. Both brackets would be nonnegative. Hence
$\max(y_{i,k},y_{j,k},\abs{d_k})<508$ for every $k\ge\ee^{483}$.

\emph{Step 3: a convergent subsequence.} By Step~2 we may pass to a subsequence along which the triples
converge to a limit $(y_{i,\infty},y_{j,\infty},d_\infty)$ and along which either $d_k>0$ for every $k$ or
$d_k<0$ for every $k$. Then $z_{i,k}\to z_{i,\infty}=y_{i,\infty}-\max(d_\infty,0)$ and
$z_{j,k}\to z_{j,\infty}=y_{j,\infty}-\max(d_\infty,0)$.

Put $b=\abs{d_\infty}$. We divide~\eqref{eq:violation}
by the positive number $\Psi(-d_k)$ and let $k\to\infty$.

\emph{Step 4: the gains.} By Lemma~\ref{lem:gapform}(c) and Lemma~\ref{lem:gainlimit}(b) and~(c),
\[
\frac{\Gain_{p_{i,k},U_\eps}(y_{i,k},y_{j,k},d_k)}{\Psi(-d_k)}
=\frac{\Gain_{p_{i,k},\Uzero}(y_{i,k},y_{j,k},d_k)}{\Psi(-d_k)}+\eps\,\frac{\Gain_{p_{i,k},\Psi}(y_{i,k},y_{j,k},d_k)}{\Psi(-d_k)}
\ \longrightarrow\ \Umean{\pm}{b}(z_{j,\infty})+\eps,
\]
with the sign $+$ if the $d_k$ are positive and the sign $-$ if they are negative. For the triple
$(y_{j,k},y_{i,k},d_k)$ and the bias $p_{j,k}$ the limit is $\Umean{\pm}{b}(z_{i,\infty})+\eps$, with the
same sign.

\emph{Step 5: the case $d_k<0$.} Here $d_\infty\le0$, so $\ee^{y_{i,k}}\to\ee^{z_{i,\infty}}$ and
$\ee^{y_{j,k}}\to\ee^{z_{j,\infty}}$. By Lemma~\ref{lem:costlimit}(a), applied to both triples, the limits
superior of the two costs divided by $\Psi(-d_k)$ are at most $6/(3+b+2z_{i,\infty})$ and
$6/(3+b+2z_{j,\infty})$.

With Step~4, the limit inferior of the left side of~\eqref{eq:violation} divided by
$\Psi(-d_k)$ is at least
\begin{multline*}
\ee^{z_{i,\infty}}\,\Bigl[\Umean{-}{b}(z_{j,\infty})+\eps-\frac{6}{3+b+2z_{i,\infty}}\Bigr]
+\ee^{z_{j,\infty}}\,\Bigl[\Umean{-}{b}(z_{i,\infty})+\eps-\frac{6}{3+b+2z_{j,\infty}}\Bigr]\\
\by{\eqref{eq:pairneg}}{\ge}\ \eps\,\bigl(\ee^{z_{i,\infty}}+\ee^{z_{j,\infty}}\bigr)\ \ge\ 2\,\eps .
\end{multline*}
So the left side of~\eqref{eq:violation} is positive for all large $k$ of the subsequence, a
contradiction.

\emph{Step 6: the case $d_k>0$.} Here $d_\infty=b\ge0$, so $\ee^{y_{i,k}}\to\ee^{b}\,\ee^{z_{i,\infty}}$ and
$\ee^{y_{j,k}}\to\ee^{b}\,\ee^{z_{j,\infty}}$. By Lemma~\ref{lem:costlimit}(b), applied to both triples, the
limits superior of the two costs divided by $\Psi(-d_k)$ are at most
\begin{gather*}
\Xib b(z_{i,\infty})\,\Bigl[\tfrac{22}{25}\,\Ups(z_{j,\infty})+\tfrac3{25}\,(1+z_{j,\infty})\,\Upst b(z_{i,\infty})\Bigr]
\qquad\text{and}\\
\Xib b(z_{j,\infty})\,\Bigl[\tfrac{22}{25}\,\Ups(z_{i,\infty})+\tfrac3{25}\,(1+z_{i,\infty})\,\Upst b(z_{j,\infty})\Bigr].
\end{gather*}

With Step~4, the limit inferior of the left side of~\eqref{eq:violation} divided by
$\Psi(-d_k)$ is at least
\begin{multline*}
\ee^{b}\,\ee^{z_{i,\infty}}\,\Bigl[\Umean{+}{b}(z_{j,\infty})+\eps-\Xib b(z_{i,\infty})\,\Bigl[\tfrac{22}{25}\,\Ups(z_{j,\infty})+\tfrac3{25}\,(1+z_{j,\infty})\,\Upst b(z_{i,\infty})\Bigr]\Bigr]\\*
+\ee^{b}\,\ee^{z_{j,\infty}}\,\Bigl[\Umean{+}{b}(z_{i,\infty})+\eps-\Xib b(z_{j,\infty})\,\Bigl[\tfrac{22}{25}\,\Ups(z_{i,\infty})+\tfrac3{25}\,(1+z_{i,\infty})\,\Upst b(z_{j,\infty})\Bigr]\Bigr]\\*
\by{\eqref{eq:pairpos}}{\ge}\ \ee^{b}\,\eps\,\bigl(\ee^{z_{i,\infty}}+\ee^{z_{j,\infty}}\bigr)\ \ge\ 2\,\eps .
\end{multline*}
This contradicts
\eqref{eq:violation} again, and the lemma is proved.
\end{proof}
\section{Sharpness of the functional inequality}\label{sec:sharp}%

The distributions $Q_L$ of Theorem~\ref{thm:sharp} lower the probability of the points with few ones by
a factor close to one. Their densities depend on the number of ones only, through a profile that is
constant up to a level $n_0$ smaller than the mean number of ones, decreases geometrically over a window
of $n_1$ levels, and vanishes on the levels beyond the window.

The number $L$ varies in this section: for
each $L$ the tests and the number $V_{Q_L}(p)$ are those of Definition~\ref{def:tests} with
$\gamma=\ee^{-L}$, and $\Ec(Q_L)$ is the energy~\eqref{eq:EcBc} with the factor $1/L$ of this $L$ in the
edge cost~\eqref{eq:edgecost}.

Throughout this section $L$ is an integer, and
\[
n=L^{3},\qquad p_i=p=\frac1L\quad(1\le i\le n),\qquad r=1-p,\qquad c=\frac{r\ln(1/r)}{p},
\]
so that all the weights $c_i$ are equal to $c$; the numbers $\gamma=\ee^{-L}$, $a=1/L$ and $\rho=L^{-2}$
are those of~\eqref{eq:parameters}.

The signs $O(\cdot)$ and $o(\cdot)$ refer to $L\to\infty$, with
implied constants that are absolute, and every statement of this section is made for all sufficiently
large $L$.

The random point $X$ has the distribution $\mup$, and for $0\le k\le n$
\[
\beta_k=\mup\bigl(\abs X=k\bigr)=\binom nk\,p^{k}\,r^{n-k}
\]
is the probability that $X$ has $k$ ones. The mean of $\abs X$ is $np=L^{2}$.

Put
\begin{equation}\label{eq:sharpparameters}
\begin{gathered}
n_0=\bigl\lfloor L^{2}-\sqrt2\,L^{3/2}-4\sqrt L\,\ln L\bigr\rfloor,\qquad
\omega=\frac12\,\ln\frac{\beta_{n_0+1}}{\beta_{n_0}}=\frac12\,\ln\frac{(n-n_0)\,p}{(n_0+1)\,r},\\
n_1=\Bigl\lfloor\frac{\ln L}{8\,\omega}\Bigr\rfloor .
\end{gathered}
\end{equation}

The \emph{profile} is the function of an integer $k\ge0$
\begin{equation}\label{eq:profile}
f(k)=\Bigl(\ee^{-\omega\,(k-n_0)_+}-\ee^{-\omega\,n_1}\Bigr)_+ .
\end{equation}
Thus $f(k)=1-\ee^{-\omega n_1}$ for $k\le n_0$, $f(n_0+k)=\ee^{-\omega k}-\ee^{-\omega n_1}$ for
$0\le k\le n_1$, and $f(k)=0$ for $k\ge n_0+n_1$.

We write $\E f$ and $\E f^2$ for the means of
$f(\abs X)$ and of $f(\abs X)^2$.

Let $Q_L$ be the distribution on $\cube n$ with the density
\begin{equation}\label{eq:sharpdensity}
g(x)=\frac{1-L^{-1/8}\,f(\abs x)}{1-L^{-1/8}\,\E f}
\end{equation}
with respect to $\mup$. Since $0\le f\le1$ and $f$ is nonincreasing, the function $g$ is positive and
increasing, and its mean under $\mup$ is one.

We write $g[k]$ for the value of $g$ at the points with
$k$ ones.

The level $n_0$ lies so far below the mean $L^{2}$ that the levels up to $n_0$ have probability at most
$\ee^{-L}\,L^{-5}$ (Lemma~\ref{lem:window}(c)), and through Lemma~\ref{lem:profile}(a) this gives the bound
$\sup g\le\ee^{\gamma}$ of Lemma~\ref{lem:istest}.

The number $\omega$ is half the logarithm of the ratio
of two consecutive binomial probabilities at $n_0$. The product $\beta_{n_0+k}\,\ee^{-2\omega k}$ stays between
$(1-(\ln L)^2/L)\,\beta_{n_0}$ and $\beta_{n_0}$ over the window (Lemma~\ref{lem:window}(a)): the factor
$\ee^{-2\omega k}$, the square of the decay of the profile, balances the growth of the binomial
probabilities.

The length $n_1$ is the largest integer with $\omega\,n_1\le\frac18\ln L$, so that the
constant $\ee^{-\omega n_1}$ of~\eqref{eq:profile} lies between $L^{-1/8}$ and $2\,L^{-1/8}$
(Lemma~\ref{lem:sharpparameters}(d)). The constant $2$ of Theorem~\ref{thm:sharp} arises as the limit
of $L/\bigl((\ee^{\omega}-1)^2\,n_0\bigr)$, by Lemma~\ref{lem:sharpparameters}(c) and Step~2 of the proof of
Lemma~\ref{lem:sharpenergy}.

\begin{lemma}\label{lem:sharpparameters}
As $L\to\infty$,
\begin{enumerate}
\item[(a)] $L^{2}-n_0=\sqrt2\,L^{3/2}\,\bigl(1+O(L^{-1}\ln L)\bigr)$, and $\frac12L^{2}\le n_0\le L^{2}-\sqrt2\,L^{3/2}$;
\item[(b)] $\omega=(2L)^{-1/2}\,\bigl(1+O(L^{-1/2})\bigr)$, and $1/(2\sqrt L)\le\omega\le1/\sqrt L$;
\item[(c)] $(\ee^{\omega}-1)^2\,n_0=\frac12L\,\bigl(1+O(L^{-1/2})\bigr)$;
\item[(d)] $\frac18\ln L-\omega<\omega\,n_1\le\frac18\ln L$, so that
$L^{-1/8}\le\ee^{-\omega n_1}\le2\,L^{-1/8}$ and $\omega\,n_1=\frac18\ln L\,\bigl(1+o(1)\bigr)$;
\item[(e)] $\frac18\sqrt L\,\ln L-1\le n_1\le\frac14\sqrt L\,\ln L$, and $n_0+n_1\le L^{2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (a).} By the definition of the integer part,
\begin{equation}\label{eq:nzero}
\sqrt2\,L^{3/2}+4\sqrt L\,\ln L\ \le\ L^{2}-n_0\ <\ \sqrt2\,L^{3/2}+4\sqrt L\,\ln L+1 .
\end{equation}
This gives the first statement, and the two inequalities for $n_0$ follow for large $L$.

\emph{Part (b).} Since $(n-n_0)\,p=L^{2}-n_0/L$ and $(n_0+1)\,r=n_0+1-n_0/L-1/L$,
\[
\ee^{2\omega}-1\by{\eqref{eq:sharpparameters}}{=}\frac{(n-n_0)\,p-(n_0+1)\,r}{(n_0+1)\,r}=\frac{L^{2}-n_0-1+1/L}{(n_0+1)\,r} .
\]
By part~(a) the numerator is $\sqrt2\,L^{3/2}\,(1+O(L^{-1}\ln L))$, and the denominator is
$L^{2}\,(1+O(L^{-1/2}))$, because $n_0=L^{2}\,(1+O(L^{-1/2}))$ and $r=1-1/L$. Hence
$\ee^{2\omega}-1=\sqrt{2/L}\,\bigl(1+O(L^{-1/2})\bigr)$.

Since $\ln(1+y)=y\,(1+O(y))$ as $y\to0$, we get
$2\,\omega=\sqrt{2/L}\,\bigl(1+O(L^{-1/2})\bigr)$, which is the first statement; the second follows for
large $L$ because $\frac12<1/\sqrt2<1$.

\emph{Part (c).} By part~(b), $\ee^{\omega}-1=\omega\,(1+O(\omega))=(2L)^{-1/2}\,(1+O(L^{-1/2}))$, and
$n_0=L^{2}\,(1+O(L^{-1/2}))$ by part~(a). The square of the first formula, multiplied by the second, is part~(c).

\emph{Part (d).} The definition of $n_1$ gives $(\ln L)/(8\,\omega)-1<n_1\le(\ln L)/(8\,\omega)$;
multiplying by $\omega$ gives the first statement. With $\ee^{\omega}\le2$ from part~(b) it gives
$L^{-1/8}\le\ee^{-\omega n_1}<\ee^{\omega}\,L^{-1/8}\le2\,L^{-1/8}$, and $\omega=o(\ln L)$.

\emph{Part (e).} By part~(b), $\sqrt L\le1/\omega\le2\sqrt L$, and the bounds for $n_1$ follow from
$(\ln L)/(8\,\omega)-1<n_1\le(\ln L)/(8\,\omega)$. For large $L$ they give
$n_1\le\sqrt2\,L^{3/2}\le L^{2}-n_0$.
\end{proof}

\begin{lemma}\label{lem:window}
For all sufficiently large $L$:
\begin{enumerate}
\item[(a)] for every integer $0\le k\le n_1$,
\[
\Bigl(1-\frac{(\ln L)^2}{L}\Bigr)\,\beta_{n_0}\,\ee^{2\omega k}\ \le\ \beta_{n_0+k}\ \le\ \beta_{n_0}\,\ee^{2\omega k};
\]
\item[(b)] $\beta_{n_0-k}\le\beta_{n_0}\,\ee^{-2\omega k}$ for every integer $0\le k\le n_0$, and
\[
\mup\bigl(\abs X\le n_0\bigr)\ \le\ \beta_{n_0}\,\Bigl(1+\frac1{2\,\omega}\Bigr),\qquad
\mup\bigl(\abs X\le n_0\bigr)=\bigl(1+o(1)\bigr)\,\frac{\beta_{n_0}}{2\,\omega};
\]
\item[(c)] $\beta_{n_0}\le\mup\bigl(\abs X\le n_0\bigr)\le\ee^{-L}\,L^{-5}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the ratio of consecutive probabilities.} For $0\le k<n$,
\[
\frac{\beta_{k+1}}{\beta_k}=\frac{(n-k)\,p}{(k+1)\,r},
\]
and this ratio is decreasing in $k$. By~\eqref{eq:sharpparameters} it equals $\ee^{2\omega}$ at $k=n_0$.

For an integer $k$ with $-n_0\le k<n-n_0$, dividing the ratio at $n_0+k$ by the ratio at $n_0$ gives
\begin{equation}\label{eq:ratiolog}
\ln\frac{\beta_{n_0+k+1}}{\beta_{n_0+k}}=2\,\omega-\ln\Bigl(1+\frac{k}{n_0+1}\Bigr)+\ln\Bigl(1-\frac{k}{n-n_0}\Bigr).
\end{equation}

\emph{Step 2: part (a).} Let $0\le k<n_1$. Lemma~\ref{lem:sharpparameters}(a) and~(e) give $n_0\ge\frac12L^{2}$ and
$n-n_0-k\ge L^{3}-L^{2}\ge\frac12L^{3}$. With these two bounds in the last step of each chain, the two logarithms in~\eqref{eq:ratiolog} satisfy
\[
0\ \le\ \ln\Bigl(1+\frac{k}{n_0+1}\Bigr)\ \le\ \frac{k}{n_0+1}\ \le\ \frac{2k}{L^{2}},\qquad
0\ \le\ -\ln\Bigl(1-\frac{k}{n-n_0}\Bigr)\ \le\ \frac{k}{n-n_0-k}\ \le\ \frac{2k}{L^{3}}.
\]
Hence the left side of~\eqref{eq:ratiolog} lies between
$2\,\omega-3k/L^{2}$ and $2\,\omega$.

We add these bounds over the $k$ steps from $n_0$ to $n_0+k$. Over these steps the
terms subtracted in the lower bounds add up to $3\,(0+1+\dots+(k-1))/L^{2}=3k(k-1)/(2L^{2})$, which is at
most $3k^2/(2L^{2})$, and so
\[
2\,\omega\,k-\frac{3\,k^2}{2\,L^{2}}\ \le\ \ln\frac{\beta_{n_0+k}}{\beta_{n_0}}\ \le\ 2\,\omega\,k\qquad(0\le k\le n_1).
\]

By Lemma~\ref{lem:sharpparameters}(e), $3k^2/(2L^{2})\le3n_1^2/(2L^{2})\le(\ln L)^2/L$, and
$\ee^{-y}\ge1-y$. With these two bounds the display is part~(a).

\emph{Step 3: the upper bounds of part (b).} For $k<n_0$ the ratio $\beta_{k+1}/\beta_k$ is at least its
value $\ee^{2\omega}$ at $n_0$. Hence $\beta_{n_0-k}\le\beta_{n_0}\,\ee^{-2\omega k}$ for $0\le k\le n_0$,
and summing the geometric series, and then with $\ee^{2\omega}-1\ge2\,\omega$,
\[
\mup\bigl(\abs X\le n_0\bigr)\ \le\ \frac{\beta_{n_0}}{1-\ee^{-2\omega}}=\beta_{n_0}\,\Bigl(1+\frac1{\ee^{2\omega}-1}\Bigr)\ \le\ \beta_{n_0}\,\Bigl(1+\frac1{2\,\omega}\Bigr).
\]

\emph{Step 4: the lower bound of part (b).} Let $1\le k\le\sqrt L\,\ln L$. For large $L$ we have
$n_0+1-k\ge\frac12L^{2}-\sqrt L\,\ln L\ge\frac25L^{2}$ and $n-n_0\ge L^{3}-L^{2}\ge2\,L^{2}$. By~\eqref{eq:ratiolog} with
$-k$ in the place of $k$, and with these two bounds in the last step,
\[
\ln\frac{\beta_{n_0-k+1}}{\beta_{n_0-k}}=2\,\omega-\ln\Bigl(1-\frac{k}{n_0+1}\Bigr)+\ln\Bigl(1+\frac{k}{n-n_0}\Bigr)
\ \le\ 2\,\omega+\frac{k}{n_0+1-k}+\frac{k}{n-n_0}\ \le\ 2\,\omega+\frac{3k}{L^{2}}.
\]

For these $k$ we have $k\,(k+1)\le2\,L\,(\ln L)^2$. Adding over the $k$ steps
from $n_0-k$ to $n_0$, and then using this bound and $\ee^{-y}\ge1-y$,
\[
\beta_{n_0-k}\ \ge\ \beta_{n_0}\,\exp\Bigl(-2\,\omega\,k-\frac{3\,k\,(k+1)}{2\,L^{2}}\Bigr)\ \ge\ \beta_{n_0}\,\ee^{-2\omega k}\,\Bigl(1-\frac{3\,(\ln L)^2}{L}\Bigr)
\qquad\bigl(0\le k\le\sqrt L\,\ln L\bigr).
\]

Summing over these $k$, whose number exceeds
$\sqrt L\,\ln L$,
\[
\mup\bigl(\abs X\le n_0\bigr)\ \ge\ \beta_{n_0}\,\Bigl(1-\frac{3\,(\ln L)^2}{L}\Bigr)\,\frac{1-\ee^{-2\omega\sqrt L\ln L}}{1-\ee^{-2\omega}} .
\]
Here $2\,\omega\,\sqrt L\,\ln L\ge\ln L$ by Lemma~\ref{lem:sharpparameters}(b), so
$\ee^{-2\omega\sqrt L\ln L}\le1/L$, and $1-\ee^{-2\omega}\le2\,\omega$. The right side is therefore at
least $(1-o(1))\,\beta_{n_0}/(2\,\omega)$.

The upper bound of Step~3 is
$(1+2\,\omega)\,\beta_{n_0}/(2\,\omega)$, and $\omega\to0$. The two bounds prove the last statement of part~(b).

\emph{Step 5: a bound for the lower tail of the binomial distribution.} We claim that for every real $y$
with $0\le y\le np$
\begin{equation}\label{eq:chernoff}
\mup\bigl(\abs X\le np-y\bigr)\ \le\ \exp\Bigl(-\frac{y^2}{2\,np}\Bigr).
\end{equation}
The coordinates of $X$ are independent, so
$\E\exp\bigl(-\frac{y}{np}\abs X\bigr)=\bigl(1-p+p\,\ee^{-y/(np)}\bigr)^{n}$. With $1+t\le\ee^{t}$ for
every real $t$, and then with $\ee^{-t}\le1-t+\frac12t^2$ for $t\ge0$,
\[
\bigl(1-p+p\,\ee^{-y/(np)}\bigr)^{n}\ \le\ \exp\Bigl(np\,\bigl(\ee^{-y/(np)}-1\bigr)\Bigr)\ \le\ \exp\Bigl(-y+\frac{y^2}{2\,np}\Bigr).
\]

By Markov's inequality for the function $\exp\bigl(-\frac{y}{np}\abs X\bigr)$, which is at least
$\exp\bigl(-\frac{y}{np}(np-y)\bigr)$ on the event $\abs X\le np-y$,
\[
\mup\bigl(\abs X\le np-y\bigr)\ \le\ \exp\Bigl(y-\frac{y^2}{np}\Bigr)\,\exp\Bigl(-y+\frac{y^2}{2\,np}\Bigr)=\exp\Bigl(-\frac{y^2}{2\,np}\Bigr).
\]

\emph{Step 6: part (c).} We apply~\eqref{eq:chernoff} with $np=L^{2}$ and $y=L^{2}-n_0$. By~\eqref{eq:nzero},
\[
\frac{y^2}{2\,L^{2}}\ \ge\ \frac{\bigl(\sqrt2\,L^{3/2}+4\sqrt L\,\ln L\bigr)^2}{2\,L^{2}}
=L+4\sqrt2\,\ln L+\frac{8\,(\ln L)^2}{L}\ \ge\ L+5\,\ln L .
\]
Hence $\beta_{n_0}\le\mup(\abs X\le n_0)\le\ee^{-L}\,L^{-5}$.
\end{proof}

\begin{lemma}\label{lem:profile}
For all sufficiently large $L$,
\begin{enumerate}
\item[(a)] $L^{-1/8}\,\E f\le5\,L^{-9/2}\,\gamma$;
\item[(b)] $\E f^2=\beta_{n_0}\,\bigl(n_1-(1+o(1))/\omega\bigr)$, and consequently
\begin{equation}\label{eq:secondmoment}
\frac{\E f^2}{\beta_{n_0}\,n_1}=1-\frac{8+o(1)}{\ln L};
\end{equation}
\item[(c)] $(\E f)^2\le\ee^{-L}\,\E f^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (a).} We have $f\le1$ on the levels up to $n_0$, $f(n_0+k)\le\ee^{-\omega k}$ for
$1\le k\le n_1-1$, and $f=0$ on the higher levels. Hence
\[
\E f\ \le\ \mup\bigl(\abs X\le n_0\bigr)+\sum_{k=1}^{n_1-1}\beta_{n_0+k}\,\ee^{-\omega k}
\ \by{Lemma~\ref{lem:window}(a),(b)}{\le}\ \beta_{n_0}\,\Bigl(1+\frac1{2\,\omega}+\sum_{k=1}^{n_1-1}\ee^{\omega k}\Bigr).
\]
The geometric sum is at most $\ee^{\omega n_1}/(\ee^{\omega}-1)\le\ee^{\omega n_1}/\omega$, and
$1\le1/\omega\le\ee^{\omega n_1}/\omega$. Hence
\[
\E f\ \le\ \beta_{n_0}\,\Bigl(1+\frac12+1\Bigr)\,\frac{\ee^{\omega n_1}}{\omega}=\frac52\,\beta_{n_0}\,\frac{\ee^{\omega n_1}}{\omega} .
\]

By
Lemma~\ref{lem:sharpparameters}(d) and~(b), $\ee^{\omega n_1}\le L^{1/8}$ and $1/\omega\le2\sqrt L$, and by
Lemma~\ref{lem:window}(c), $\beta_{n_0}\le\ee^{-L}\,L^{-5}$. Therefore
\[
L^{-1/8}\,\E f\ \le\ \tfrac52\cdot2\sqrt L\cdot\ee^{-L}\,L^{-5}=5\,L^{-9/2}\,\gamma .
\]

\emph{Part (b), Step 1: the window.} By the description of $f$ after~\eqref{eq:profile},
\begin{equation}\label{eq:momentsplit}
\E f^2=\bigl(1-\ee^{-\omega n_1}\bigr)^2\,\mup\bigl(\abs X\le n_0\bigr)+\sum_{k=1}^{n_1-1}\beta_{n_0+k}\,\bigl(\ee^{-\omega k}-\ee^{-\omega n_1}\bigr)^2 .
\end{equation}

By Lemma~\ref{lem:window}(a), $\beta_{n_0+k}\,(\ee^{-\omega k}-\ee^{-\omega n_1})^2$ equals
$\beta_{n_0}\,(1-\ee^{-\omega(n_1-k)})^2$ up to a factor between $1-(\ln L)^2/L$ and $1$. Replacing $k$
by $n_1-k$, the sum in~\eqref{eq:momentsplit} is therefore
\[
\bigl(1+O\bigl(L^{-1}(\ln L)^2\bigr)\bigr)\,\beta_{n_0}\sum_{k=1}^{n_1-1}\bigl(1-\ee^{-\omega k}\bigr)^2 .
\]

Expanding the square and summing the two geometric series from $k=0$ to $n_1-1$,
\[
\sum_{k=1}^{n_1-1}\bigl(1-\ee^{-\omega k}\bigr)^2=n_1-\frac{2\,\bigl(1-\ee^{-\omega n_1}\bigr)}{1-\ee^{-\omega}}+\frac{1-\ee^{-2\omega n_1}}{1-\ee^{-2\omega}} .
\]

As $L\to\infty$ we have $\omega\to0$ and $\ee^{-\omega n_1}\to0$ by Lemma~\ref{lem:sharpparameters}(b) and~(d), so
$1-\ee^{-\omega}=\omega\,(1+o(1))$ and $1-\ee^{-2\omega}=2\,\omega\,(1+o(1))$, and the right side is
\[
n_1-\frac{2+o(1)}{\omega}+\frac{1+o(1)}{2\,\omega}=n_1-\frac{3+o(1)}{2\,\omega} .
\]
This sum of squares is at most $n_1$, and $n_1\,(\ln L)^2/L=o(1/\omega)$ by Lemma~\ref{lem:sharpparameters}(b)
and~(e), so the factor $1+O\bigl(L^{-1}(\ln L)^2\bigr)$ in front of the sum changes it by $o(1/\omega)$. The sum in~\eqref{eq:momentsplit} is therefore $\beta_{n_0}\,\bigl(n_1-(3+o(1))/(2\,\omega)\bigr)$.

\emph{Part (b), Step 2: the levels up to $n_0$.} By Lemma~\ref{lem:window}(b) and
$\ee^{-\omega n_1}\to0$, the first term of~\eqref{eq:momentsplit} is
$(1+o(1))\,\beta_{n_0}/(2\,\omega)$. Adding the result of Step~1,
\[
\E f^2=\beta_{n_0}\,\Bigl(n_1-\frac{3+o(1)}{2\,\omega}+\frac{1+o(1)}{2\,\omega}\Bigr)=\beta_{n_0}\,\Bigl(n_1-\frac{1+o(1)}{\omega}\Bigr).
\]
Dividing by $\beta_{n_0}\,n_1$ and using $\omega\,n_1=\frac18\ln L\,(1+o(1))$ from
Lemma~\ref{lem:sharpparameters}(d) gives~\eqref{eq:secondmoment}.

\emph{Part (c).} By the proof of part~(a) and Lemma~\ref{lem:sharpparameters}(d) and~(b),
$(\E f)^2\le\frac{25}4\,\beta_{n_0}^2\,L^{1/4}\cdot4L\le25\,\beta_{n_0}^2\,L^{5/4}$. By part~(b),
$\E f^2\ge\frac12\,\beta_{n_0}\,n_1\ge\frac12\,\beta_{n_0}$ for large $L$. With
$\beta_{n_0}\le\ee^{-L}\,L^{-5}$,
\[
\frac{(\E f)^2}{\E f^2}\ \le\ 50\,\beta_{n_0}\,L^{5/4}\ \by{Lemma~\ref{lem:window}(c)}{\le}\ 50\,L^{-15/4}\,\ee^{-L}\ \le\ \ee^{-L}.\qedhere
\]
\end{proof}

The density $g$ is itself a test, and this identifies $V_{Q_L}(p)$.

\begin{lemma}\label{lem:istest}
For all sufficiently large $L$ we have $\sup g\le\ee^{\gamma}$, the function $g$ is a test at the biases
$p$ in the sense of Definition~\ref{def:tests}, and
\begin{equation}\label{eq:VequalsD}
V_{Q_L}(p)=\E_{Q_L}\ln g=D(Q_L\,\Vert\,\mup).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the supremum.} The largest value of $g$ is taken where $f=0$, that is, on the levels from
$n_0+n_1$ on, and it is $1/(1-L^{-1/8}\,\E f)$. By Lemma~\ref{lem:profile}(a), $L^{-1/8}\,\E f\le\gamma/2$ for large $L$. Since
$\ee^{-\gamma}\le1-\gamma+\frac12\gamma^2\le1-\frac12\gamma$ for $0\le\gamma\le1$, we get
$\sup g\le1/(1-\frac12\gamma)\le\ee^{\gamma}$.

\emph{Step 2: $g$ is a test.} The function $g$ is nonnegative and increasing. For a nonempty set
$S\subseteq[n]$ we have $\Mpin S(g)\le\sup g\le\ee^{\gamma}\le\ee^{\gamma\abs S}$, and for the empty set
$\Mpin{\emptyset}(g)=\E_{\mup}\,g=1$. So $g$ satisfies~\eqref{eq:tests}, and
$V_{Q_L}(p)\ge\E_{Q_L}\ln g$.

\emph{Step 3: no test does better.} Let $h$ be a test at the biases $p$ with $\E_{Q_L}\ln h>-\infty$. The
density $g$ is positive, so
\[
\E_{Q_L}\ln h-\E_{Q_L}\ln g=\E_{Q_L}\ln\frac hg\ \by{Jensen}{\le}\ \ln\E_{Q_L}\frac hg=\ln\E_{\mup}h\ \by{\eqref{eq:tests}, $S=\emptyset$}{\le}\ 0,
\]
and the tests with
$\E_{Q_L}\ln h=-\infty$ play no role in the supremum. Hence $V_{Q_L}(p)\le\E_{Q_L}\ln g$.

The number $\E_{Q_L}\ln g$ is the relative entropy of $Q_L$ with respect to
$\mup$, because $g$ is the density of $Q_L$.
\end{proof}

\begin{lemma}\label{lem:sharpentropy}
As $L\to\infty$,
\[
D(Q_L\,\Vert\,\mup)=\tfrac12\,L^{-1/4}\,\E f^2\,\bigl(1+O(L^{-1/8})\bigr).
\]
\end{lemma}

\begin{proof}
Since $\E_{\mup}\,g=1$, we have $D(Q_L\,\Vert\,\mup)=\E_{\mup}\bigl[g\ln g-g+1\bigr]$.

The function
$y\mapsto(1+y)\ln(1+y)-y$ vanishes at $0$ together with its derivative, and its second derivative is
$1/(1+y)$. By Taylor's formula with integral remainder, for $\abs y<1$,
\begin{equation}\label{eq:entropytaylor}
\frac{y^2}{2\,(1+\abs y)}\ \le\ (1+y)\ln(1+y)-y\ \le\ \frac{y^2}{2\,(1-\abs y)} .
\end{equation}

We apply~\eqref{eq:entropytaylor} with $y=g-1$. The numbers $f$ and $\E f$ lie in $[0,1]$, and by~\eqref{eq:sharpdensity}
\begin{equation}\label{eq:gminusone}
g-1=\frac{L^{-1/8}\,\bigl(\E f-f(\abs x)\bigr)}{1-L^{-1/8}\,\E f},\qquad\text{so}\qquad \abs{g-1}\ \le\ \frac{L^{-1/8}}{1-L^{-1/8}}\ \le\ 2\,L^{-1/8}.
\end{equation}
Hence
$D(Q_L\,\Vert\,\mup)=\frac12\,\E_{\mup}(g-1)^2\,\bigl(1+O(L^{-1/8})\bigr)$, and
\[
\E_{\mup}(g-1)^2\by{\eqref{eq:gminusone}}{=}\frac{L^{-1/4}\,\bigl(\E f^2-(\E f)^2\bigr)}{\bigl(1-L^{-1/8}\,\E f\bigr)^2}\by{Lemma~\ref{lem:profile}(a),(c)}{=}L^{-1/4}\,\E f^2\,\bigl(1+O(\ee^{-L})\bigr).\qedhere
\]
\end{proof}

For the energy and the variation we sum over the levels. Let $\tilde f$ be a real function of
two real variables. In a direction $i$ the sections of $g$ at a point $x\subseteq[n]\setminus\{i\}$ are
$g_1(x)=g[\abs x+1]$ and $g_0(x)=g[\abs x]$. The coordinate $i$ is present with probability $p$,
independently of the others, so
$p\,\E_{-i}\,\tilde f(g_1,g_0)=\E\bigl[1_{\{i\in X\}}\,\tilde f\bigl(g[\abs X],g[\abs X-1]\bigr)\bigr]$.
Summing over $i$,
\begin{equation}\label{eq:levels}
\sum_{i=1}^{n}p\,\E_{-i}\,\tilde f(g_1,g_0)=\E\Bigl[\abs X\,\tilde f\bigl(g[\abs X],g[\abs X-1]\bigr)\Bigr]=\sum_{k=1}^{n}k\,\beta_k\,\tilde f\bigl(g[k],g[k-1]\bigr).
\end{equation}

By~\eqref{eq:sharpdensity} and~\eqref{eq:profile} the increments of $g$ are
\begin{equation}\label{eq:increments}
g[n_0+k]-g[n_0+k-1]=\frac{L^{-1/8}\,(\ee^{\omega}-1)\,\ee^{-\omega k}}{1-L^{-1/8}\,\E f}\qquad(1\le k\le n_1),
\end{equation}
and $g[k]=g[k-1]$ for all other levels $k\ge1$.

\begin{lemma}\label{lem:sharpenergy}
As $L\to\infty$,
\begin{enumerate}
\item[(a)] $\Ec(Q_L)=\frac14\,L^{3/4}\,\beta_{n_0}\,n_1\,\bigl(1+O(L^{-1/8})\bigr)$;
\item[(b)] $\Bc(Q_L)\le4\,L^{2}\,\beta_{n_0}$ for all sufficiently large $L$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: the edge cost on an edge of the window.} Let $y=g[n_0+k]$ and $z=g[n_0+k-1]$ with
$1\le k\le n_1$. By~\eqref{eq:gminusone} and~\eqref{eq:increments} we have $z=1+O(L^{-1/8})$ and
$0<y-z\le2\,L^{-1/8}$.

Put $t=(y-z)/z$, so that
$t=O(L^{-1/8})$. By Definition~\ref{def:energy}, $\psi(y,z)=y-z-z\ln(y/z)=z\,\bigl(t-\ln(1+t)\bigr)$, and
$\frac12t^2-\frac13t^3\le t-\ln(1+t)\le\frac12t^2$ for $t\ge0$. Hence
\[
\psi(y,z)=\frac{(y-z)^2}{2\,z}\,\bigl(1+O(t)\bigr)=\tfrac12\,(y-z)^2\,\bigl(1+O(L^{-1/8})\bigr).
\]

The second part of the edge cost is
$a\,(\sqrt y-\sqrt z)^2=(y-z)^2/\bigl(L\,(\sqrt y+\sqrt z)^2\bigr)\le(y-z)^2/L$, because
$y\ge z\ge\frac14$. Together,
\begin{equation}\label{eq:edgecostwindow}
\ecost(y,z)=\tfrac12\,(y-z)^2\,\bigl(1+O(L^{-1/8})\bigr),
\end{equation}
uniformly in $k$.

\emph{Step 2: part (a).} All weights are equal to $c$, and $\ecost(y,y)=0$, so the levels outside the window, where $g[k]=g[k-1]$, contribute nothing. By
Definition~\ref{def:energy},
\begin{align*}
\Ec(Q_L)&\by{\eqref{eq:levels}}{=}c\sum_{k=1}^{n_1}(n_0+k)\,\beta_{n_0+k}\,\ecost\bigl(g[n_0+k],g[n_0+k-1]\bigr)\\
&\by{\eqref{eq:edgecostwindow}, \eqref{eq:increments}}{=}\frac{c\,L^{-1/4}\,(\ee^{\omega}-1)^2\,\bigl(1+O(L^{-1/8})\bigr)}{2\,\bigl(1-L^{-1/8}\,\E f\bigr)^2}\sum_{k=1}^{n_1}(n_0+k)\,\beta_{n_0+k}\,\ee^{-2\omega k}.
\end{align*}

By Lemma~\ref{lem:window}(a) and Lemma~\ref{lem:sharpparameters}(a) and~(e), each term of the last sum is
$n_0\,\beta_{n_0}\,\bigl(1+O(L^{-1}(\ln L)^2)\bigr)$; here
$1\le(n_0+k)/n_0\le1+n_1/n_0=1+O(L^{-3/2}\ln L)$, because $n_1\le\frac14\sqrt L\,\ln L$ and
$n_0\ge\frac12L^{2}$. So the sum is
$n_0\,\beta_{n_0}\,n_1\,\bigl(1+O(L^{-1}(\ln L)^2)\bigr)$. Further,
$(\ee^{\omega}-1)^2\,n_0=\frac12L\,(1+O(L^{-1/2}))$ by Lemma~\ref{lem:sharpparameters}(c), and
$L^{-1/8}\,\E f=O(\ee^{-L})$ by Lemma~\ref{lem:profile}(a). Finally $1-1/L\le c\le1$, because
$p\le\ln(1/r)\le p+p^2$ for $p\le\frac12$.

All error terms are $O(L^{-1/8})$, and
\[
\Ec(Q_L)=\tfrac12\,L^{-1/4}\cdot\tfrac12\,L\cdot\beta_{n_0}\,n_1\,\bigl(1+O(L^{-1/8})\bigr)=\tfrac14\,L^{3/4}\,\beta_{n_0}\,n_1\,\bigl(1+O(L^{-1/8})\bigr).
\]

\emph{Step 3: part (b).} The density $g$ is increasing, so $(g_1-g_0)_+=g_1-g_0$. By
Definition~\ref{def:variation},
\begin{align*}
\Bc(Q_L)&\by{\eqref{eq:levels}}{=}c\sum_{k=1}^{n_1}(n_0+k)\,\beta_{n_0+k}\,\bigl(g[n_0+k]-g[n_0+k-1]\bigr)\\
&\by{\eqref{eq:increments}}{=}\frac{c\,L^{-1/8}\,(\ee^{\omega}-1)}{1-L^{-1/8}\,\E f}\sum_{k=1}^{n_1}(n_0+k)\,\beta_{n_0+k}\,\ee^{-\omega k}.
\end{align*}
Here $c\le1$, $1-L^{-1/8}\,\E f\ge\frac12$, $n_0+k\le L^{2}$ by Lemma~\ref{lem:sharpparameters}(e), and
$\beta_{n_0+k}\le\beta_{n_0}\,\ee^{2\omega k}$ by Lemma~\ref{lem:window}(a). The remaining sum is
$\sum_{k=1}^{n_1}\ee^{\omega k}\le\ee^{\omega}\,\ee^{\omega n_1}/(\ee^{\omega}-1)$. Hence, with $\ee^{\omega}\le2$ and $\ee^{\omega n_1}\le L^{1/8}$ in the last step,
\begin{align*}
\Bc(Q_L)&\ \le\ 2\,L^{-1/8}\,(\ee^{\omega}-1)\cdot L^{2}\,\beta_{n_0}\cdot\frac{\ee^{\omega}\,\ee^{\omega n_1}}{\ee^{\omega}-1}
=2\,L^{-1/8}\,L^{2}\,\beta_{n_0}\,\ee^{\omega}\,\ee^{\omega n_1}\\
&\ \by{Lemma~\ref{lem:sharpparameters}(b),(d)}{\le}\ 4\,L^{2}\,\beta_{n_0}.\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Let $Q_L$ be the distribution with the density~\eqref{eq:sharpdensity}; this density is an increasing
function of the number of ones.

\emph{Step 1: the first limit, with its rate.} By~\eqref{eq:VequalsD}, Lemma~\ref{lem:sharpentropy} and
Lemma~\ref{lem:sharpenergy}(a),
\[
\frac{L\,V_{Q_L}(p)}{\Ec(Q_L)}=\frac{L\cdot\frac12\,L^{-1/4}\,\E f^2}{\frac14\,L^{3/4}\,\beta_{n_0}\,n_1}\,\bigl(1+O(L^{-1/8})\bigr)
=\frac{2\,\E f^2}{\beta_{n_0}\,n_1}\,\bigl(1+O(L^{-1/8})\bigr).
\]
By~\eqref{eq:secondmoment}, and because $L^{-1/8}=o(1/\ln L)$,
\[
\frac{L\,V_{Q_L}(p)}{\Ec(Q_L)}=2\,\Bigl(1-\frac{8+o(1)}{\ln L}\Bigr)\,\bigl(1+O(L^{-1/8})\bigr)=2-\frac{16+o(1)}{\ln L},
\]
which tends to $2$.

\emph{Step 2: the second limit.} Since $\rho=L^{-2}$,
\begin{align*}
\frac{\rho\,\Bc(Q_L)}{\Ec(Q_L)/L}=\frac{\Bc(Q_L)}{L\,\Ec(Q_L)}&\ \by{Lemma~\ref{lem:sharpenergy}}{\le}\ \frac{4\,L^{2}\,\beta_{n_0}}{\frac14\,L^{7/4}\,\beta_{n_0}\,n_1\,(1+o(1))}=\frac{(16+o(1))\,L^{1/4}}{n_1}\\
&\by{Lemma~\ref{lem:sharpparameters}(e)}{=}O\Bigl(\frac{L^{-1/4}}{\ln L}\Bigr),
\end{align*}
which tends to $0$.

\emph{Step 3: the constant.} Let $\kappa'$ be a constant such that
$V_Q(p)\le \kappa'\,\Ec(Q)/L+2\,\rho\,\Bc(Q)$ for all large $L$, all biases and all distributions $Q$. For the
biases and the distributions $Q_L$ of this section, dividing by the positive number $\Ec(Q_L)/L$ gives
\[
\frac{L\,V_{Q_L}(p)}{\Ec(Q_L)}\ \le\ \kappa'+\frac{2\,\rho\,\Bc(Q_L)}{\Ec(Q_L)/L}.
\]
By Steps~1 and~2 the left side tends to $2$ and the last term tends to $0$, so $\kappa'\ge2$.
\end{proof}

The term $16/\ln L$ comes from the mean $\E f^2$. Up to factors $1+o(1)$, the $n_1$ levels of the window
contribute equally to the energy. In $\E f^2$ the level $n_0+k$ carries the additional factor
$(1-\ee^{-\omega(n_1-k)})^2$, and by Lemma~\ref{lem:profile}(b) these factors and the levels up to $n_0$
add up to $n_1-(1+o(1))/\omega$. The quotient $1/(\omega\,n_1)$ is $(8+o(1))/\ln L$, and the factor $2$ in Step~1 of the proof of Theorem~\ref{thm:sharp} makes it the term $16/\ln L$.

\begin{remark}\label{rem:raised}
On the distributions $Q_L$ the quotient of Theorem~\ref{thm:sharp} keeps its limit when the tests are
taken at the raised biases $q_i=q=p+\rho\,p\,r$ and when, in addition, the energy has the weights $1$; the
number $V_Q(q)$ and the energy $E(Q)$ are the two quantities that Proposition~\ref{prop:small}(i)
compares. That is,
\[
\frac{L\,V_{Q_L}(q)}{\Ec(Q_L)}\ \longrightarrow\ 2\qquad\text{and}\qquad\frac{L\,V_{Q_L}(q)}{E(Q_L)}\ \longrightarrow\ 2 .
\]

To see this, let $h$ be a test at the biases $q$. A point with the
distribution $\mupin[q]{S}$ can be coupled with a point with the distribution $\mupin{S}$ so that the first point contains the second,
and $h$ is increasing; so $\Mpin[p,]{S}(h)\le\Mpin[q,]{S}(h)$ for every $S$. Hence $h$ is a test at the
biases $p$, and $V_{Q_L}(q)\le V_{Q_L}(p)$.

In the other direction the last statement of
Proposition~\ref{prop:biases}, which is stated for all biases in $(0,1)$, gives
$V_{Q_L}(p)\le V_{Q_L}(q)+2\,\rho\,B(Q_L)$, and $\rho\,B(Q_L)=\rho\,\Bc(Q_L)/c=o\bigl(\Ec(Q_L)/L\bigr)$ by
Step~2 of the proof of Theorem~\ref{thm:sharp}. With Step~1 of that proof the two inequalities give the
first limit.

The second limit follows from the first, because all the weights $c_i$ are equal to $c$, so
that $\Ec(Q_L)=c\,E(Q_L)$, and $c=1+O(1/L)$.

Both limits are statements about the distributions $Q_L$ at the bias $1/L$.
Proposition~\ref{prop:small}(i) concerns biases smaller than the number
$p_0(L)=\min\bigl(1/2,p_*(\rho)\bigr)$, and the proof of Lemma~\ref{lem:scalar} obtains $p_*(\rho)$ without a
numerical value. So it is not determined here whether $1/L<p_0(L)$, that is, whether
Proposition~\ref{prop:small}(i) applies to the distributions $Q_L$ themselves.
\end{remark}
\section{A bound in terms of the isoperimetric deficit}\label{sec:deficit}

All biases are equal to one number $p\in(0,1)$ in this section, and $r=1-p$, $\theta=\ln(1/p)$ and
$c=r\ln(1/r)/p$ are the numbers of Theorem~\ref{thm:deficit}.

For a finite set $T$ of coordinates, $\mup$
is the product measure on the cube $\cube T$ under which every coordinate is present with probability
$p$.

An \emph{event} on $\cube T$ is a family of subsets of $T$, a point of the cube being identified
with the set of its ones as in Section~\ref{sec:intro}.

Cubes of sets $T$ other than $[n]$ occur because
the proof passes from a family $F$ of subsets of $[n]$ to its sections $F_J$ (Section~\ref{sec:definitions}), which are events on the
cubes $\cube{[n]\setminus J}$, and to events contained in these sections.

Theorem~\ref{thm:deficit} is obtained from Theorem~\ref{thm:tradeoff} by minimizing the quantity~\eqref{eq:Obj} over the pairs
of a set $J$ of fixed coordinates and an increasing event on the cube of the other \mbox{coordinates}.

The
event of a minimizing pair has a probability that grows by at most a fixed factor for each coordinate
fixed to one. Keller, Lifshitz and Marcus obtain a property of this kind for a restriction chosen by an
extremal condition~\cite[Section~6.3]{KLM}; see the paragraphs after Theorem~\ref{thm:sharp} in the
Introduction. For an event with this property Theorem~\ref{thm:tradeoff} bounds the logarithm of the
reciprocal of the probability by a multiple of the mean number of pivotal coordinates.

The minimization
is Proposition~\ref{prop:reduction}, and Lemmas~\ref{lem:forced}
to~\ref{lem:maxset} prepare it. Two values of the parameter of Theorem~\ref{thm:tradeoff} occur: the
number $L$ of Theorem~\ref{thm:deficit}, with the price $\gamma=\ee^{-L}$ of a fixed coordinate, and a
smaller number $L_0$, with the second price $\gamma_0=\ee^{-L_0}$, at which Theorem~\ref{thm:tradeoff} is
applied.

Let $A$ be a nonempty increasing event on $\cube T$, so that $T\in A$. As for families of subsets of
$[n]$, the section of $A$ at a set $S\subseteq T$ is the event
$A_S=\{x\subseteq T\setminus S:\ x\cup S\in A\}$ on $\cube{T\setminus S}$, and
$\mupin S(A)=\mup(A_S)$ is the probability of $A$ when the coordinates of $S$ are fixed to one. The
section $A_S$ is nonempty and increasing, and $(A_S)_{S'}=A_{S\cup S'}$ for every
$S'\subseteq T\setminus S$.

We put
\[D(A)=\ln\frac1{\mup(A)} ,\]
which is the relative entropy of the distribution $\mup(\cdot\mid A)$ with respect to $\mup$.

Definition~\ref{def:variation} is used on the cube $\cube T$ in place of $\cube n$. For a function
$f\ge0$ on $\cube T$ and $i\in T$ it reads $B_i(f)=p\,\E_{-i}(f_1-f_0)_+$ and $B(f)=\sum_{i\in T}B_i(f)$,
where $f_1$ and $f_0$ are the sections of $f$ in direction $i$ and $\E_{-i}$ is the mean under $\mup$ on
$\cube{T\setminus\{i\}}$. As in Section~\ref{sec:definitions}, $B(f)$ is the variation of $f$.

The numbers $B_i(A)$ and $B(A)$ are
the values of $B_i$ and $B$ at the density $1_A/\mup(A)$ of $\mup(\cdot\mid A)$, and $B(A)$ is the
variation of the event $A$.

The function $B_i$ is positively homogeneous. Since $A$ is increasing, the
difference of the two sections of $1_A$ in direction $i$ is the indicator of the set of the points
$x\subseteq T\setminus\{i\}$ with $x\cup\{i\}\in A$ and $x\notin A$. The point $x\cup\{i\}$ of $\cube T$
has $p$ times the measure of the point $x$ of $\cube{T\setminus\{i\}}$. Therefore
\begin{equation}\label{eq:Bindicator}
B_i(1_A)=\mup(A)\,B_i(A)=\mup\bigl(\{x\in A:\ i\in x,\ x\setminus\{i\}\notin A\}\bigr),\qquad
B(1_A)=\mup(A)\,B(A).
\end{equation}

Let $S\subseteq T$ and $p_S=p^{\abs S}$, the probability that all coordinates of $S$ are present. The
members of $A$ that contain $S$ are the points $y\cup S$ with $y\in A_S$, and the point $y\cup S$ of
$\cube T$ has $p_S$ times the measure of the point $y$ of $\cube{T\setminus S}$. Hence
\begin{equation}\label{eq:containS}
\mup\bigl(\{x\in A:\ S\subseteq x\}\bigr)=p_S\,\mupin S(A).
\end{equation}

Let $i\in S$. The section $A_{S\setminus\{i\}}$ is an event on the cube of the coordinates in
$(T\setminus S)\cup\{i\}$, and a point of this cube is $y\cup\{i\}$ or $y$ with $y\subseteq T\setminus S$.
The point $y\cup\{i\}$ belongs to $A_{S\setminus\{i\}}$ exactly when $y\in A_S$, and the point $y$ belongs
to $A_{S\setminus\{i\}}$ exactly when $y\cup(S\setminus\{i\})\in A$. The coordinate $i$ is present with probability $p$, so
\begin{equation}\label{eq:conditioni}
\mupin{S\setminus\{i\}}(A)=p\,\mupin S(A)+r\,\mup\bigl(\{y\subseteq T\setminus S:\ y\cup(S\setminus\{i\})\in A\}\bigr).
\end{equation}

The event in the last term is contained in $A_S$, because $A$ is increasing. The probability in the last term lies
between $0$ and $\mupin S(A)$, and~\eqref{eq:conditioni} gives
\begin{equation}\label{eq:fixone}
p\,\mupin S(A)\ \le\ \mupin{S\setminus\{i\}}(A)\ \le\ \mupin S(A).
\end{equation}

Removing the coordinates of $S$ one at a time, we obtain
\begin{equation}\label{eq:fixall}
\mup(A)\ \le\ \mupin S(A)\ \le\ p^{-\abs S}\,\mup(A)\qquad\text{for every }S\subseteq T .
\end{equation}

For a number $\gamma_0>0$ we say that $A$ satisfies the \emph{condition on the means with exponent
$\gamma_0$} if
\begin{equation}\label{eq:momentcondition}%
\mupin S(A)\ \le\ \ee^{\gamma_0\abs S}\,\mup(A)\qquad\text{for every }S\subseteq T .
\end{equation}
In terms of the density $g=1_A/\mup(A)$, a nonnegative increasing function, this is the bound
$\Mpin S(g)\le\ee^{\gamma_0\abs S}$ for the
integrals of $g$ under the measures $\mupin S$, that is, the constraint~\eqref{eq:tests} on the cube
$\cube T$ with $\gamma_0$ in the place of $\gamma$.

When $\gamma_0=\ee^{-L_0}$ with a number $L_0\ge1024$,
as in Lemma~\ref{lem:tradeoffhyp}, the condition on the means with exponent $\gamma_0$ therefore states exactly
that $g$ is a test in the sense of Definition~\ref{def:tests}, on the cube $\cube T$ and with $L_0$ in
the place of $L$.

A coordinate $i\in T$ is \emph{forced} for $A$ if every
member of $A$ contains $i$.

\begin{lemma}\label{lem:forced}
Let $T$ be a finite set of coordinates, let $A$ be a nonempty increasing event on $\cube T$, and let
$i\in T$ be forced for $A$. Then
\begin{equation}\label{eq:forced}
D(A)=D\bigl(A_{\{i\}}\bigr)+\theta\qquad\text{and}\qquad B(A)=B\bigl(A_{\{i\}}\bigr)+1 .
\end{equation}
Consequently, for every $S\subseteq T$ the subcube $\{x\subseteq T:\ x\supseteq S\}$ has $B=\abs S$ and
$D=\theta\abs S$. If $F=\{x\subseteq[n]:\ x\supseteq S\}$ with $S\subseteq[n]$, and $0<\gamma\le\theta$,
then
\begin{equation}\label{eq:subcube}
\gamma\abs J+\ln\frac1{\mupin J(F)}\ \ge\ \gamma\abs S\quad\text{for every }J\subseteq[n],\qquad
\text{with equality for }J=S .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the probability.} Every member $x$ of $A$ contains $i$, and $x\setminus\{i\}$ belongs to
$A_{\{i\}}$. Conversely $y\cup\{i\}\in A$ for every $y\in A_{\{i\}}$. So $A$ is the set of the points
$y\cup\{i\}$ with $y\in A_{\{i\}}$, and by~\eqref{eq:containS} for the set $\{i\}$,
\[\mup(A)=p\,\mup\bigl(A_{\{i\}}\bigr),\qquad D(A)=D\bigl(A_{\{i\}}\bigr)+\ln\frac1p=D\bigl(A_{\{i\}}\bigr)+\theta .\]

\emph{Step 2: the pivotal coordinates.} For every $x\in A$ the point $x\setminus\{i\}$ lacks the forced
coordinate $i$ and is outside $A$. By~\eqref{eq:Bindicator}, $\mup(A)\,B_i(A)=\mup(A)$, that is,
$B_i(A)=1$.

Let $j\in T$ with $j\ne i$, and let $x=y\cup\{i\}$ with $y\in A_{\{i\}}$. Then $j\in x$
exactly when $j\in y$, and $x\setminus\{j\}=(y\setminus\{j\})\cup\{i\}$ belongs to $A$ exactly when
$y\setminus\{j\}$ belongs to $A_{\{i\}}$. By~\eqref{eq:Bindicator} for $A$ and for $A_{\{i\}}$,
\[\mup(A)\,B_j(A)=p\,\mup\bigl(\{y\in A_{\{i\}}:\ j\in y,\ y\setminus\{j\}\notin A_{\{i\}}\}\bigr)
=p\,\mup\bigl(A_{\{i\}}\bigr)\,B_j\bigl(A_{\{i\}}\bigr).\]
With $\mup(A)=p\,\mup(A_{\{i\}})$ this gives $B_j(A)=B_j(A_{\{i\}})$.

Summing over the coordinates of $T$,
we obtain $B(A)=1+B(A_{\{i\}})$.

\emph{Step 3: subcubes.} Let $A=\{x\subseteq T:\ x\supseteq S\}$. If $S$ is empty, $A$ is the whole cube:
$D(A)=0$, and $B(A)=0$ because the set in~\eqref{eq:Bindicator} is empty for every $i$.

If $i\in S$, then
$i$ is forced for $A$, and $A_{\{i\}}$ is the subcube $\{y\subseteq T\setminus\{i\}:\ y\supseteq
S\setminus\{i\}\}$ of $\cube{T\setminus\{i\}}$. By~\eqref{eq:forced} and induction on $\abs S$ we get
$B(A)=\abs S$ and $D(A)=\theta\abs S$.

\emph{Step 4: the inequality~\eqref{eq:subcube}.} Let $F=\{x\subseteq[n]:\ x\supseteq S\}$ and
$J\subseteq[n]$. The section $F_J$ is the set of the points $y\subseteq[n]\setminus J$ with
$y\supseteq S\setminus J$, a subcube of $\cube{[n]\setminus J}$. By Step~3,
$\ln\bigl(1/\mupin J(F)\bigr)=D(F_J)=\theta\,\abs{S\setminus J}$. Since $\gamma\le\theta$,
\[\gamma\abs J+\ln\frac1{\mupin J(F)}=\gamma\abs J+\theta\,\abs{S\setminus J}
\ \ge\ \gamma\,\abs{J\cap S}+\gamma\,\abs{S\setminus J}=\gamma\abs S ,\]
so the left side is at least $\gamma\abs S$ for every $J$, with equality for $J=S$.
\end{proof}

The map $\Uavg_i$ defined before Lemma~\ref{lem:averaging} is used here on the cube $\cube T$, for
$i\in T$. Let $f\ge0$ be a function on $\cube T$ with the sections $f_1,f_0$ in direction $i$. At a point
$x\subseteq T\setminus\{i\}$ with $f_1(x)\ge f_0(x)$ the function $\Uavg_if$ has the same two values as
$f$, and at a point with $f_1(x)<f_0(x)$ both values are replaced by the mean $p\,f_1(x)+r\,f_0(x)$.
Lemma~\ref{lem:averaging} is applied on the cube $\cube T$ with the measure $\mup$.

\begin{lemma}\label{lem:sweep}
Let $T$ be a finite set of coordinates, and let $\Uavg$ be the composition of the maps $\Uavg_i$,
$i\in T$, each applied once, in a fixed order. For every function $f\ge0$ on $\cube T$:
\begin{enumerate}
\item[(i)] $\Uavg f$ is nonnegative and increasing;
\item[(ii)] $\int\Uavg f\,\dd\mup=\int f\,\dd\mup$;
\item[(iii)] $B_j(\Uavg f)\le B_j(f)$ for every $j\in T$, and therefore $B(\Uavg f)\le B(f)$;
\item[(iv)] if $A$ is an increasing event on $\cube T$ and $f\le1_A$, then $\Uavg f\le1_A$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: one map in its own direction.} Let $i\in T$ and $f\ge0$. Every value of $\Uavg_if$ is a
value of $f$ or a mean of two values of $f$, so $\Uavg_if\ge0$. At every point
$x\subseteq T\setminus\{i\}$ the value of $\Uavg_if$ at $x\cup\{i\}$ is at least its value at $x$, so
$\Uavg_if$ is nondecreasing in direction $i$.

If $f$ is nondecreasing in direction $i$, then
$\Uavg_if=f$; in particular $\Uavg_i1_A=1_A$ for every increasing event $A$.

The number $(f_1(x)-f_0(x))_+$ is the same for $\Uavg_if$ as for $f$ at a point $x$ where the two values
are kept. At a point where they are replaced by their mean the number $(f_1(x)-f_0(x))_+$ is $0$ for $f$, because $f_1(x)<f_0(x)$,
and $0$ for $\Uavg_if$, because the two new values are equal. Hence $B_i(\Uavg_if)=B_i(f)$.

\emph{Step 2: one map in another direction.} Let $j\in T$ with $j\ne i$, and let $f_1,f_0$ now be the
sections of $f$ in direction $j$, two functions on $\cube{T\setminus\{j\}}$.

The map $\Uavg_i$ changes
values only within pairs of points $x\cup\{i\}$, $x$, and the two points of such a pair agree in the
coordinate $j$. Hence the sections of $\Uavg_if$ in direction $j$ are $\Uavg_i(f_1)$ and $\Uavg_i(f_0)$,
where $\Uavg_i$ acts on the functions on $\cube{T\setminus\{j\}}$.

Suppose that $f$ is nondecreasing in direction $j$, that is, $f_1\ge f_0$. The map $\Uavg_i$ preserves
order by Lemma~\ref{lem:averaging}, so $\Uavg_i(f_1)\ge\Uavg_i(f_0)$, and $\Uavg_if$ is nondecreasing in
direction $j$.

For every $f\ge0$ we apply~\eqref{eq:noincrease} to the function $\tilde\psi(y,z)=(y-z)_+$, which is continuous,
convex and positively homogeneous on $[0,\infty)^2$. Multiplied by $p$, the inequality reads
\[B_j(\Uavg_if)=p\,\E_{-j}\bigl((\Uavg_if)_1-(\Uavg_if)_0\bigr)_+\ \le\ p\,\E_{-j}(f_1-f_0)_+=B_j(f).\]

\emph{Step 3: the composition.} We apply the maps $\Uavg_i$ to $f$ one after the other. Once $\Uavg_i$
has been applied, the function is nondecreasing in direction $i$ by Step~1, and by Step~2 every later
map keeps it nondecreasing in direction $i$. So $\Uavg f$ is nondecreasing in every direction.

For
$x\subseteq x'$ the point $x'$ is reached from $x$ by adding one coordinate at a time, hence
$\Uavg f(x)\le\Uavg f(x')$, and $\Uavg f$ is increasing. The function $\Uavg f$ is nonnegative by Step~1.
These two properties are~(i).

Each map $\Uavg_i$ preserves the integral with respect to $\mup$ by Lemma~\ref{lem:averaging}, which
gives~(ii). By Steps~1 and~2 no map $\Uavg_i$ increases $B_j$, for any $j\in T$, which gives~(iii).

For~(iv), let $f\le1_A$ with $A$ increasing. Since $\Uavg_i$ preserves order and $\Uavg_i1_A=1_A$ by
Step~1, we get $\Uavg_if\le\Uavg_i1_A=1_A$, and the same holds after each further map.
\end{proof}

\begin{lemma}\label{lem:layers}
Let $T$ be a finite set of coordinates, and let $f\ge0$ be an increasing function on $\cube T$ with
$\int f\,\dd\mup>0$. Then there are finitely many nonempty increasing events $A^\circ$ on $\cube T$, each
contained in $\{x:f(x)>0\}$, and numbers $\lambda_{A^\circ}>0$ with $\sum_{A^\circ}\lambda_{A^\circ}=1$,
such that
\begin{equation}\label{eq:layers}
B(f)=\Bigl(\int f\,\dd\mup\Bigr)\,\sum_{A^\circ}\lambda_{A^\circ}\,B(A^\circ).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the layers.} For a positive value $y$ of $f$, the \emph{layer} of $f$ at $y$ is the event
$\{f\ge y\}=\{x:f(x)\ge y\}$. The layer contains a point at which $f$ equals $y$, it is increasing
because $f$ is, and it is contained in $\{x:f(x)>0\}$.

Two different positive values of $f$ have
different layers, because the layer at the larger value contains no point at which $f$ takes the
smaller value.

\emph{Step 2: $f$ as a sum over its layers.} For a positive value $y$ of $f$ let $y'$ be the largest
number smaller than $y$ that is $0$ or a value of $f$.

Fix a point $x$. The layers that contain $x$ are the
layers at the positive values $y\le f(x)$, and the differences $y-y'$ of these values add up to $f(x)$.
Hence
\begin{equation}\label{eq:layersum}
f=\sum_y\,(y-y')\,1_{\{f\ge y\}},
\end{equation}
where the sum is over the positive values $y$ of $f$.

\emph{Step 3: the coefficients.} For the layer $A^\circ=\{f\ge y\}$ put
\[\lambda_{A^\circ}=\frac{(y-y')\,\mup(A^\circ)}{\int f\,\dd\mup}.\]
These numbers are positive. Integrating~\eqref{eq:layersum} with respect to $\mup$ gives
\[\int f\,\dd\mup=\sum_y\,(y-y')\,\mup(\{f\ge y\}),\]
so the sum of the numbers $\lambda_{A^\circ}$ is $1$.

\emph{Step 4: the variation.} For an increasing function $\tilde f\ge0$ on $\cube T$ the sections in a
direction $i$ satisfy $\tilde f_1\ge\tilde f_0$, so $B_i(\tilde f)=p\,\E_{-i}(\tilde f_1-\tilde f_0)$.
This expression is linear in $\tilde f$. The function $f$ and the indicators in~\eqref{eq:layersum} are
increasing, and therefore
\begin{align*}
B(f)&=\sum_y\,(y-y')\,B\bigl(1_{\{f\ge y\}}\bigr)
\by{\eqref{eq:Bindicator}}{=}\sum_y\,(y-y')\,\mup(\{f\ge y\})\,B(\{f\ge y\})\\*
&\by{Step 3}{=}\Bigl(\int f\,\dd\mup\Bigr)\,\sum_{A^\circ}\lambda_{A^\circ}\,B(A^\circ).\qedhere
\end{align*}
\end{proof}

For a nonempty set $S\subseteq T$ the variation of $A$ splits into three terms: one for the members of
$A$ that lack a coordinate of $S$, one for the section $A_S$, and one for the directions in $S$.

\begin{lemma}\label{lem:eventsplit}
Let $T$ be a finite set of coordinates, let $A$ be a nonempty increasing event on $\cube T$, and let
$S\subseteq T$ be nonempty. Put
\begin{equation}\label{eq:splitnotation}
p_{S\mid A}=\frac{p_S\,\mupin S(A)}{\mup(A)},\qquad
b_i=\ln\frac{\mupin S(A)}{\mupin{S\setminus\{i\}}(A)}\quad(i\in S),\qquad
A'=\{x\in A:\ S\not\subseteq x\}.
\end{equation}
\begin{enumerate}
\item[(i)] We have $\mup(A\setminus A')=p_{S\mid A}\,\mup(A)$ and $\mup(A')=(1-p_{S\mid A})\,\mup(A)$, so
that $p_{S\mid A}$ is the conditional probability, given $A$, that all coordinates of $S$ are present.
Here $0<p_{S\mid A}\le1$, with $p_{S\mid A}=1$ exactly when every coordinate of $S$ is forced for $A$,
and $0\le b_i\le\theta$ for every $i\in S$.
\item[(ii)] The variations of $A$, of the function $1_{A'}$ and of the section $A_S$ satisfy
\begin{equation}\label{eq:splitidentity}
\mup(A)\,B(A)=B(1_{A'})+p_{S\mid A}\,\mup(A)\,\Bigl[B(A_S)+\frac1r\sum_{i\in S}\bigl(1-\ee^{-b_i}\bigr)\Bigr].
\end{equation}
\item[(iii)] If $p_{S\mid A}<1$, there are finitely many nonempty increasing events $A^\circ$ on
$\cube T$, each contained in $A$, and numbers $\lambda_{A^\circ}>0$ with
$\sum_{A^\circ}\lambda_{A^\circ}=1$, such that
\begin{equation}\label{eq:splitinequality}
B(A)\ \ge\ (1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}\,B(A^\circ)+p_{S\mid A}\,B(A_S)
+\frac{p_{S\mid A}}r\sum_{i\in S}\bigl(1-\ee^{-b_i}\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: part~(i).} The event $A\setminus A'$ is the set of the members of $A$ that contain $S$,
and by~\eqref{eq:containS} its probability is $p_S\,\mupin S(A)=p_{S\mid A}\,\mup(A)$. It contains the
point $T$, so $p_{S\mid A}>0$, and it is a part of $A$, so $p_{S\mid A}\le1$.

Every point of $\cube T$
has positive measure. Hence $p_{S\mid A}=1$ exactly when $A'$ is empty, that is, when every member of
$A$ contains every coordinate of $S$.

By~\eqref{eq:fixone} the quotient
$\mupin S(A)/\mupin{S\setminus\{i\}}(A)$ lies between $1$ and $1/p$, so $0\le b_i\le\theta$.

\emph{Step 2: a direction $j\in T\setminus S$.} Take sections in direction $j$ and let
$x\subseteq T\setminus\{j\}$. Since $j\notin S$, the points $x\cup\{j\}$ and $x$ both contain $S$ or
both fail to contain $S$. In the first case $1_{A'}$ vanishes at both points and $1_A=1_{A\setminus A'}$
at both. In the second case $1_{A\setminus A'}$ vanishes at both points and $1_A=1_{A'}$ at both.

In
either case, at the point $x$,
\[\bigl(1_{A,1}-1_{A,0}\bigr)_+=\bigl(1_{A',1}-1_{A',0}\bigr)_++\bigl(1_{A\setminus A',1}-1_{A\setminus A',0}\bigr)_+ ,\]
and after multiplication by $p$ and integration over $x$,
\[B_j(1_A)=B_j(1_{A'})+B_j(1_{A\setminus A'}).\]

The event $A\setminus A'$ is increasing, and its members are the points $y\cup S$ with $y\in A_S$. For
such a member, $j\in y\cup S$ exactly when $j\in y$, and $(y\cup S)\setminus\{j\}$ belongs to
$A\setminus A'$ exactly when $y\setminus\{j\}$ belongs to $A_S$.

We use~\eqref{eq:Bindicator} for the
event $A\setminus A'$ on $\cube T$ and for the event $A_S$ on $\cube{T\setminus S}$:
\[B_j(1_{A\setminus A'})=p_S\,\mup\bigl(\{y\in A_S:\ j\in y,\ y\setminus\{j\}\notin A_S\}\bigr)
=p_S\,\mupin S(A)\,B_j(A_S)=p_{S\mid A}\,\mup(A)\,B_j(A_S).\]
The last two displays give
\begin{equation}\label{eq:splitoutside}
B_j(1_A)=B_j(1_{A'})+p_{S\mid A}\,\mup(A)\,B_j(A_S)\qquad(j\in T\setminus S).
\end{equation}

\emph{Step 3: a direction $i\in S$.} Take sections in direction $i$ and let
$x\subseteq T\setminus\{i\}$. The point $x$ lacks the coordinate $i$ of $S$, so $1_{A'}(x)=1_A(x)$.

If
$x\cup\{i\}$ fails to contain $S$, then $1_{A'}=1_A$ at $x\cup\{i\}$ as well, and the number
$(f_1(x)-f_0(x))_+$ is the same for $f=1_{A'}$ as for $f=1_A$. If $x\cup\{i\}$ contains $S$, that is,
if $x\supseteq S\setminus\{i\}$, then $1_{A'}$ vanishes at $x\cup\{i\}$ and this number is $0$ for
$f=1_{A'}$; for $f=1_A$ it is $1_A(x\cup\{i\})-1_A(x)$, because $A$ is increasing. Hence
\[B_i(1_A)-B_i(1_{A'})=p\,\E_{-i}\Bigl[1_{\{x\supseteq S\setminus\{i\}\}}\,\bigl(1_A(x\cup\{i\})-1_A(x)\bigr)\Bigr].\]

The points $x\subseteq T\setminus\{i\}$ that contain $S\setminus\{i\}$ are the points
$y\cup(S\setminus\{i\})$ with $y\subseteq T\setminus S$, and such a point has $p^{\abs S-1}$ times the
measure of the point $y$ of $\cube{T\setminus S}$. With $x\cup\{i\}=y\cup S$ the right side becomes
\[p_S\,\Bigl[\mupin S(A)-\mup\bigl(\{y\subseteq T\setminus S:\ y\cup(S\setminus\{i\})\in A\}\bigr)\Bigr].\]

By~\eqref{eq:conditioni} the probability inside the bracket equals
$\bigl(\mupin{S\setminus\{i\}}(A)-p\,\mupin S(A)\bigr)/r$. Since $r+p=1$, the bracket is
\[\frac{r\,\mupin S(A)-\mupin{S\setminus\{i\}}(A)+p\,\mupin S(A)}{r}
=\frac{\mupin S(A)-\mupin{S\setminus\{i\}}(A)}{r}\by{\eqref{eq:splitnotation}}{=}\mupin S(A)\,\frac{1-\ee^{-b_i}}{r},\]
and therefore
\begin{equation}\label{eq:splitinside}
B_i(1_A)-B_i(1_{A'})=p_{S\mid A}\,\mup(A)\,\frac{1-\ee^{-b_i}}{r}\qquad(i\in S).
\end{equation}

\emph{Step 4: part~(ii).} We add~\eqref{eq:splitoutside} over $j\in T\setminus S$
and~\eqref{eq:splitinside} over $i\in S$. The sum of $B_j(A_S)$ over the coordinates $j$ of the cube
$\cube{T\setminus S}$ is $B(A_S)$, so
\[B(1_A)=B(1_{A'})+p_{S\mid A}\,\mup(A)\,\Bigl[B(A_S)+\frac1r\sum_{i\in S}\bigl(1-\ee^{-b_i}\bigr)\Bigr],\]
and $B(1_A)=\mup(A)\,B(A)$ by~\eqref{eq:Bindicator}.

\emph{Step 5: part~(iii).} Let $p_{S\mid A}<1$, so that $A'$ is nonempty. The event $A'$ misses the
point $T$ and is therefore not increasing, and we replace its indicator by an increasing function.

Let
$\Uavg$ be as in Lemma~\ref{lem:sweep}, and put $f=\Uavg1_{A'}$. By Lemma~\ref{lem:sweep}(i) the function
$f$ is nonnegative and increasing, by~(ii) its integral is $\mup(A')=(1-p_{S\mid A})\,\mup(A)>0$, by~(iv) it satisfies $f\le1_A$ because $1_{A'}\le1_A$ and $A$ is
increasing, and by~(iii) $B(f)\le B(1_{A'})$.

Lemma~\ref{lem:layers} gives events $A^\circ$ and numbers
$\lambda_{A^\circ}$ for this $f$. Each $A^\circ$ is contained in $\{x:f(x)>0\}$, hence in $A$, and
\[B(1_{A'})\ \by{Lemma~\ref{lem:sweep}(iii)}{\ge}\ B(f)\by{\eqref{eq:layers}}{=}(1-p_{S\mid A})\,\mup(A)\sum_{A^\circ}\lambda_{A^\circ}\,B(A^\circ).\]
We insert this bound in~\eqref{eq:splitidentity} and divide by $\mup(A)$, which
gives~\eqref{eq:splitinequality}.
\end{proof}

\begin{lemma}\label{lem:maxset}
Let $T$ be a nonempty finite set of coordinates and let $A$ be a nonempty increasing event on
$\cube T$. For a nonempty set $S'\subseteq T$ let $b(S')$ be the number with
\begin{equation}\label{eq:bS}
\mupin{S'}(A)=\ee^{b(S')\abs{S'}}\,\mup(A).
\end{equation}
That is, fixing the coordinates of $S'$ to one multiplies the probability of $A$ by
$\ee^{b(S')}$ for each coordinate of $S'$. Let $b$ be the largest of the numbers $b(S')$, let $S$ be a nonempty set with $b(S)=b$, and let
$p_{S\mid A}$ and $b_i$ be the numbers in~\eqref{eq:splitnotation} for this set $S$. Then:
\begin{enumerate}
\item[(i)] $0\le b\le\theta$, and $A$ satisfies the condition on the means~\eqref{eq:momentcondition} with an
exponent $\gamma_0>0$ exactly when $b\le\gamma_0$;
\item[(ii)] $b_i\ge b$ for every $i\in S$;
\item[(iii)] $p_{S\mid A}=\ee^{-(\theta-b)\abs S}$ and $D(A_S)=D(A)-b\abs S$;
\item[(iv)] if no coordinate of $T$ is forced for $A$, then $p_{S\mid A}<1$ and $b<\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(i).} For a nonempty set $S'\subseteq T$ the bounds~\eqref{eq:fixall} say that
$1\le\ee^{b(S')\abs{S'}}\le p^{-\abs{S'}}$, that is, $0\le b(S')\le\theta$.

The inequality
in~\eqref{eq:momentcondition} is an equality for the empty set, and for a nonempty set $S'$ it says
that $b(S')\le\gamma_0$. So~\eqref{eq:momentcondition} holds exactly
when the largest of the numbers $b(S')$ is at most $\gamma_0$.

\emph{Part~(ii).} Let $i\in S$. If $S=\{i\}$, then $\mupin{S\setminus\{i\}}(A)=\mup(A)$ and
$b_i=\ln\bigl(\mupin S(A)/\mup(A)\bigr)=b$. If $S$ has at least two coordinates, then $S\setminus\{i\}$
is nonempty and $b(S\setminus\{i\})\le b$, so that by~\eqref{eq:bS}
\[\mupin{S\setminus\{i\}}(A)\ \le\ \ee^{b\,(\abs S-1)}\,\mup(A)\qquad\text{and}\qquad
\ee^{b_i}=\frac{\mupin S(A)}{\mupin{S\setminus\{i\}}(A)}\ \ge\ \frac{\ee^{b\abs S}\,\mup(A)}{\ee^{b\,(\abs S-1)}\,\mup(A)}=\ee^{b}.\]

\emph{Part~(iii).} By~\eqref{eq:splitnotation} and~\eqref{eq:bS}, and since $p_S=p^{\abs S}=\ee^{-\theta\abs S}$,
\[p_{S\mid A}=\frac{p_S\,\mupin S(A)}{\mup(A)}=\ee^{-\theta\abs S}\,\ee^{b\abs S},\qquad
D(A_S)=\ln\frac1{\mupin S(A)}=\ln\frac1{\mup(A)}-b\abs S=D(A)-b\abs S .\]

\emph{Part~(iv).} Let $i\in S$. By hypothesis $i$ is not forced for $A$, so some member of $A$ lacks
$i$, and this member belongs to the event $A'$ of~\eqref{eq:splitnotation}. Hence
$\mup(A')>0$ and $p_{S\mid A}<1$ by Lemma~\ref{lem:eventsplit}(i), and then $b<\theta$ by part~(iii).
\end{proof}

In Proposition~\ref{prop:reduction} the price $\gamma$ of a fixed coordinate stands in the conclusion,
and the second price $\gamma_0$ is the exponent of the condition on the means in the hypothesis.

\begin{proposition}\label{prop:reduction}%
Let $n\ge1$, and let $\gamma$, $\gamma_0$ and $\kappa_0$ be numbers with $0<\gamma<\kappa_0<\theta$ and
$0<\gamma_0<\theta$. Assume that
\begin{equation}\label{eq:reductionhyp}
D(A)\ \le\ \kappa_0\,B(A)
\end{equation}
for every set $T\subseteq[n]$ and every nonempty increasing event $A$ on $\cube T$ that satisfies the
condition on the means~\eqref{eq:momentcondition} with exponent $\gamma_0$. Put
\begin{equation}\label{eq:kdef}
k=\frac{\kappa_0-\gamma}{\theta-\kappa_0},\qquad\text{so that}\qquad
\gamma+k\theta=(1+k)\,\kappa_0=\frac{\kappa_0\,(\theta-\gamma)}{\theta-\kappa_0},
\end{equation}
and assume that
\begin{equation}\label{eq:conditionK}
\frac{(\gamma+k\theta)\,\bigl(1-\ee^{-\gamma_0}\bigr)}{r}\ \ge\ k\,\gamma_0+\gamma .
\end{equation}
Then every nonempty increasing family $F$ of subsets of $[n]$ has a set $J\subseteq[n]$ with
\begin{equation}\label{eq:reductionbound}
\gamma\abs J+\ln\frac1{\mupin J(F)}\ \le\ \gamma\,B(F)+k\,\Bigl(\theta\,B(F)-\ln\frac1{\mup(F)}\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
The number $k$ is positive, because $\gamma<\kappa_0<\theta$. The two identities in~\eqref{eq:kdef} hold
because
\[\gamma+k\theta=\frac{\gamma\,(\theta-\kappa_0)+(\kappa_0-\gamma)\,\theta}{\theta-\kappa_0}
=\frac{\kappa_0\,(\theta-\gamma)}{\theta-\kappa_0}\qquad\text{and}\qquad
1+k=\frac{\theta-\gamma}{\theta-\kappa_0}.\]

Fix a nonempty increasing family $F$ of subsets of $[n]$.

\emph{Step 1: a minimizing pair.} A \emph{pair} consists of a set $J\subseteq[n]$ and a nonempty
increasing event $A$ on $\cube{[n]\setminus J}$ that is contained in the section $F_J$. Such a pair plays
the part that the pairs $(J,P)$ play in Section~\ref{sec:maximizer}, with the event $A$ in the place of
the distribution $P$.

For a pair
$(J,A)$ put
\begin{equation}\label{eq:Obj}%
\Obj(J,A)=\gamma\abs J+(\gamma+k\theta)\,B(A)-k\,D(A).
\end{equation}

There are finitely many pairs, and $(\emptyset,F)$ is one of them. Let $\Obj^*$ be the smallest value
of $\Obj$ on the pairs. Among the pairs with $\Obj(J,A)=\Obj^*$ we fix one for which $\abs J$ is largest,
we call it $(J,A)$ from now on, and we put $T=[n]\setminus J$.

\emph{Step 2: no coordinate of $T$ is forced for $A$.} Suppose that $i\in T$ is forced for $A$. The
section $A_{\{i\}}$ is a nonempty increasing event on $\cube{T\setminus\{i\}}$. For $y\in A_{\{i\}}$ the
point $y\cup\{i\}$ belongs to $A$, hence to $F_J$, so that $y\cup\{i\}\cup J\in F$ and
$y\in F_{J\cup\{i\}}$. Thus $(J\cup\{i\},A_{\{i\}})$ is a pair, and by~\eqref{eq:forced}
\begin{align*}
\Obj\bigl(J\cup\{i\},A_{\{i\}}\bigr)&=\gamma\,(\abs J+1)+(\gamma+k\theta)\,\bigl(B(A)-1\bigr)-k\,\bigl(D(A)-\theta\bigr)\\
&=\Obj(J,A)+\gamma-(\gamma+k\theta)+k\theta=\Obj(J,A).
\end{align*}

The pair $(J\cup\{i\},A_{\{i\}})$ attains $\Obj^*$ with a set of $\abs J+1$ coordinates, which contradicts the choice of
$(J,A)$.

\emph{Step 3: two further pairs, if the condition on the means fails.} Suppose that $A$ does not satisfy the
condition on the means~\eqref{eq:momentcondition} with exponent $\gamma_0$. Then $T$ is nonempty, because for
the empty set $T$ the condition consists of the equality for $S=\emptyset$.

Let $S$, $b$, $p_{S\mid A}$
and $b_i$ be as in Lemma~\ref{lem:maxset}. By part~(i) of that lemma $b>\gamma_0$, by part~(ii) $b_i\ge b$
for every $i\in S$, and by part~(iv) and Step~2 we have $p_{S\mid A}<1$ and $b<\theta$. Also $p_{S\mid A}>0$ by Lemma~\ref{lem:eventsplit}(i). So
\[\gamma_0<b<\theta\qquad\text{and}\qquad0<p_{S\mid A}<1 .\]

Let $A^\circ$ and $\lambda_{A^\circ}$ be the
events and the numbers of Lemma~\ref{lem:eventsplit}(iii).

Each $(J,A^\circ)$ is a pair, because $A^\circ$ is a nonempty increasing event on $\cube T$ with
$A^\circ\subseteq A\subseteq F_J$. Also $(J\cup S,A_S)$ is a pair: the section $A_S$ is a nonempty
increasing event on $\cube{T\setminus S}$, and $A_S\subseteq(F_J)_S=F_{J\cup S}$.

\emph{Step 4: the three terms of $\Obj(J,A)$.} We multiply~\eqref{eq:splitinequality} by the positive
number $\gamma+k\theta$ and use $1-\ee^{-b_i}\ge1-\ee^{-b}$ for each of the $\abs S$ coordinates $i\in S$:
\begin{equation}\label{eq:descentB}
\begin{aligned}
(\gamma+k\theta)\,B(A)\ \ge\ {}&(1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}\,(\gamma+k\theta)\,B(A^\circ)
+p_{S\mid A}\,(\gamma+k\theta)\,B(A_S)\\
&+p_{S\mid A}\,\abs S\,\frac{(\gamma+k\theta)\,\bigl(1-\ee^{-b}\bigr)}{r}.
\end{aligned}
\end{equation}

For each $A^\circ$ we have $\mup(A^\circ)\le\mup(A)$ and hence $D(A^\circ)\ge D(A)$, and
$D(A_S)=D(A)-b\abs S$ by Lemma~\ref{lem:maxset}(iii). The numbers $(1-p_{S\mid A})\,\lambda_{A^\circ}$
and $p_{S\mid A}$ are positive, and since $\sum_{A^\circ}\lambda_{A^\circ}=1$ they satisfy the identity
$(1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}+p_{S\mid A}=1$. Therefore
\begin{align*}
D(A)&=(1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}\,D(A)+p_{S\mid A}\,D(A)\\
&\ \le\ (1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}\,D(A^\circ)+p_{S\mid A}\,\bigl(D(A_S)+b\abs S\bigr),
\end{align*}
and after multiplication by $-k<0$,
\begin{equation}\label{eq:descentD}
-k\,D(A)\ \ge\ -(1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}\,k\,D(A^\circ)-p_{S\mid A}\,k\,D(A_S)-p_{S\mid A}\,\abs S\,k\,b .
\end{equation}

The set $S$ is disjoint from $J$, so $\abs{J\cup S}=\abs J+\abs S$ and, by the same identity,
\begin{equation}\label{eq:descentJ}
\gamma\abs J=(1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}\,\gamma\abs J+p_{S\mid A}\,\gamma\abs{J\cup S}-p_{S\mid A}\,\abs S\,\gamma .
\end{equation}

\emph{Step 5: the sum.} For $y\ge0$ put
\begin{equation}\label{eq:gap}
\gap(y)=\frac{(\gamma+k\theta)\,\bigl(1-\ee^{-y}\bigr)}{r}-k\,y-\gamma .
\end{equation}

By the definition~\eqref{eq:Obj}, the sum of~\eqref{eq:descentB}, \eqref{eq:descentD}
and~\eqref{eq:descentJ} has $\Obj(J,A)$ on the left. On the right, the terms with $A^\circ$ add up to $\Obj(J,A^\circ)$, the terms with $A_S$ and $J\cup S$
add up to $\Obj(J\cup S,A_S)$, and the three last terms add up to $p_{S\mid A}\abs S\,\gap(b)$:
\begin{equation}\label{eq:descent}
\Obj(J,A)\ \ge\ (1-p_{S\mid A})\sum_{A^\circ}\lambda_{A^\circ}\,\Obj(J,A^\circ)+p_{S\mid A}\,\Obj(J\cup S,A_S)
+p_{S\mid A}\,\abs S\,\gap(b).
\end{equation}

\emph{Step 6: $\gap(b)>0$.} The second derivative of the function~\eqref{eq:gap} is
$\gap''(y)=-(\gamma+k\theta)\,\ee^{-y}/r<0$, so $\gap$ is strictly concave. The
assumption~\eqref{eq:conditionK} says that $\gap(\gamma_0)\ge0$. Since $\ee^{-\theta}=p$ and $1-p=r$,
\[\gap(\theta)=\frac{(\gamma+k\theta)\,(1-p)}{r}-k\theta-\gamma=0 .\]

By Step~3, $b=(1-z)\,\gamma_0+z\,\theta$ with a number $0<z<1$, and strict concavity gives
\[\gap(b)\ >\ (1-z)\,\gap(\gamma_0)+z\,\gap(\theta)\ \ge\ 0 .\]

\emph{Step 7: the condition on the means holds.} Every value of $\Obj$ on the right of~\eqref{eq:descent} is
the value at a pair, so it is at least $\Obj^*=\Obj(J,A)$, and the coefficients $(1-p_{S\mid A})\,\lambda_{A^\circ}$ and
$p_{S\mid A}$ of these values add up to $1$. Hence~\eqref{eq:descent} gives
$\Obj^*\ge\Obj^*+p_{S\mid A}\abs S\,\gap(b)$. This contradicts $p_{S\mid A}>0$, $\abs S\ge1$ and
$\gap(b)>0$. So $A$ satisfies the condition on the means~\eqref{eq:momentcondition} with exponent $\gamma_0$.

\emph{Step 8: the bound~\eqref{eq:reductionbound}.} By Step~7 the assumption~\eqref{eq:reductionhyp} applies to the event $A$ on
$\cube T$ and gives $\kappa_0\,B(A)\ge D(A)$. Hence
\begin{align*}
(\gamma+k\theta)\,B(A)-k\,D(A)&\by{\eqref{eq:kdef}}{=}(1+k)\,\kappa_0\,B(A)-k\,D(A)\\
&\ \by{\eqref{eq:reductionhyp}}{\ge}\ (1+k)\,D(A)-k\,D(A)=D(A).
\end{align*}

Since $A\subseteq F_J$, we have $\mup(A)\le\mup(F_J)=\mupin J(F)$, that is,
$D(A)\ge\ln\bigl(1/\mupin J(F)\bigr)$. With this bound and the last display,
\[\gamma\abs J+\ln\frac1{\mupin J(F)}\ \le\ \gamma\abs J+D(A)\ \by{\eqref{eq:Obj}}{\le}\ \Obj(J,A)\by{Step 1}{=}\Obj^*\ \by{Step 1}{\le}\ \Obj(\emptyset,F),\]
and
$\Obj(\emptyset,F)=(\gamma+k\theta)\,B(F)-k\ln\bigl(1/\mup(F)\bigr)$ is the right side
of~\eqref{eq:reductionbound}.
\end{proof}

Theorem~\ref{thm:tradeoff} supplies the assumption~\eqref{eq:reductionhyp}. In Lemma~\ref{lem:tradeoffhyp}
the number $L_0$ takes the place of $L$ in that theorem, so that the factor $\ee^{-L}$
in~\eqref{eq:tradeoff} becomes the second price $\gamma_0=\ee^{-L_0}$.

\begin{lemma}\label{lem:tradeoffhyp}
Let $L_0\ge1024$ and $\gamma_0=\ee^{-L_0}$, and let $\kappa(L_0)$ be the number that~\eqref{eq:kappa}
assigns to $L_0$. For every finite set $T$ of coordinates, every nonempty increasing event $A$ on
$\cube T$ that satisfies the condition on the means~\eqref{eq:momentcondition} with exponent $\gamma_0$ has
\[D(A)\ \le\ \kappa(L_0)\,c\,B(A).\]
\end{lemma}

\begin{proof}
If $T$ is empty, the cube has one point, $A$ consists of this point, and $D(A)=0=B(A)$.

Let $T$ be
nonempty and number its coordinates from $1$ to $\abs T$. Theorem~\ref{thm:tradeoff} then applies to
the cube $\cube T$ with all biases equal to $p$, to the event $A$, which is a nonempty increasing
family of subsets of $T$, and to the number $L_0$ in the place of $L$. All the weights $c_i$ are equal to $c$, so $\Bc(A)=c\,B(A)$, and the theorem gives a set $S\subseteq T$ with
\[\ee^{-L_0}\abs S+\ln\frac1{\mupin S(A)}\ \le\ \kappa(L_0)\,\Bc(A)=\kappa(L_0)\,c\,B(A).\]

By~\eqref{eq:momentcondition},
$\ln\bigl(1/\mupin S(A)\bigr)\ge\ln\bigl(1/\mup(A)\bigr)-\gamma_0\abs S=D(A)-\ee^{-L_0}\abs S$. The left
side of the display is therefore at least $D(A)$.
\end{proof}

\begin{lemma}\label{lem:deficitparameters}
Let $L\ge\max\bigl(1200,\,8\ln(1/r)\bigr)$ and put
\begin{equation}\label{eq:deficitparameters}
\gamma=\ee^{-L},\qquad\gamma_0=\frac{2L\gamma}{r},\qquad L_0=L-\ln\frac{2L}{r},\qquad
\kappa_0=\kappa(L_0)\,c,\qquad k=\frac{\kappa_0-\gamma}{\theta-\kappa_0}.
\end{equation}
Then:
\begin{enumerate}
\item[(a)] $\gamma_0=\ee^{-L_0}$ and $1024<0.8685\,L\le L_0<L$;
\item[(b)] $2/L<\kappa(L_0)\le2.672/L$;
\item[(c)] $r\le c$, $r\le\theta$ and $c/\theta\le1+\ln(1/r)\le1+L/8$;
\item[(d)] $0<\gamma<\kappa_0\le0.3363\,\theta$ and $0<\gamma_0<r/3<\theta$;
\item[(e)] $0<k<0.51$ and $k\le4.1\,c/(\theta L)$;
\item[(f)] the inequality~\eqref{eq:conditionK} holds for these numbers $\gamma$, $\gamma_0$ and $k$;
\item[(g)] for fixed $p$ and $L\to\infty$ we have $L\,\kappa(L_0)\to2$, $k\to0$ and $k\,\theta L/(2c)\to1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The hypothesis $L\ge8\ln(1/r)$ says that $\ln(1/r)\le L/8$, that is, $r\ge\ee^{-L/8}$.

\emph{Part~(a).} We have $\ln(1/\gamma_0)=L-\ln(2L/r)=L_0$, and $L_0<L$ because $2L/r>1$. Since
$\ln(2L/r)=\ln(2L)+\ln(1/r)$ and $\ln(1/r)\le L/8$,
\[L_0\ \ge\ \tfrac78\,L-\ln(2L).\]

The function $y\mapsto\ln(2y)/y$ has the derivative $(1-\ln(2y))/y^2$, which is negative for $y>\ee/2$.
Hence $\ln(2L)/L\le\ln(2400)/1200$ for $L\ge1200$. Since $2400=2^{11}\cdot\frac{75}{64}$, $\ln2<0.69315$
and $\ln(1+y)<y$ for $y>0$,
\[\ln2400=11\ln2+\ln\Bigl(1+\frac{11}{64}\Bigr)\ <\ 7.62465+0.171875\ <\ 7.8 .\]
So $\ln(2L)\le(7.8/1200)\,L=0.0065\,L$, and
\[L_0\ \ge\ (0.875-0.0065)\,L=0.8685\,L\ \ge\ 0.8685\cdot1200=1042.2\ >\ 1024 .\]

\emph{Part~(b).} The function $y\mapsto y-20\ln y$ has the derivative $1-20/y>0$ for $y>20$, and its
value at $y=1024$ is $1024-200\ln2>0$. With part~(a) this gives $0<L_0-20\ln L_0<L_0<L$, and
by~\eqref{eq:kappa}
\[\kappa(L_0)\ >\ \frac{2}{L_0-20\ln L_0}\ >\ \frac2L .\]

By Lemma~\ref{lem:kappa}, $L_0\,\kappa(L_0)\le2.32$. With $L_0\ge0.8685\,L$ and
$0.8685\cdot2.672=2.320632\ge2.32$,
\[\kappa(L_0)\ \by{Lemma~\ref{lem:kappa}}{\le}\ \frac{2.32}{L_0}\ \by{part~(a)}{\le}\ \frac{2.32}{0.8685\,L}\ \le\ \frac{2.672}{L}.\]

\emph{Part~(c).} For every $y>0$ we have $\ln y\le y-1$. At $y=p$ this gives
$\theta=\ln(1/p)\ge1-p=r$. At $y=r$ it gives $\ln(1/r)\ge1-r=p$, hence $c=r\ln(1/r)/p\ge r$. At $y=1/r$
it gives $\ln(1/r)\le1/r-1=p/r$, that is, $r\ln(1/r)\le p$; adding $p\ln(1/r)$ to both sides, we get
$\ln(1/r)\le p\,(1+\ln(1/r))$. With $\theta\ge r$, then with this bound, and then with $\ln(1/r)\le L/8$,
\[\frac c\theta=\frac{r\ln(1/r)}{p\,\theta}\ \le\ \frac{\ln(1/r)}{p}\ \le\ 1+\ln\frac1r\ \le\ 1+\frac L8 .\]

\emph{Part~(d).} Since $r\ge\ee^{-L/8}$ and $2\,\ee^{7L/8}>L$,
\[\kappa_0=\kappa(L_0)\,c\ \by{part~(b)}{>}\ \frac{2c}{L}\ \by{part~(c)}{\ge}\ \frac{2r}{L}\ \ge\ \frac{2\,\ee^{-L/8}}{L}\ >\ \ee^{-L}=\gamma ,\]
and again by parts~(b) and~(c),
\[\frac{\kappa_0}{\theta}=\kappa(L_0)\,\frac c\theta\ \le\ \frac{2.672}{L}\,\Bigl(1+\frac L8\Bigr)
=\frac{2.672}{L}+0.334\ \le\ \frac{2.672}{1200}+0.334\ <\ 0.3363 .\]

For the second price $\gamma_0$ we use $r^2\ge\ee^{-L/4}$, and then $\ee^{y}>y^2/2$ at $y=3L/4$, which gives
$\ee^{3L/4}>9L^2/32\ge6L$ because $L\ge22$:
\[\frac{\gamma_0}{r}=\frac{2L\,\ee^{-L}}{r^2}\ \le\ 2L\,\ee^{-3L/4}\ <\ \frac{2L}{6L}=\frac13 .\]
So $0<\gamma_0<r/3$, and $r/3<r\le\theta$ by part~(c).

\emph{Part~(e).} By part~(d), $\gamma<\kappa_0<\theta$, so $k>0$, and $1-\kappa_0/\theta\ge0.6637$.
Hence
\[k\ \by{\eqref{eq:deficitparameters}}{\le}\ \frac{\kappa_0}{\theta-\kappa_0}=\frac{\kappa_0/\theta}{1-\kappa_0/\theta}\ \le\ \frac{1}{0.6637}\cdot\frac{\kappa_0}{\theta}.\]
With $\kappa_0/\theta\le0.3363$ and $0.51\cdot0.6637=0.338487>0.3363$ this gives $k<0.51$. With
$\kappa_0/\theta\le2.672\,c/(\theta L)$ from part~(b) and $4.1\cdot0.6637=2.72117\ge2.672$ it gives
\[k\ \le\ \frac{2.672}{0.6637}\cdot\frac{c}{\theta L}\ \le\ \frac{4.1\,c}{\theta L}.\]

\emph{Part~(f).} We give a lower bound for the left side of~\eqref{eq:conditionK} minus $k\,\gamma_0$.
First, $1-\ee^{-\gamma_0}\ge\gamma_0-\gamma_0^2/2$. Second, $k\theta\le\gamma+k\theta$, that is,
$k\le(\gamma+k\theta)/\theta$. These two bounds give
\begin{equation}\label{eq:Kchain}
\begin{aligned}
\frac{(\gamma+k\theta)\,\bigl(1-\ee^{-\gamma_0}\bigr)}{r}-k\,\gamma_0
&\ \ge\ \frac{(\gamma+k\theta)\,(\gamma_0-\gamma_0^2/2)}{r}-\frac{(\gamma+k\theta)\,\gamma_0}{\theta}\\
&=(\gamma+k\theta)\,\gamma_0\,\Bigl(\frac1r-\frac1\theta-\frac{\gamma_0}{2r}\Bigr).
\end{aligned}
\end{equation}

For the bracket in~\eqref{eq:Kchain} we use that the function $y\mapsto-\ln(1-y)-2y/(2-y)$ on $[0,1)$ vanishes at $y=0$ and has the derivative
\[\frac1{1-y}-\frac{4}{(2-y)^2}=\frac{y^2}{(1-y)\,(2-y)^2}\ \ge\ 0 .\]
At $y=r$ this shows $\theta=-\ln(1-r)\ge2r/(2-r)$, that is, $1/\theta\le1/r-1/2$. By part~(d),
$\gamma_0/(2r)<1/6$. The bracket in~\eqref{eq:Kchain} is therefore at least $1/2-1/6=1/3$.

By~\eqref{eq:kdef} and parts~(b) and~(c), $\gamma+k\theta=(1+k)\,\kappa_0\ge\kappa_0>2c/L\ge2r/L$. The
right side of~\eqref{eq:Kchain} is therefore larger than
\[\frac{2r}{L}\cdot\gamma_0\cdot\frac13=\frac{2r}{3L}\cdot\frac{2L\gamma}{r}=\frac43\,\gamma\ \ge\ \gamma ,\]
which is~\eqref{eq:conditionK}.

\emph{Part~(g).} Let $p$ be fixed and $L\to\infty$. Then $L_0=L-\ln(2L/r)\to\infty$ and $L_0/L\to1$. By
Lemma~\ref{lem:kappa}, $L_0\,\kappa(L_0)\to2$, hence $L\,\kappa(L_0)\to2$, and
$\kappa_0=\kappa(L_0)\,c\to0$. By part~(b), $\gamma/\kappa_0\le L\gamma/(2c)=L\,\ee^{-L}/(2c)\to0$.
Therefore
\[k=\frac{\kappa_0}{\theta}\cdot\frac{1-\gamma/\kappa_0}{1-\kappa_0/\theta}\ \longrightarrow\ 0
\qquad\text{and}\qquad
\frac{k\,\theta L}{2c}=\frac{L\,\kappa(L_0)}{2}\cdot\frac{1-\gamma/\kappa_0}{1-\kappa_0/\theta}\ \longrightarrow\ 1 .\qedhere\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deficit}]
Let $L\ge\max\bigl(1200,\,8\ln(1/r)\bigr)$, and let $\gamma$, $\gamma_0$, $L_0$, $\kappa_0$ and $k$ be the
numbers in~\eqref{eq:deficitparameters}. Let $F$ be a nonempty increasing family of subsets of $[n]$
and $m=\mup(F)$.

\emph{Step 1: the bound with the coefficient $k$.} By Lemma~\ref{lem:deficitparameters}(a), $L_0\ge1024$
and $\gamma_0=\ee^{-L_0}$. Lemma~\ref{lem:tradeoffhyp} therefore gives the
assumption~\eqref{eq:reductionhyp} of Proposition~\ref{prop:reduction} with $\kappa_0=\kappa(L_0)\,c$ and
this $\gamma_0$. By Lemma~\ref{lem:deficitparameters}(d) we have $0<\gamma<\kappa_0<\theta$ and
$0<\gamma_0<\theta$, and by Lemma~\ref{lem:deficitparameters}(f) the assumption~\eqref{eq:conditionK}
holds.

Proposition~\ref{prop:reduction} gives a set $J\subseteq[n]$ with
\begin{equation}\label{eq:deficitexact}
\gamma\abs J+\ln\frac1{\mupin J(F)}\ \le\ \gamma\,B(F)+k\,\Bigl(\theta\,B(F)-\ln\frac1m\Bigr),
\end{equation}
in which the coefficient is
\begin{equation}\label{eq:kexact}
k=\frac{\kappa(L_0)\,c-\gamma}{\theta-\kappa(L_0)\,c},\qquad L_0=L-\ln\frac{2L}{r}.
\end{equation}

\emph{Step 2: the deficit.} The total influence is $I_p(F)=m'(p)$, and $\log_pm=\ln(1/m)/\theta$. The isoperimetric
inequality gives
\[m\,B(F)\by{\eqref{eq:Bcommon}}{=}p\,I_p(F)\ \by{\eqref{eq:isoperimetric}}{\ge}\ m\log_pm=\frac{m\ln(1/m)}{\theta},\]
that is,
$\theta\,B(F)-\ln(1/m)\ge0$, and by Lemma~\ref{lem:forced} this number is $0$ when $F$ is a subcube.

\emph{Step 3: the coefficient $4.1\,c/(\theta L)$.} By Lemma~\ref{lem:deficitparameters}(e),
$k\le4.1\,c/(\theta L)$. By Step~2 the inequality~\eqref{eq:deficitexact} remains true when $k$ is
replaced by any number $k'\ge k$, and for $k'=4.1\,c/(\theta L)$ it is~\eqref{eq:deficit}. By
Lemma~\ref{lem:deficitparameters}(g), $k=(2+o(1))\,c/(\theta L)$ as $L\to\infty$ for fixed $p$.

\emph{Step 4: subcubes.} Let $F=\{x\subseteq[n]:\ x\supseteq S\}$. By Lemma~\ref{lem:forced},
$B(F)=\abs S$ and $\ln(1/m)=\theta\abs S$, so the right side of~\eqref{eq:deficit} and the right side
of~\eqref{eq:deficitexact} equal $\gamma\abs S$. Since $\gamma<\theta$ by
Lemma~\ref{lem:deficitparameters}(d), the inequality~\eqref{eq:subcube} shows that the left side is at
least $\gamma\abs S$ for every $J$, with equality for $J=S$.
\end{proof}

\begin{remark}\label{rem:deficit}
Let $k$ be the coefficient~\eqref{eq:kexact}, let $\kappa_0=\kappa(L_0)\,c$, and let $k'\ge k$. For
the minimum over $J$ of $\gamma\abs J+\ln\bigl(1/\mupin J(F)\bigr)$ we have two bounds:
$\gamma\,B(F)+k'\,\bigl(\theta\,B(F)-\ln(1/m)\bigr)$ by Step~3 of the proof of Theorem~\ref{thm:deficit}, and
$\kappa(L)\,c\,B(F)$ by Theorem~\ref{thm:tradeoff} with the same $L$. The first is the smaller one
exactly when $k'\ln(1/m)>\bigl(\gamma+k'\theta-\kappa(L)\,c\bigr)\,B(F)$, that is, when
\[\ln\frac1m\ >\ \frac{\gamma+k'\theta-\kappa(L)\,c}{k'\theta}\cdot\theta\,B(F).\]

For $k'=k$ the fraction is $\bigl((1+k)\,\kappa_0-\kappa(L)\,c\bigr)/(k\theta)$ by~\eqref{eq:kdef}. Its
value for $p=1/2$ and $L=1200$ is $0.0098$ to four decimal places. For these $p$ and $L$ we have
$c=\theta=\ln2$ and $L_0=1200-\ln4800=1191.5236\ldots$, and the formula~\eqref{eq:kappa} gives
$\kappa(L)=0.00189296\ldots$ and $\kappa(L_0)=0.00190801\ldots$. Hence $\kappa_0=0.00132253\ldots$,
$k=0.00191166\ldots$, $(1+k)\,\kappa_0=0.00132506\ldots$ and $\kappa(L)\,c=0.00131210\ldots$, and the
denominator $k\theta=(1+k)\,\kappa_0-\gamma$ agrees with $(1+k)\,\kappa_0$ in these decimal places, because
$\gamma=\ee^{-1200}$.

The fraction tends to $0$ as $L\to\infty$
for fixed $p$, because $L\,\kappa_0/c$, $L\,\kappa(L)$ and $k\,\theta L/c$ tend to $2$ and $k$ tends to
$0$ (Lemmas~\ref{lem:kappa} and~\ref{lem:deficitparameters}(g)).

For the coefficient
$k'=4.1\,c/(\theta L)$ of~\eqref{eq:deficit} the fraction is $1-(L\,\kappa(L)-L\gamma/c)/4.1$. This
number lies between $0.43$ and $0.52$, because $2<L\,\kappa(L)\le2.32$ by~\eqref{eq:kappa} and
Lemma~\ref{lem:kappa}, and $0<L\gamma/c\le L\gamma/r\le L\,\ee^{-7L/8}$.
\end{remark}

\begin{remark}\label{rem:smalldeficit}
Let $k$ be the coefficient~\eqref{eq:kexact}. Let $\eps_{\mathrm{iso}}\ge0$ and suppose that
$\theta\,B(F)\le(1+\eps_{\mathrm{iso}})\ln(1/m)$. Then the
deficit is at most $\eps_{\mathrm{iso}}\ln(1/m)$ and $B(F)\le(1+\eps_{\mathrm{iso}})\log_pm$,
and~\eqref{eq:deficitexact} gives
\[\gamma\abs J+\ln\frac1{\mupin J(F)}\ \le\ \bigl(\gamma\,(1+\eps_{\mathrm{iso}})+k\,\theta\,\eps_{\mathrm{iso}}\bigr)\,\log_pm .\]
When $\eps_{\mathrm{iso}}\le\gamma/(k\theta)$, the right side is at most
$(2+\eps_{\mathrm{iso}})\,\gamma\log_pm$. The set $J$ then has at most $(2+\eps_{\mathrm{iso}})\log_pm$
coordinates, and $\mupin J(F)\ge\exp\bigl(-(2+\eps_{\mathrm{iso}})\,\gamma\log_pm\bigr)$, where $\log_pm$ is
the number of fixed coordinates of a subcube of measure $m$.

The upper bound $\gamma/(k\theta)$ for
$\eps_{\mathrm{iso}}$ in this statement is at least $L\gamma/(4.1\,c)$ by
Lemma~\ref{lem:deficitparameters}(e).

For comparison, the theorems quoted after Theorem~\ref{thm:deficit} in the
Introduction~\cite{KeLo,KeLi,Ellis,EKL} describe, up to a set of small relative measure, the families
of bounded deficit for the uniform measure and the families of small deficit for $\mup$ with $p$
bounded away from $1$.
\end{remark}
\section{Open problems}\label{sec:open}

\emph{The constant for families.} For $L\ge1024$ let $\kappa_\ast(L)$ be the least number such that every
nonempty increasing family $F$ under every product measure has a set $J$ of coordinates with
\[\ee^{-L}\abs{J}+\ln\frac1{\mupin{J}(F)}\ \le\ \kappa_\ast(L)\,\frac{\Bc(F)}{L},\]
and let $\kappa_\ast=\limsup_{L\to\infty}\kappa_\ast(L)$.

Theorem~\ref{thm:tradeoff} gives
$\kappa_\ast(L)\le L\,\kappa(L)$, and $L\,\kappa(L)\to2$ by Lemma~\ref{lem:kappa}; so $\kappa_\ast\le2$.
Proposition~\ref{prop:example}(a) gives, for each $L$, a family $F$ with $\Bc(F)>0$ for which the minimum
over $J$ of the left side equals $(1+o(1))\,\Bc(F)/L$; so $\kappa_\ast(L)\ge1+o(1)$ and $\kappa_\ast\ge1$.

Theorem~\ref{thm:tradeoff} follows from
the functional
inequality~\eqref{eq:functional}, and in that inequality the constant $2$ in front of $\Ec(Q)/L$ cannot be lowered when the
inequality is asked for all large $L$, by Theorem~\ref{thm:sharp}. The value of $\kappa_\ast$ is open.

The same gap appears in Conjecture~6(a), read with natural logarithms. Let $K(C)$ be the infimum of the
numbers $K$ for which Conjecture~6(a) holds with the constant $C$ and some $\delta>0$; it is nondecreasing
in $C$.

Theorem~\ref{thm:kk}, applied
with $\alpha$ close to $1$, gives $\ln K(C)\le(2+o(1))C$ as $C\to\infty$.

In the other direction, for
each fixed $p$ the numbers $C_\ell$ of Proposition~\ref{prop:example}(c) tend to infinity,
by~\eqref{eq:Cell} their differences $C_{\ell+1}-C_\ell$ are bounded above, and
$\ln K(C_\ell)\ge(c+o(1))\,C_\ell$, with the number $c$ of that proposition. Since $K(C)$ is nondecreasing in
$C$ and $c\to1$ as $p\to0$,
$\liminf_{C\to\infty}\ln K(C)/C\ge1$.

The limit inferior and the limit superior of $\ln K(C)/C$ as $C\to\infty$ lie between $1$ and $2$, and
their values are open.

\emph{Small values of $L$.} Theorem~\ref{thm:tradeoff} is stated for $L\ge1024$. The factor
$\ee^{1024}$ of the constant $K$ in Theorem~\ref{thm:kk} is the value of $\ee^{L}$ at the smallest of these
$L$: Step~4 of the proof of Theorem~\ref{thm:kk} takes $L=\max(1024,\,4.64\,C)$.

In the proofs, the bound
$L\ge1024$ is the hypothesis of the numerical inequalities of Lemmas~\ref{lem:kappa}
and~\ref{lem:parameters}, and their proofs use the values of the parameters at $L=1024$. The parameter $s$
of~\eqref{eq:parameters} is positive exactly when $L>20\ln L$, which for $L\ge2$ means $L>89.99\ldots$,
and a smaller lower bound for $L$ can be sought between this number and $1024$,
beginning with the numerical inequalities of these two lemmas.

An inequality of the form
$\ee^{-L}\abs{J}+\ln\bigl(1/\mupin{J}(F)\bigr)\le\kappa'\,\Bc(F)/L$ for every $L\ge1$, with an absolute
constant $\kappa'$, would give Conjecture~6(a) with $K=\tfrac12\,\ee^{\max(1,\,2\kappa'C)}$ and
$\delta=\ee^{-C}/2$: in Step~4 of the proof of Theorem~\ref{thm:kk} the numbers $1$ and $2\kappa'$
would take the places of $1024$ and $4.64$.

The constant $K=\tfrac12\,\ee^{\max(1,\,2\kappa'C)}$ is smaller than the constant $K$ of
Theorem~\ref{thm:kk} for every $C$ exactly when $\kappa'\le2.32$.

\emph{Arbitrary families.} The theorem of Keevash, Lifshitz, Long and Minzer quoted after
Theorem~\ref{thm:kk} holds for every Boolean function when $p\le1/2$~\cite[Theorem~1.5]{KLLM}.

Ellis conjectured
that for the uniform measure every family $A$ of measure $m\le1/2$ whose edge boundary has at most
$C\abs{A}\log_2(1/m)$ edges satisfies the conclusion of Conjecture~6(a), when the coordinates of the set
may be fixed to $0$ as well as to $1$~\cite[Conjecture~13]{Ellis}.

The tests of
Theorem~\ref{thm:functional} are increasing functions and its sets fix coordinates to $1$. A proof of
Ellis's conjecture, or of its analogue for $\mup$, along the lines of this paper would need a form of
Theorem~\ref{thm:functional} with both values $0$ and $1$.

\end{document}